\documentclass[11pt,reqno]{amsart}

\usepackage{geometry}

\title{Topological Hochschild Homology and Drinfeld's operator}
\author{Zhiyou Wu}

\usepackage{amsmath,amssymb,url,amsthm,mathtools,mathrsfs}
\usepackage{graphicx}
\usepackage{tikz-cd}
\usetikzlibrary{cd}
\usepackage{tikz}
\makeatletter
\newcommand*{\rom}[1]{\expandafter\@slowromancap\romannumeral #1@}
\makeatother

\usepackage{relsize} 
\usepackage[bbgreekl]{mathbbol} 
\usepackage{amsfonts} 
\DeclareSymbolFontAlphabet{\mathbb}{AMSb} 
\DeclareSymbolFontAlphabet{\mathbbl}{bbold} 
\newcommand{\prism}{{\mathbbl{\Delta}}}



\tikzset{
    labl/.style={anchor=north, rotate=90, inner sep=.8mm}
}

\newtheorem{proposition}{Proposition}[section]
\newtheorem{theorem}[proposition]{Theorem}
\newtheorem{example}[proposition]{Example}
\newtheorem{corollary}[proposition]{Corollary}

\newtheorem{remark}[proposition]{Remark}
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{warning}[proposition]{Warning}

\newcommand{\nc}{\newcommand}
\nc{\on}{\operatorname}

\usepackage[unicode,bookmarksnumbered,hidelinks]{hyperref}
\usepackage{microtype}
\newcommand{\THH}{\on{THH}}
\newcommand{\HH}{\on{HH}}
\newcommand{\TC}{\on{TC}^{-}}
\newcommand{\TP}{\on{TP}}
\newcommand{\Fil}{\on{Fil}}
\newcommand{\Gr}{\on{Gr}}
\newcommand{\Tot}{\on{Tot}}
\newcommand{\ev}{\on{ev}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\Sp}{\mathbb{S}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Ltensor}{\mathbin{\otimes^{\mathbb L}}}
\newcommand{\ctensor}{\mathbin{\widehat{\otimes}}}
\newcommand{\pd}[1]{\langle #1\rangle}
\newcommand{\wc}{W(k)}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\crys}{\mathrm{crys}}
\newcommand{\coker}{\on{Coker}}
\newcommand{\cN}{\mathcal N}
\newcommand{\tF}{\widetilde{\delta}}
\newcommand{\id}{\on{id}}
\newcommand{\Spec}{\on{Spec}}
\newcommand{\can}{\on{can}}
\newcommand{\Sym}{\on{Sym}}
\newcommand{\G}{\mathbb{G}}
\newcommand{\Cech}{\v Cech}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\begin{document}
\begin{abstract}
We use topological Hochschild homology to  construct the Drinfeld operators on the de Rham and crystalline cohomology of varieties over  perfect fields together with torsion mixed characteristic liftings. We recover the operators constructed by Drinfeld as special cases. We can produce new operators that change cohomological degrees, and our method works also for ramified liftings. It is based on a study of filtered Adams/descent spectral sequence of $\THH(\mathcal{O}/\omega^m) \to \THH(k) $ together with their even filtration. 
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}

Let $k$ be a perfect field of characteristic $p>0$. A smooth
$k$-scheme $X$ together with a smooth lift to $W_2(k)$ has a
natural $\mu_p$-action on its de Rham complex. This observation
of Drinfeld gives a decomposition indexed by $\Z/p$ refining the
decomposition in small degrees of Deligne and Illusie \cite{DI87}. See
\cite{Drinfeldprism}, \cite[Example 4.7.17 and Remark 4.7.18]{Bhatt-Lurie1},
\cite[Remark 5.16]{Bhatt-Lurie2} and
\cite[Theorem 5.4 and Corollary 5.6]{LiMondal}.
The purpose of this paper is to see the action directly in the
descent diagram for topological Hochschild homology, and to
determine what the same diagram gives over a ramified base and
before reduction of crystalline cohomology modulo $p$.
The same descent diagram gives operations
$H^a_{\dR}(X/k)\to H^{a+h}_{\dR}(X/k)$ for $h>0$.
They vanish on smooth affines. In Theorem~\ref{thm:intro-higher-dr}
we give examples in which they are nonzero for arbitrarily
large $h$ and show how they detect an obstruction to extending
the model. We also ask which classes lift and whether the
operators determine the lift of the scheme.

Let $K$ be a finite extension of $\wc[1/p]$ with residue field
$k$. Fix a uniformizer $\omega$ of $\cO=\mathcal O_K$ and let
$E_\omega(z)\in\wc[z]$ be its monic minimal polynomial.

\subsection{Conventions}
A bar denotes reduction to $k$. We write
$\mathfrak X$ for a smooth scheme over $\cO/\omega^m$,
$X=\mathfrak X_k$ and
$\mathfrak X_r=\mathfrak X\times_{\cO/\omega^m}\cO/\omega^r$
for $1\leq r\leq m$. On an affine open we use
$\mathfrak X=\Spec S$ and $X=\Spec R$, where $R=S/\omega$.
We write $\phi$ for Frobenius on $k$ and $\wc$, and
$M^{(1)}=M\Ltensor_{k,\phi}k$, $f^{(1)}=f\otimes_{k,\phi}1$
for the Frobenius twists. We view $\Omega^\bullet_{X/k}$ as a
complex on $X^{(1)}=X\times_{k,\phi}k$ by pushforward along the
relative Frobenius $F_{X/k}$. Its conjugate filtration is
$\tau_{\leq j}F_{X/k,*}\Omega^\bullet_{X/k}$, with graded pieces
$\Omega^j_{X^{(1)}/k}[-j]$ by Cartier. We usually omit $F_{X/k,*}$.
These truncations are taken before applying derived global sections.

All tensor products of filtered objects are derived. We take
topological homology theories with $\Z_p$-coefficients. For a
commutative algebra $D$ over a commutative ring spectrum $P$,
$\THH(D/P)$ denotes relative topological Hochschild homology,
with underlying spectrum the $p$-completion of
$D\Ltensor_{D\Ltensor_P D}D$. We omit $P$ for the sphere $\Sp$.
The circle $\mathbb T$ acts by rotation. Negative and periodic
topological cyclic homology are given respectively by
\[
 \TC(D/P)=\THH(D/P)^{h\mathbb T},\qquad
 \TP(D/P)=\THH(D/P)^{t\mathbb T}
\]
with $p$-completion understood. Here $h\mathbb T$ denotes
homotopy fixed points and $t\mathbb T$ the Tate construction.
We use $\HH$ for derived Hochschild homology of ordinary rings.
We normalize the B\"okstedt generator $u\in\THH_2(k)$ by the
class $[p]$ of $p$ in $(p)/(p^2)$ over $\wc$.

For a decreasing filtration, $\Gr^j$ denotes the cofiber of
$\Fil^{j+1}\to\Fil^j$. We use the even filtration $\Fil^\bullet_{\ev}$
on $\THH$ and the motivic filtrations on $\TC$ and $\TP$.
We call the filtration degree $j$ the weight. The notation
$[-2\bullet]$ shifts weight $j$ by $[-2j]$. Homological degree
$h$ after this shift corresponds to topological degree $2j+h$
before the shift. In cohomological notation $\pi_h=H^{-h}$.

The constructions on schemes are made on affine opens and
then by Zariski descent. In sheaf statements $\THH(X)$,
$\TC(X)$ and $\TP(X)$ stand for the corresponding sheaves
on $X$. In cohomology statements we apply derived global
sections, taking derived limits for completed complexes.

Write $k\pd x$ for the divided power algebra with basis $x^{[n]}$,
$n\geq0$. The Kronecker symbol $\delta_{a,b}$ equals $1$ if
$a=b$ and $0$ otherwise. For any specified basis of monomials,
$\on{pr}_w$ is the linear map sending a basis monomial $w'$ to
$\delta_{w,w'}$. In a product of modules we use the continuous
coordinate projection.

\subsection{The action on the de Rham complex}

\begin{theorem}\label{thm:intro-dr}
Let $\mathfrak X$ be smooth over $\cO/\omega^m$, $m\geq2$.
There is a functorial action on $\Omega^\bullet_{X/k}$, and hence
on $R\Gamma_{\dR}(X/k)$, of the affine group scheme
$\Spec\!\big((k\pd x)^{(1)}\big)$. Its coproduct is the Frobenius twist of
\[
 \Delta(x^{[n]})=\sum_{a+c=n}
              x^{[a]}(1-\overline{p/\omega}\,x)^c\otimes x^{[c]}.
\]
The action depends only on $\mathfrak X_2=\mathfrak X\bmod\omega^2$.
It preserves the conjugate filtration and acts on the $j$-th
graded piece by the character
$\big((1-\overline{p/\omega}x)^{-j}\big)^{(1)}$.
Write the coaction and its components in
$D(\cO_{X^{(1)}})$ as
\begin{equation}\label{eq:intro-dr-proj}
\begin{aligned}
 \rho_{\dR}^0\colon F_{X/k,*}\Omega^\bullet_{X/k}
  &\longrightarrow (k\pd x)^{(1)}\otimes_k F_{X/k,*}\Omega^\bullet_{X/k},\\
 D_n^{(1)}&=(\on{pr}_{(x^{[n]})^{(1)}}\otimes\id)\circ\rho_{\dR}^0.
\end{aligned}
\end{equation}
Thus $\on{pr}_{(x^{[n]})^{(1)}}((x^{[r]})^{(1)})=\delta_{n,r}$.
The superscript $0$ on $\rho_{\dR}^0$ refers to the homological
degree of the cooperations. On the whole complex we have
\[
 D_0^{(1)}=\id,\qquad
 D_n^{(1)}=\prod_{i=0}^{n-1}
           \big(D_1^{(1)}+i\,\overline{p/\omega}^{\,p}\id\big).
\]
\begin{enumerate}
\item If $K$ is unramified, the group is $\G_m^\sharp$, the
divided power envelope of the identity in $\G_m$. Restriction
to the subgroup $\mu_p$ defined by the Frobenius twist of
\[
 k\pd x\longrightarrow k[T]/(T^p-1),\qquad
 x^{[n]}\longmapsto\overline{\left(\frac{\omega}{p}\right)^n\frac{(1-T^{-1})^n}{n!}}
\]
is Drinfeld's action for the lift $\mathfrak X_2$ over $W_2(k)$.
The fraction is taken in $\wc[T]/(T^p-1)$ before reduction.
The weight on $\Omega^j_{X^{(1)}/k}[-j]$ is $j\bmod p$.
\item If $K$ is ramified, the group is the divided power additive
group $\G_a^\sharp$. The operator $D_1^{(1)}$ lowers the conjugate
filtration by one. For $j\geq1$ its component from step $j$ to
step $j-1$ on the associated graded is the Frobenius twist of
the boundary of
\[
 0\longrightarrow\Omega^{j-1}_{X/k}
 \xrightarrow{\ d\omega\wedge\ }\Omega^j_{\mathfrak X_2/k}|_X
 \longrightarrow\Omega^j_{X/k}\longrightarrow0
\]
shifted by $[-j]$. For $j=1$ this is the Frobenius twist of
the Kodaira--Spencer map. Since $p\in(\omega^2)$, we have
$\cO/\omega^2\simeq k[\omega]/(\omega^2)$. Here $d\omega$ is the
K\"ahler differential of $\omega$ over $k$, taken on $\mathfrak X_2$
and then restricted to $X$.
\end{enumerate}
\end{theorem}

We prove the formula for the action in Theorem~\ref{thm:operator}
and the two identifications in Propositions~\ref{prop:mup}
and~\ref{prop:ks}. The comparison in the first case uses the
classification of Li and Mondal. Corollary~\ref{cor:projectors}
gives the $\Z/p$-grading explicitly. In either case every
homomorphism from $\mu_{p^2}$ to the group in
Theorem~\ref{thm:intro-dr} factors through the $p$-th power
map to $\mu_p$ by Corollary~\ref{cor:mup2}.

\subsection{The Hopf algebroid of the special fiber}
We explain the origin of $x$ and of the Frobenius twist in
Theorem~\ref{thm:intro-dr}. Consider the filtered tensor product
\begin{equation}\label{eq:main-object}
 \Fil^\bullet_{\ev}\THH(k)
 \otimes_{\Fil^\bullet_{\ev}\THH(\cO/\omega^m)}
 \Fil^\bullet_{\ev}\THH(k).
\end{equation}

\begin{theorem}\label{thm:intro-thh}
Let $m\geq2$. In filtration degree $j\geq0$ we have
\[
 \Fil^j_{\ev}\THH(\cO/\omega^m)\simeq
 \tau_{\geq 2j-1}\THH(\cO/\omega^m).
\]
If $S$ is smooth over $\cO/\omega^m$ and $R=S/\omega$, the
canonical map
\[
 \Fil^\bullet_{\ev}\THH(S)
 \otimes_{\Fil^\bullet_{\ev}\THH(\cO/\omega^m)}
 \Fil^\bullet_{\ev}\THH(k)
 \longrightarrow \Fil^\bullet_{\ev}\THH(R)
\]
is an equivalence. For the B\"okstedt class $u$ corresponding to
$[p]$, the associated graded of \eqref{eq:main-object} gives a
graded Hopf algebroid over $k[u]$ with
\[
 \pi_*\!\left(k[u]\Ltensor_{\Gr^\bullet_{\ev}\THH(\cO/\omega^m)[-2\bullet]}k[u]\right)
  \cong k[u_L]\pd{b,f,c_0,c_1,\ldots}\otimes_k\Lambda_k(e,z_0,z_1,\ldots).
\]
Here $\pi_*$ is taken after shifting by $[-2j]$ in filtration
degree $j$. The degrees of the generators are
\[
\begin{array}{l|rrrrrr}
 \text{generator}&u_L&b&e&f&z_i&c_i\\ \hline
 \text{filtration degree }j&1&1&0&0&p^i&p^{i+1}\\
 \text{homological degree }h&0&0&1&2&1&2
\end{array}
\]
The two units agree on $k$ and send $u$ to $u_L$ and
$u_R=u_L-\overline{p/\omega}\,b$, respectively. The coproduct
$\Delta$ takes values in the tensor square over $k[u]$, with
$u_R\otimes1=1\otimes u_L$. On the generators we have
\[
\begin{aligned}
 \Delta(b)&=b\otimes1+1\otimes b,\qquad
 \Delta(e)=e\otimes1+1\otimes e,\\
 \Delta(f)&=f\otimes1+1\otimes f+\delta_{m,2}\,e\otimes e,\\
 \Delta(z_i)&=z_i\otimes1+1\otimes z_i
                    +2\delta_{m,2}\delta_{i,0}\,e\otimes b,\\
 \Delta(c_i)&=c_i\otimes1+1\otimes c_i
            +\overline{p/\omega}\,e\otimes z_{i+1}
            -\delta_{p,2}\,z_i\otimes z_i .
\end{aligned}
\]
Use the divided power addition formula on $b,f,c_i$, taking
divided powers of order at least two of each displayed product of
odd classes to be zero. The counit kills the exterior generators
and the positive divided powers.
\end{theorem}

The proof uses the polynomial cover
$\THH(\cO/\omega^m)\to\THH(\cO/\omega^m\,/\,\Sp[z])$,
$z\mapsto\omega$, where $\Sp[z]$ is the spherical monoid algebra
on the nonnegative integers. See Propositions~\ref{prop:descent-D}
and~\ref{prop:basechange} and Theorem~\ref{thm:whole-hopf}.
The images of $u_1=[E_\omega(z_1)]$ under the two maps agree
in the tensor product. By \eqref{eq:kchart} this says
\[
 \overline{E_\omega(0)/p}\,(u_R-u_L)
   =\overline{E_\omega'(0)}\,(t_{L,z_1}-t_{R,z_1}).
\]
Here $b=t_{L,z_1}-t_{R,z_1}$ is the difference of the two
conormal classes of $z_1$. Dividing by $\overline{E_\omega(0)/p}$
gives $u_R=u_L-\overline{p/\omega}\,b$.
The remaining generators
$e,f,z_i,c_i$ come from the resolution \eqref{eq:Tate-d}.
The change of coordinates \eqref{eq:strings} identifies the
coproduct with insertion of the middle vertex. In
Appendix~\ref{app:comparison} we compare with the unfiltered
tensor product. Proposition~\ref{prop:longer-lift} describes
the effect of increasing $m$ on the higher operations.

Since $b^p=0$, inverting either unit inverts both.
In filtration degree $j=0$ and homological degree $h=0$ the
classes are $x^{[n]}=b^{[n]}/u_L^n$. The factor in the coproduct
comes from $u_R/u_L$ in the first tensor factor. In filtration
degree $j$ the comparison
\[
 \big(\Gr^j_{\ev}\THH(R)[-2j]\big)^{(1)}
       \simeq\tau_{\leq j}\Omega^\bullet_{R/k}
\]
takes multiplication by $u$ to the inclusion of consecutive conjugate steps.

\subsection{Operators changing the de Rham degree}
The projection to homological degree zero in
Theorem~\ref{thm:intro-dr} forgets part of the coaction.
For example $z_0/u_L$ has filtration degree zero and
homological degree one. In cohomological notation its degree
is $-1$. Thus its coefficient on a class of de Rham degree
$a$ lies in de Rham degree $a+1$.

\begin{theorem}\label{thm:intro-higher-dr}
Let $\mathfrak X$ be smooth over $\cO/\omega^m$, $m\geq2$,
with $X$ quasi-compact and separated. There is a functorial
multiplicative coaction
\[
\begin{gathered}
 \rho_{\dR}\colon H^*_{\dR}(X/k)\\
 \longrightarrow
 \left(k\pd{x,f,c_i/u_L^{p^{i+1}}\mid i\geq0}
       \otimes_k\Lambda_k(e,z_i/u_L^{p^i}\mid i\geq0)\right)^{(1)}
       \otimes_k H^*_{\dR}(X/k).
\end{gathered}
\]
We write the right coaction with the cooperation first,
using the graded symmetry. Its coproduct is obtained from
Theorem~\ref{thm:intro-thh} by inverting $u_L$, taking
filtration degree zero and twisting by Frobenius. Each
factor uses its own left unit in the denominators. For a
basis monomial $w$ of homological degree $h$ in the divided
power and exterior generators, set
\[
 B_w^{(1)}=(\on{pr}_{w^{(1)}}\otimes\id)\rho_{\dR}
   \colon H^a_{\dR}(X/k)\longrightarrow H^{a+h}_{\dR}(X/k).
\]
In particular $B_{x^{[n]}}^{(1)}=D_n^{(1)}$ on cohomology.
\begin{enumerate}
\item All the coefficients are compositions of the $D_n^{(1)}$
and the following graded derivations. On input from conjugate
step $j$ of $H^a_{\dR}(X/k)$ their values lie in the indicated
steps of the target cohomology groups.
\[
\begin{array}{c|c|c}
  \text{operator} & \text{de Rham degree of the output} &
         \text{conjugate step}\\ \hline
  B_e^{(1)} & a+1 & j\\
  B_f^{(1)} & a+2 & j\\
  B_{z_i/u_L^{p^i}}^{(1)} & a+1 & j-p^i\\
  B_{c_i/u_L^{p^{i+1}}}^{(1)} & a+2 & j-p^{i+1}
\end{array}
\]
In particular all the $B_w^{(1)}$ with $h>0$ vanish on
de Rham cohomology if $X$ is affine.
\item Let $\beta$ be the Bockstein for multiplication by $p$
on $R\Gamma_{\crys}(X/\wc)$, followed by reduction modulo $p$.
On $H^*_{\dR}(X/k)$ one has
\[
\begin{aligned}
 B_e^{(1)}
  &=D_1^{(1)}\beta-\beta D_1^{(1)}-\overline{p/\omega}^{\,p}\beta,\\
 B_f^{(1)}
  &=-\beta B_{z_0/u_L}^{(1)}-B_{z_0/u_L}^{(1)}\beta,\\
 B_{c_i/u_L^{p^{i+1}}}^{(1)}
  &=\beta B_{z_{i+1}/u_L^{p^{i+1}}}^{(1)}
     +B_{z_{i+1}/u_L^{p^{i+1}}}^{(1)}\beta .
\end{aligned}
\]
Moreover $(B_e^{(1)})^2=-\delta_{m,2}B_f^{(1)}$.
\item Let $\operatorname{ob}(\mathfrak X)\in H^2(X,T_{X/k})$
be the obstruction to extending the model to $\cO/\omega^{m+1}$,
with sign as in \eqref{eq:ob-cocycle}.
Write $\iota_a:H^a(X,\cO_X)^{(1)}\to H^a_{\dR}(X/k)$ for the
map from conjugate step zero. Precomposing $B_{z_0/u_L}^{(1)}$
with the map from the first conjugate step gives the composite
\[
\begin{gathered}
 H^a(X^{(1)},\tau_{\leq1}F_{X/k,*}\Omega^\bullet_{X/k})
      \xrightarrow{\ \text{Cartier quotient}\ }
         H^{a-1}(X,\Omega^1_{X/k})^{(1)}\\
 \xrightarrow{\ (\operatorname{ob}(\mathfrak X)\smile -)^{(1)}\ }
      H^{a+1}(X,\cO_X)^{(1)}
       \xrightarrow{\ \iota_{a+1}\ } H^{a+1}_{\dR}(X/k).
\end{gathered}
\]
The cup product uses evaluation of vector fields on one-forms.
In particular for $t\in H^0(X,\cO_X)$,
\[
 B_{z_0/u_L}^{(1)}([t^{p-1}dt])=-B_f^{(1)}(t^p)
  =\iota_2\big((\operatorname{ob}(\mathfrak X)\smile dt)^{(1)}\big).
\]
If a smooth extension exists, the only possibly
nonzero coefficients of positive homological degree are
$B_{x^{[n]}e}^{(1)}=D_n^{(1)}B_e^{(1)}$.
\item For every $m\geq2$ and $h=2r+\epsilon>0$, $\epsilon\in\{0,1\}$,
there are smooth models for which
\[
 B_{e^\epsilon f^{[r]}}^{(1)}
   \colon H^0_{\dR}(X/k)\longrightarrow H^h_{\dR}(X/k)
\]
is nonzero. For $m\geq3$ the operators $B_f^{(1)}$ and
$B_{z_0/u_L}^{(1)}$ can distinguish two marked models which
agree modulo $\omega^{m-1}$ and have identical $D_n^{(1)}$
and $B_e^{(1)}$.
\end{enumerate}
\end{theorem}

For (1) see Propositions~\ref{prop:dr-filtration}
and~\ref{prop:dr-composition}. Proposition~\ref{prop:all-quotients}
computes these maps on the successive conjugate quotients
using the resolution \eqref{eq:dr-all-quotients}.
Corollaries~\ref{cor:dr-relations}
and~\ref{cor:higher-weights} give the commutation relations and
the effect on Drinfeld's $\mu_p$-weights. For (2) we compare
the periodic coaction modulo $p$ with $\rho_{\dR}$ in
Proposition~\ref{prop:dr-bockstein}. For the resulting
vanishing criterion see Corollary~\ref{cor:positive-liftable}.
On conjugate step zero
$B_e^{(1)}$ is induced by the negative of the boundary for
$\mathfrak X_2$, twisted by Frobenius. See
Proposition~\ref{prop:step-zero-operations} for both $B_e$ and $B_f$.
For (3) see Proposition~\ref{prop:first-step-z},
Corollary~\ref{prop:dr-obstruction} and
Proposition~\ref{prop:longer-lift}. For (4) see
Proposition~\ref{prop:nonzero-dr} and
Corollary~\ref{cor:distinguish-last-order}.
Examples~\ref{ex:proper-degree-one} and~\ref{ex:proper-z} exhibit
nonzero maps $H^1_{\dR}\to H^2_{\dR}$ on smooth proper schemes.
In the second example $B_{z_0/u_L}^{(1)}$ detects the last
order of a lift even when the degree-preserving operations
agree.

\subsection{Negative and periodic cyclic homology}
We give $\TC$ and $\TP$ their motivic filtrations. Choose the
generators of \eqref{eq:perfect-cyclic}. On homotopy groups the
canonical map $\can\colon\TC(k)\to\TP(k)$ is given by
\[
 \TC_*(k)=\wc[u,v]/(uv-p),\qquad
 \TP_*(k)=\wc[\sigma^{\pm1}],\qquad
 \can(u)=p\sigma,\quad \can(v)=\sigma^{-1}.
\]
We place $\TC_{2j}(k)$ and $\TP_{2j}(k)$ in motivic filtration
degree $j$ and homological degree $h=0$. The symbol $\ctensor$
denotes the derived tensor product in the circle filtration
\eqref{eq:circle}, followed by completion in that filtration for
each motivic filtration degree.

To specify the generators, take $z\mapsto0$ in the relative
calculation over $\Sp[z]$. By \eqref{eq:one-end} the polynomial
variable has divided powers $z^{[n]}$ in $\TP_*(k/\Sp[z])$.
There is a unique $t^{[n]}\in\TC_*(k/\Sp[z])$ with
$\can(t^{[n]})=z^{[n]}\sigma^n$. We use the same symbols for
their images under reduction at the second vertex. We use
$t^{[n]}=z^{[n]}\sigma^n$ also in the periodic calculation.

When $m=1$ reduction is the identity, so the two tensor products
below are the coefficient rings of $k$ in homological degree
zero. For $m\geq2$ we describe a basis of cycles.
Take $n,r\geq0$ and a sequence
of nonnegative integers $r_i$ of finite support, $i\geq0$.
Use the following rows in the indicated order, with $i$ increasing.
Omit every row of index zero. The last two columns give the degrees
of the \emph{lower} monomial.
\begin{equation}\label{eq:cyclic-rows}
\begin{array}{c|cc|c|cc}
 \text{index}&\text{lower}&\text{upper}&a_\lambda&
 \substack{\text{motivic filtration}\\\text{degree }j}&
 \substack{\text{homological}\\\text{degree }h}\\ \hline
 n   &t^{[n]}&e\,t^{[n-1]}&nv&n&0\\
 r   &Z_0 F^{[r-1]}&F^{[r]}&v&1&2r-1\\
 r_i &Z_{i+1} C_i^{[r_i-1]}&C_i^{[r_i]}&p&r_i p^{i+1}&2r_i-1
\end{array}
\end{equation}
Here $e,Z_i$ are exterior generators and $F,C_i$ are divided
power generators in the resolution of
Proposition~\ref{prop:cyclic-Tate}. In row $\lambda$ the
differential $\partial$ takes the upper monomial to $a_\lambda$
times the lower one. The upper monomial has homological degree
one higher. Its motivic filtration degree is one less in the
first two rows and unchanged in the last row. For $\TP$ substitute
$v=\sigma^{-1}$ throughout.

For a nonempty list distinguish the first available row $*$
in the following order.
\[
 \text{row of }r,\qquad
 \text{row of }n\text{ if }p\nmid n,\qquad
 \text{first row of type }r_i,\qquad
 \text{row of }n .
\]
Then $a_*$ divides every $a_\lambda$.
For a subset $I$ of the rows let $M_I$ be the ordered product
using the upper monomials precisely in $I$. Denote its motivic
filtration degree by $j_I$ and its homological degree by $h_I$.
For $*\notin I$ let $\epsilon_I$ be the sum of the homological
degrees of the factors of $M_I$ preceding row $*$. Put
\begin{equation}\label{eq:cyclic-cycle}
 \gamma_I=\frac{(-1)^{\epsilon_I}}{a_*}\,
                \partial M_{I\cup\{*\}} .
\end{equation}
Use the graded Leibniz rule and divide each coefficient before
passing to homology. The term from differentiating row $*$ is
$M_I$. All other terms use the upper monomial in that row.
For the empty list set $a_*=0$, $\gamma_\varnothing=1$ and
$j_\varnothing=h_\varnothing=0$.

\begin{theorem}\label{thm:intro-cyclic}
Let $m\geq2$. In motivic filtration degree $j$ and homological
degree $h$ the two algebras of cooperations are given by
\begin{subequations}\label{eq:intro-cyclic-all}
\begin{align}
 \pi_h\!\left(\TC_*(k)
    \ctensor_{\Gr^\bullet\TC(\cO/\omega^m)[-2\bullet]}
    \TC_*(k)\right)_j
 &\cong
 \prod_{n,r,(r_i)}
 \ \bigoplus_{\substack{*\notin I\\ h_I=h}}
 \left(\frac{\wc[u,v]}{(uv-p,a_*)}\right)_{\!j-j_I}\gamma_I ,
 \label{eq:intro-TC-all}\\
 \pi_h\!\left(\TP_*(k)
    \ctensor_{\Gr^\bullet\TP(\cO/\omega^m)[-2\bullet]}
    \TP_*(k)\right)_j
 &\cong
 \prod_{n,r,(r_i)}
 \ \bigoplus_{\substack{*\notin I\\ h_I=h}}
 \left(\frac{\wc[\sigma^{\pm1}]}{(a_*)}\right)_{\!j-j_I}\gamma_I .
 \label{eq:intro-TP-all}
\end{align}
\end{subequations}
The coefficient rings act through the left unit. Both algebras
vanish in negative homological degrees. For $h>0$ the only
possible coefficient modules
for $\TC$ are $k[u]$ if $r>0$ or $p\nmid n$, and $k[u,v]/(uv)$
otherwise. For $\TP$ the former summands vanish and the latter
have coefficients $k[\sigma^{\pm1}]$.

To multiply,
expand the two cycles of \eqref{eq:cyclic-cycle}, using exterior
signs and $x^{[a]}x^{[b]}=\binom{a+b}a x^{[a+b]}$ for each
divided power variable. Add the row indices. In the resulting
list keep just the monomials $M_I$ with $*\notin I$, replace
each by $\gamma_I$ and reduce its coefficient modulo the new
$a_*$. The empty list gives the unit.

In particular, in homological degree $h=0$ we obtain the
following isomorphisms of algebras graded by motivic filtration
degree $j$
\begin{subequations}\label{eq:intro-cyclic}
\begin{align}
 \pi_0\!\left(\TC_*(k)
    \ctensor_{\Gr^\bullet\TC(\cO/\omega^m)[-2\bullet]}
    \TC_*(k)\right)
 &\cong \frac{\big(\wc[u,v]/(uv-p)\big)\widehat{\pd t}}{(vt)},
     \label{eq:intro-TC}\\[2mm]
 \pi_0\!\left(\TP_*(k)
    \ctensor_{\Gr^\bullet\TP(\cO/\omega^m)[-2\bullet]}
    \TP_*(k)\right)
 &\cong \left(\frac{\wc\widehat{\pd z}}{(z)}\right)[\sigma^{\pm1}].
     \label{eq:intro-TP}
\end{align}
\end{subequations}
In homological degree $h=0$, the motivic filtration degrees of
$u,v,\sigma$ are $1,-1,1$, respectively. The class $t^{[n]}$
has filtration degree $j=n$ and $z^{[n]}$ has filtration degree
$j=0$. The hat on the divided powers denotes the product over
$n\geq0$ in each filtration degree. The ideals $(vt)$ and $(z)$
are the closures of the ordinary principal ideals.

The two units $\eta_L(a)=a\otimes1$ and $\eta_R(a)=1\otimes a$
agree on $\wc$. Define $L$ in \eqref{eq:intro-TC} and denote
its image in \eqref{eq:intro-TP} by the same letter
\[
 L=1+\phi\!\left(\frac{pE_\omega'(0)}{E_\omega(0)}\right)(p-1)!\,v^p t^{[p]}
 \xmapsto{\ \can\ }
 1+\phi\!\left(\frac{pE_\omega'(0)}{E_\omega(0)}\right)(p-1)!\,z^{[p]} .
\]
The values of the two units on the generators are
\[
\begin{aligned}
 \eta_L(u)&=u,            &\eta_R(u)&=u+\frac{pE_\omega'(0)}{E_\omega(0)}t,\\
 \eta_L(v)&=v,            &\eta_R(v)&=L^{-1}v,\\
 \eta_L(\sigma)&=\sigma,  &\eta_R(\sigma)&=L\sigma .
\end{aligned}
\]

The coproducts are induced by the middle cofaces in the
Amitsur diagrams of the reduction maps
\[
 \Gr^\bullet\TC(\cO/\omega^m)[-2\bullet]\longrightarrow\TC_*(k),
 \qquad
 \Gr^\bullet\TP(\cO/\omega^m)[-2\bullet]\longrightarrow\TP_*(k).
\]
To compute their targets in all degrees use two copies of
\eqref{eq:cyclic-rows} over the same left coefficient ring,
one for each of the two remaining vertices after evaluation at
the first vertex. Choose a single distinguished row for the
combined list, taking the smallest $p$-adic valuation of $n$
if only rows of the first type occur. In these coordinates
$\Delta_{\TC}$ and $\Delta_{\TP}$ send $\gamma_I$ to the same
cycle in the copy for the last vertex. The change to consecutive
vertices is given in Section~\ref{subsec:derived-cyclic}.
In positive homological degrees this target can contain
$\on{Tor}$ classes, as in \eqref{eq:mixed-coproduct} and
\eqref{eq:mixed-periodic}. Formula \eqref{eq:all-boundary}
computes the integral coproducts using reduction modulo $p$.

In homological degree $h=0$ we have for every $n\geq0$
\[
\begin{aligned}
 \Delta_{\TC}(t^{[n]})&=\sum_{a+b=n}
        t^{[a]} L^{\lfloor b/p\rfloor-b}\otimes t^{[b]},\\
 \Delta_{\TP}(z^{[n]})&=\sum_{a+b=n}
        z^{[a]} L^{\lfloor b/p\rfloor}\otimes z^{[b]}.
\end{aligned}
\]
The first identity is in motivic filtration degree $j=n$ and the
second in motivic filtration degree $j=0$. The targets are the
ordinary tensor squares of the algebras on the right of
\eqref{eq:intro-TC} and \eqref{eq:intro-TP} over
$\wc[u,v]/(uv-p)$ and $\wc[\sigma^{\pm1}]$, respectively,
completed in the total divided power index. In each square we use
$\eta_R$ on the first factor and $\eta_L$ on the second. Thus
$1\otimes v=L^{-1}v\otimes1$ and $1\otimes\sigma=L\sigma\otimes1$.
The counits are induced by multiplication and kill the positive
divided powers.

In motivic filtration degree $j=0$ and homological degree $h=0$,
$\Delta_{\TP}$ makes $\wc\widehat{\pd z}/(z)$ a complete Hopf
algebra over $\wc$. Let $W$ be the scheme of $p$-typical Witt
vectors over $\wc$ and let $W[p]=\ker([p]\colon W\to W)$.
With $X_0$ the first Witt coordinate we have
\[
 \Gamma(W[p],\cO_{W[p]})\cong\wc\pd{X_0}/(pX_0).
\]
After completion in the divided power index we have an
isomorphism of complete Hopf algebras
\[
 \frac{\wc\widehat{\pd{X_0}}}{(pX_0)}
    \xrightarrow{\ \sim\ }\frac{\wc\widehat{\pd z}}{(z)},
 \qquad
 X_0^{[n]}\longmapsto\frac{(pn)!}{p^n n!}\,z^{[pn]} .
\]
In particular $X_0$ maps to $(p-1)!\,z^{[p]}$. The coproduct
on the left is induced by the Witt vector law
\[
 (X,Y)\longmapsto X+Y+
    \underline{\phi\!\left(\frac{pE_\omega'(0)}{E_\omega(0)}\right)}XY .
\]
The underline denotes the image under the canonical map
$\wc\to W(\wc)$ of $\delta$-rings.
\end{theorem}

The use of ordinary ideals in \eqref{eq:intro-cyclic} is important.
For instance $z z^{[n-1]}=n z^{[n]}$ gives, in motivic filtration
degree $j=0$ and homological degree $h=0$ for $\TP$, an
isomorphism of $\wc$-modules
\[
 \wc\widehat{\pd z}/(z)
   \cong\wc\times\prod_{n>0}(\wc/n)z^{[n]} .
\]
Thus $z=0$ and $z^{[p]}$ generates a copy of $k$.

For example, for $i\geq0$ the two rows $n=p$, $r_i=1$
give a class in motivic filtration degree $j=p-1+p^{i+1}$ and
homological degree $h=2$,
\[
 e\,t^{[p-1]} Z_{i+1}-v\,t^{[p]} C_i .
\]
In both algebras its coefficient module is the left coefficient
ring modulo $p$. Neither monomial separately is a cycle. See
\eqref{eq:degree-two-list} for the other generators in
homological degree two and \eqref{eq:even-periodic-delta}
for the periodic coproduct of this class when $i=0$.

Propositions~\ref{prop:cyclic-descent} and~\ref{prop:circle-interchange}
reduce the calculation to relative cyclic homology. We prove
\eqref{eq:intro-cyclic-all} and the multiplication rule in
Proposition~\ref{prop:cyclic-all}. For the units and the coproducts
in homological degree zero see Theorems~\ref{thm:cyclic-units},
\ref{thm:witt} and~\ref{thm:TC-closed} and
Corollary~\ref{cor:witt-binomial}.

\subsection{Operators on crystalline cohomology}
Write $\cN^{\geq j}$ for step $j$ of the Nygaard filtration and use derived
reduction for complexes with finite coefficients. In particular
$R\Gamma_{\crys}(X/\wc)/n$ denotes the cofiber of
multiplication by $n$ on $R\Gamma_{\crys}(X/\wc)$.

In motivic filtration degree $j$ write $\rho_{\TC,j}$
and $\rho_{\TP,j}$
for the coactions of \eqref{eq:higher-N-coaction} on the shifted
graded complexes. They send $y$ to $1\otimes y$ at the right
vertex and apply the descent isomorphism to the left vertex.
In the resulting complex of cooperations over the left
coefficients use the basis
\[
  \gamma_I,\quad (-1)^{\epsilon_I}M_{I\cup\{*\}}
       \qquad (*\notin I)
\]
for each nonempty list of \eqref{eq:cyclic-rows}.
Let $\on{pr}_{\gamma_I}$ be the identity on the pair
\[
    (-1)^{\epsilon_I} M_{I\cup\{*\}}
          \xrightarrow{\ a_*\ }\gamma_I
\]
and zero on the empty list and all other pairs. This is a
projection of complexes by \eqref{eq:cyclic-pair}. In the
notation for the projection the list is understood. For the
single row $n>0$ the pair is
$e\,t^{[n-1]}\xrightarrow{nv}t^{[n]}$.
For $\TP$ multiply the source vector by $\sigma^{1-n}$ and
the target vector by $\sigma^{-n}$. Since $v=\sigma^{-1}$,
the pair in weight zero is
$e\,z^{[n-1]}\xrightarrow{n}z^{[n]}$.
Denote these two projections by $\on{pr}_{t^{[n]}}$ and
$\on{pr}_{z^{[n]}}$, respectively. We tensor the projections
over the left coefficients with the identity of the smooth
complex, then take weight $j$ and derived global sections.

\begin{theorem}\label{thm:intro-crys}
Let $\mathfrak X$ be smooth over $\cO/\omega^m$, $m\geq2$.
The following coefficient operations in homological degree
$h=0$ depend only on $\mathfrak X\bmod\omega^2$.
\begin{enumerate}
\item For $\TC$ in motivic filtration degree $j\in\Z$ and
$n>0$, the composite
$(\on{pr}_{t^{[n]}}\ctensor\id)_j\circ\rho_{\TC,j}$ is a map
\[
\begin{gathered}
 \cN^{\geq j}R\Gamma_{\crys}(X/\wc)\\[-1mm]
 \longrightarrow
 \on{cofib}\!\left(
  \cN^{\geq j-n+1}R\Gamma_{\crys}(X/\wc)
  \xrightarrow{\ n\,\mathrm{incl}\ }
  \cN^{\geq j-n}R\Gamma_{\crys}(X/\wc)\right).
\end{gathered}
\]
\item For $\TP$ in motivic filtration degree $j=0$ put
$P_n=(\on{pr}_{z^{[n]}}\ctensor\id)_0\circ\rho_{\TP,0}$. Thus
\[
 P_n:R\Gamma_{\crys}(X/\wc)\longrightarrow
                        R\Gamma_{\crys}(X/\wc)/n,\qquad n>0.
\]
It vanishes for $p\nmid n$. By adjunction it gives an endomorphism
with $\wc/n$-coefficients. Composition with the boundary for
multiplication by $n$ gives integral operations
\[
 H^a_{\crys}(X/\wc)\longrightarrow H^{a+1}_{\crys}(X/\wc)[n],
\]
where $[n]$ on the right denotes the $n$-torsion subgroup.
\item Under crystalline--de Rham comparison the reduction of
$P_{pn}$ satisfies
\[
 \overline P_{pn}=(-1)^nD_n^{(1)}
 \quad\text{on } R\Gamma_{\dR}(X/k),\qquad n\geq1.
\]
Here $\overline P_{pn}$ is adjoint to the composite of $P_{pn}$
with reduction from coefficients modulo $pn$ to coefficients
modulo $p$.
\end{enumerate}

For each list and subset $I$ in \eqref{eq:intro-cyclic-all}
with $*\notin I$ and positive homological degree $h_I$,
the two maps in motivic filtration degree $j$ are
\[
 (\on{pr}_{\gamma_I}\ctensor\id)_j\circ\rho_{\TC,j},
 \qquad
 (\on{pr}_{\gamma_I}\ctensor\id)_j\circ\rho_{\TP,j}.
\]
Here $j_I$ is the motivic filtration degree of $\gamma_I$.
We remove the factors $\sigma^j$ and $\sigma^{j-j_I}$ in
the periodic source and target. Write $\Gr_{\cN}^q$ for the
cofiber of the inclusion of Nygaard step $q+1$ into step $q$.
\begin{enumerate}
\setcounter{enumi}{3}
\item If $r>0$ or $p\nmid n$, the operation for $\TC$ is
\[
 \cN^{\geq j}R\Gamma_{\crys}(X/\wc)
   \longrightarrow
  \big(\Gr_{\cN}^{j-j_I}R\Gamma_{\crys}(X/\wc)\big)[h_I].
\]
The corresponding summand for $\TP$ is zero.
\item If $r=0$ and $p\mid n$, including $n=0$, we have a
commutative square
\[
\begin{tikzcd}[column sep=large]
 \cN^{\geq j}R\Gamma_{\crys}(X/\wc) \arrow[r]\arrow[d]&
 \big(\cN^{\geq j-j_I}R\Gamma_{\crys}(X/\wc)/p\big)[h_I]\arrow[d]\\
 R\Gamma_{\crys}(X/\wc)\arrow[r]&
 \big(R\Gamma_{\crys}(X/\wc)/p\big)[h_I].
\end{tikzcd}
\]
The top and bottom arrows are for $\TC$ and $\TP$, respectively.
The bottom arrow induces an operation of degree $h_I$ on the
de Rham complex and, by the integral Bockstein, maps
\[
 H^a_{\crys}(X/\wc)\longrightarrow
 H^{a+h_I+1}_{\crys}(X/\wc)[p].
\]
\end{enumerate}
The operations in (4) and (5) vanish if $\mathfrak X$ lifts
smoothly to $\cO/\omega^{m+1}$.
\end{theorem}

The comparison in (3) uses the two different maps from $\TC$ to
$\TP$. In the relative coordinates of Theorem~\ref{thm:intro-cyclic}
we have
\[
 \can(t^{[n]})=z^{[n]}\sigma^n,\qquad
 \phi^{h\mathbb T}(t^{[n]})
      =\frac{(pn)!}{p^n n!}z^{[pn]}\sigma^n .
\]
The second coefficient reduces to $(-1)^n$ modulo $p$.
See Theorem~\ref{thm:crystalline} for (1)--(3),
Proposition~\ref{prop:coefficients} for composition and products,
Corollary~\ref{cor:higher-crys} for (4)--(5) and
Proposition~\ref{prop:longer-lift} for the vanishing.
Corollary~\ref{cor:all-adjoints} computes every periodic
operation of (5) on de Rham cohomology from the coaction of
Theorem~\ref{thm:intro-thh} and the crystalline Bockstein.
The Bockstein term in \eqref{eq:corrected-coaction} comes
from changing the initial vertex and vanishes in the ramified
case. See \eqref{eq:first-even-adjoint} for the first mixed
example.
The Adams spectral sequences for reduction to $k$ are given in
\eqref{eq:adams} and \eqref{eq:cyclic-adams}.

\subsection{Convergence and recovery of the lift}
How much of $\mathfrak X$ is determined by the operators on
$X$? A marking of a lift is an identification of its special
fiber with $X$. All isomorphisms of marked lifts respect this
identification. We distinguish a map on cohomology from the
coherent coaction on complexes of sheaves. The latter consists
of the descent isomorphism with its multiplication and its
compatibilities on strings of all lengths.

In motivic filtration degree $j=0$ we use the following
circle-filtered complex of periodic cooperations
\[
 \mathcal K_{\TP}(z_0,z_1)_0\simeq
 \left(\TP_*(k)
    \ctensor_{\Gr^\bullet\TP(\cO/\omega^m)[-2\bullet]}
                         \TP_*(k)\right)_0 .
\]
This retains all homological degrees $h$. Write
$C^\bullet_{\mathfrak X}$ for the cosimplicial algebra of
sheaves \eqref{eq:coherent-nerve} built from the $\THH$
coaction. Its degree $s$ uses $s$ consecutive arrows, with
$\Gr^\bullet_{\ev}\THH(X)[-2\bullet]$ at the first vertex.
It is formed before inverting $u$ or taking homotopy groups.

\begin{theorem}\label{thm:intro-recovery}
Let $\mathfrak X$ be smooth over $\cO/\omega^m$, $m\geq2$.
On each affine open of $X$ the formula
\[
 \mathcal U_{\mathfrak X}(a\otimes c)
              =(a\otimes1)\rho_{\TP,0}(c)
\]
defines a filtered automorphism of
$\mathcal K_{\TP}(z_0,z_1)_0\ctensor_{\wc}R\Gamma_{\crys}(-/\wc)$,
where the crystalline complex carries the Nygaard filtration.
These automorphisms are compatible with restriction. Together
with their multiplicative descent data on strings they recover
the coactions for $\THH$, $\TC$ and $\TP$ in all degrees.
\begin{enumerate}
\item In filtration degree $j\geq0$, the Adams spectral sequence
\eqref{eq:adams} converges strongly to the homotopy groups of
$\Gr^j_{\ev}\THH(\mathfrak X)$ locally on $\mathfrak X$.
With $N=m(j+1)$ its page $E_{N+1}$ vanishes in descent
degrees $s\geq N$. The two sequences \eqref{eq:cyclic-adams}
converge strongly at each finite circle cutoff, with bounds
\eqref{eq:cyclic-bounds}. The derived limits of the resulting
totalizations compute the motivic graded pieces of $\TC$ and
$\TP$ of the lift. If $X$ is proper, the two spectral
sequences on derived global sections converge strongly without
a circle cutoff. In motivic filtration degree $j=0$ their
limiting edge in cohomological degree $a$ is
\[
  \on{im}\big(H^a(\Gr^0\TP(\mathfrak X))
                 \longrightarrow H^a_{\crys}(X/\wc)\big).
\]
\item Taking filtration degree $j=0$ and then homological
degree $h=0$ of the partial totalizations gives natural
isomorphisms of sheaves of $\cO/\omega^m$-algebras
\[
  \pi_0\Tot_s(C^\bullet_{\mathfrak X})_0
    \cong \cO_{\mathfrak X}/\omega^{s+1}\cO_{\mathfrak X},
             \qquad s\geq0 .
\]
They identify the tower maps with reduction. In particular
the coherent multiplicative coaction on sheaves through
descent degree $m-1$ determines the marked lift.
\item Two marked lifts have the same endomorphism $D_1^{(1)}$
of $\tau_{\leq1}F_{X/k,*}\Omega^\bullet_{X/k}$ in
$D(\cO_{X^{(1)}})$ if and only if their marked reductions
modulo $\omega^2$ are isomorphic. In the unramified case
one can use just the weight-one projector of Drinfeld's
$\mu_p$-action on this complex.
\item If $\mathfrak X$ extends smoothly to $\cO/\omega^{m+1}$,
the homotopy class of $\mathcal U_{\mathfrak X}$ as a
filtered linear map of sheaves depends only on the marked
first thickening.
\item For $p>3$ and every $m\geq2$ there are smooth proper
surfaces with two marked lifts that differ modulo $\omega^2$
and have equivalent multiplicative descent diagrams after
derived global sections, inducing the identity on the marked
special fiber complexes.
\end{enumerate}
\end{theorem}

We construct $\mathcal U_{\mathfrak X}$ in
Proposition~\ref{prop:total-crystalline} and give the formula
for every motivic filtration degree in \eqref{eq:total-periodic}.
For (1) see Propositions~\ref{prop:adams}
and~\ref{prop:cyclic-bound} and Corollary~\ref{cor:complete-convergence}.
In Section~\ref{sec:reconstruction} we assemble the operations
on all de Rham cohomology into one automorphism
\eqref{eq:universal-operator} over the graded Hopf algebra
\eqref{eq:all-coefficients}. Theorems~\ref{thm:recover-sheaf}
and~\ref{thm:first-recovery} prove (2) and (3).
Corollaries~\ref{cor:adams-edge} and~\ref{cor:prismatic-edge}
identify the classes in coherent and crystalline cohomology
which lift. Corollary~\ref{cor:first-global} describes exactly
what $H^1_{\dR}$ detects at first order.
Proposition~\ref{prop:linear-information} proves (4).
Example~\ref{ex:long-cubics} gives two higher order lifts
with the same individual operations in all homological degrees.
Proposition~\ref{prop:global-surface} proves (5).

\subsection*{Acknowledgements}
We are grateful to the support of the
National Key R\&D Program of China (Grant No.~2025YFA1018000).
The author would also like to Shizhang Li for discussions. 
\section{Even filtration on \texorpdfstring{$\THH(\cO/\omega^m)$}{THH of the base}}\label{sec:descent}

\subsection{Conventions on descent}
We follow the Adams indexing convention of \cite{Lecturesynthetic}.
For a decreasing filtration $F$ we have
\[
 E_1^{n,s}=\pi_n\Gr^s F,\qquad
 d_r:E_r^{n,s}\longrightarrow E_r^{n-1,s+r}.
\]
For a cosimplicial spectrum $X^\bullet$, write
$\Tot_s X^\bullet=\lim_{\Delta_{\leq s}}X^\bullet$ and
$\Tot_{-1}X^\bullet=0$. Apply the convention to the fibers of
$\Tot X^\bullet\to\Tot_{s-1}X^\bullet$. Thus
\begin{equation}\label{eq:descent-index}
 E_1^{n,s}=N^s\pi_{n+s}X^\bullet,\qquad
 E_2^{n,s}=H^s(\pi_{n+s}X^\bullet).
\end{equation}
Here $N^s$ is the intersection of the kernels of the codegeneracies
and $d_1=\sum_i(-1)^i d^i$ on normalized cochains.
In \eqref{eq:descent-index} $s$ is the descent degree and $n$
is the topological degree in the abutment. We write $j$ for
the filtration degree of a motivic graded piece and $h$ for
homological degree after shifting it by $[-2j]$. Thus a term
in these degrees contributes to $n=2j+h-s$.

Recall that if $D\to P$ is a map of commutative ring spectra, the
cooperations and their coproduct are given by the upper row of
\[
\begin{tikzcd}[column sep=large]
 P\otimes_D P \arrow[r,"1\otimes\eta\otimes1"]\arrow[d,equal]&
 P\otimes_D P\otimes_D P \arrow[d,"\sim"]\\
 P\otimes_D P \arrow[r,"\Delta"]&
 (P\otimes_D P)\otimes_P(P\otimes_D P).
\end{tikzcd}
\]
In the upper row $\eta:D\to P$ is inserted between the two factors.
In the lower right corner we use the right unit on the first tensor
factor and the left unit on the second one. All tensor products of
spectra and complexes in this paper are derived. When we pass to
homotopy groups we use the ordinary tensor product only after verifying
flatness, or when taking $\pi_0$ of a connective tensor product.
For instance, if $\pi_*(P\otimes_D P)$ is flat over $\pi_*P$, the
cosimplicial homotopy groups of the Amitsur resolution of $D\to P$
are the cobar diagram of a graded Hopf algebroid. This identifies
the $E_2$-term of \eqref{eq:descent-index}. Convergence to $D$ is a
separate assertion. We use this distinction also for filtered rings.

\subsection{The polynomial cover}
By \cite[Definition 2.2.15 and Corollary 2.2.17]{Evenfil},
if a ring spectrum admits a $p$-completely evenly faithfully
flat cover by an even ring, its $p$-complete even filtration in
degree $j$ is obtained by applying $\tau_{\geq 2j}$ to the terms
of the \Cech\ nerve and totalizing. We use the following description. All the variables
$z_i$ map to $\omega$. For the special fiber they all map to zero.

We use $\THH_i$, $\HH_i$, $\TC_i$ and $\TP_i$ for the homotopy
groups in topological degree $i$, with $*$ denoting all degrees.

\begin{lemma}\label{comeuu}
For $q\geq 0$ there is an isomorphism of graded rings
\begin{align}
 &\THH_*(\cO/\omega^m\,/\,\Sp[z_1,\ldots,z_{q+1}])\notag\\
 &\qquad\cong
 (\cO/\omega^m)[u_1]\pd{t_{z_1^m},t_{z_2-z_1},\ldots,t_{z_{q+1}-z_q}} .
 \label{eq:polynomial-chart}
\end{align}
Odd homotopy groups vanish. The brackets denote the divided power
polynomial algebra. Each displayed generator has topological degree
$2$, or weight $1$. The generator $u_1$ corresponds to $E_\omega(z_1)$.
The subscript of a divided power generator specifies the equation
which defines its conormal class. The map from absolute $\THH$ to
the term $q=0$ is evenly faithfully flat, and \eqref{eq:polynomial-chart}
is the homotopy of its \Cech\ nerve.
\end{lemma}

\begin{proof}
By \cite[Proposition 3.7]{Krause2022} the case of one variable follows
from
\[
 \THH(\cO/\omega^m\,/\,\Sp[z])
 \simeq \THH(\cO/\Sp[z])\otimes_{\Z[z]}
                 \HH(\Z[z]/z^m\,/\,\Z[z]).
\]
Here and below the topological terms are $p$-completed. In particular
the first factor has homotopy $\cO[u_1]$. The identifications in
degree two are
\[
\begin{tikzcd}[column sep=small]
\THH_2(\cO/\Sp[z]) \arrow[r,"\sim"]&
 \HH_2(\cO/\wc[z]) \arrow[r,"\sim"]&
 (E_\omega(z))/(E_\omega(z))^2 \\
\HH_2(\Z[z]/z^m\,/\,\Z[z]) \arrow[rr,"\sim"]&&
 (z^m)/(z^m)^2 .
\end{tikzcd}
\]
The bottom row may be computed integrally. For the remaining variables
use base change for relative $\THH$ along the diagonal which sends all
the $z_i$ to $z$. After tensoring with the first factor, the additional
factor is
\[
 \HH(\Z[z]\,/\,\Z[z_1,\ldots,z_{q+1}]).
\]
Indeed $\THH(\cO/\omega^m\,/\,\Sp[z_1])$ is an algebra over
$\Z[z_1]$ after forgetting the circle action. We may therefore
linearize the spherical diagonal over $\Z$ in this tensor product.
Its kernel over $\Z$ is generated by the regular sequence
$z_2-z_1,\ldots,z_{q+1}-z_q$. The Hochschild--Kostant--Rosenberg
filtration \cite{Antieau2019} for a regular quotient has graded terms
$\Gamma^i(I/I^2)[2i]$, where $I$ is its defining ideal. Thus it
computes the homotopy rings here, with no extensions in a fixed
degree. These factors are free over $\Z[z]$.

For the last assertion observe that for any ordinary ring $S$
equipped with a map $\Sp[z]\to S$, there is a pushout of underlying
commutative ring spectra
\[
\begin{tikzcd}
 \HH(\Z[z]/\Z)\arrow[r]\arrow[d]&\Z[z]\arrow[d]\\
 \THH(S)\arrow[r]&\THH(S/\Sp[z]).
\end{tikzcd}
\]
This follows from base change along $\THH(\Sp[z])\to\Sp[z]$
and the $\Z$-algebra structure on $\THH(S)$.
The top map is evenly free by \cite[Proposition 4.2.4]{Evenfil}.
The iterated pushouts give precisely the displayed polynomial bases.
For $S=\cO/\omega^m$ they are already $p$-complete, since the
underlying spectra are modules over $\cO/\omega^m$.
\end{proof}

\begin{remark}\label{rem:descendable}
One also has descent before taking the filtration. Indeed, the fiber
of $\HH(\Z[z]/\Z)\to\Z[z]$ is $1$-connective whereas the source
is $1$-truncated. The map from the tensor square of the fiber to the
source is therefore null as a module map. This proves descendability
in the sense of \cite[Definition 3.18]{Mathew2016}, and the same holds
after base change. For several polynomial variables one applies the
argument successively.
\end{remark}

\begin{warning}\label{warn:singular-diagonal}
Although $\omega^m=0$ in $\cO/\omega^m$, replacing $\Sp[z]$
by $\Sp[z]/z^m$ changes the diagonal in Lemma~\ref{comeuu}.
For $m>1$ the map
\[
 \Z[z_1,z_2]/(z_1^m,z_2^m)\longrightarrow\Z[z]/z^m,
 \qquad z_1,z_2\longmapsto z
\]
has kernel $I=(z_2-z_1)$. Its generator is a zero divisor, since
\[
 (z_2-z_1)\sum_{i=0}^{m-1}z_1^i z_2^{m-1-i}=z_2^m-z_1^m=0.
\]
Writing $z_2=z_1+(z_2-z_1)$ and expanding $z_2^m$ modulo $I^2$
gives the conormal module
\[
 I/I^2\cong \frac{\Z[z]}{(z^m,mz^{m-1})}\cdot[z_2-z_1].
\]
This is also the degree-two relative Hochschild homology of
the diagonal by the Hochschild--Kostant--Rosenberg filtration.
Thus the free divided power calculation of \eqref{eq:polynomial-chart}
already fails in degree two for the truncated base.
\end{warning}

\subsection{The two units}
Let us spell out all the maps of the Hopf algebroid of the polynomial
cover. The two maps
\[
 \THH_*(\cO/\omega^m\,/\,\Sp[z])
 \ \substack{\xrightarrow{\ \eta_L\ }\\[-1mm]\xrightarrow[\ \eta_R\ ]{}}
 \ \THH_*(\cO/\omega^m\,/\,\Sp[z_1,z_2])
\]
are induced by the two substitutions in the following diagram.
\[
\begin{tikzcd}[column sep=large]
 \wc[z] \arrow[r,"z\mapsto z_1"]\arrow[dr,"z\mapsto\omega"']&
 \wc[z_1,z_2]\arrow[d]\\
 &\cO/\omega^m\\
 \wc[z]\arrow[r,"z\mapsto z_2"']\arrow[ur,"z\mapsto\omega"]&
 \wc[z_1,z_2]\arrow[u].
\end{tikzcd}
\]
The common kernel in $\wc[z_1,z_2]$ is
$(E_\omega(z_1),z_1^m,z_2-z_1)$. Modulo its square one has
\[
 E_\omega(z_2)=E_\omega(z_1)+E_\omega'(\omega)(z_2-z_1),\qquad
 z_2^m=z_1^m+m\omega^{m-1}(z_2-z_1).
\]
In the next two formulas $u=[E_\omega(z)]$ is the relative
generator in the source. The two units are given by
\begin{align}
 \eta_L(u)&=u_1,\qquad
 \eta_R(u)=u_1+E_\omega'(\omega)t_{z_2-z_1},\label{eq:unit-cover}\\
 \eta_L(t_{z^m}^{[r]})&=t_{z_1^m}^{[r]},\qquad
 \eta_R(t_{z^m}^{[r]})=
 \sum_{i=0}^r (m\omega^{m-1})^i t_{z_1^m}^{[r-i]} t_{z_2-z_1}^{[i]} .
 \label{eq:unit-cover-y}
\end{align}
Both units are the identity on $\cO/\omega^m$. For the last
formula one first works over $\Z[z]/z^m$, with $m z^{m-1}$ in
place of $m\omega^{m-1}$. The map is a map of Hochschild homology
rings of regular quotients. The formula on powers determines the
formula on divided powers there since these rings are $\Z$-torsion
free. One can now substitute $z=\omega$. For $m\geq 2$ the terms
with $i\geq 2$ vanish. For $m=1$ they must be retained.

To compute the coproduct use the diagram of equations
\[
\begin{tikzcd}
 \Z[z_1,z_3]\arrow[r,hook]\arrow[d]&
 \Z[z_1,z_2,z_3]\arrow[d]\\
 \Z[z]\arrow[r,equal]&\Z[z].
\end{tikzcd}
\qquad
 z_3-z_1\longmapsto(z_2-z_1)+(z_3-z_2).
\]
Linearizing the additional factor in the proof of
Lemma~\ref{comeuu} and using torsion freeness once more gives
\begin{equation}\label{adfde}
 \Delta(t_{z_2-z_1}^{[r]})=\sum_{i=0}^r
        t_{z_2-z_1}^{[i]}\otimes t_{z_2-z_1}^{[r-i]} .
\end{equation}
In the three-variable ring the two factors on the right become
$t_{z_2-z_1}^{[i]}$ and $t_{z_3-z_2}^{[r-i]}$, respectively.
The counit takes $t_{z_2-z_1}^{[r]}$ to zero for $r>0$, and
reversal interchanges the two units and takes $t_{z_2-z_1}^{[r]}$
to $(-1)^r t_{z_2-z_1}^{[r]}$. This finishes the calculation of
the Hopf algebroid of the polynomial cover.

\begin{remark}
For $\cO$ itself one omits $t_{z_1^m}$ and all of its positive divided
powers. This recovers \cite[Proposition 4.15]{Liu2022}, with
$z_2-z_1$ in place of the opposite difference. Here the map on
divided powers was computed before extension of scalars to
$\cO/\omega^m$.
\end{remark}

\subsection{The descent differential}
Let $D$ be the derivation of weight $-1$ on
$(\cO/\omega^m)[u_1]\pd{t_{z_1^m}}$ given by
\begin{equation}\label{eq:D}
 D(u_1)=E_\omega'(\omega),\qquad
 D(t_{z_1^m}^{[r]})=m\omega^{m-1}t_{z_1^m}^{[r-1]} \quad (r>0).
\end{equation}
Write $M_j$ for its restriction from filtration degree $j$ to
filtration degree $j-1$.
Numbering the columns from $i=0$ to $j$ by
$u_1^i t_{z_1^m}^{[j-i]}$, the $i$-th column has entries
$iE_\omega'(\omega)$ in row $i-1$ and $m\omega^{m-1}$ in row $i$.
Rows outside $0,\ldots,j-1$ are omitted.
Thus the matrix is
\[
 M_j=\begin{pmatrix}
 m\omega^{m-1}& E_\omega'(\omega)& & &\\
 &m\omega^{m-1}&2E_\omega'(\omega)& &\\
 &&\ddots&\ddots&\\
 &&&m\omega^{m-1}&j E_\omega'(\omega)
 \end{pmatrix}.
\]

\begin{proposition}\label{prop:descent-D}
For every filtration degree $j\geq 0$,
$\Gr^j_{\ev}\THH(\cO/\omega^m)[-2j]$ is the two-term complex
given by the matrix $M_j$ above. Its source is in homological
degree $h=0$ and its target is in homological degree $h=-1$.
Restoring the shift gives
\[
 \pi_n\Gr^j_{\ev}\THH(\cO/\omega^m)=
 \begin{cases}
 \ker M_j& n=2j,\\
 \coker M_j& n=2j-1,\\
 0&\text{otherwise}.
 \end{cases}
 \qquad
 \Fil^j_{\ev}\THH(\cO/\omega^m)\simeq
 \tau_{\geq 2j-1}\THH(\cO/\omega^m).
\]
\end{proposition}

\begin{proof}
The formulas \eqref{eq:unit-cover}--\eqref{eq:unit-cover-y}
give the coaction $x\mapsto\sum_{r\geq0}D^r(x)t_{z_2-z_1}^{[r]}$.
Indeed the Leibniz rule for $D^r$ gives the binomial coefficients
in the product of divided powers. Thus our cosimplicial ring is
the cochain diagram for the additive divided power group acting on
$(\cO/\omega^m)[u_1]\pd{t_{z_1^m}}$. Over $\cO/\omega^m$, the trivial
comodule admits the cofree resolution
\[
 0\longrightarrow\cO/\omega^m\longrightarrow
 (\cO/\omega^m)\pd{t_{z_2-z_1}}
 \xrightarrow{\ \partial\ }(\cO/\omega^m)\pd{t_{z_2-z_1}}
 \longrightarrow0 .
\]
Here $\partial(t_{z_2-z_1}^{[r]})=t_{z_2-z_1}^{[r-1]}$ for
$r>0$ and $\partial(1)=0$. In the last term the weight is
shifted up by one. The resolution is split over the
coefficient ring. The comodule identity for $\partial$ follows from
\eqref{adfde}. Cotensoring computes the same cohomology as the
normalized complex, since a cofree term has a split augmented
cochain diagram, by the counit. The induced map is $D$ by taking
the coefficient of $t_{z_2-z_1}^{[1]}$. This proves the first assertion,
by even descent and exactness of the associated graded.

The same calculation in \eqref{eq:descent-index} before taking
the graded gives two columns $s=0,1$. Convergence follows from
Remark~\ref{rem:descendable}. Alternatively the filtration is
complete, starts in filtration degree zero, and its piece in
filtration degree $j$ is $(2j-1)$-connective and $2j$-truncated. Passing to the limit of
the finite intervals of the filtration gives the stated truncation.
\end{proof}

\begin{example}
Let $\cO=\wc$, $\omega=p$, $m\geq 2$. Then $E_p(z)=z-p$.
In filtration degree $j$, replace $t_{z_1^m}^{[r]}$ by
$t_{z_1^m}^{[r]}-mp^{m-1}u_1t_{z_1^m}^{[r-1]}$ for $r>0$, leaving $1$ fixed.
This gives a triangular change of basis. The new elements have
derivative zero since $(mp^{m-1})^2=0$. Thus the matrix reduces to
the diagonal entries $1,\ldots,j$ and one zero column. It follows
that
\[
 \pi_{2j}\THH(W_m(k))\cong
 W_m(k)\oplus\bigoplus_{i=1}^j W_m(k)[i],\qquad
 \pi_{2j-1}\THH(W_m(k))\cong
 \bigoplus_{i=1}^j W_m(k)/i ,
\]
where $[i]$ denotes the subgroup killed by $i$ in this display.
This recovers \cite[Example 6.1]{Krause2022}. For $m=1$, replacing
$u_1$ by $u_1-E_\omega'(0)t_{z_1}$ over $k$ leaves just
$\partial/\partial t_{z_1}$ in divided power coordinates, as expected.
\end{example}

\begin{remark}
The filtration on the base in Proposition~\ref{prop:descent-D}
must be distinguished from applying double speed Postnikov
truncation directly to the absolute spectrum. For example, at
$j=p$ the last cokernel for $W_m(k)$ contains $W_m(k)/p$.
This group in degree $2p-1$ belongs to $\Fil^p_{\ev}$ and
is removed by $\tau_{\geq2p}$. In the descent calculation we
apply $\tau_{\geq2j}$ on the even relative charts.
\end{remark}

\section{The Hopf algebroid of the special fiber}\label{sec:coop}

\subsection{The two cosimplicial directions}
We now compute the cooperations for the reduction map
\[
 \Fil^\bullet_{\ev}\THH(\cO/\omega^m)\longrightarrow
 \Fil^\bullet_{\ev}\THH(k).
\]
Assume $m\geq2$ in this section. When $m=1$ the map is the identity.
There are two indices. The integer $q$ is the degree in the
\Cech\ nerve of the polynomial cover. It accounts for the
$q+1$ variables $z_1,\ldots,z_{q+1}$. The integer $r$ is the
degree in the Amitsur diagram of reduction to $k$. It accounts
for the $r+1$ copies of the special fiber.

We explain the passage from spectra to complexes. On each
even chart the graded piece of weight zero is the Eilenberg--Mac
Lane ring of $\pi_0$, so the graded algebra is canonically an
algebra over $H\Z$ in weight zero. The structure maps respect
this action. Limits and relative tensor products of these
algebras are computed over $H\Z$ as well, since their diagrams
are over this common ring. In graded complexes we remove the
suspension $[2j]$ in filtration degree $j$. This is symmetric
monoidal in graded complexes since the suspensions are even.
The chart in each filtration degree is now concentrated in
homological degree zero. Maps between the resulting discrete
commutative algebras are maps of graded rings. Thus the resolutions
below take place in the derived category of graded abelian groups.
A class of filtration degree $j$ and homological degree $h$
has topological degree $2j+h$.

We use multiplicative free resolutions only for these discrete
charts. More precisely, a bounded below homological complex of
free modules is $K$-flat. Tensoring such a resolution with the
other vertex computes the underlying derived tensor. If the
resolution is a commutative differential graded algebra with a
multiplicative augmentation, the comparison from the derived
pushout to this ordinary tensor preserves multiplication and is
an equivalence on underlying complexes by $K$-flatness. The same
argument applies to maps of the resolutions. This use of explicit
complexes requires no rectification assertion for general
commutative ring spectra.

With these conventions the term of bidegree $(q,r)$ is
\begin{equation}\label{eq:twodirections}
 \underbrace{
 \THH_*(k/\Sp[z_1,\ldots,z_{q+1}])
 \Ltensor\cdots\Ltensor
 \THH_*(k/\Sp[z_1,\ldots,z_{q+1}])
 }_{r+1\ \text{factors over }\THH_*(\cO/\omega^m\,/\,\Sp[z_1,\ldots,z_{q+1}])}.
\end{equation}
In the Amitsur direction the three cofaces from $r=1$ to $r=2$
insert the unit in the first, middle and last positions. Identify
the term of \eqref{eq:twodirections} for $r=2$ with the derived
tensor square of the term for $r=1$ over
$\THH_*(k/\Sp[z_1,\ldots,z_{q+1}])$. The cofaces are
\[
 d^0(x)=1\otimes x,\qquad d^1(x)=\Delta(x),\qquad
 d^2(x)=x\otimes1.
\]
Here $\Delta$ is the coproduct we seek. Formula \eqref{adfde}
computes the middle coface in the polynomial direction $q$.

\begin{lemma}\label{lem:interchange}
For every $r\geq0$ the totalization in $q$ of
\eqref{eq:twodirections} in filtration degree $j$, shifted by
$[2j]$, is the $j$-th graded piece of the $(r+1)$-fold tensor product of
$\Fil^\bullet_{\ev}\THH(k)$ over
$\Fil^\bullet_{\ev}\THH(\cO/\omega^m)$.
\end{lemma}

\begin{proof}
The associated graded is symmetric monoidal for the tensor product
of decreasing filtrations, and commutes with limits by exactness of
finite cofibers. Since the relative spectra are even, each chart
in filtration degree $j$ is in homological degree zero after the
shift $[-2j]$. We can therefore take derived tensor products of
ordinary graded rings.
It remains to justify the passage through totalization.

For the base ring in \eqref{eq:twodirections} use the
coordinates of \eqref{eq:polynomial-chart}. In
$\THH_*(k/\Sp[z_1,\ldots,z_{q+1}])$ use the same differences
$t_{z_{i+1}-z_i}$ together with $t_{z_1}$ and the absolute
class $u\in\THH_2(k)$ corresponding to $p$. The $i$-th
codegeneracy identifies two adjacent variables $z_i,z_{i+1}$,
so it sets $t_{z_{i+1}-z_i}$ and all its positive divided powers equal
to zero, and reindexes the other differences. Thus a normalized
monomial must use all $q$ differences. The same assertion holds for
a pointwise tensor product of these diagrams over $\Z$, with a
difference allowed to occur in any one of the factors. This works
for derived tensor products over $\Z$ as well, by splitting off
the summands indexed by the monomials before tensoring. In weight
$j$ the normalized terms vanish for $q>j$.

Consider the full subcategory generated by these diagrams and the
unit under tensor products and colimits in nonnegative weights.
The same bound holds throughout it. Indeed the normalized object is
a functorial finite direct summand in each degree, hence commutes
with colimits, and tensor products distribute over colimits.
For such diagrams the totalization tower in filtration degree $j$ stops at
$\Tot_j$, since the $q$-th fiber is the $q$-fold loop of the
normalized object. Each finite partial totalization commutes with
colimits in a stable category, as is also seen inductively from
these fibers. Moreover
\[
 \Tot X^\bullet\otimes\Tot Y^\bullet
 \simeq \Tot_{q,r}(X^q\otimes Y^r)
 \simeq \Tot_q(X^q\otimes Y^q).
\]
For the first equivalence take the finite sum of weight splittings
and use the two finite towers. For the second use coinitiality of
the diagonal of $\Delta$, equivalently siftedness of
$\Delta^{\rm op}$. Thus totalization is symmetric monoidal and
preserves colimits on the diagrams in question. It carries relative
tensor products to relative tensor products, by resolving modules
by free modules. The same proof allows the constant diagram $k[u]$.
\end{proof}

\subsection{A change of coordinates in the nerve}
We keep the relative generator $u_1=[E_\omega(z_1)]$ of
Lemma~\ref{comeuu} and use the absolute generator $u=[p]$
of $\THH_2(k)$. In the map of conormal modules induced by
$z_1\mapsto0$ we have
\[
 \begin{array}{rcl}
 (p,z_1)/(p,z_1)^2 &\longrightarrow& (p)/(p^2)\\[1mm]
 [E_\omega(z_1)]=\overline{E_\omega(0)/p}\,[p]
             +\overline{E_\omega'(0)}[z_1]
    &\longmapsto&\overline{E_\omega(0)/p}\,[p] .
 \end{array}
\]
The ideals are taken in $\wc[z_1]$ and $\wc$, respectively.
Since $E_\omega$ is Eisenstein, $E_\omega(0)/p$ is a unit.
Expand $0=E_\omega(\omega)=E_\omega(0)+E_\omega'(0)\omega
\bmod \omega^2$. Dividing by $\omega E_\omega(0)/p$ and reducing
to $k$ gives
\begin{equation}\label{eq:normalization}
 \frac{\overline{E_\omega'(0)}}{\overline{E_\omega(0)/p}}
   =\overline{\frac{pE_\omega'(0)}{E_\omega(0)}}
   =-\overline{p/\omega}.
\end{equation}

In the conormal module of $(p,z_1,\ldots,z_{q+1})$ one has
\[
 E_\omega(z_1)=\frac{E_\omega(0)}p\,p+E_\omega'(0)z_1,\qquad
 z_1^m=0\pmod{(p,z_1,\ldots,z_{q+1})^2}.
\]
Thus reduction to the special fiber in \eqref{eq:polynomial-chart}
is described by
\begin{equation}\label{eq:kchart}
\begin{aligned}
 \THH_*(k/\Sp[z_1,\ldots,z_{q+1}])
     &= k[u]\pd{t_{z_1},\ldots,t_{z_{q+1}}},\\
 u_1&\longmapsto \overline{E_\omega(0)/p}\,u
                     +\overline{E_\omega'(0)}\,t_{z_1},\\
 t_{z_1^m}^{[r]}&\longmapsto0\quad(r>0),\\
 t_{z_{i+1}-z_i}^{[r]}&\longmapsto (t_{z_{i+1}}-t_{z_i})^{[r]} .
\end{aligned}
\end{equation}
For the assertion on $t_{z_1^m}^{[r]}$ one first uses the regular quotients
$\Z[z]/z^m\to\Z[z]/z$ over $\Z[z]$, as in the proof of
\eqref{eq:unit-cover-y}. In particular we did not infer vanishing
of a divided power from vanishing of its first power in characteristic
$p$.

Setting the polynomial variable equal to zero gives the augmentation
\begin{equation}\label{eq:augmentation}
\begin{gathered}
 \THH_*(\cO/\omega^m\,/\,\Sp[z_1])\longrightarrow k[u],\\
 \omega\longmapsto0,\qquad u_1\longmapsto\overline{E_\omega(0)/p}\,u,
 \qquad t_{z_1^m}^{[r]}\longmapsto0\quad(r>0).
\end{gathered}
\end{equation}
Base change along \eqref{eq:augmentation} at both vertices gives
\begin{equation}\label{eq:derived-arrow}
 k[u]\Ltensor_{\THH_*(\cO/\omega^m\,/\,\Sp[z]),\,\eta_L}
 \THH_*(\cO/\omega^m\,/\,\Sp[z_1,z_2])
 \Ltensor_{\eta_R,\,\THH_*(\cO/\omega^m\,/\,\Sp[z])} k[u].
\end{equation}
Here $\eta_L$ uses $z\mapsto z_1$ and $\eta_R$ uses $z\mapsto z_2$.

\begin{proposition}\label{prop:pullback}
For $r=1$, \eqref{eq:twodirections} is obtained from
\eqref{eq:derived-arrow} by adjoining the free divided power
variables $t_{L,z_1},\ldots,t_{L,z_{q+1}}$. For $r=2$ one
adjoins the same variables to the tensor product of two copies
of \eqref{eq:derived-arrow} over $k[u]$, using the right unit
on the first and the left unit on the second. More generally,
for $r$ arrows one uses $r$ consecutive copies. In the $q$
direction the polynomial coordinates form a split augmented
cosimplicial algebra.
In particular the descent spectral sequence of
\eqref{eq:twodirections} has only the column $q=0$ from $E_2$ on.
\end{proposition}

\begin{proof}
The fundamental identity, including the structure map on the
right, is
\begin{equation}\label{eq:strings}
\begin{gathered}
 k[u]\otimes_{\THH_*(\cO/\omega^m\,/\,\Sp[z]),\,\eta_L}
 \THH_*(\cO/\omega^m\,/\,\Sp[z_0,z_1,\ldots,z_{q+1}])\\
 \xrightarrow{\ \sim\ }\THH_*(k/\Sp[z_1,\ldots,z_{q+1}]).
\end{gathered}
\end{equation}
Evaluate at vertex $0$ by \eqref{eq:augmentation}. The map sends
$t_{z_1-z_0}$ to $t_{z_1}$ and $t_{z_{i+1}-z_i}$ to
$t_{z_{i+1}}-t_{z_i}$. This is an invertible triangular change
of divided power coordinates. The map from
$\THH_*(\cO/\omega^m\,/\,\Sp[z_1,\ldots,z_{q+1}])$ uses vertices
$1,\ldots,q+1$ and is exactly \eqref{eq:kchart}. The tensor
product in \eqref{eq:strings} is underived by freeness.

For clarity, consider the functors of points of the corresponding
derived affine schemes. An object indexed by $q$ on the left of
\eqref{eq:strings} is a string of arrows with first vertex equipped
with \eqref{eq:augmentation}. Two copies over the same string of
$q$ arrows give the left picture below. Composition and inversion
in the groupoid give the equivalence
\[
\begin{tikzcd}[column sep=1.5em,row sep=1em]
 L\arrow[dr,"g_L"]&&&\\
 &1\arrow[r]&\cdots\arrow[r]&q+1\\
 R\arrow[ur,"g_R"']&&&
\end{tikzcd}
\qquad\simeq\qquad
\begin{tikzcd}[column sep=1.5em,row sep=1em]
 L\arrow[dr,"g_L"]\arrow[dd,"g_R^{-1}g_L"']&&&\\
 &1\arrow[r]&\cdots\arrow[r]&q+1\\
 R&&&
\end{tikzcd}
\ .
\]
Given the new arrow $g:L\to R$, the inverse recovers
$g_R=g_Lg^{-1}$. These constructions are inverse by the groupoid
identities, also on derived fiber products. The string starting at
$L$ gives the free divided power factor and $g$ gives
\eqref{eq:derived-arrow}. For three copies let $g_i:L_i\to1$ be the arrows
to the common vertex. Omitting the middle copy composes the two arrows
\[
 L_0\xrightarrow{\ g_1^{-1}g_0\ }L_1
    \xrightarrow{\ g_2^{-1}g_1\ }L_2,\qquad
 (g_2^{-1}g_1)(g_1^{-1}g_0)=g_2^{-1}g_0 .
\]
On functions this is the coproduct $\Delta$. The other two cofaces
retain just the second or the first arrow. To contract the remaining
cosimplicial factor use the extra codegeneracy
\[
 f(t_{L,z_1},\ldots,t_{L,z_{q+1}})
       \longmapsto f(0,t_{L,z_1},\ldots,t_{L,z_q}).
\]
This contracts the normalized complexes
also after taking homotopy groups.
\end{proof}

We can now read off the two units. In polynomial degree zero
the ordinary tensor product is the pushout
\[
\begin{tikzcd}[column sep=large,row sep=large]
 &(\cO/\omega^m)[u_1]\pd{t_{z_1^m}}
 \arrow[dl]\arrow[dr]&\\
 k[u_L]\pd{t_{L,z_1}}\arrow[dr]&&k[u_R]\pd{t_{R,z_1}}\arrow[dl]\\
 &k[u_L]\pd{t_{L,z_1},t_{R,z_1}}.&
\end{tikzcd}
\]
The two composites to the bottom ring take
$u_1=[E_\omega(z_1)]$ to the same element.
Writing out \eqref{eq:kchart} on each side gives the diagram
\[
\begin{tikzcd}[column sep=10em,row sep=large]
 u_1\arrow[r,mapsto,"\text{via the left factor}"]\arrow[d,equal]&
 \overline{E_\omega(0)/p}\,u_L+\overline{E_\omega'(0)}\,t_{L,z_1}
 \arrow[d,equal]\\
 u_1\arrow[r,mapsto,"\text{via the right factor}"']&
 \overline{E_\omega(0)/p}\,u_R+\overline{E_\omega'(0)}\,t_{R,z_1}.
\end{tikzcd}
\]
Moving the terms in $u$ to one side, we obtain
\[
 \overline{E_\omega(0)/p}\,(u_R-u_L)
     =\overline{E_\omega'(0)}\,(t_{L,z_1}-t_{R,z_1}).
\]
Divide by the unit $\overline{E_\omega(0)/p}$ and use
\eqref{eq:normalization} to get
\begin{equation}\label{eq:b-units}
 b=t_{L,z_1}-t_{R,z_1},\qquad u_R=u_L-\overline{p/\omega}\,b .
\end{equation}
The difference is independent of the vertex since the two images of
$t_{z_{i+1}-z_i}$ agree. Under \eqref{eq:strings}, $b$ is the
coordinate of the arrow $g_R^{-1}g_L$. Equivalently, it is the
image of $t_{z_2-z_1}$ in \eqref{eq:derived-arrow}. In particular
$b^{[r]}$ is a specified divided power of a free coordinate.
In three copies the difference of the outer conormal classes
is the sum of the two successive differences. Hence
\[
 \Delta(b)=b\otimes1+1\otimes b,\qquad
 \Delta(b^{[n]})=\sum_{a+c=n} b^{[a]}\otimes b^{[c]}
\]
by \eqref{adfde}.

\subsection{A free resolution at a vertex}
We next calculate all the higher homotopy groups of
\eqref{eq:derived-arrow}. By Lemma~\ref{lem:interchange} and
Proposition~\ref{prop:pullback} we are now taking derived tensor
products of discrete graded rings. This is the point at which an
ordinary free resolution may be used.

For $i\geq0$ put
\[
 y_i=\frac{(p^i)!}{p^{(p^i-1)/(p-1)}}\,t_{z_1^m}^{[p^i]}.
\]
The coefficient is a $p$-adic unit. By writing the divided powers
in base $p$ one obtains
\begin{equation}\label{eq:pd-presentation}
 \THH_*(\cO/\omega^m\,/\,\Sp[z_1])=
 (\cO/\omega^m)[u_1,y_0,y_1,\ldots]/(y_i^p-py_{i+1}\mid i\geq0).
\end{equation}
Indeed monomials with all exponents less than $p$ are unit
multiples of the usual divided power basis. We resolve
\eqref{eq:augmentation} by the differential graded algebra
\begin{equation}\label{eq:Tate}
 \THH_*(\cO/\omega^m\,/\,\Sp[z_1])\otimes
 \Lambda(\widetilde e,\widetilde z_i\mid i\geq0)
 \otimes \Gamma(\widetilde f,\widetilde c_i\mid i\geq0)
\end{equation}
over the one-variable ring. Here $\Lambda$ is exterior, including at
$p=2$, and $\Gamma$ denotes divided powers. The generators have
degrees
\[
\begin{array}{l|rrrr}
 &\widetilde e&\widetilde f&\widetilde z_i&\widetilde c_i\\ \hline
 \text{filtration degree }j&0&0&p^i&p^{i+1}\\
 \text{homological degree }h&1&2&1&2
\end{array}
\]
The differential preserves filtration degree $j$ and lowers
homological degree $h$ by one. It is given by
\begin{equation}\label{eq:Tate-d}
\begin{array}{ll}
 \partial\widetilde e=\omega,&
 \partial\widetilde f=\omega^{m-1}\widetilde e,\\
 \partial\widetilde z_i=y_i,&
 \partial\widetilde c_i=p\widetilde z_{i+1}-y_i^{p-1}\widetilde z_i .
\end{array}
\end{equation}
We set $\partial x^{[r]}=x^{[r-1]}\partial x$ for the even generators.
The augmentation kills all the new generators. The variable
$\widetilde z_i$ in this resolution is unrelated to the polynomial
variables $z_1,z_2,\ldots$ of the cover.

\begin{lemma}\label{lem:Tate}
The complex \eqref{eq:Tate} is a free resolution of $k[u]$.
\end{lemma}
\begin{proof}
First use $\cO[u_1,y_0,\ldots,y_N]$. The sequence
$\omega,y_0,\ldots,y_N$ is regular, as is the sequence
\[
 \omega^m,\quad p y_1-y_0^p,\ \ldots,\ p y_N-y_{N-1}^p .
\]
For the latter assertion, after each relation the quotient is free
on powers less than $p$ of the preceding variables over the
polynomial ring in the remaining ones. In the quotient by the second
sequence take the Koszul complex on the first. Its homology is exterior
over $k[u]$ on the cycles on the right of \eqref{eq:Tate-d}, with
$i<N$ for the $\widetilde c_i$. Indeed this complex computes the
derived tensor product of the two quotients over the polynomial ring.
Resolving the other quotient instead gives an exterior algebra with
zero differential. In the double Koszul complex the degree-one
generator for a relation minus its displayed expression in the
Koszul generators is a cycle, identifying the bases. Filtering by
total divided power degree now gives a tensor product of complexes
$\Lambda(\xi)\otimes\Gamma(x)$ with
$\partial x^{[r]}=\xi x^{[r-1]}$. Each is exact away from the
unit. The filtration is finite in each homological degree. Passing
to the filtered colimit in $N$ proves the lemma.
\end{proof}

\begin{theorem}\label{thm:whole-hopf}
The homotopy groups of \eqref{eq:derived-arrow} agree with those
of the associated graded of \eqref{eq:main-object} shifted by
$[-2\bullet]$. They give a graded Hopf algebroid over $k[u]$ with
\begin{equation}\label{eq:whole-ring}
 \pi_*\!\left(k[u]\Ltensor_{\Gr^\bullet_{\ev}\THH(\cO/\omega^m)[-2\bullet]}k[u]\right)
  \cong k[u_L]\pd{b,f,c_0,c_1,\ldots}\otimes_k\Lambda_k(e,z_0,z_1,\ldots).
\end{equation}
The degrees of the generators are
\[
\begin{array}{l|rrrrrr}
 \text{generator}&u_L&b&e&f&z_i&c_i\\ \hline
 \text{filtration degree }j&1&1&0&0&p^i&p^{i+1}\\
 \text{homological degree }h&0&0&1&2&1&2
\end{array}
\]
Here $z_i$ is the class of $\widetilde z_i$. The units are given
by \eqref{eq:b-units}. The tensor product in the coproduct $\Delta$
is over $k[u]$ with $u_R\otimes1=1\otimes u_L$. We write
$\delta_{a,b}$ for the Kronecker symbol. Then
\begin{equation}\label{eq:whole-coprod}
\begin{aligned}
 \Delta(b)&=b\otimes1+1\otimes b,\qquad
 \Delta(e)=e\otimes1+1\otimes e,\\
 \Delta(f)&=f\otimes1+1\otimes f+\delta_{m,2}\,e\otimes e,\\
 \Delta(z_i)&=z_i\otimes1+1\otimes z_i
                    +2\delta_{m,2}\delta_{i,0}\,e\otimes b,\\
 \Delta(c_i)&=c_i\otimes1+1\otimes c_i
            +\overline{p/\omega}\,e\otimes z_{i+1}
            -\delta_{p,2}\,z_i\otimes z_i .
\end{aligned}
\end{equation}
For each divided power generator expand the divided powers of the
indicated sum by the divided power addition formula. A product
of two displayed odd variables has divided powers zero in orders
$\geq2$ in this rule. The counit kills the augmentation ideal
generated by the exterior classes and the positive divided powers.
Reversal interchanges $u_L,u_R$, negates $b,e,f$, and sends
\[
 z_i\longmapsto-z_i+2\delta_{m,2}\delta_{i,0}eb,\qquad
 c_i\longmapsto-c_i+\overline{p/\omega} e z_{i+1}.
\]
The same expansion rule applies to reversal.
\end{theorem}

\begin{proof}
Tensor the left end of \eqref{eq:derived-arrow} first. By
\eqref{eq:unit-cover}--\eqref{eq:unit-cover-y} the result is
$k[u_L]\pd b$, on which the right copy of $\omega$ and every
$y_i$ act by zero. Resolve the right end by \eqref{eq:Tate}.
All differentials become zero, giving \eqref{eq:whole-ring}.
Multiplication is computed by this resolution since its terms are
free and its augmentation is multiplicative. The result is free over
the left unit, and also over the right by \eqref{eq:b-units}.
In particular no K\"unneth differential intervenes for two
composable arrows.

We compute the middle coface. A final subscript on a resolution
variable records its vertex. Thus $\widetilde e_1$ and
$\widetilde e_2$ belong to different copies of \eqref{eq:Tate}.
To compare vertices $1$ and $2$, first work over
$\THH_*(\cO/\omega^m\,/\,\Sp[z_1,z_2])$ with
\emph{both} ends resolved. Write $y_i'$ for $\eta_R(y_i)$ and
$y_i$ for $\eta_L(y_i)$. Set
\begin{align}
 \ell_i&=m\omega^{m-2}t_{z_2-z_1}\prod_{a<i}y_a^{p-1},&
 h_i&=\ell_i\sum_{a=0}^{p-2}(y_i')^{p-2-a}y_i^a .
 \label{eq:lift-correction}
\end{align}
The empty product is $1$. Then
\begin{equation}\label{eq:identity-l}
 y_i'=y_i+\omega\ell_i,\qquad
 (y_i')^{p-1}-y_i^{p-1}=\omega h_i,\qquad
 p\ell_{i+1}-(y_i')^{p-1}\ell_i=h_i y_i .
\end{equation}
For the first equality apply \eqref{eq:unit-cover-y} to
$t_{z_1^m}^{[p^i]}$ and use
\[
 \frac{(p^i)!}{p^{(p^i-1)/(p-1)}} t_{z_1^m}^{[p^i-1]}
       =\prod_{a<i}y_a^{p-1}.
\]
The second is the difference of two powers. For the third,
$\ell_{i+1}=y_i^{p-1}\ell_i$. Subtract the right hand side from
the left and expand $y_i'=y_i+\omega\ell_i$. The only possible
remainder is $-\binom p2\omega\ell_i^2y_i^{p-2}$ since
$(\omega\ell_i)^2=0$. It vanishes for $m\geq3$ by the power of
$\omega$, and for $m=2$ by $p\mid\binom p2$ when $p$ is odd,
and by the factor $m^2$ when $p=2$.

In the first resolution put
\[
 Z_i'=\widetilde z_{i,1}+\ell_i\widetilde e_1,\qquad
 C_i'=\widetilde c_{i,1}-h_i\widetilde e_1\widetilde z_{i,1}.
\]
These are lifts of the \emph{right} equations at the left vertex.
Indeed \eqref{eq:identity-l} gives
\[
 \partial Z_i'=y_i',\qquad
 \partial C_i'=pZ_{i+1}'-(y_i')^{p-1}Z_i'.
\]
The following table gives cycles in the complex with both
vertices resolved. Augmentation at vertex $1$ sends each cycle
on the right to the indicated generator on the left.
\begin{equation}\label{eq:cycles}
\begin{aligned}
 e&\longleftarrow \widetilde e_2-\widetilde e_1,\\
 z_i&\longleftarrow \widetilde z_{i,2}-Z_i',\\
 f&\longleftarrow \widetilde f_2-\widetilde f_1
         -\omega^{m-2}\widetilde e_1(\widetilde e_2-\widetilde e_1),\\
 c_i&\longleftarrow \widetilde c_{i,2}-C_i'
       -(p/\omega)\widetilde e_1(\widetilde z_{i+1,2}-Z_{i+1}')\\
    &\hspace{30mm}+(y_i')^{p-2}Z_i'(\widetilde z_{i,2}-Z_i').
\end{aligned}
\end{equation}
For example,
\[
 \partial(\widetilde c_{i,2}-C_i')
  =p(\widetilde z_{i+1,2}-Z_{i+1}')
             -(y_i')^{p-1}(\widetilde z_{i,2}-Z_i').
\]
The two parenthesized differences are cycles. Since
$\partial\widetilde e_1=\omega$ and $\partial Z_i'=y_i'$,
the last two terms of the lift of $c_i$ cancel this differential.
For divided powers, expand in the free divided power algebra
tensored with the exterior algebra. For an odd product $xy$ the
rule $(xy)^{[r]}=0$ for $r\geq2$ satisfies the differential formula
because $xy\partial(xy)=0$. Thus the resulting elements are cycles
lifting the corresponding divided powers.

Finally insert the middle vertex before augmenting vertex $0$.
To display the map of complexes let $\mathcal K_{\THH}(z_{i_0},\ldots,z_{i_r})$
be the differential graded algebra obtained from
$\THH_*(\cO/\omega^m\,/\,\Sp[z_{i_0},\ldots,z_{i_r}])$ by adjoining
one copy of \eqref{eq:Tate} at each vertex. Use that vertex's
structure map for its differential. Write
\[
 \mathcal R_i=
 \Lambda_k(\widetilde e_i,\widetilde z_{a,i}\mid a\geq0)
 \otimes_k\Gamma_k(\widetilde f_i,\widetilde c_{a,i}\mid a\geq0)
\]
for the algebra of resolution variables alone with zero
differential. We have the commutative square
\begin{equation}\label{eq:explicit-middle}
\begin{tikzcd}[column sep=large,row sep=large]
 \mathcal K_{\THH}(z_0,z_2)
 \arrow[r,"{\text{insert the vertex }z_1}"]\arrow[d,"\sim"']&
 \mathcal K_{\THH}(z_0,z_1,z_2)\arrow[d,"\sim"]\\
 k[u_L]\pd b\otimes_k\mathcal R_2
 \arrow[r,"{d^1}"']&
 k[u_L]\pd{b\otimes1,1\otimes b}\otimes_k
               \mathcal R_1\otimes_k\mathcal R_2 .
\end{tikzcd}
\end{equation}
Both vertical maps augment only the resolution at vertex $0$.
They are quasi-isomorphisms by freeness over this vertex and
Lemma~\ref{lem:Tate}. The top arrow includes the two existing
resolution factors unchanged and inserts the unit at vertex $1$.
In the bottom right ring $b\otimes1$ comes from $z_1-z_0$
and $1\otimes b$ from $z_2-z_1$. Thus the bottom arrow maps
$b^{[n]}$ to $\sum_{a+c=n}b^{[a]}\otimes b^{[c]}$ and leaves the
resolution variables at vertex $2$ unchanged.

We now identify the bottom right ring with the tensor square in
\eqref{eq:whole-coprod}. For a generator $x=e,f,z_i,c_i$, its
resolution variable at vertex $1$ gives $x\otimes1$, and its
variable at vertex $2$ gives $\Delta(x)$ by the square.
The element $1\otimes x$ is the image of the corresponding
cycle on the right of \eqref{eq:cycles}, since the second
factor uses vertices $1$ and $2$. In this ring
\[
 \omega=y_i=y_i'=0,\qquad
 \ell_i=2\delta_{m,2}\delta_{i,0}(1\otimes b),\qquad h_i=0 .
\]
For instance, substitution into the second and fourth cycles gives
\[
\begin{aligned}
 1\otimes z_i&=\Delta(z_i)-z_i\otimes1
           -2\delta_{m,2}\delta_{i,0}\,e\otimes b,\\
 1\otimes c_i&=\Delta(c_i)-c_i\otimes1
      -\overline{p/\omega}\,e\otimes z_{i+1}
      +\delta_{p,2}\,z_i\otimes z_i .
\end{aligned}
\]
Indeed $(y_i')^{p-2}$ vanishes unless $p=2$, when it is $1$
and $\ell_i=0$. Solving these equations for the coproducts
and doing the same for $e,f$ gives \eqref{eq:whole-coprod}.
The same substitution in the divided powers proves the stated rule.
Reversing the arrow gives the formulas for the inverse, or one can
set the composite equal to the identity in \eqref{eq:whole-coprod}.
\end{proof}

\begin{remark}
In the last paragraph all computations take place in a complex with
zero differential after the single augmentation at vertex $0$.
Before that augmentation the two differentials in
\eqref{eq:Tate-d} involving $y_i$ use different units.
Replacing $y_i'$ by $y_i$ at the outset would miss the last term
in the formula for $\Delta(z_0)$.
\end{remark}

\subsection{The spectral sequence of cooperations}\label{sec:ss-coop}
In polynomial degree $q$ the relative Hopf algebroid is over
$\THH_*(k/\Sp[z_1,\ldots,z_{q+1}])$ of \eqref{eq:kchart}.
For $r=1$, Proposition~\ref{prop:pullback} identifies the homotopy
groups of \eqref{eq:twodirections} with
\[
 k[u_L]\pd{t_{L,z_1},\ldots,t_{L,z_{q+1}},b,f,c_0,c_1,\ldots}
        \otimes_k\Lambda_k(e,z_0,z_1,\ldots).
\]
Besides \eqref{eq:b-units} the right unit is given by
\[
       t_{R,z_i}^{[n]}=\sum_{s=0}^n(-1)^s
                          t_{L,z_i}^{[n-s]} b^{[s]}.
\]
The coproduct on $b,e,f,z_i,c_i$ is \eqref{eq:whole-coprod}
and a coordinate $t_{L,z_i}$ is read from the first vertex.
This proves flatness over either relative unit in every $q$.

For $r$ arrows we use consecutive tensor products over $k[u]$,
with the zeroth tensor power equal to $k[u]$. Fix filtration degree
$j$ and homological degree $h$. In polynomial descent degree $q$,
the term $E_1^{2j+h-q,q}(j;r)$ is the component of filtration
degree $j$ and homological degree $h$ of
\[
 N^q\!\left(
   \big(k[u_L]\pd{b,f,c_i\mid i\geq0}\otimes_k
                 \Lambda_k(e,z_i\mid i\geq0)\big)^{\otimes_{k[u]}r}
   \pd{t_{L,z_1},\ldots,t_{L,z_{q+1}}}\right).
\]
The differential $d_1$ is the alternating sum of the substitutions
omitting one $t_{L,z_i}$ from the list of arguments. For $q=0$
it is $f(t_{L,z_2})-f(t_{L,z_1})$. All positive columns contract
by the extra codegeneracy of Proposition~\ref{prop:pullback}.
Thus for filtration degree $j$ and homological degree $h$ we get
\[
 E_2^{2j+h-q,q}(j;r)=
 \begin{cases}
  \left(\big(k[u_L]\pd{b,f,c_i\mid i\geq0}\otimes_k
          \Lambda_k(e,z_i\mid i\geq0)\big)^{\otimes_{k[u]} r}
                     \right)_{h,j}&q=0,\\
  0&q>0 .
 \end{cases}
\]
The subscript $(h,j)$ selects homological degree $h$ and filtration
degree $j$ after the shift $[-2j]$. The structure maps are maps of
these spectral sequences, with the
middle coface going from $r=1$ to $r=2$. This formulation avoids
identifying the normalized terms for $r=2$ with the termwise tensor
square of the normalized terms for $r=1$. The ordinary Hopf
algebroid on the abutment follows from flatness and the collapse.

\begin{example}\label{ex:witt2}
Take $\omega=p$ and $m=2$. Then $u_1=[z_1-p]$ maps to
$t_{L,z_1}-u_L$ and to $t_{R,z_1}-u_R$. Hence in our convention
$u_R=u_L-b$. With the alternative generator $[-p]$ this same
equality reads $(-u_R)=(-u_L)+b$. The generator $z_0$ has
filtration degree $j=1$ and homological degree $h=1$. Its
coproduct is
\[
 \Delta(z_0)=z_0\otimes1+1\otimes z_0+2e\otimes b .
\]
There is a useful independent check of this term. Replace
$t_{z_1^2}$ by $t_{z_1^2}-2pu_1$, which is invariant by
\eqref{eq:unit-cover} and \eqref{eq:unit-cover-y}. The corresponding
resolution generator is $\widetilde z_0-2u_1\widetilde e$.
Its class on the arrow is $z_0+2u_R e$. To check that it is
primitive use $\Delta(u_R)=1\otimes u_R$ and
$u_R\otimes1=1\otimes u_L$. The extra terms are
\[
  2e\otimes b+2e\otimes(u_R-u_L)=0.
\]
At $p=2$ the change of generator vanishes. The term
$-z_i\otimes z_i$ in $\Delta(c_i)$ remains.
\end{example}

\section{Operators on de Rham cohomology}\label{sec:dr}

\subsection{Base change for a smooth model}
Let $S$ be smooth over $\cO/\omega^m$ and $R=S/\omega$.
For a smooth scheme $\mathfrak X$ over $\cO/\omega^m$ write
$X=\mathfrak X_k$. We first work on affine opens. Sheaf versions
of the constructions are obtained by Zariski descent.
On the polynomial cover of the base the groups in
\eqref{eq:polynomial-chart} lie in even degrees. For $S$ the
corresponding terms are graded complexes. We keep the convention
that the shift $[-2\bullet]$ places the relative homotopy rings
of the base in homological degree zero.

\begin{proposition}\label{prop:basechange}
For $1\leq i\leq q+1$ there are natural equivalences
\begin{equation}\label{eq:chart-change}
\begin{gathered}
 \Gr^\bullet_{\ev}\THH(S/\Sp[z])[-2\bullet]
 \Ltensor_{\THH_*(\cO/\omega^m\,/\,\Sp[z]),\,\eta_i}
 \THH_*(\cO/\omega^m\,/\,\Sp[z_1,\ldots,z_{q+1}])\\
 \xrightarrow{\ \sim\ }
 \Gr^\bullet_{\ev}\THH(S/\Sp[z_1,\ldots,z_{q+1}])[-2\bullet],
\end{gathered}
\end{equation}
\begin{equation}\label{eq:fiber-change}
 \Gr^\bullet_{\ev}\THH(S/\Sp[z])[-2\bullet]
 \Ltensor_{\THH_*(\cO/\omega^m\,/\,\Sp[z])} k[u]
 \xrightarrow{\ \sim\ }\Gr^\bullet_{\ev}\THH(R)[-2\bullet].
\end{equation}
Here $\eta_i$ uses $z\mapsto z_i$, and the second map uses
\eqref{eq:augmentation}. In particular, the canonical map of
filtered objects
\begin{equation}\label{eq:basechange}
 \Fil^\bullet_{\ev}\THH(S)
 \otimes_{\Fil^\bullet_{\ev}\THH(\cO/\omega^m)}
       \Fil^\bullet_{\ev}\THH(k)
 \longrightarrow \Fil^\bullet_{\ev}\THH(R)
\end{equation}
is an equivalence.
\end{proposition}

\begin{proof}
Choose locally an \'etale map
$(\cO/\omega^m)[x_1,\ldots,x_l]\to S$. For the second descent
direction introduce $r+1$ sets of these variables. We write
$x_{\nu,h}$ for the $h$-th copy of $x_\nu$ and let
$t_{x_{\nu,h+1}-x_{\nu,h}}$ be the conormal class of the indicated
difference. For fixed $q,r$ the relative homotopy ring is
\begin{equation}\label{eq:smooth-chart}
 \big(S\otimes_{\cO/\omega^m}\THH_*(\cO/\omega^m\,/\,\Sp[z_1,\ldots,z_{q+1}])\big)
 \pd{t_{x_{\nu,h+1}-x_{\nu,h}}}_{1\leq\nu\leq l,\ 1\leq h\leq r}.
\end{equation}
For the polynomial algebra this follows by the diagonal calculation
in Lemma~\ref{comeuu}, using that it is obtained by base change
along $\Sp\to\Sp[x_1,\ldots,x_l]$. For the \'etale algebra it
follows by \'etale base change for $\THH$, applied also after
passing to relative $\THH$. In particular these homotopy groups are
even. The map to the cover adjoining the $x_\nu$ is evenly free by
the pushout in Lemma~\ref{comeuu}. Totalizing in $r$ therefore
computes $\Gr^\bullet_{\ev}\THH(S/\Sp[z_1,\ldots,z_{q+1}])[-2\bullet]$.

Before totalization the two assertions follow directly from
\eqref{eq:smooth-chart} and flatness of $S$ over $\cO/\omega^m$.
In the second assertion the remaining polynomial cover is the one
given by $x_1,\ldots,x_l$ on $R$. For fixed weight the normalized
terms in $r$ vanish for $r$ larger than the weight. Thus finite
totalization and tensor product commute as in
Lemma~\ref{lem:interchange}. More explicitly, after including the
constant coefficient ring and the modules used for base change,
the same bound holds on all the tensor powers used to resolve the
modules. This proves \eqref{eq:chart-change} and
\eqref{eq:fiber-change}. All maps checked here are the natural
maps of relative theories. The choice of coordinates is only used
to check that they are equivalences.

For \eqref{eq:basechange} use the two sets of indices $q,r$.
Before either totalization, base change in \eqref{eq:smooth-chart}
along
\[
 \THH_*(\cO/\omega^m\,/\,\Sp[z_1,\ldots,z_{q+1}])
 \longrightarrow\THH_*(k/\Sp[z_1,\ldots,z_{q+1}])
\]
gives the corresponding formula for $R$. In both directions the same bound on normalized
terms applies. This proves the assertion on associated graded
objects. The argument is local on $S$ and passes to a finite
affine open cover and its intersections by exactness. For an
affine scheme one may take a finite cover by principal opens
and the finite alternating \Cech\ complex.

For completeness, in the affine coordinate calculation the
$j$-th graded pieces before removing $[2j]$ are at least
$j$-connective, since every normalized difference in either
direction costs one unit of weight. Equivalently one can use the
diagonal polynomial cover with the same bound. This estimate holds
also for $\Fil^j$ by completeness. All three filtered factors are
constant in nonpositive weights and connective there. The same
bounds hold for their filtered tensor product, by the formula for
Day convolution and a free simplicial resolution over the filtered
base. Indeed in filtration degree $j$ the indices of the factors have sum at
least $j$, and replacing negative indices by zero only increases
the sum. Thus the source of \eqref{eq:basechange} is complete.
One may make this last check locally and then use finite descent
as above. A map of complete filtrations which is an equivalence
on the associated graded is an equivalence.
\end{proof}

\subsection{The coaction}
In \eqref{eq:chart-change} take $q=1$. Extension of scalars
along either $z\mapsto z_1$ or $z\mapsto z_2$ identifies the
upper left term with the upper right term after base change in
\[
\begin{tikzcd}[column sep=large,row sep=large]
 \Gr^\bullet_{\ev}\THH(S/\Sp[z])[-2\bullet]
 \arrow[r,shift left=.65ex,"\eta_L"]
 \arrow[r,shift right=.65ex,"\eta_R"']&
 \Gr^\bullet_{\ev}\THH(S/\Sp[z_1,z_2])[-2\bullet]\\
 \THH_*(\cO/\omega^m\,/\,\Sp[z])\arrow[u]
 \arrow[r,shift left=.65ex,"\eta_L"]
 \arrow[r,shift right=.65ex,"\eta_R"']&
 \THH_*(\cO/\omega^m\,/\,\Sp[z_1,z_2])\arrow[u].
\end{tikzcd}
\]
The two resulting identifications give the descent isomorphism.
Its cocycle condition follows by taking $q=2$. Evaluate both
ends by \eqref{eq:augmentation}. To write the result, evaluate
the left end of \eqref{eq:derived-arrow} first. By
\eqref{eq:strings} for $q=0$ the resulting ring is
$\THH_*(k/\Sp[z])$, where $z$ is the variable at the remaining
vertex. Thus \eqref{eq:fiber-change} gives the isomorphism
\begin{equation}\label{eq:comodule}
\begin{tikzcd}[row sep=large]
 \left(\THH_*(k/\Sp[z])
    \Ltensor_{\THH_*(\cO/\omega^m\,/\,\Sp[z])}k[u]\right)
    \Ltensor_{\eta_R,k[u]}\Gr^\bullet_{\ev}\THH(R)[-2\bullet]
       \arrow[d,"\sim"]\\
 \left(\THH_*(k/\Sp[z])
    \Ltensor_{\THH_*(\cO/\omega^m\,/\,\Sp[z])}k[u]\right)
    \Ltensor_{\eta_L,k[u]}\Gr^\bullet_{\ev}\THH(R)[-2\bullet].
\end{tikzcd}
\end{equation}
In the parentheses the left unit $k[u]\to\THH_*(k/\Sp[z])$
is induced by the map from absolute to relative $\THH$.
The right unit comes from the last factor $k[u]$.
Denote by $\rho_{\mathfrak X}$ the composite of
$y\mapsto 1\otimes y$ with \eqref{eq:comodule}. In particular
$u$ at the right vertex goes to $u_R$ expressed in left
coordinates. By the calculation with three copies in
Proposition~\ref{prop:pullback}, this agrees with the coaction
from \eqref{eq:basechange}. We use $\rho_{\mathfrak X}$ in all
filtration degrees at once, with its compatibility with
multiplication, the unit and composition on strings of every
length. We call this the coherent coaction. The maps on homotopy
groups forget these higher compatibilities.

The derived tensor product in parentheses in \eqref{eq:comodule}
is connective in homological degree. Its canonical truncation to
degree zero gives $k[u_L]\pd b$ by Theorem~\ref{thm:whole-hopf}.
This truncation is compatible with the nerve by flatness over
both units.
As $b^p=0$, inverting $u_L$ also inverts $u_R$ and conversely.
After localization, in filtration degree $j=0$ and homological
degree $h=0$ the Hopf algebra is
\begin{equation}\label{eq:drgroup}
 k\pd x,\qquad x^{[r]}=\frac{b^{[r]}}{u_L^r},\qquad
 \Delta(x)=x\otimes1+1\otimes x-\overline{p/\omega}\,x\otimes x.
\end{equation}
In fact
\begin{equation}\label{eq:drgroup-all}
 \Delta(x^{[n]})=\sum_{a+c=n}
 x^{[a]}(1-\overline{p/\omega}\,x)^c\otimes x^{[c]} .
\end{equation}
Indeed $\Delta(u_L)=u_L\otimes1$ and the tensor product is
balanced by $u_R\otimes1=1\otimes u_L$. For $a+c=n$ this gives
\[
 \frac{b^{[a]}\otimes b^{[c]}}{u_L^n\otimes1}
    =\frac{b^{[a]}}{u_L^a}\left(\frac{u_R}{u_L}\right)^c
                   \otimes\frac{b^{[c]}}{u_L^c}.
\]
Summing the terms in $\Delta(b^{[n]})$ and substituting
$u_R/u_L=1-\overline{p/\omega}\,x$ proves \eqref{eq:drgroup-all}.

\subsection{Descent along reduction to the special fiber}\label{subsec:adams}
We have totalized in the polynomial direction. For the other
direction of \eqref{eq:twodirections} form the following
cosimplicial graded algebra of sheaves $C^\bullet_{\mathfrak X}$
on $X$. In \eqref{eq:coherent-nerve} and \eqref{eq:amitsur-lift}
all tensor products without a subscript are derived over
$\Gr^\bullet_{\ev}\THH(\cO/\omega^m)[-2\bullet]$. Thus
\begin{equation}\label{eq:coherent-nerve}
 C^s_{\mathfrak X}=
 \underbrace{\big(k[u]\Ltensor\cdots\Ltensor k[u]\big)}_{s+1\ \mathrm{copies}}
 \Ltensor_{\eta_L,k[u]}\Gr^\bullet_{\ev}\THH(X)[-2\bullet].
\end{equation}
The first copy of $k[u]$ gives $\eta_L$.
The first coface applies $\rho_{\mathfrak X}$, the interior
cofaces insert the coproduct $\Delta$, and the last adds the
unit. The codegeneracies apply the counit. In particular
\[
\begin{tikzcd}[column sep=huge]
 \Gr^\bullet_{\ev}\THH(X)[-2\bullet]
     \arrow[r,shift left=.8ex,"\rho_{\mathfrak X}"]
     \arrow[r,shift right=.8ex,"1\otimes(-)"']&
 C^1_{\mathfrak X}\arrow[r,shift left=1.5ex,"d^0"]
                   \arrow[r,"d^1" description]
                   \arrow[r,shift right=1.5ex,"d^2"']&
 C^2_{\mathfrak X}.
\end{tikzcd}
\]
Here $d^i$ omits the vertex in position $i$, starting at zero.
In particular $d^0$ places the old cooperation on the second
edge and coacts on the smooth factor along the first edge.
The map $d^1$ applies $\Delta$ to the old cooperation and
$d^2$ places it on the first edge. Coassociativity is the
identification $d^0\rho_{\mathfrak X}\simeq d^1\rho_{\mathfrak X}$.
This description uses the derived cooperations and the
coherent coaction on the special fiber. It requires no
augmentation as part of the input.

\begin{proposition}\label{prop:adams}
For a smooth $\cO/\omega^m$-algebra $S$ with reduction $R$,
fix filtration degree $j$, and write $h$ for homological degree
after shifting by $[-2j]$ and $s$ for Adams descent degree.
The spectral sequence for reduction is
\begin{equation}\label{eq:adams}
\begin{aligned}
 E_1^{2j+h-s,s}
 &=N^s\Big(
 \big(k[u_L]\pd{b,f,c_i\mid i\geq0}\otimes_k
      \Lambda_k(e,z_i\mid i\geq0)\big)^{\otimes_{k[u]}s}\\[-1mm]
 &\hspace{33mm}\otimes_{k[u]}
      \pi_*\big(\Gr^\bullet_{\ev}\THH(R)[-2\bullet]\big)
                          \Big)_{h,j}\\
 &\ \Longrightarrow\ \pi_{2j+h-s}\Gr^j_{\ev}\THH(S).
\end{aligned}
\end{equation}
The subscript $(h,j)$ means homological degree $h$ and filtration
degree $j$. Restoring the shift and totalizing in descent degree
$s$ gives the topological degree $2j+h-s$ on the right.
Use consecutive arrows with the graded complex of $R$ at the
first vertex. The $E_2$-term is the cohomology of the normalized
comodule complex for Theorem~\ref{thm:whole-hopf}. For each
filtration degree $j\geq0$ the spectral sequence converges
strongly. With $N=m(j+1)$ it satisfies
$E_{N+1}^{*,s}=0$ in descent degrees $s\geq N$.
\end{proposition}
\begin{proof}
Proposition~\ref{prop:basechange} identifies the restriction of
\eqref{eq:coherent-nerve} to $\Spec R$ with the Amitsur diagram
\begin{equation}\label{eq:amitsur-lift}
 \Gr^\bullet_{\ev}\THH(S)[-2\bullet]
   \Ltensor\underbrace{k[u]\Ltensor\cdots\Ltensor k[u]}_{s+1\ \mathrm{copies}} .
\end{equation}
Indeed, use the first copy of $k[u]$ to reduce $S$ to $R$.
Omitting that copy changes the vertex used for reduction and
gives exactly \eqref{eq:comodule}. Flatness over both units in
Theorem~\ref{thm:whole-hopf} now gives \eqref{eq:adams} by
\eqref{eq:descent-index}.

For convergence let $I$ be the fiber of
$\Gr^\bullet_{\ev}\THH(\cO/\omega^m)[-2\bullet]\to k[u]$.
In the rest of the proof all tensor powers are derived over
the source of this map. There is a fiber sequence for $s\geq0$
\begin{equation}\label{eq:adams-cubes}
 I^{\otimes s}\otimes\Gr^\bullet_{\ev}\THH(S)[-2\bullet]
 \longrightarrow \Gr^\bullet_{\ev}\THH(S)[-2\bullet]
 \longrightarrow \Tot_{s-1} C^\bullet_{\mathfrak X}(\Spec R).
\end{equation}
In fact the punctured $s$-cube obtained by replacing a
nonempty subset of $s$ copies of the unit by $k[u]$ computes
$\Tot_{s-1}$ of \eqref{eq:amitsur-lift}. Taking fibers in one
direction at a time gives the first term. The transition from
$s+1$ to $s$ on the fibers applies $I\to\mathbf 1$ in the
last factor. This is the cubical description of the Adams
tower in \cite[Propositions 2.11 and 2.14]{MNN}, tensored
with the graded complex of $S$. Only finite limits are used
at each stage.

In weight zero the multiplication map out of $I^{\otimes m}$
is null. Indeed $I_0=(\omega)\subset\cO/\omega^m$, the tensor
power in weight zero is connective and the target is discrete.
On degree zero the map is multiplication of $m$ elements of
$(\omega)$. Since the weights are nonnegative, mapping a module
to the quotient supported in weight zero is equivalent to
mapping its weight-zero part to this quotient. Thus the map
from $I^{\otimes m}$ to the unit factors through the submodule
in strictly positive weights. The map out of
$I^{\otimes m(j+1)}$ therefore factors through weights
$\geq j+1$, also after tensoring with any module in nonnegative
weights.

It follows from \eqref{eq:adams-cubes} that in filtration degree
$j$ every composite of $N=m(j+1)$ consecutive transitions on
the fibers is null. Their inverse limit is zero. To see the
page bound, write $F^s$ for these fibers in this weight, with
$F^s=F^0$ for $s<0$. In the derived exact couple the group
at index $s$ on the tower side at page $N+1$ is
$\on{im}(\pi_*F^{s+N}\to\pi_*F^s)$, which vanishes for $s\geq0$.
The two groups adjacent to $E_{N+1}^{*,s}$ on that side have
indices $s-N$ and $s+1$. Thus this term vanishes for $s\geq N$.
The induced filtration on the abutment is finite, proving
strong convergence. The same proof works for sheaves, since
all the maps giving the bound come from the base.
\end{proof}

\begin{example}\label{ex:adams0}
For $S=\cO/\omega^m$ in filtration degree $j=0$ this gives the
ordinary Adams spectral sequence for $\cO/\omega^m\to k$.
We specify the topological degree $n$ and the descent degree $s$
in that order. The class $e$ has homological degree $h=1$ in
descent degree $s=1$, so $n=2j+h-s=0$. Write $\alpha$ for its
class in bidegree $(n,s)=(0,1)$.
If $m=2$ the $E_2$-page is $k[\alpha]/\alpha^2$, concentrated
in stem zero. If $m>2$, then
\[
 E_2=k[\alpha]\otimes\Lambda(\beta),\qquad
 |\beta|=(1,1),\qquad d_{m-1}\beta=\alpha^m
\]
after scaling $\beta$, and $E_\infty=k[\alpha]/\alpha^m$.
The class of $f$ in descent degree $s=1$ is $\beta$ up to a
nonzero scalar. Since $f$ has filtration degree $j=0$ and
homological degree $h=2$, its topological degree in the spectral
sequence is $n=2j+h-s=1$.

Indeed by \eqref{eq:whole-coprod} the graded dual of the
weight-zero coalgebra has a generator dual to $e$ and one dual
to $f$. The latter has ordinary polynomial powers since the
coalgebra on $f$ has divided powers. The square of the former
is $\delta_{m,2}$ times the latter up to sign. This accounts
for the full dual by the basis $f^{[r]},ef^{[r]}$.
For $m=2$ resolve the augmentation of a polynomial algebra by
its one-step resolution. For $m>2$ tensor that resolution for
the generator dual to $f$ with the periodic resolution for the
square-zero generator dual to $e$. This gives the stated
$E_2$-terms. For $m>2$ the only possible first differential
is $d_r\beta$ a nonzero multiple of $\alpha^{r+1}$. It must
occur by convergence. The quotient then has length $r+1$,
so $r+1=m$ by the length of $\cO/\omega^m$. The filtration on
the abutment is the filtration by powers of $\omega$, as is
also seen by multiplying copies of the augmentation ideal.
\end{example}

\subsection{From the Nygaard filtration to de Rham cohomology}
We recall how the Frobenius twist enters the comparison. By
\cite[Theorem 5.0.3]{Evenfil} and
\cite[Lemma 8.2, Theorem 8.17 and Corollary 8.18]{BMS2}, in
filtration degree $j$ we have
\begin{equation}\label{eq:conj}
 \big(\Gr^j_{\ev}\THH(R)[-2j]\big)^{(1)}
    \ \simeq\ \Fil^{\rm conj}_{\leq j}\Omega^\bullet_{R/k}
    =\tau_{\leq j}\Omega^\bullet_{R/k}.
\end{equation}
The twist on the left is extension of scalars along
$\phi:k\to k$. On a smooth scheme the right hand side is a
complex on $X^{(1)}$ by pushforward along relative Frobenius.
In particular the quotient of step $j$ by step $j-1$
is $\Omega^j_{X^{(1)}/k}[-j]$ by Cartier. The map before
linearizing is the divided crystalline Frobenius on
$\cN^{\geq j}/\cN^{\geq j+1}$, reduced modulo $p$.
Multiplication by $u=[p]$ is carried to the inclusion of two
consecutive terms of this filtration, since
$\phi(px)/p^{j+1}=\phi(x)/p^j$. This fixes the choice of
period generator on the perfect field. All of these identifications
are multiplicative. In particular
\[
 \left(\Gr^\bullet_{\ev}\THH(R)[-2\bullet][u^{-1}]\right)_0^{(1)}
     \simeq \Omega^\bullet_{R/k}.
\]
The subscript $0$ selects filtration degree $j=0$. All
homological degrees $h$ are retained.
On a smooth scheme one applies this calculation to the complex of
sheaves before taking global sections. We first give the formulas
on the weight-zero complex before twisting. After
\eqref{eq:conj}, the Hopf algebra and the coefficient maps are
$(k\pd x)^{(1)}$ and $D_n^{(1)}$, respectively.

\begin{theorem}\label{thm:operator}
For $m\geq2$ a smooth $\cO/\omega^m$-model gives a functorial
action of the group with Hopf algebra \eqref{eq:drgroup-all} on
$\big(\Gr^\bullet_{\ev}\THH(R)[-2\bullet][u^{-1}]\big)_0$.
It preserves the filtration whose $j$-th step is
$\Gr^j_{\ev}\THH(R)[-2j]$ with structure map given by division
by $u^j$. Its Frobenius twist is the conjugate filtration on
$\Omega^\bullet_{R/k}$.
Before twisting, the action on the $j$-th graded piece is
through the character
\[
                 (1-\overline{p/\omega} x)^{-j}.
\]
Let $D_n$ be the composite of this coaction with the map
$x^{[r]}\otimes y\mapsto\delta_{n,r}y$. Its twist is
\eqref{eq:intro-dr-proj}. Then
\begin{equation}\label{eq:distribution}
 D_0=1,\qquad D_n=\prod_{i=0}^{n-1}(D_1+i\overline{p/\omega}).
\end{equation}
For a ramified extension the group is $\G_a^\sharp$, the divided
power additive group, and $D_1$ lowers the conjugate filtration by
one. In the unramified case it is $\G_m^\sharp$, the divided power
envelope of the identity in $\G_m$. The operator
$\overline{\omega/p}D_1$ acts by $j$ on the $j$-th conjugate graded
piece.
\end{theorem}
\begin{proof}
After projection to $k[u_L]\pd b$ in \eqref{eq:comodule}, write
the coaction in filtration degree $j$ in the basis $b^{[i]}$ over $k[u_L]$.
The following diagram describes its localization
\begin{equation}\label{eq:localized-coaction}
\begin{tikzcd}[column sep=large,row sep=large]
 y\arrow[r,mapsto]\arrow[d,mapsto]&
 \displaystyle\sum_{i=0}^{j} b^{[i]}\otimes y_{j-i}
          \arrow[d,mapsto,"{\text{divide by }u_R^j}"]\\
 y/u^j\arrow[r,mapsto]&
 \displaystyle(1-\overline{p/\omega}x)^{-j}
         \sum_{i=0}^{j}x^{[i]}\otimes\frac{y_{j-i}}{u^{j-i}} .
\end{tikzcd}
\end{equation}
Projection onto $b^{[i]}$ gives the component $y\mapsto y_{j-i}$
from filtration degree $j$ to filtration degree $j-i$.
The diagram is an identity of maps of complexes. The right
vertical map uses $u_R^j=u_L^j(1-\overline{p/\omega}x)^j$.
The counit gives $y_j=y$, and every $i>0$ gives a map through
a lower step. This proves the filtration and character assertions.

The formula also justifies the passage to global sections.
Since $x^p=0$, the inverse power in \eqref{eq:localized-coaction}
is a polynomial of degree at most $p-1$. Thus on step $j$ only
the finite list $x^{[0]},\ldots,x^{[j+p-1]}$ occurs.
Taking derived global sections commutes with this finite
sum. For each $a$ the map from the $j$-th conjugate step to the
whole de Rham complex induces an isomorphism on hypercohomology
in degrees $\leq a$ once $j\geq a$. Indeed its cofiber has
cohomology sheaves in degrees $>j$. Taking the filtered colimit
of the resulting maps gives the coaction on $R\Gamma_{\dR}(X/k)$.

In \eqref{eq:drgroup-all} the coefficient of
$x^{[1]}\otimes x^{[n]}$ can only come from
$\Delta(x^{[n+1]})$ and $\Delta(x^{[n]})$. Their contributions
are $1$ and $-n\overline{p/\omega}$, respectively. Comparing with
the iterated coaction gives $D_1D_n=D_{n+1}-n\overline{p/\omega}D_n$.
This proves \eqref{eq:distribution}. Finally $\overline{p/\omega}$
vanishes precisely when $p\in(\omega^2)$, i.e. when $K$ is
ramified. Otherwise the coordinate $1-\overline{p/\omega}\,x$
identifies the group law with multiplication.
\end{proof}

\subsection{Operators changing the de Rham degree}\label{subsec:higher-dr}
We now use \eqref{eq:comodule} before truncating the cooperations
to homological degree zero. Suppose $X$ is quasi-compact and
separated. We can compute derived global sections on a finite
affine cover, using the ordered \Cech\ complex. Its intersections
are affine. In each filtration degree the smooth complexes have
quasi-coherent cohomology sheaves by \eqref{eq:conj}. Extension
by the cooperations commutes with this finite limit. Moreover
\eqref{eq:whole-ring} is free over the left unit, so the
K\"unneth map for the target of \eqref{eq:comodule} is an
isomorphism on homotopy groups. The same holds for two successive
arrows, using freeness over both units.

Invert $u$ and take filtration degree $j=0$. Retaining every
homological degree $h$, we obtain the Hopf algebra
\begin{equation}\label{eq:dr-normalized}
 k\pd{x,f,c_i/u_L^{p^{i+1}}\mid i\geq0}
       \otimes_k\Lambda_k(e,z_i/u_L^{p^i}\mid i\geq0).
\end{equation}
The displayed fractions on the $c_i$ specify also their divided
powers, with the denominator raised to the corresponding power.
The coproduct is obtained by dividing \eqref{eq:whole-coprod}
by the left denominator. For instance
\begin{equation}\label{eq:zetazero}
 \Delta(z_0/u_L)=(z_0/u_L)\otimes1+
       (1-\overline{p/\omega} x)\otimes(z_0/u_L)
       +2\delta_{m,2}e(1-\overline{p/\omega} x)\otimes x .
\end{equation}
For $i>0$ the element $z_i/u_L^{p^i}$ is primitive, since
$(1-\overline{p/\omega} x)^p=1$. The same substitution in the last
line of \eqref{eq:whole-coprod} gives
\[
\begin{aligned}
 \Delta(c_i/u_L^{p^{i+1}})
 ={}&(c_i/u_L^{p^{i+1}})\otimes1+
              1\otimes(c_i/u_L^{p^{i+1}})
      +\overline{p/\omega} e\otimes(z_{i+1}/u_L^{p^{i+1}})\\
 &-\delta_{p,2}(1-\overline{p/\omega} x)^{p^i}
          (z_i/u_L^{p^i})\otimes(z_i/u_L^{p^i}).
\end{aligned}
\]
In these formulas a class in the second tensor factor is
normalized using the left endpoint of that factor. On homotopy
groups, localize $\rho_{\mathfrak X}$ by the two units, take
filtration degree $j=0$ and apply the Frobenius twist.
Write $\rho_{\dR}$ for the resulting coaction on all of
$H^*_{\dR}(X/k)$. We display the cooperation first, as in
\eqref{eq:comodule}. Interchanging the two factors by the
graded symmetry gives the usual right coaction for $\Delta$.
For a basis monomial $w$ in the displayed
normalized generators of homological degree $h$, set
\begin{equation}\label{eq:all-B}
 B_w^{(1)}=(\on{pr}_{w^{(1)}}\otimes\id)\circ\rho_{\dR}
   \colon H^a_{\dR}(X/k)\longrightarrow H^{a+h}_{\dR}(X/k).
\end{equation}
Indeed, homological degree $-a$ in the tensor product leaves
degree $-a-h$ in the second factor.
Before twisting we write $B_w$ for the same projection. On
cohomology, $B_{x^{[n]}}=D_n$ by \eqref{eq:localized-coaction}.
For the remaining calculations we write the formulas before
twisting. To obtain the identities on $H^*_{\dR}(X/k)$ twist
each operator by $^{(1)}$ and raise scalars in $k$ to the
$p$-th power.

\subsubsection{The conjugate filtration}
We order the exterior factors by putting $e$ first and then
the $z_i$ in increasing order. Thus a basis monomial in
\eqref{eq:dr-normalized} has the form
\begin{equation}\label{eq:dr-monomial}
 w=x^{[n]}e^\epsilon f^{[r]}
       \prod_{\nu=1}^s\frac{z_{i_\nu}}{u_L^{p^{i_\nu}}}
       \prod_{i\geq0}\frac{c_i^{[r_i]}}{u_L^{r_i p^{i+1}}},
 \qquad \epsilon\in\{0,1\},\quad i_1<\cdots<i_s .
\end{equation}
All divided power indices are nonnegative, with only finitely
many $r_i$ nonzero. Its homological degree $h$ and the
filtration degree $d$ of its numerator apart from $b^{[n]}$ are
\[
 h=\epsilon+2r+s+2\sum_i r_i,\qquad
 d=\sum_{\nu=1}^s p^{i_\nu}+\sum_i r_i p^{i+1}.
\]
On cohomology let $\Fil^{\rm conj}_{\leq j}H^a_{\dR}(X/k)$
denote the image of the hypercohomology of
$\tau_{\leq j}F_{X/k,*}\Omega^\bullet_{X/k}$, with negative
steps zero.

\begin{proposition}\label{prop:dr-filtration}
For $w$ as in \eqref{eq:dr-monomial} one has
\[
 B_w^{(1)}\big(\Fil^{\rm conj}_{\leq j}H^a_{\dR}(X/k)\big)
 \ \subseteq\
 \Fil^{\rm conj}_{\leq j-d}H^{a+h}_{\dR}(X/k).
\]
If $K$ is ramified one may replace $j-d$ by $j-d-n$.
If quasi-coherent cohomology on $X$ vanishes above degree $l$,
then $B_w^{(1)}=0$ for $h+d>l$. In particular every operation
of positive degree vanishes on the de Rham cohomology of a
smooth affine.
\end{proposition}
\begin{proof}
Before localization fix the monomial
\[
 v=e^\epsilon f^{[r]}z_{i_1}\cdots z_{i_s}\prod_i c_i^{[r_i]} .
\]
Let $y$ have filtration degree $j$ and homological degree $-a$.
The part of $\rho_{\mathfrak X}(y)$ with these exponents of
$e,f,z_i,c_i$ is uniquely of the form
\[
        \sum_{q=0}^{j-d} b^{[q]}v\otimes y_{j-d-q}.
\]
Here for each filtration degree $j'=j-d-q$ the class
$y_{j'}$ belongs to
$H^{a+h}(R\Gamma(X,\Gr^{j'}_{\ev}\THH(X)[-2j']))$.
As in \eqref{eq:localized-coaction}, division by $u_R^j$ gives
\begin{equation}\label{eq:positive-localization}
 (1-\overline{p/\omega}x)^{-j}
 \sum_{q=0}^{j-d} x^{[q]}\frac{v}{u_L^d}
             \otimes\frac{y_{j-d-q}}{u^{j-d-q}} .
\end{equation}
The coefficient of $x^{[n]}v/u_L^d$ therefore comes from
conjugate steps at most $j-d$. In the ramified case only
$q=n$ contributes. This proves the assertions on the images
of the steps, without assuming that their maps into de Rham
cohomology are injective.

Every class in $H^a_{\dR}(X/k)$ comes from step $a$ by
\eqref{eq:conj}. By the hypercohomology spectral sequence,
step $a-d$ has zero hypercohomology above $a-d+l$.
This proves the vanishing. It also proves finiteness of the
coaction on each class. Indeed $h+d\leq l$ bounds every index
except $n$, and \eqref{eq:positive-localization} bounds $n$
by $a-d+p-1$ since $x^p=0$.
\end{proof}

\subsubsection{Products and compositions}
For a monomial $v$ let $h(v)$ denote its homological degree.
We write $[v]$ and $[v\otimes w]$ for extraction of the
indicated coefficients in the basis \eqref{eq:dr-monomial}
and its tensor square.

\begin{proposition}\label{prop:dr-composition}
For $y$ of cohomological degree $a$ and $y'$ homogeneous, one has
\begin{equation}\label{eq:dr-product}
 B_w(yy')=\sum_{v,t}(-1)^{(a+h(v))h(t)}
            [w](vt)\, B_v(y) B_t(y').
\end{equation}
In particular $B_e,B_f,B_{z_i/u_L^{p^i}},B_{c_i/u_L^{p^{i+1}}}$
are graded derivations. Composition is given by
\begin{equation}\label{eq:dr-composition}
 B_v B_w=(-1)^{h(v)h(w)}
           \sum_t [v\otimes w]\Delta(t)\,B_t ,
\end{equation}
where the operator on the right in a composition acts first.
For the monomial \eqref{eq:dr-monomial} this gives
\begin{equation}\label{eq:dr-ordered}
 B_w=
 B_{z_{i_s}/u_L^{p^{i_s}}}\cdots B_{z_{i_1}/u_L^{p^{i_1}}}
 D_n B_e^\epsilon B_f^r
       \prod_{i\geq0} B_{c_i/u_L^{p^{i+1}}}^{\,r_i}.
\end{equation}
\end{proposition}
\begin{proof}
In multiplying $v\otimes B_v(y)$ by $t\otimes B_t(y')$ one
moves $t$ past $B_v(y)$, of cohomological degree $a+h(v)$.
This gives \eqref{eq:dr-product}. None of the four types of
generators in the statement can occur in the product of two
positive length monomials, which proves the derivation rule.

For the order and sign in \eqref{eq:dr-composition}, use the
cofaces $d^0,d^1$ of \eqref{eq:coherent-nerve}. The two
cooperation factors are written in the order of the consecutive
edges, with the smooth factor last. On a summand of the
coaction, the two maps are given by
\[
\begin{aligned}
 d^1(t\otimes B_t(y))&=\Delta(t)\otimes B_t(y),\\
 d^0(w\otimes B_w(y))
   &=(1\otimes w\otimes1)
          \sum_v v\otimes1\otimes B_v B_w(y)\\
   &=\sum_v (-1)^{h(v)h(w)}v\otimes w\otimes B_v B_w(y).
\end{aligned}
\]
Indeed $d^0$ puts $w$ on the second edge and transports the
smooth factor along the first. Comparing $v\otimes w$ in
$d^1\rho_{\mathfrak X}=d^0\rho_{\mathfrak X}$ after localization
proves \eqref{eq:dr-composition}. In particular the coefficient
of $e\otimes e$ on the two sides is respectively
$\delta_{m,2}B_f(y)$ and $-B_e^2(y)$.

For \eqref{eq:dr-ordered} project the four factors of the
iterated coproduct onto
\[
 \Lambda_k(z_i/u_L^{p^i}\mid i\geq0)\otimes k\pd x\otimes
 \Lambda_k(e)\otimes k\pd{f,c_i/u_L^{p^{i+1}}\mid i\geq0},
\]
setting the other generators and their positive divided
powers to zero in each factor. The image of $w$ in
\eqref{eq:dr-monomial} is
\[
 (-1)^{s\epsilon}
 \left(\prod_{\nu=1}^s\frac{z_{i_\nu}}{u_L^{p^{i_\nu}}}\right)
 \otimes x^{[n]}\otimes e^\epsilon\otimes
 \left(f^{[r]}\prod_i\frac{c_i^{[r_i]}}{u_L^{r_i p^{i+1}}}\right).
\]
Indeed the mixed terms of \eqref{eq:zetazero} require an
$x$ before a $z_0/u_L$ or an $e$ before an $x$. Neither
order is allowed. The extra terms for $f,c_i$ require two
slots for $e$, two for the same exterior $z_i/u_L^{p^i}$,
or an $e$ before a $z_{i+1}/u_L^{p^{i+1}}$. They also vanish.
The sign from moving $e$ past the $s$ exterior factors cancels
the sign of \eqref{eq:dr-composition}.

Now refine the first and last factors \emph{before} projecting.
In the first extract the distinct exterior generators in
decreasing order of $i$. The mixed terms are still excluded
since no index occurs twice. Reversing the exterior order
cancels the composition sign. In the last factor split off
one generator at a time. Every such divided power split has
coefficient $1$, giving ordinary powers of the operators even
for exponents at least $p$.
\end{proof}

\begin{corollary}\label{cor:dr-relations}
Write $[-,-]$ for the ordinary commutator and $\{-,-\}$ for
the anticommutator. The degree-one operators satisfy
\begin{equation}\label{eq:dr-brackets}
\begin{aligned}
 B_e^2&=-\delta_{m,2}B_f,
 & B_{z_i/u_L^{p^i}}^2
       &=\delta_{p,2}B_{c_i/u_L^{p^{i+1}}},\\
 [D_1,B_e]&=-2\delta_{m,2}B_{z_0/u_L},
 & [D_1,B_{z_i/u_L^{p^i}}]
       &=-\delta_{i,0}\overline{p/\omega}\,B_{z_i/u_L^{p^i}} .
\end{aligned}
\end{equation}
One also has
\[
 \{B_e,B_{z_0/u_L}\}=0,\qquad
 \{B_e,B_{z_{i+1}/u_L^{p^{i+1}}}\}
        =-\overline{p/\omega}\,B_{c_i/u_L^{p^{i+1}}}
        \quad(i\geq0).
\]
The operators for distinct $z_i/u_L^{p^i}$ anticommute.
The degree-two derivations $B_f,B_{c_i/u_L^{p^{i+1}}}$
commute with all the coefficients.
\end{corollary}
\begin{proof}
For instance \eqref{eq:zetazero} and $\Delta(xe)$ give
\[
\begin{array}{c|cc}
     & [x\otimes e]\Delta & [e\otimes x]\Delta\\ \hline
 xe & 1 & 1\\
 z_0/u_L & 0 & 2\delta_{m,2}
\end{array}
\]
and there are no other contributions. Hence $D_1B_e=B_{xe}$
and $B_eD_1=B_{xe}+2\delta_{m,2}B_{z_0/u_L}$.
Similarly the term $-\overline{p/\omega}\,x\otimes(z_0/u_L)$
gives the second commutator. For two distinct odd generators
the two splittings of their product have opposite signs.
The terms left in the anticommutators come from the coproducts
of the normalized $c_i$, with the minus sign of
\eqref{eq:dr-composition}. Extracting the same odd generator
on both sides gives the two squares, without division by $2$.
Finally a single $f$ or normalized $c_i$ in either factor
can only come from the divided power splitting of that
generator. This proves the commutations by \eqref{eq:dr-ordered}
and \eqref{eq:distribution}.
\end{proof}

\subsubsection{The operators on conjugate step zero}
Let $\iota_a:H^a(X,\cO_X)^{(1)}\to H^a_{\dR}(X/k)$ be the
map from step zero. It is induced by
$\cO_{X^{(1)}}\to F_{X/k,*}\Omega^\bullet_{X/k}$, which
takes $t^{(1)}$ to $t^p$ on functions. In particular
$\iota_a$ need not be viewed as an inclusion.

\begin{proposition}\label{prop:step-zero-operations}
Represent $c\in H^a(X,\cO_X)$ on an affine cover. Lift a
representative to a cochain $\widetilde c$ of functions on
$\mathfrak X$. With $d$ the \Cech\ differential, choose
cochains $y,z$ on $\mathfrak X$ such that
\begin{equation}\label{eq:two-obstructions}
       d\widetilde c=\omega y,\qquad dy=\omega^{m-1}z .
\end{equation}
Then
\begin{equation}\label{eq:step-zero-operations}
\begin{aligned}
 B_e^{(1)}\iota_a(c^{(1)})
       &=-\iota_{a+1}\big([\bar y]^{(1)}\big),\\
 B_f^{(1)}\iota_a(c^{(1)})
       &=-\iota_{a+2}\big([\bar z]^{(1)}\big).
\end{aligned}
\end{equation}
Here $[\bar y]$ is the boundary for
$0\to\cO_X\xrightarrow{\omega}\cO_{\mathfrak X_2}\to\cO_X\to0$.
The class $[\bar z]$ is the composite of the boundaries for
\[
\begin{aligned}
 0&\longrightarrow\cO_{\mathfrak X_{m-1}}
       \xrightarrow{\ \omega\ }\cO_{\mathfrak X}
       \longrightarrow\cO_X\longrightarrow0,\\
 0&\longrightarrow\cO_X
       \xrightarrow{\ \omega^{m-1}\ }\cO_{\mathfrak X}
       \longrightarrow\cO_{\mathfrak X_{m-1}}\longrightarrow0
\end{aligned}
\]
in that order.
\end{proposition}
\begin{proof}
Flatness over $\cO/\omega^m$ gives both exact sequences.
Since $\omega\,dy=0$, one can choose $z$ as in
\eqref{eq:two-obstructions}, and $\omega^{m-1}dz=0$ gives
$d\bar z=0$. The descriptions by boundaries follow by lifting
cochains. In particular the resulting classes are independent
of all choices.

In filtration degree zero before localization, the descent
diagram is that for $\cO/\omega^m\to k$ on functions.
The resolution \eqref{eq:Tate-d} in this degree is
\[
 \cdots\xrightarrow{\ \omega\ }
  (\cO/\omega^m)\widetilde f
 \xrightarrow{\ \omega^{m-1}\ }
  (\cO/\omega^m)\widetilde e
 \xrightarrow{\ \omega\ }\cO/\omega^m\longrightarrow k .
\]
Put the resolution on the left of the \Cech\ complex.
With total differential $\partial$ we have
\[
 \partial(\widetilde c-\widetilde e\,y)
  =\widetilde e\,dy=\omega^{m-1}\widetilde e\,z,\qquad
 \partial(\widetilde c-\widetilde e\,y-\widetilde f\,z)
  =-\widetilde f\,dz .
\]
The remaining terms of a cocycle lift have resolution degree
at least three. They can be chosen successively by exactness
of the resolution tensored with each flat group of cochains.
The ordered \Cech\ complex is bounded, so the procedure stops.
After insertion and augmentation of the left vertex the
coefficients of $e$ and $f$ are therefore $-\bar y$ and
$-\bar z$. This is the choice of cycles in \eqref{eq:cycles}.
Division by $u_R^0$ changes neither coefficient. The comparison
\eqref{eq:conj} on step zero now gives
\eqref{eq:step-zero-operations}. In particular for $m=2$
the two boundaries giving $[\bar z]$ are the same, which
also checks the sign of $B_e^2$ on step zero.
\end{proof}

\subsection{The subgroup \texorpdfstring{$\mu_p$}{mu p} and the comparison}
Suppose $K$ is unramified. Then $\omega/p\in\wc^\times$ and
$E_\omega(z)=z-\omega$. Write $T$ for the universal character
on $\mu_p$. To get weight $j$ on the $j$-th conjugate graded
piece we send $1-\overline{p/\omega}\,x$ to $T^{-1}$. The map
on all divided powers is
\begin{equation}\label{eq:subgroup}
 k\pd x\longrightarrow k[T]/(T^p-1),\qquad
 x^{[n]}\longmapsto
 \overline{\left(\frac{\omega}{p}\right)^n\frac{(1-T^{-1})^n}{n!}} .
\end{equation}
The fraction is computed in $\wc[T]/(T^p-1)$ before reduction.
Indeed, for $\tau=T^{-1}-1$, the relation $(1+\tau)^p=1$ implies
$\tau^p\in p\tau\wc[T]/(T^p-1)$. Hence for $n>0$,
\[
 \tau^n\in p^{\lfloor(n-1)/(p-1)\rfloor}\wc[T]/(T^p-1),
 \qquad v_p(n!)\leq\lfloor(n-1)/(p-1)\rfloor .
\]
The target and its tensor square over $\wc$ are torsion free.
The product and coproduct identities can therefore be checked
after inverting $p$, where they are the binomial formula and
$\Delta(T^{-1})=T^{-1}\otimes T^{-1}$. Reduction proves the
assertion. The map is surjective in view of its value on $x$.
In particular, declaring all $x^{[n]}$ for $n\geq p$ to be zero
would in general give the wrong map.

\begin{proposition}\label{prop:mup}
The restriction of the twisted action of Theorem~\ref{thm:operator}
along the Frobenius twist of \eqref{eq:subgroup} agrees with
Drinfeld's $\mu_p$-action on the mod $p$ de Rham complex of
a smooth lift to $W_2(k)$, applied to
the reduction of the given model modulo $p^2$. With the convention
of \cite[Theorem 5.4]{LiMondal} its weight on the $j$-th conjugate
graded piece is $j\bmod p$.
\end{proposition}
\begin{proof}
The weight follows from \eqref{eq:subgroup}, since the base change
of the character $T^j$ is still $T^j$. We explain why
the calculation of weights suffices for this comparison of natural
actions. For a perfect field $k$ the automorphism group in the
classification of \cite[Theorem 4.24 and Remark 4.28]{LiMondal}, for smooth
$W_m(k)$-algebras and coefficients of characteristic $p$, is
$W^\times[F]$ if $m\geq2$. Here $W$ is the scheme of $p$-typical
Witt vectors and $F$ its Frobenius. Indeed the Frobenius components
in the endomorphism monoid with positive exponent are not invertible.
More explicitly, restrict an action to the finitely generated
polynomial algebras and take the left Kan extension in
\cite[Definition 2.31]{LiMondal}. This gives an action on their
functor with parameters $(1,m)$. The comparison of this extension
with the original functor on smooth algebras is the canonical one
and is an equivalence by derived de Rham comparison. Indeed reduction
of a polynomial resolution modulo $p$ resolves the special fiber
by flatness, and derived de Rham cohomology of a smooth
$k$-algebra is computed by its de Rham complex. Hence the
comparison is equivariant by the universal property of the Kan
extension. The action constructed above is natural as an
action on commutative algebra objects, since all maps before and
after truncation in \eqref{eq:comodule} are multiplicative.

The first Witt coordinate gives $W^\times[F]\to\mu_p$ in
characteristic $p$. There is at most one homomorphism from $\mu_p$
to $W^\times[F]$ with prescribed first coordinate. Indeed the ratio
of two such maps lands in the kernel. Filtering that kernel by
successive zero Witt coordinates after the initial $1$, the successive
quotients embed in $\G_a$. A diagonalizable group has no nonzero
homomorphism to $\G_a$, as is seen by comparing coefficients of
characters in the primitive element equation. Induction on the
Witt coordinates proves uniqueness. By
\cite[Theorem 5.4]{LiMondal} the first coordinate is read off
on the first conjugate graded piece, already for the affine line.
For both actions it is $T$. They thus agree as natural actions.
The reference action on $W_m(k)$ is induced from $W_2(k)$ by
\cite[Corollary 4.27]{LiMondal} and the same uniqueness argument.
This proves the assertion on
smooth affines and then on schemes by descent.
\end{proof}

\begin{corollary}\label{cor:projectors}
Let $X$ be smooth of dimension at most $l$. Suppose that $\cO$ is
unramified. On $H^a_{\dR}(X/k)$ put
\[
 \Theta=\big(\overline{\omega/p}\,D_1\big)^{(1)}
        =\overline{\omega/p}^{\,p}D_1^{(1)} .
\]
For any $r$ with $p^r>l$, the projector onto the
$\mu_p$-weight $i\in\F_p$ of Drinfeld's action is
\begin{equation}\label{eq:projector}
             1-(\Theta^{p^r}-i)^{p-1}.
\end{equation}
If $\cO$ is ramified, $(D_1^{(1)})^{l+1}=0$.
\end{corollary}
\begin{proof}
The filtration on cohomology by the images of the conjugate steps
has at most $l+1$ terms besides zero. Its $j$-th quotient is a
subquotient of $H^{a-j}(X^{(1)},\Omega^j_{X^{(1)}/k})$. On that
quotient $\Theta$ is $j$ and $\mu_p$ has weight $j\bmod p$.
Since the group of \eqref{eq:drgroup} is commutative, $\Theta$
preserves each $\mu_p$-weight space. Taking a weight space is
exact. Thus on weight $i$ the endomorphism $\Theta-i$ lowers the
filtration by one. It follows that $\Theta^{p^r}=i$ there, which
gives \eqref{eq:projector}. In the ramified case use the last
filtration assertion of Theorem~\ref{thm:operator} directly.
\end{proof}

\begin{corollary}\label{cor:higher-weights}
Suppose $K$ is unramified. On the $\mu_p$-weight $i$ of
$H^a_{\dR}(X/k)$ the operator $B_{z_0/u_L}^{(1)}$ takes values
in weight $i-1$ of $H^{a+1}_{\dR}(X/k)$. The operator
\[
 B_e^{(1)}-2\delta_{m,2}\overline{\omega/p}^{\,p}B_{z_0/u_L}^{(1)}
\]
preserves $\mu_p$-weights, as do $B_f^{(1)}$, the
$B_{z_i/u_L^{p^i}}^{(1)}$ for $i>0$ and all
$B_{c_i/u_L^{p^{i+1}}}^{(1)}$.
\end{corollary}
\begin{proof}
Twist \eqref{eq:dr-brackets} and multiply the commutators
with $D_1^{(1)}$ by $\overline{\omega/p}^{\,p}$. This gives
\[
 (\Theta-(i-1))B_{z_0/u_L}^{(1)}
          =B_{z_0/u_L}^{(1)}(\Theta-i)
\]
and the remaining operators in the statement commute with
$\Theta$. Apply the projectors \eqref{eq:projector}.
\end{proof}

\begin{corollary}\label{cor:mup2}
Every homomorphism from $\mu_{p^2}$ to the group of
\eqref{eq:drgroup} factors through $T\mapsto T^p$ to $\mu_p$.
In the ramified case every such homomorphism is trivial.
\end{corollary}
\begin{proof}
In the multiplicative case $1-\overline{p/\omega} x$ is group-like and
its $p$-th power is $1$. Its image is a character of
$\mu_{p^2}$ of order dividing $p$. On the kernel of $T\mapsto T^p$
it is therefore $1$, and $x$ has zero image. By
\eqref{eq:drgroup-all} the first positive divided power with
nonzero image would then be primitive. There is no such element
in the group algebra of the character group. This proves the
factorization by faithfully flat descent. In the additive case the
same argument starts with $x$ itself.
\end{proof}

\begin{remark}
The corollary concerns the ordinary group acting after extracting
the weight-zero de Rham complex. It makes no assertion that a map
to a derived group is determined by its map on ordinary rings.
The integral analogue of the truncation in
\eqref{eq:comodule} requires some additional care, to which we
now turn.
\end{remark}

\section{The negative and periodic cyclic descent diagrams}\label{sec:cyclic}

\subsection{Relative coefficients}
We next compute the two descent diagrams for $\TC$ and $\TP$.
For these theories we use the even filtrations of $\THH$ with
circle action, followed by homotopy fixed points and the Tate
construction in the sense of \cite[Corollary 2.2.17(2)]{Evenfil}.
More explicitly, on an even cover the filtrations used are the
double speed Postnikov filtrations of the respective fixed point
and Tate spectra. On the absolute theories they agree with the
Bhatt--Morrow--Scholze filtrations by
\cite[Theorem 5.0.3]{Evenfil}. The circle filtration on their
coefficients will be kept as a second filtration.

Let $\phi$ on $\wc[[z_1,\ldots,z_{q+1}]]$ be Witt Frobenius
on coefficients with $\phi(z_i)=z_i^p$. In terms of the monic polynomial
$E_\omega(z)$ the relative prismatic envelope of
\cite[\S\S3--4]{AKNfinite} is
\begin{equation}\label{eq:envelope}
\begin{gathered}
 \prism_{\cO/\omega^m\,/\,\wc[[z_1,\ldots,z_{q+1}]]}\\
 =\wc[[z_1,\ldots,z_{q+1}]]
  \left\{\frac{z_1^m}{E_\omega(z_1)},\frac{z_2-z_1}{E_\omega(z_1)},\ldots,
           \frac{z_{q+1}-z_1}{E_\omega(z_1)}\right\}^{\wedge}_{\delta}.
\end{gathered}
\end{equation}
The braces mean the prismatic envelope. For example, for the first
fraction one adjoins a variable $a$ with $E_\omega(z_1)a=z_1^m$ together
with its iterated $\delta$'s and the corresponding $\delta$-relations.
Here $\delta(x)=(\phi(x)-x^p)/p$ on a $p$-torsion free
$\delta$-ring. We use the $(p,E_\omega(z_1))$-completed envelopes and, for
the power series formulas, their complete filtration with the
$z_i$ of filtration one. We use the Frobenius twist along
the displayed power series base. The two maps we need are
\[
\begin{tikzcd}[column sep=huge]
 \prism_{\cO/\omega^m\,/\,\wc[[z_1,\ldots,z_{q+1}]]}
       \arrow[r,shift left=.75ex,"w"]&
 \prism^{(1)}_{\cO/\omega^m\,/\,\wc[[z_1,\ldots,z_{q+1}]]}
       \arrow[l,shift left=.75ex,"\Phi"] .
\end{tikzcd}
\]
Here $w(x)=x\otimes1$ and $\Phi(x\otimes a)=\phi(x)a$.
A hat on the twist denotes Nygaard completion. The latter is
already complete for the filtration by the variables by
\cite[\S2 and Proposition 3.34]{AKNfinite}. Thus $w$ takes
$z_i$ in the untwisted ring to $z_i^p$ in the twisted ring,
and $\Phi$ takes $1\otimes z_i$ to $z_i$.
We use the letter $z_i$ for $1\otimes z_i$ in the twist.

We recall the precise input from relative prismatic cohomology.
The ring in \eqref{eq:envelope} computes relative prismatic
cohomology, and $\cN^{\geq j}$ is the Nygaard filtration on the
twist. With the monic generator, the condition on $x$ in
Nygaard degree $j\geq0$ is that $\Phi(x)$ be divisible by
$E_\omega(z_1)^j$. The ideal $(E_\omega(z_1))$ defines a bounded prism and
the residual equations $z_1^m,z_2-z_1,\ldots,z_{q+1}-z_1$ are
a regular sequence modulo $E_\omega(z_1)$, by first eliminating the
differences and then using that $\omega^m$ is regular in $\cO$.
We may use spherical Witt vectors in the base by
\cite[Examples 2.8--2.9]{Guo}. Thus the hypotheses of
\cite[Theorem 4.1 and Corollary 4.4]{Guo} hold. We use also
\cite[Theorem 9.6]{AKNrelative} for the description by envelopes.
In particular the relative homotopy groups of both cyclic theories
are even.

We specify how we use naturality. The maps of polynomial bases
are inclusions, repetitions, permutations and specializations of
variables to zero. All are maps of $\delta$-rings. A choice of the
first variable, and hence of $E_\omega(z_1)$, need not be respected.
One applies the comparison to the underlying $\delta$-pairs,
using \cite[Theorem 1.2(1),(2),(7),(8)]{AKNrelative}. This also
allows completion in all the $z_i$, since their $m$-th powers
vanish on the quotient. To check compatibility with the
topological maps in \cite[Theorem 4.1]{Guo}, adjoin compatible
$p$-power roots of every variable as in the proof there.
Each of the listed substitutions extends to the roots by the
same rule. On the resulting quasiregular semiperfectoid charts
the comparison is the natural absolute comparison. The equality
of the two maps can be checked there. Indeed on each circle
graded piece this extension of the target is faithfully flat
by polynomial base change, and injectivity on the completed
coefficient groups follows by separatedness. Thus a change of
orientation below is a change of basis of the twist.

The ideal is independent of the choice of generator, but the
formula for divided Frobenius uses an orientation. We require the
generator to specialize to $p$ at $z_1=0$, so we use
$pE_\omega(z_1)/E_\omega(0)$. This is multiplication of the
monic generator by the unit $p/E_\omega(0)$ of $\wc$.
Choose the Breuil--Kisin orientation $s_1$ with crystalline
normalization at the origin, as in
\cite[Lemmas 4.14--4.15]{AKNfinite}. It satisfies
\[
 \phi(s_1)=\frac{E_\omega(0)}p\,\frac{s_1}{E_\omega(z_1)} .
\]
Write $\sigma_1=w(s_1)$ for the corresponding generator of
the twist in degree two of $\TP$. We use $u$ for the B\"okstedt
class. In motivic filtration degree $j$ the charts lie in
homological degree $h=0$ after shifting by $[-2j]$. Their
topological degree $2j$ groups are
\begin{equation}\label{eq:cyclic-rings}
\begin{aligned}
 \TC_{2j}(\cO/\omega^m\,/\,\Sp[z_1,\ldots,z_{q+1}])
    &=\cN^{\geq j}\widehat{\prism}^{(1)}_{\cO/\omega^m\,/\,\wc[[z_1,\ldots,z_{q+1}]]}
       \,\sigma_1^j,\\
 \TP_{2j}(\cO/\omega^m\,/\,\Sp[z_1,\ldots,z_{q+1}])
    &=\widehat{\prism}^{(1)}_{\cO/\omega^m\,/\,\wc[[z_1,\ldots,z_{q+1}]]}
       \,\sigma_1^j .
\end{aligned}
\end{equation}
In these coordinates the two maps are
\[
 \can(x\sigma_1^j)=x\sigma_1^j,\qquad
 \phi^{h\mathbb T}(x\sigma_1^j)
   =w\!\left(\left(\frac{E_\omega(0)}p\right)^j
                   \frac{\Phi(x)}{E_\omega(z_1)^j}\right)\sigma_1^j .
\]
This expression is extended by continuity. Its coefficient is
$\phi(x)/\phi(p E_\omega(z_1)/E_\omega(0))^j$. For $j\leq0$
the Nygaard step is the whole completed twist.
We shall use the following classes in the negative cyclic ring
\[
 V_1=\sigma_1^{-1},\qquad
 U_1=\frac{pE_\omega(z_1)}{E_\omega(0)}\sigma_1,\qquad
 U_1V_1=\frac{pE_\omega(z_1)}{E_\omega(0)}.
\]
When the base is the perfect field and there are no variables these
formulas give
\begin{equation}\label{eq:perfect-cyclic}
 \TC_*(k)=\wc[u,v]/(uv-p),\quad
 \TP_*(k)=\wc[\sigma^{\pm1}],\quad
 \can(u)=p\sigma,\quad \phi^{h\mathbb T}(u)=\sigma .
\end{equation}
Here $\can(v)=\sigma^{-1}$ and
$\phi^{h\mathbb T}(v)=p\sigma^{-1}$. Reduction of $u$ to
$\THH(k)$ is the generator used above. One can equivalently make
the common choice of scale for the orientations first over $\F_p$
by requiring this last equality and then extend to $k$.

\subsection{Structure maps of the polynomial cover}
Work with the two variables $z_1,z_2$ of a single arrow. In the
untwisted envelope put
\begin{equation}\label{eq:ratios}
 \xi=\frac{E_\omega(0)}p\frac{z_2-z_1}{E_\omega(z_1)},\qquad
 h(z_1,z_2)=1+\frac{E_\omega(z_2)-E_\omega(z_1)}{z_2-z_1}
                          \frac{p}{E_\omega(0)}\xi .
\end{equation}
The difference quotient is a polynomial. The unit $h(z_1,z_2)$
compares the two generators of the prismatic ideal, since
$E_\omega(z_2)=E_\omega(z_1)h(z_1,z_2)$.
The left unit uses $z_1$. The right unit is given by
\begin{equation}\label{eq:untwisted-units}
\begin{aligned}
 z_2&=z_1+\frac{pE_\omega(z_1)}{E_\omega(0)}\xi,\\
 \frac{z_2^m}{E_\omega(z_2)}
   &=h(z_1,z_2)^{-1}\left(\frac{z_1^m}{E_\omega(z_1)}+
     \frac{z_2^m-z_1^m}{z_2-z_1}\frac{p}{E_\omega(0)}\xi\right).
\end{aligned}
\end{equation}
Here $\delta$ denotes the $p$-derivation.
Write $\Delta_{\rm pris}$ for the coproduct on
the untwisted envelope, $\iota$ for reversal and $\varepsilon$
for the counit. Then
\begin{equation}\label{eq:untwisted-composition}
\begin{aligned}
 \Delta_{\rm pris}(\xi)&=\xi\otimes1+h(z_1,z_2)\otimes\xi,\\
 \iota(\xi)&=-h(z_1,z_2)^{-1}\xi,\qquad
 \varepsilon(\xi)=0 .
\end{aligned}
\end{equation}
For the second formula of \eqref{eq:untwisted-units} use
$z_2^m-z_1^m=(z_2-z_1)\sum_{a=0}^{m-1}z_2^{m-1-a}z_1^a$.
For the coproduct the first tensor factor uses $z_1,z_2$ and
the second uses $z_2,z_3$. In the three-variable envelope we have
\[
 \frac{E_\omega(0)}p\frac{z_3-z_1}{E_\omega(z_1)}
 =\frac{E_\omega(0)}p\frac{z_2-z_1}{E_\omega(z_1)}
  +h(z_1,z_2)\frac{E_\omega(0)}p\frac{z_3-z_2}{E_\omega(z_2)}.
\]
This is precisely the first line of \eqref{eq:untwisted-composition}.
Interchanging the variables or setting them equal gives the second.
The maps on $\delta^r(z_1^m/E_\omega(z_1))$ and $\delta^r(\xi)$
are obtained by applying the iterated $p$-derivation to the
entire formulas. In the twist one applies $w$ and makes the
indicated substitutions on the base variables. Thus
\[
 w(\xi)=\phi\!\left(\frac{E_\omega(0)}p\right)
                 \frac{z_2^p-z_1^p}{\phi(E_\omega(z_1))} .
\]
The change of basis on the twists is
\begin{equation}\label{eq:orientation}
 \sigma_2=H(z_1,z_2)\sigma_1,\qquad
 H(z_1,z_2)=w\left(\prod_{r\geq0}\phi^r(h(z_1,z_2))\right).
\end{equation}
Indeed $s_2/s_1$ reduces to $1$ at the origin and satisfies
$\phi(s_2/s_1)=(s_2/s_1)/h(z_1,z_2)$. Iteration gives the
convergent product because Frobenius increases positive filtration.
The factor $r=0$ is essential. See \cite[Lemmas 4.37--4.40]{AKNfinite}.
The formulas determine the two units on $\TC$ by restriction to
the Nygaard submodules. In particular
\[
 V_2=H(z_1,z_2)^{-1}V_1,\qquad
 U_2=\frac{pE_\omega(z_2)}{E_\omega(0)}\,H(z_1,z_2)\sigma_1 .
\]

\subsection{The two-column calculation}
We give the coefficient calculation for the descent spectral sequences
explicitly. On $x\in\cN^{\geq j}$ for $j\geq0$ use the operation
\begin{equation}\label{eq:deltatilde}
\begin{aligned}
 \tF_j(x)
 &=\delta(x)-\delta\!\left((U_1V_1)^j\right)
                           \frac{\phi(x)}{\phi(U_1V_1)^j}\\
 &=\frac1p\left(
   \left(\frac{(p E_\omega(z_1)/E_\omega(0))^p}
                   {\phi(p E_\omega(z_1)/E_\omega(0))}\right)^j
            \phi(x)-x^p\right).
\end{aligned}
\end{equation}
Here $U_1V_1=pE_\omega(z_1)/E_\omega(0)$ belongs to the base
$\wc[[z_1]]$. The map $\Phi$ fixes the base in the second tensor
factor and commutes with $\phi$. Applying $\Phi$ to the last
line of \eqref{eq:deltatilde} and using the definition of
$\delta$ gives
\begin{equation}\label{eq:divided-tF}
 \frac{\Phi(\tF_j(x))}{(U_1V_1)^{pj}}
    =\delta\!\left(\frac{\Phi(x)}{(U_1V_1)^j}\right).
\end{equation}
The right hand side is integral. In particular $\tF_j(x)$ belongs
to Nygaard degree $pj$. Write
\[
 f_0=z_1^m,\quad g_0=z_2-z_1,\qquad
 f_{i+1}=\tF_{p^i}(f_i),\quad
 g_{i+1}=\tF_{p^i}(g_i).
\]
As $\Phi(z_i)=z_i$, iteration of \eqref{eq:divided-tF} gives
\begin{equation}\label{eq:divided-fg}
 \frac{\Phi(f_i)}{(U_1V_1)^{p^i}}
    =\delta^i\!\left(\frac{E_\omega(0)}p\frac{z_1^m}{E_\omega(z_1)}\right),
 \qquad
 \frac{\Phi(g_i)}{(U_1V_1)^{p^i}}=\delta^i(\xi).
\end{equation}
Thus the unit $E_\omega(0)/p$ occurs \emph{inside} the iterated
$\delta$ in both formulas.
By \cite[Construction 3.17, Proposition 3.19 and Proposition 3.34]{AKNfinite}
the completed weight-zero ring of the one-variable chart has
$\wc$-basis
\[
 z_1^a\prod_i f_i^{r_i},\qquad
   0\leq a<m,\quad 0\leq r_i<p,\quad r_i=0\text{ for }i\gg0 .
\]
For two variables include $\prod_i g_i^{s_i}$ with the same
restrictions on $s_i$. In $\cN^{\geq j}$ multiply these basis
elements by $E_\omega(z_1)^{\max(j-\sum p^i(r_i+s_i),0)}$.
This gives the same submodule as using powers of $U_1V_1$,
since the two generators differ by a unit.
Here and below a basis means that infinite expansions
are allowed in the stated completion.

Let $[g_0]$ extract the coefficient of the monomial $g_0$,
with all other $g_i$ absent, over the left vertex.
In motivic filtration degree $j$, for $x$ in the one-variable
twisted envelope, set
\begin{equation}\label{eq:connection}
 \nabla_j(x)=[g_0]\left(H(z_1,z_2)^j\,\eta_R(x)-\eta_L(x)\right).
\end{equation}
Here $\eta_R(x)$ is calculated on the coefficient ring, before the
change of $\sigma$. Thus in computing the first term one replaces
$z_1$ by $z_2$ and calculates $f_i$ with $U_2V_2$ in
\eqref{eq:deltatilde}, then rewrites in
the displayed left basis. For example $\nabla_0(z_1)=1$ and
$\nabla_0(z_1^m)=m z_1^{m-1}$ when $m<p$, since $g_0^l$ is
a different basis monomial for $1<l<p$.

\begin{proposition}\label{prop:cyclic-descent}
Fix motivic filtration degree $j$. On the line $n+s=2j$ of
\eqref{eq:descent-index}, the $E_2$-terms for $\TC$ and $\TP$
are the cohomology of the corresponding rows in
\begin{equation}\label{eq:cyclic-2term}
\begin{tikzcd}[column sep=2.2em,row sep=1.7em]
 \text{filtration degree }j&
 \text{homological degree }h=0&
 \text{homological degree }h=-1\\[-1em]
 \TC(\cO/\omega^m)&
 \cN^{\geq j}\widehat{\prism}^{(1)}_{\cO/\omega^m\,/\,\wc[[z_1]]} \arrow[r,"\nabla_j"]\arrow[d,hook]&
 \cN^{\geq j-1}\widehat{\prism}^{(1)}_{\cO/\omega^m\,/\,\wc[[z_1]]} \arrow[d,hook]\\
 \TP(\cO/\omega^m)&
 \widehat{\prism}^{(1)}_{\cO/\omega^m\,/\,\wc[[z_1]]}\arrow[r,"\nabla_j"]&
 \widehat{\prism}^{(1)}_{\cO/\omega^m\,/\,\wc[[z_1]]}
\end{tikzcd}
\end{equation}
The columns have descent degrees $s=0,1$, respectively. The
homological degrees shown are those after shifting by $[-2j]$.
The vertical maps give $\can$. For the cyclotomic Frobenius
one applies \eqref{eq:cyclic-rings} on the
cosimplicial rings and projects the arrow term by $[g_0]$.
All odd lines and all other columns vanish at $E_2$.
Thus in filtration degree $j$, the kernel has homological
degree $h=0$ and gives $\pi_{2j}$, while the cokernel has
homological degree $h=-1$ and gives $\pi_{2j-1}$.
\end{proposition}
\begin{proof}
The $E_1$-differential from the vertex to the arrow is the
difference of the units, hence is the expression inside brackets
in \eqref{eq:connection}. The projection onto the two-term
complexes by the identity in degree zero and $[g_0]$ in degree
one is the quasi-isomorphism of
\cite[Definition 4.41 and Lemma 4.43]{AKNfinite}. We have removed
the bases $\sigma_1^j$ in the first column and $\sigma_1^{j-1}$
in the second one. This proves the assertions on graded pieces by
even descent. The filtration is complete and exhaustive by the
comparison with \cite{BMS2}. Since the piece of filtration degree $j$ has
homotopy only in degrees $2j,2j-1$, the connectivity tends to
infinity with $j$ and the upper bound tends to minus infinity in
the other direction. This proves convergence and excludes additive
extensions in each degree.
\end{proof}

\subsection{Frobenius in the second column}
Here is a formula for the map on the second terms in
\eqref{eq:cyclic-2term}. We give the details since the two
terms in the lower row have different Frobenius maps.
Fix motivic filtration degree $j$. An element in the second
column has descent degree $s=1$, hence homological degree $h=-1$
in the shifted two-term complex. Given
$x\in\cN^{\geq j-1}\widehat{\prism}^{(1)}_{\cO/\omega^m\,/\,\wc[[z_1]]}$,
let $y\in\cN^{\geq j}\widehat{\prism}^{(1)}_{\cO/\omega^m\,/\,\wc[[z_1,z_2]]}$
be the solution of
\begin{equation}\label{eq:horizontal-primitive}
 \varepsilon(y)=0,\qquad
 [1\otimes g_0]\,\Delta_{\TP}(y)=H(z_1,z_2)^j\eta_R(x).
\end{equation}
Here $\varepsilon$ sets $z_2=z_1$. The coproduct $\Delta_{\TP}$
on the coefficient ring inserts the middle variable, sending
$y(z_1,z_2)$ to $y(z_1,z_3)$. The symbol $[1\otimes g_0]$
extracts the coefficient of $g_0=z_3-z_2$ in the second tensor
factor, with the other $g_i$ absent, over the first factor.
The Frobenius in the second column is
\begin{equation}\label{eq:column-phi}
 x\longmapsto [g_0]\,
                w\!\left(\left(\frac{E_\omega(0)}p\right)^j
                        \frac{\Phi(y)}{E_\omega(z_1)^j}\right).
\end{equation}

Indeed a normalized one-cocycle, written without $\sigma_1^j$,
satisfies
\[
    \Delta_{\TP}(y)=y\otimes1+H(z_1,z_2)^j\otimes y.
\]
Taking $[1\otimes g_0]$ kills the first term. In the second term
the coefficient $x=[g_0]y$ at the start of the second arrow
is $\eta_R(x)$ on the first arrow. This gives
\eqref{eq:horizontal-primitive}. Projection onto $[g_0]$ identifies
the module of one-cocycles with the entire second term, before
dividing by boundaries. This follows from
\cite[Lemma 4.43 and Definition 4.54]{AKNfinite}, or from the
quasi-isomorphism in the proof of
Proposition~\ref{prop:cyclic-descent} since it is the identity
in degree zero. In particular a solution exists. For uniqueness,
on the augmentation ideal the operation
$y\mapsto[1\otimes g_0]\Delta_{\TP}(y)$ is injective by
\cite[Lemma 4.53]{AKNfinite}. The proof there also gives a
method for solving the equation. Filter by polynomial degree,
giving $g_i$ filtration $p^i$. On the associated graded the
divided powers of $g_0$ form a basis. By the additive coproduct
the leading term of the operation on $g_0^{[a]}$, $a>0$, is
$g_0^{[a-1]}$, with other terms of smaller divided power index.
Solve this triangular system in each polynomial degree, subtract
the result and continue in the next degree. Completeness gives
the required solution. Applying \eqref{eq:cyclic-rings} to
this cocycle proves \eqref{eq:column-phi}.

For example take filtration degree $j=0$ and $x=1=\nabla_0(z_1)$.
Then $y=g_0$. In the torsion free chart the identity
\eqref{eq:deltatilde} gives
\[
 \delta(U_1V_1)g_0^p=
 (U_1V_1)^p\sum_{i=1}^{p-1}\frac{\binom pi}{p}z_1^{p-i}g_0^i
             -\phi(U_1V_1)g_1 .
\]
Hence \eqref{eq:column-phi} takes $1$ to
\[
 [g_0](z_2^p-z_1^p)
 =p z_1^{p-1}+\frac{(U_1V_1)^p}{\delta(U_1V_1)}z_1^{p-1}
 =\frac{\phi(U_1V_1)}{\delta(U_1V_1)}z_1^{p-1}.
\]
This is $\nabla_0(z_1^p)$, as the commutative square of
differentials requires.

\begin{remark}
The projection $[g_0]$ is an additive projection. For the coproduct
and for base change we keep the full cosimplicial rings
\eqref{eq:cyclic-rings}. Treating either row of
\eqref{eq:cyclic-2term} as a presentation by commutative rings
would lose the descent isomorphism.
\end{remark}

\subsection{The tensor product and its completion}\label{subsec:completion}
There is an extra convergence issue here. A fixed weight in
$\TP$ can involve arbitrarily high powers of the polynomial
differences. We describe the completion in which the tensor
calculation is made.

Give \eqref{eq:cyclic-rings} its decreasing circle filtration
$F_{\rm circ}^l$. For motivic filtration degree $j$ and circle
filtration degree $l$, the two charts are
\begin{equation}\label{eq:circle}
\begin{aligned}
 F_{\rm circ}^l\TC_{2j}(\cO/\omega^m\,/\,\Sp[z_1,\ldots,z_{q+1}])
      &=\cN^{\geq j+\max(l,0)}
        \widehat{\prism}^{(1)}_{\cO/\omega^m\,/\,\wc[[z_1,\ldots,z_{q+1}]]}\sigma_1^j,\\
 F_{\rm circ}^l\TP_{2j}(\cO/\omega^m\,/\,\Sp[z_1,\ldots,z_{q+1}])
      &=\cN^{\geq j+l}
        \widehat{\prism}^{(1)}_{\cO/\omega^m\,/\,\wc[[z_1,\ldots,z_{q+1}]]}\sigma_1^j .
\end{aligned}
\end{equation}
These are the homotopy fixed point and Tate filtrations. Indeed
the image of the $l$-th step for $l\geq0$ in the first row is
multiplication by $V_1^l$ from motivic filtration degree $j+l$. This follows from
the even homotopy fixed point spectral sequence, since the leading
class of $V_1$ generates its filtration-one line. The second
statement follows by translation in the periodic theory.
Equivalently one may use the canonical generator of
$H^2(B\mathbb T,\Z)$ in the associated graded. Denote this last
class, of weight $-1$ and circle filtration $1$, by $\upsilon$.
Naturally in the diagram the associated graded rings are
\begin{equation}\label{eq:circle-gr}
\begin{aligned}
 \Gr_{\rm circ}\TC_*(\cO/\omega^m\,/\,\Sp[z_1,\ldots,z_{q+1}])
   &=\THH_*(\cO/\omega^m\,/\,\Sp[z_1,\ldots,z_{q+1}])[\upsilon],\\
 \Gr_{\rm circ}\TP_*(\cO/\omega^m\,/\,\Sp[z_1,\ldots,z_{q+1}])
   &=\THH_*(\cO/\omega^m\,/\,\Sp[z_1,\ldots,z_{q+1}])[\upsilon^{\pm1}].
\end{aligned}
\end{equation}
In motivic filtration degree $j$, the coefficient of $\upsilon^l$
in circle filtration degree $l$ has $\THH$ filtration degree
$j+l$. The formulas also hold in the smooth calculation by first
using the even polynomial covers. They concern the circle filtration
on a motivic graded piece.

For the rest of the paper $\ctensor$ on these diagrams means the
derived tensor in the circle filtration followed by completion in
that filtration, weight by weight. Thus inequalities on the sum of
filtrations are used when tensoring. On the negative cyclic charts
this is derived $V_1$-completion. On the periodic charts one keeps
the filtration in \eqref{eq:circle} even though $V_1$ is a unit.
This last distinction is necessary.

\begin{proposition}\label{prop:circle-interchange}
In circle-complete graded complexes, the analogues of
\eqref{eq:chart-change}, \eqref{eq:fiber-change} and
Proposition~\ref{prop:pullback} hold for $\TC$ and $\TP$.
The derived tensor products in \eqref{eq:intro-TC-all}
and \eqref{eq:intro-TP-all} are
respectively equivalent to
\begin{equation}\label{eq:cyclic-arrow}
\begin{gathered}
 \TC_*(k)
    \ctensor_{\TC_*(\cO/\omega^m\,/\,\Sp[z]),\,\eta_L}
       \TC_*(\cO/\omega^m\,/\,\Sp[z_1,z_2])
    \ctensor_{\eta_R,\,\TC_*(\cO/\omega^m\,/\,\Sp[z])}
       \TC_*(k),\\[2mm]
 \TP_*(k)
    \ctensor_{\TP_*(\cO/\omega^m\,/\,\Sp[z]),\,\eta_L}
       \TP_*(\cO/\omega^m\,/\,\Sp[z_1,z_2])
    \ctensor_{\eta_R,\,\TP_*(\cO/\omega^m\,/\,\Sp[z])}
       \TP_*(k).
\end{gathered}
\end{equation}
For $S$ smooth over $\cO/\omega^m$ and $R=S/\omega$, we have
\[
\begin{aligned}
 \Gr^\bullet\TC(S)[-2\bullet]
 \ctensor_{\Gr^\bullet\TC(\cO/\omega^m)[-2\bullet]}\TC_*(k)
 &\simeq\Gr^\bullet\TC(R)[-2\bullet],\\
 \Gr^\bullet\TP(S)[-2\bullet]
 \ctensor_{\Gr^\bullet\TP(\cO/\omega^m)[-2\bullet]}\TP_*(k)
 &\simeq\Gr^\bullet\TP(R)[-2\bullet].
\end{aligned}
\]
As in \eqref{eq:comodule}, each equivalence identifies the two
base changes along $\eta_R$ and $\eta_L$ to the corresponding
derived tensor product in \eqref{eq:cyclic-arrow}.
\end{proposition}
\begin{proof}
For any finite number of endpoints, projection to the charts
in \eqref{eq:cyclic-rings} gives a map from each completed
tensor product to the totalization in $q$ of the tensor products
on the charts. For $\TC$ this uses the base map
\[
 \Gr^\bullet\TC(\cO/\omega^m)[-2\bullet]\longrightarrow
 \TC_*(\cO/\omega^m\,/\,\Sp[z_1,\ldots,z_{q+1}]),
\]
and for $\TP$ it uses
\[
 \Gr^\bullet\TP(\cO/\omega^m)[-2\bullet]\longrightarrow
 \TP_*(\cO/\omega^m\,/\,\Sp[z_1,\ldots,z_{q+1}]).
\]
Both sides are complete,
since limits preserve completeness. Associated graded commutes
with these limits and is symmetric monoidal on complete filtered
objects. By \eqref{eq:circle-gr} the resulting map is precisely
the map of Lemma~\ref{lem:interchange} extended by the common
polynomial or Laurent variable $\upsilon$. At fixed motivic
filtration degree $j$ and circle filtration degree $l$ only the
$\THH$ calculation in filtration degree $j+l$ occurs. In particular there is
no passage of an infinite sum through a totalization. The map is
an equivalence by completeness. The same argument with the
additional variables in \eqref{eq:smooth-chart} proves the smooth
base change assertions.

For each theory the map from the completed tensor product of $q$
copies of the two-variable ring to the $(q+1)$-variable ring is
an equivalence by the same associated graded test. Applying this
test to the maps
\[
\begin{aligned}
 \TC_*(k)\ctensor_{\TC_*(\cO/\omega^m\,/\,\Sp[z]),\,\eta_L}
      \TC_*(\cO/\omega^m\,/\,\Sp[z_0,\ldots,z_{q+1}])
       &\longrightarrow \TC_*(k/\Sp[z_1,\ldots,z_{q+1}]),\\
 \TP_*(k)\ctensor_{\TP_*(\cO/\omega^m\,/\,\Sp[z]),\,\eta_L}
      \TP_*(\cO/\omega^m\,/\,\Sp[z_0,\ldots,z_{q+1}])
       &\longrightarrow \TP_*(k/\Sp[z_1,\ldots,z_{q+1}])
\end{aligned}
\]
proves that both are equivalences, using
\eqref{eq:strings} for the latter. The change of strings in
Proposition~\ref{prop:pullback} therefore applies, with all
pullbacks interpreted by complete derived tensors. The extra
codegeneracy sets the first variable equal to zero. It respects
the circle filtration and contracts the augmented diagram. Thus
the spectral sequence in the polynomial direction for the
cooperations, including the diagram of composable arrows, again
has only the column $q=0$ at $E_2$. After taking the circle
associated graded, the term in motivic filtration degree $j$ and
circle filtration degree $l$ is the part of
Theorem~\ref{thm:whole-hopf} in filtration degree $j+l$ times
$\upsilon^l$, with the homological degree $h$ unchanged.
Here $l\geq0$ for $\TC$ and $l\in\Z$ for $\TP$.
\end{proof}

\begin{lemma}\label{lem:continuous}
The canonical map and the cyclotomic Frobenius give maps from
the negative to the periodic completed descent diagrams, including
their smooth modules and the diagrams of composable arrows.
\end{lemma}
\begin{proof}
The canonical map respects the circle filtration. For Frobenius,
the image of $V_1$ is $\phi(U_1V_1)\sigma_1^{-1}$. The element
$\phi(U_1V_1)$ in weight zero reduces modulo $\cN^{\geq1}$ to
$p\delta(U_1V_1)$ in $\cO/\omega^m$. Thus
$\phi(U_1V_1)^m\in\cN^{\geq1}$. In motivic filtration degree $j$
a section in circle filtration $l\geq0$ is $V_1^l$ times a section
in motivic filtration degree $j+l$. By \eqref{eq:cyclic-rings} the coefficient of its image
belongs to $\cN^{\geq\lfloor l/m\rfloor}$, hence its circle
filtration is at least $\lfloor l/m\rfloor-j$. This bound also
holds after adjoining the smooth coordinates by using the same
$V_1$ and pulling back the relation on $\phi(U_1V_1)^m$.
In the smooth calculation the charts over a polynomial algebra
are obtained by base change and the assertion is local for the
\'etale topology.

For tensors one can avoid any dependence of the bound on the
number of resolutions. Over a common negative cyclic vertex the
circle filtration on each chart is the filtration by powers of
the same $V_1$, since the other choices differ by units of
filtration zero. A factor of $V_1^l$ can be moved to the base
before applying the map. In the periodic target the filtration
in weight $a$ starts with the whole chart at $-a$, by
\eqref{eq:circle}. These lower bounds add on tensor products,
also on the terms of a free simplicial resolution. Thus for
total motivic filtration degree $j$ the same bound $\lfloor l/m\rfloor-j$ applies
to the map of tensors. It tends to infinity, which gives the map
on completions. One may apply the argument on each term of the
polynomial diagrams before taking limits. At a field endpoint the
formula simplifies to $\phi^{h\mathbb T}(v)=p\sigma^{-1}$.
\end{proof}

\begin{remark}\label{rem:threefiltrations}
The collapse in the last proposition is in the polynomial direction.
There are still differentials and extensions in passing from the
circle associated graded to the cyclic cooperations. We compute
them by a resolution below. No assertion about commuting an
uncompleted periodic tensor product with an infinite limit is
needed.
\end{remark}

\section{Cyclic cooperations and operators on crystalline cohomology}
\label{sec:crys}

\subsection{Evaluation at the first vertex}
We first calculate the two tensor products in \eqref{eq:cyclic-arrow}
with only the first vertex evaluated. Denote the remaining variable
by $z$. Proposition~\ref{prop:circle-interchange} identifies the two
results with the relative groups of $\TC$ and $\TP$ for $k/\Sp[z]$,
where $z\mapsto0$.

\begin{lemma}\label{lem:field-envelope}
With $t=z\sigma$ of filtration degree $j=1$, the two rings
with first vertex evaluated are concentrated in homological
degree $h=0$ and are given by
\begin{equation}\label{eq:one-end}
\begin{aligned}
 \TC_*(k/\Sp[z])&=
    \left(\wc[u,v]/(uv-p)\right)\widehat{\pd t},\\
 \TP_*(k/\Sp[z])&=\wc\widehat{\pd z}[\sigma^{\pm1}].
\end{aligned}
\end{equation}
Here $z=vt$. The hat means products in the divided power index
in each weight. The map $\can$ sends $t^{[r]}$ to
$z^{[r]}\sigma^r$.
\end{lemma}
\begin{proof}
Use the crystalline orientation $p$ on $\wc[[z]]$.
The untwisted envelope adjoins $\xi=z/p$ and the twist adjoins
$w(\xi)=z^p/p$. In the former
$\phi(\xi)=p^{p-1}\xi^p$ and in the latter
$\phi(z)=z^p$. Thus the iterated $\delta$'s of $\xi$
are unit multiples of $\xi^{[p^i]}$, and those of $z^p/p$ are
unit multiples of $z^{[p^{i+1}]}$. For example, for
$e_i=(p^i-1)/(p-1)$ and $i\geq1$ one has
\[
 \delta(z^{p^i}/p^{e_i})
       =(p^{(p-1)e_i}-1)z^{p^{i+1}}/p^{e_{i+1}}.
\]
Multiplying the argument by a $p$-adic unit changes the leading
unit but leaves it a unit. The envelope bases of
\cite[Propositions 3.33--3.34]{AKNfinite}, or the base $p$
expansion of each divided power, now give the divided power bases
in $\xi$ and $z$, respectively. The divided relative Frobenius is
calculated from $\Phi(z^{[r]})=p^r\xi^{[r]}$. In particular
\begin{equation}\label{eq:field-N}
 \cN^{\geq j}\widehat{\prism}^{(1)}_{k/\wc[[z]]}
       =\prod_{r\geq0}p^{\max(j-r,0)}\wc\,z^{[r]} .
\end{equation}
For clarity, the upper bound on the coefficients in
\eqref{eq:field-N} follows by testing divisibility by $p^j$
under $\Phi$ in the basis $\xi^{[r]}$. For the reverse inclusion,
$\tF^i(z)$ belongs to Nygaard degree $p^i$, and
\[
 p^{-p^i}\Phi(\tF^i(z))=\delta^i(\xi)=k_i\xi^{[p^i]},
                  \qquad k_i\in\Z_p^\times .
\]
This is the divided Frobenius identity \eqref{eq:divided-tF}
for the relation $z$ and orientation $p$. The formula for $\Phi$
on the two bases is injective. Hence
$\tF^i(z)=k_i z^{[p^i]}$. Multiplying according to the base $p$
expansion of $r$ gives $z^{[r]}$ in Nygaard degree $r$, since
the multinomial coefficient involved is a unit. Now use
$p\in\cN^{\geq1}$ and completeness. Equivalently one may make
the calculation first in finite weight and then take the inverse
limit. In filtration degree $j$, multiplication by $\sigma^j$
gives the first ring of \eqref{eq:one-end}, since the coefficient
of $t^{[r]}$ has filtration degree $j-r$ and is generated by $u^{j-r}$ for $j\geq r$
and by $v^{r-j}$ for $j<r$. The proof with several remaining
variables gives the same formula with total divided power degree.
\end{proof}

\subsection{The second vertex and the two units}
The map at the second vertex takes $z_2$ to $z$ in
\eqref{eq:one-end}. Before imposing the equations at this vertex,
the change of orientation is
\begin{equation}\label{eq:H}
 H(z)=H(0,z)=\prod_{r\geq1}\frac{\phi^r(E_\omega(z))}{\phi^r(E_\omega(0))}
       \quad\text{in }\wc\widehat{\pd z}.
\end{equation}
The product starts with $r=1$ because \eqref{eq:orientation}
contains $w$. Each denominator is $p$ times a unit. Each
nonconstant term of the numerator is divisible by $z^{p^r}$,
hence by $p$ in the divided power algebra.
In particular the images of $V_2,U_2$ in the negative cyclic chart
are
\begin{equation}\label{eq:units-before}
 H(z)^{-1}v,\qquad
 H(z)\left(u+\frac{p}{E_\omega(0)}
               \frac{E_\omega(z)-E_\omega(0)}{z}\,t\right).
\end{equation}

We need to impose the equations defining the augmentation at the
second vertex. In addition to $z$ they include $f_i$ in the periodic
ring and $f_i\sigma_2^{p^i}$ in the negative cyclic ring. The
following divisibility is important in the ramified case as well.

\begin{lemma}\label{lem:extra-equations}
For $m\geq2$ the images of all these additional equations belong
to $(z)$ in their respective rings in \eqref{eq:one-end}.
\end{lemma}
\begin{proof}
First work in the periodic ring. In the untwisted envelope of the
special fiber we have $z=p\xi$ and
\[
 \frac{E_\omega(0)}p\frac{z^m}{E_\omega(z)}
    =\frac{p^{m-1}\xi^m}
       {1+\frac{p}{E_\omega(0)}\frac{E_\omega(z)-E_\omega(0)}{z}\xi}.
\]
The denominator is a unit. Since $m\geq2$ and $E_\omega(0)/p$
is a unit, $z^m/E_\omega(z)$ belongs to $(z)$. This ideal is
stable under $\delta$ since $\delta(z)=0$. The same holds after
applying $w$, since $w(z)=z^p$. The twisted envelope is generated
over the base by the $w(\delta^i(z^m/E_\omega(z)))$, with completion.
Consequently the map from the twisted envelope of the vertex to
$\wc\widehat{\pd z}/(z)$ factors through evaluation at zero,
which kills the $f_i$. The ideal is closed, since on the coefficient
of $z^{[n]}$ for $n>0$ it is exactly $n\wc$, and its constant
coefficient is zero.

We check the stronger assertion with Nygaard degrees. On the
second vertex the image of $f_i\sigma_2^{p^i}$ is
\begin{equation}\label{eq:Yi}
 H(z)^{p^i}\left(\frac{pE_\omega(z)}{E_\omega(0)}\right)^{p^i}
     \delta^i\!\left(\frac{E_\omega(0)}p\frac{z^m}{E_\omega(z)}\right)
           \sigma^{p^i}.
\end{equation}
The expression may be computed over $\wc[1/p][[z]]$ before
expanding in divided powers. Indeed $\Phi$ sends the twisted
coordinate $z$ to $z$ and the divided Frobenius of $f_i$ to
$\delta^i\big((E_\omega(0)/p)\,z^m/E_\omega(z)\big)$ by
\eqref{eq:divided-fg}. The expansion
in the torsion free target of \eqref{eq:one-end} is unique.
Its order in $z$ is at least $mp^i$, since $\delta$ multiplies
an order bound by $p$. Write its coefficient of
$z^{[n]}\sigma^{p^i}$ as $A_n$. By the first part $A_n\in n\wc$.
As $n\geq mp^i>p^i$, we have in the negative cyclic ring
\[
 A_n z^{[n]}\sigma^{p^i}
       = (vt)\,(A_n/n)\, v^{n-p^i-1}t^{[n-1]} .
\]
The series on the right converges in the stated completion.
\end{proof}

\begin{theorem}\label{thm:cyclic-units}
In homological degree $h=0$ the two tensor products
\eqref{eq:cyclic-arrow}, with all motivic filtration degrees $j$
retained, are
\begin{equation}\label{eq:TC-zero}
\begin{gathered}
 \pi_0\left(\TC_*(k/\Sp[z])
       \ctensor_{\TC_*(\cO/\omega^m\,/\,\Sp[z])}\TC_*(k)\right)\\
       =\big(\wc[u,v]/(uv-p)\big)\widehat{\pd t}/(vt),
\end{gathered}
\end{equation}
\begin{equation}\label{eq:TP-zero}
\begin{gathered}
 \pi_0\left(\TP_*(k/\Sp[z])
       \ctensor_{\TP_*(\cO/\omega^m\,/\,\Sp[z])}\TP_*(k)\right)\\
       =\big(\wc\widehat{\pd z}/(z)\big)[\sigma^{\pm1}].
\end{gathered}
\end{equation}
Here $\pi_0$ means homological degree $h=0$ in the shifted
complex. The filtration degrees $j$ of $u,t,\sigma,v,z$ are
$1,1,1,-1,0$ respectively. We have evaluated the left vertex
using \eqref{eq:one-end}. All ideals are closed. In the first
formula put $x_0=(p-1)!\,v^pt^{[p]}$ and in the second put
$x_0=(p-1)!\,z^{[p]}$. Let
$L=1+\phi(pE_\omega'(0)/E_\omega(0))\,x_0$. The left units are
the displayed inclusions. The right units are
\begin{equation}\label{eq:cyclic-units}
 \eta_R(u)=u+\frac{pE_\omega'(0)}{E_\omega(0)} t,\qquad
 \eta_R(v)=L^{-1}v,\qquad
 \eta_R(\sigma)=L\sigma .
\end{equation}
In particular $\eta_R(uv)=p$. Both units coincide on $\wc$.
\end{theorem}
\begin{proof}
The ordinary pushout imposes exactly the equations in
Lemma~\ref{lem:extra-equations} and $z=0$. The complete free
resolution below verifies as well that the ordinary complete
pushout computes $\pi_0$ of the derived one. Modulo $(z)$ the
product \eqref{eq:H} reduces to
$1+\phi(pE_\omega'(0)/E_\omega(0))\,z^p/p$.
Indeed $z^N/p\in(z)$ for $N>p$, since $(N-1)!$ is then
divisible by $p$. In the negative cyclic ring the same calculation
uses $z^{[p]}=v^pt^{[p]}$. We have
\[
 p x_0=0,\qquad
 t x_0=0,\quad u x_0=0
       \quad\text{in the ring of \eqref{eq:TC-zero}}.
\]
For the last equality use $uv=p$ and $p t^{[p]}=t t^{[p-1]}$.
Notice that $x_0^p$ need not vanish integrally. Its coefficient
on $z^{[p^2]}$ has valuation $1$, whereas $(z)$ in that
coefficient is $p^2\wc$. The inverse of $L$ exists by completeness
in the divided power index.
Substitution of $H(z)=L$ into \eqref{eq:units-before} gives the
formulas for $u$ and $v$, and \eqref{eq:orientation} gives the
formula for $\sigma$.
\end{proof}

\subsection{The complete resolution and the higher groups}
We describe the derived rings underlying
Theorem~\ref{thm:cyclic-units}. This will also specify the
coproduct before taking homological degree zero. At the first
vertex recall that
\[
 U=\frac{pE_\omega(z)}{E_\omega(0)}\sigma_1,\qquad
 V=\sigma_1^{-1},\qquad Y_i=f_i\sigma_1^{p^i}.
\]
In the following formulas $UV=pE_\omega(z)/E_\omega(0)$ belongs
to $\wc[[z]]$. Put
\[
 A_i(z)=p-\ell_i(z)(UV)^{p^{i+1}},\qquad
 \ell_0(z)=\frac{-1}{\delta(UV)},\qquad
 \ell_{i+1}(z)=
 \frac{\ell_i(z)^p}{1-\delta\big((UV)^{p^{i+1}}\ell_i(z)\big)}.
\]
All the denominators are units in $\wc[[z]]$. These are the
coefficients in \cite[Lemma 3.24]{AKNfinite} for the relation
$z^m$, for which $\delta(z^m)=0$. In particular there is no
remainder term in that lemma. We obtain
\begin{equation}\label{eq:cyclic-presentation}
 UV=\frac{pE_\omega(z)}{E_\omega(0)},\qquad VY_0=z^m,\qquad
             Y_i^p=-A_i(z)Y_{i+1}.
\end{equation}
These are a presentation in the complete graded sense. Indeed they
reduce modulo $V$ to the base $\cO/\omega^m$ with polynomial
generator $U$ and relations $Y_i^p=-pY_{i+1}$. The monomials
in the $Y_i$ with exponents less than $p$ are a basis by the
Nygaard calculation. Equivalently the relations and the complete
basis of \cite[Proposition 3.34]{AKNfinite} give the same normal
form by successively reducing powers of $z$ and $Y_i$. In the
periodic ring use the same formulas with $V$ invertible and the
circle filtration of \eqref{eq:circle}.

Here is the resolution of the map to the perfect field coefficients.
Over either vertex ring take the complete free module with exterior
generators $\widetilde e,\widetilde z_i$ and divided power generators
$\widetilde f,\widetilde c_i$. Their degrees are
\[
\begin{array}{l|rrrr}
 &\widetilde e&\widetilde f&\widetilde z_i&\widetilde c_i\\ \hline
 \text{motivic filtration degree }j&0&0&p^i&p^{i+1}\\
 \text{homological degree }h&1&2&1&2
\end{array}
\]
The differential preserves motivic filtration degree $j$ and
lowers homological degree $h$ by one. It is given by
\begin{equation}\label{eq:cyclic-Tate}
\begin{aligned}
 \partial\widetilde e&=z,&
 \partial\widetilde z_i&=Y_i,\\
 \partial\widetilde f&=z^{m-1}\widetilde e-V\widetilde z_0,&
 \partial\widetilde c_i&=A_i(z)\widetilde z_{i+1}
                         +Y_i^{p-1}\widetilde z_i .
\end{aligned}
\end{equation}
The new generators have circle filtration zero. By
\eqref{eq:cyclic-presentation} the square of the differential is
zero. The augmentation sends $z,Y_i$ and all the resolution
generators to zero. To check exactness take the circle associated
graded. The resulting resolution is the one in
Lemma~\ref{lem:Tate}, extended by $\upsilon$ or
$\upsilon^{\pm1}$, with the sign convention
$Y_i^p=-pY_{i+1}$. The proof of that lemma applies verbatim to
these relations, or one rescales the successive $Y_i$ by signs.
The augmented complex is therefore exact by completeness. In
particular we have a filtered free resolution, built in
homological degrees $0,1,\ldots$ and completed. It computes the
complete derived tensor since after taking circle associated
graded its free resolution computes the ordinary derived tensor.

\begin{proposition}\label{prop:cyclic-Tate}
Over the ring \eqref{eq:one-end} with the left vertex evaluated,
the following is a filtered model for the derived cooperations.
Take the complete free module on exterior generators $e,Z_i$
and divided power generators $F,C_i$. They have degrees
\[
\begin{array}{l|rrrr}
 &e&F&Z_i&C_i\\ \hline
 \text{motivic filtration degree }j&0&0&p^i&p^{i+1}\\
 \text{homological degree }h&1&2&1&2
\end{array}
\]
The differential is
\begin{equation}\label{eq:small-cyclic}
 \partial e=vt,\qquad \partial Z_i=0,\qquad
 \partial F=vZ_0,\qquad \partial C_i=pZ_{i+1}.
\end{equation}
In the periodic case $v=\sigma^{-1}$ and $t=z\sigma$. The differential
is the same, with the circle filtration of \eqref{eq:circle}.
\end{proposition}

\begin{proof}
Evaluate the left vertex and resolve the right vertex by
\eqref{eq:cyclic-Tate}. In this proof $Y_i$ denotes its image
\eqref{eq:Yi}, $V=H(z)^{-1}v$, and $z=vt$. By
Lemma~\ref{lem:extra-equations} we may write $Y_i=z B_i$ in the
ring \eqref{eq:one-end}. The quotient $B_i$ is unique since
multiplication by $z$ on the divided power basis is the shift
with coefficients $(n+1)v$ in the first ring and $n+1$ in the
second. Define
\[
 e=\widetilde e,\qquad Z_i=\widetilde z_i-B_i e,\qquad
 F=-H(z)\widetilde f .
\]
Then $\partial Z_i=0$ and $VB_0=z^{m-1}$ by
\eqref{eq:cyclic-presentation}. This gives $\partial F=vZ_0$.
The same substitution in the last equation of
\eqref{eq:cyclic-Tate} gives
\[
 \partial\widetilde c_i=A_i(z)Z_{i+1}+Y_i^{p-1}Z_i ,
\]
because $z(A_i(z)B_{i+1}+Y_i^{p-1}B_i)=0$. Put
\[
 C_i=\left(\frac{A_i(0)}p\right)^{-1}
 \left(\widetilde c_i
  -e\left(\frac{A_i(z)-A_i(0)}z Z_{i+1}
                      +Y_i^{p-2} B_i Z_i\right)\right).
\]
The quotient of the two power series is integral and
$A_i(0)/p=1-\ell_i(0)p^{p^{i+1}-1}$ is a unit. Differentiating
the displayed expression gives exactly $pZ_{i+1}$. All changes of
basis are invertible and preserve the circle filtration, since
their coefficients lie in the negative cyclic chart, even when
we later work periodically. On the even generators extend the
substitution by divided power expansion as in \eqref{eq:cycles}.
This proves the proposition.
\end{proof}

\subsection{The graded algebras and the circle differentials}
We compute the homology of \eqref{eq:small-cyclic} as an algebra.
For the purpose of multiplying classes it is useful to keep
$e$ in the resolution. For instance a multiple of $Z_{i+1}$ may
be a boundary in two different ways, using $\partial C_i=pZ_{i+1}$
and $\partial(e\,t^{[p-1]})=pv\,t^{[p]}$. The difference of the
two primitives gives a class in even homological degree.

\begin{proposition}\label{prop:cyclic-all}
The classes $\gamma_I$ of \eqref{eq:cyclic-cycle} give
\eqref{eq:intro-TC-all} and \eqref{eq:intro-TP-all} with the
multiplication in Theorem~\ref{thm:intro-cyclic}. More precisely,
for each nonempty list of rows in \eqref{eq:cyclic-rows} there is
a direct sum decomposition over the left coefficients into the
following two-term complexes, one for each $I$ with $*\notin I$,
\begin{equation}\label{eq:cyclic-pair}
 \begin{array}{ccc}
 (-1)^{\epsilon_I}M_{I\cup\{*\}}&
       \xrightarrow{\quad a_*\quad}&\gamma_I\\
 \text{homological degree }h_I+1&&
       \text{homological degree }h_I\\
 \text{motivic filtration degree }j_I+\deg(a_*)&&
       \text{motivic filtration degree }j_I.
 \end{array}
\end{equation}
Here $\deg(a_*)$ is the motivic filtration degree of the
coefficient, equal to $-1$ for $v,nv$ and $0$ for $p$.
The decomposition respects the circle filtration and $\can$.
\end{proposition}

\begin{proof}
A monomial has a unique list of indices. Its first index $n$
is the sum of the divided power index of $t$ and the exponent
of $e$. Its second index $r$ is the sum of the divided power
index of $F$ and the exponent of $Z_0$. Similarly $r_i$ is
the sum of the divided power index of $C_i$ and the exponent
of $Z_{i+1}$. Use the order of \eqref{eq:cyclic-rows} for
the exterior variables. The three nonzero differentials on
these factors are precisely
\[
\begin{aligned}
 \partial(e\,t^{[n-1]})&=v t\,t^{[n-1]}=nv\,t^{[n]},\\
 \partial F^{[r]}&=v Z_0 F^{[r-1]},\\
 \partial C_i^{[r_i]}&=p Z_{i+1} C_i^{[r_i-1]} .
\end{aligned}
\]
Thus the list is unchanged by the differential. For fixed indices
the complex is the tensor product of the indicated rows over
$\wc[u,v]/(uv-p)$, or over $\wc[\sigma^{\pm1}]$ for $\TP$.

The distinguished coefficient $a_*$ is a non-zero-divisor in
either coefficient ring. Each quotient $a_\lambda/a_*$ is
integral and of nonnegative circle filtration. In fact
$p/v=u$, $p/(nv)=u/n$ for $p\nmid n$, and
$nv/p=(n/p)v$ for $p\mid n$. This verifies the divisibility
in \eqref{eq:cyclic-cycle}. Since $\partial^2=0$ and the
complex is free for fixed indices, $\partial\gamma_I=0$.
In the differential of $M_{I\cup\{*\}}$ only the term
differentiating the distinguished row has that row lower.
Its sign is $(-1)^{\epsilon_I}$. Consequently
\[
 \gamma_I=M_I+
  \sum_{\lambda\in I}\pm\frac{a_\lambda}{a_*}
                 M_{(I\setminus\{\lambda\})\cup\{*\}}.
\]
The signs here are fixed by \eqref{eq:cyclic-cycle}. Keeping
the monomials with the distinguished row upper, this is an
invertible triangular change of basis, in both directions
preserving the circle filtration. In this basis the differential
is exactly \eqref{eq:cyclic-pair}. The empty list contributes
one copy of the coefficient ring with zero differential.

A cycle therefore has a unique expansion in the $\gamma_I$
before passing to homology. Its coefficient on $\gamma_I$
is exactly its original coefficient on $M_I$. Boundaries have
all these coefficients divisible by $a_*$, and conversely.
Multiplication of two monomials adds their lists of indices
componentwise whenever the product is nonzero. Applying this
observation to a product of cycles proves the multiplication
rule, including its independence of the lifts of the coefficients.
This argument also applies at $p=2$, where squares of exterior
generators are zero in the resolution.

At fixed motivic filtration degree $j$ and homological degree
$h$ only finitely many basis terms occur below any fixed
circle filtration bound. Indeed $h$ bounds $r$ and
$\sum_i r_i$, and a large positive motivic filtration degree
of a monomial forces a compensating coefficient of large
circle filtration by \eqref{eq:circle}. Thus we take the product
over the lists. The image of the differential is the product
of the individual images by \eqref{eq:cyclic-pair}, and each
output coefficient in a product uses only finitely many input
coefficients. Finally the substitution $v=\sigma^{-1}$,
$u=p\sigma$, $t^{[n]}=z^{[n]}\sigma^n$ preserves the chosen
pairs, even when a pair becomes acyclic.
\end{proof}

For clarity the motivic filtration degree $j_I$ and the
homological degree $h_I$ can be read off without expanding a
cycle. Write $\# I_{n,r}$ for the number of the first two
types of rows in $I$. Then
\[
\begin{aligned}
 j_I&=n+\mathbf1_{r>0}+\sum_i r_i p^{i+1}-\# I_{n,r},\\
 h_I&=\max(2r-1,0)+\sum_i\max(2r_i-1,0)+\#I .
\end{aligned}
\]
In positive homological degree at least one of $r,r_i$ is
positive. The coefficient modules for each $\gamma_I$ are
therefore
\begin{equation}\label{eq:higher-coefficients}
 \begin{array}{c|cc}
  &\TC&\TP\\ \hline
  r>0\ \text{or}\ p\nmid n & k[u]&0\\
  r=0,\ p\mid n & k[u,v]/(uv)& k[\sigma^{\pm1}].
 \end{array}
\end{equation}
Here $p\mid n$ includes $n=0$. For example, the entire list of
generators in homological degree $h=1$, with $n\geq0$, is
\[
 \begin{array}{c|c|c}
     &\text{motivic filtration degree }j&
             \text{annihilator in the left coefficients}\\ \hline
   t^{[n]}Z_0     & n+1       &(v)\\
   t^{[n]}Z_{i+1} & n+p^{i+1} &(p,nv)\quad (i\geq0).
 \end{array}
\]
For $\TP$ the first row disappears and the second remains
precisely for $p\mid n$.

In homological degree $h=2$ the classes with two distinct
exterior generators are
\[
  t^{[n]}Z_i Z_b,\qquad n\geq0,\quad 0\leq i<b,
  \qquad \text{motivic filtration degree }j=n+p^i+p^b .
\]
Their annihilator is $(v)$ for $i=0$ and $(p,nv)$ for $i>0$.
All the remaining generators in homological degree $h=2$ are
listed below, with $n>0$ and $i\geq0$. The middle column gives
the motivic filtration degree and the last the annihilator.
\begin{equation}\label{eq:degree-two-list}
\begin{array}{l|c|c}
  \text{cycle}&j&\text{annihilator}\\ \hline
  e\,t^{[n-1]}Z_0-n t^{[n]}F
     & n &(v)\\
  t^{[n]}C_i-\dfrac{u}{n} e\,t^{[n-1]}Z_{i+1}
               \quad(p\nmid n)
     & n+p^{i+1}&(v)\\[2mm]
  e\,t^{[n-1]}Z_{i+1}-\dfrac{n}{p}v\,t^{[n]}C_i
               \quad(p\mid n)
     & n-1+p^{i+1}&(p)
\end{array}
\end{equation}
Indeed the sum of the lower homological degrees is either two,
giving the products above, or one, in which case exactly one
row other than the distinguished row must be upper. With only
the first type of row present there is no such choice. For
instance
\[
 \partial(e\,t^{[n-1]}C_i)
        =nv\,t^{[n]}C_i-p e\,t^{[n-1]}Z_{i+1}.
\]
For $p\nmid n$ divide by $nv$ and for $p\mid n$ divide by
$-p$. This explains the different generators in the last two
rows. In the periodic case substitute $v=\sigma^{-1}$ and
discard rows with unit annihilator.

More generally in homological degree $h=2a$, $a\geq1$,
the list $n=p$, $r_i=a$, all other indices zero, gives the
cycle in motivic filtration degree $j=p-1+ap^{i+1}$
\begin{equation}\label{eq:even-cycle}
 e\,t^{[p-1]}Z_{i+1} C_i^{[a-1]}-v\,t^{[p]}C_i^{[a]} .
\end{equation}
Its product with $Z_{i+1}$ is
$-v\,t^{[p]}Z_{i+1} C_i^{[a]}$, nonzero in both algebras by
\eqref{eq:higher-coefficients}. The second term of the cycle
is thus essential to the multiplication.

\subsubsection{The circle differentials}
We now apply the circle filtration to \eqref{eq:cyclic-pair}.
Write $a=v_p(n)$ and $n'=n/p^a$ when $n>0$. On the $E_1$-page
the coefficient ring is $k[u,\upsilon]$ for $\TC$ and
$k[u,\upsilon^{\pm1}]$ for $\TP$, by \eqref{eq:circle-gr}.
Every differential preserves motivic filtration degree $j$ and
lowers homological degree $h$ by one. Its page is the increase in
circle filtration degree $l$. With the signs absorbed into
the source in \eqref{eq:cyclic-pair}, the nonzero differentials are
\begin{equation}\label{eq:circle-diffs}
\begin{array}{c|c|c}
 \text{retained entry}&\text{page}&
         \text{map from the upper to the lower term}\\ \hline
 v&1&\upsilon\\
 p&1&u\upsilon\\
 nv&a+1&\bar n'\,u^a\upsilon^{a+1}.
\end{array}
\end{equation}
In fact $nv=n'u^a v^{a+1}$. The leading multiplication is injective
on the associated graded coefficient ring, so the upper term
disappears on the indicated page and only the quotient remains
for each $I$. The empty list contributes the coefficient ring.
The actual quotient by $a_*$ in \eqref{eq:cyclic-pair} resolves
the additive extensions. This proves convergence on each pair
and in each completed motivic filtration degree. In particular
for $\TP$ a retained $v$ leaves nothing,
whereas $p$ leaves the reduction modulo $p$ and $nv$ leaves the
quotient modulo $n$.

For comparison, without the circle filtration one may eliminate
the pair $e,vt$ first since $vt=z$ is regular before the quotient.
The resulting coefficient on $t^{[n]}$ is
\begin{equation}\label{eq:tor-coeff}
             \wc[u,v]/(uv-p,nv)
\end{equation}
in filtration degree $j=n$ and homological degree $h=0$ for
its generator. For $\TP$ the coefficient on $z^{[n]}$ is
$(\wc/n)[\sigma^{\pm1}]$, with generator in filtration degree
$j=0$ and homological degree $h=0$. Here $n=0$ imposes no
condition. This proves the remaining assertion on $\pi_0$ in
Theorem~\ref{thm:cyclic-units}. In particular eliminating $e$
already on the first page of \eqref{eq:circle-diffs} would lose
differentials of arbitrarily large length.

\subsection{The entire derived coproduct}\label{subsec:derived-cyclic}
We compute the coproduct before passing to homological degree
zero, using a resolution at every vertex. This avoids a flatness
assumption on \eqref{eq:TC-zero} or \eqref{eq:TP-zero}. For the list
of variables $z_{i_0},\ldots,z_{i_r}$ write
\[
 \mathcal K_{\TC}(z_{i_0},\ldots,z_{i_r}),\qquad
 \mathcal K_{\TP}(z_{i_0},\ldots,z_{i_r})
\]
for the complexes obtained from the upper and lower rows of
\eqref{eq:cyclic-rings}, respectively, by adjoining one copy of
\eqref{eq:cyclic-Tate} at each vertex. Its differential uses the
structure map from that vertex. The free resolution and
Proposition~\ref{prop:circle-interchange} identify these complexes
with the corresponding completed derived tensor products.
Inserting a middle vertex gives the following two squares.
\begin{subequations}\label{eq:derived-diagonal}
\begin{equation}\label{eq:derived-diagonal-TC}
\begin{tikzcd}[column sep=6em,row sep=large]
 \mathcal K_{\TC}(z_0,z_2)
       \arrow[r,"\text{insert }z_1"]\arrow[d,equal]&
 \mathcal K_{\TC}(z_0,z_1,z_2)\arrow[d,"\sim"]\\
 \mathcal K_{\TC}(z_0,z_2)\arrow[r,"{\Delta_{\TC}}"']&
 \mathcal K_{\TC}(z_0,z_1)\ctensor_{\TC_*(k)}
                   \mathcal K_{\TC}(z_1,z_2).
\end{tikzcd}
\end{equation}
\begin{equation}\label{eq:derived-diagonal-TP}
\begin{tikzcd}[column sep=6em,row sep=large]
 \mathcal K_{\TP}(z_0,z_2)
       \arrow[r,"\text{insert }z_1"]\arrow[d,equal]&
 \mathcal K_{\TP}(z_0,z_1,z_2)\arrow[d,"\sim"]\\
 \mathcal K_{\TP}(z_0,z_2)\arrow[r,"{\Delta_{\TP}}"']&
 \mathcal K_{\TP}(z_0,z_1)\ctensor_{\TP_*(k)}
                   \mathcal K_{\TP}(z_1,z_2).
\end{tikzcd}
\end{equation}
\end{subequations}
The right vertical maps are inverse to the equivalences induced
by the two inclusions of consecutive variables into $z_0,z_1,z_2$.
The tensor product on each bottom row uses the right unit of
the first factor and the left unit of the second, both at $z_1$.
The left columns compute the two rings in \eqref{eq:cyclic-arrow}.
The top maps send every resolution generator at $z_0$ or $z_2$
to the generator of the same name at that vertex. On the
coefficients use \eqref{eq:untwisted-composition} and
\eqref{eq:orientation}.
For a repeated vertex identify its variables and multiply the
corresponding resolution factors. Reversal permutes vertices,
with the usual sign for interchanging odd variables. The
differential \eqref{eq:cyclic-Tate} commutes with each of these
rules term by term. We next compute the homology of the targets
and express the maps in the basis of \eqref{eq:cyclic-cycle}.

\subsubsection{Evaluation at a common initial vertex}
For example, in the three-variable calculation put $z=z_1$,
$z'=z_2$, $t=z\sigma$, $s=z'\sigma$ after evaluation at $z_0$.
Write $e,Z_i,F,C_i$ for the generators at $z$ and use primes
for those at $z'$. For $\TC$ the coefficient ring is
$\big(\wc[u,v]/(uv-p)\big)\widehat{\pd{t,s}}$. For $\TP$ it is
$\wc\widehat{\pd{z,z'}}[\sigma^{\pm1}]$. Before taking homology
the two differentials are given simultaneously by
\begin{equation}\label{eq:two-copies}
\begin{array}{c|cccc}
 &\partial e&\partial Z_i&\partial F&\partial C_i\\ \hline
 \text{at }z  & vt &0&vZ_0&pZ_{i+1}\\
 \text{at }z' & vs &0&vZ'_0&pZ'_{i+1}.
\end{array}
\end{equation}
The last row gives the differential on the primed generators,
and $v=\sigma^{-1}$ for $\TP$.

Indeed the augmentation of the resolution at $z_0$ is a filtered
quasi-isomorphism after extension to the multivariable chart
by Proposition~\ref{prop:circle-interchange}. To check this
directly on each circle graded piece use \eqref{eq:circle-gr}.
The chart is free over its first vertex on the divided powers
of the differences. At this vertex the augmented resolution
is exact by Lemma~\ref{lem:Tate}. The other resolution factors
are free in each homological degree and bounded below.
After augmentation, Lemma~\ref{lem:field-envelope} gives the
displayed coefficient rings, and the change of generators in
Proposition~\ref{prop:cyclic-Tate} applies separately at $z,z'$.

The same proof applies to $z_0,\ldots,z_d$. Concatenate the $d$
lists of \eqref{eq:cyclic-rows}, in order of the vertices, and
use \emph{one} distinguished row for the whole list. First take
a row with coefficient $v$, then one with coefficient $nv$ for
$p\nmid n$, then one with coefficient $p$, in order of preference.
If all the entries are $nv$ with $p\mid n$, take one with
$v_p(n)$ minimal. Break ties in order of the list. In the last
case the additional quotients are $n'/n\in\Z_p$ with
$v_p(n')\geq v_p(n)$. The proof of
Proposition~\ref{prop:cyclic-all} now applies without change.
Thus \eqref{eq:cyclic-pair} and the multiplication rule compute
the entire target of each coproduct, with motivic filtration
degree $j_I$ and homological degree $h_I$ calculated over all
rows together.

In these coordinates the following formulas hold for every
cycle of \eqref{eq:cyclic-cycle}, including its left coefficient.
We indicate the copy by displaying the variable and the generators
used in the cycle.
\begin{equation}\label{eq:all-middle-faces}
\begin{aligned}
 \gamma_I\otimes1&\longmapsto\gamma_I(t,e,Z_i,F,C_i),\\
 \Delta_{\TC}(\gamma_I)&\longmapsto\gamma_I(s,e',Z'_i,F',C'_i),\\
 \Delta_{\TP}(\gamma_I)&\longmapsto\gamma_I(s,e',Z'_i,F',C'_i)
                                  \quad(v=\sigma^{-1}).
\end{aligned}
\end{equation}
Here the maps to the common coordinates are the inverses of the
right vertical arrows in \eqref{eq:derived-diagonal}. In fact
evaluation at $z_0$ commutes with both inclusions which retain
$z_0$. For the middle coface this gives the square
\[
\begin{tikzcd}[column sep=large]
 \mathcal K_{\TC}(z_0,z_2)
       \arrow[r,"\text{insert }z_1"]\arrow[d,"\sim"']&
 \mathcal K_{\TC}(z_0,z_1,z_2)\arrow[d,"\sim"]\\
 \text{complex \eqref{eq:small-cyclic} at }z'
       \arrow[r,hook]&\text{complex \eqref{eq:two-copies}.}
\end{tikzcd}
\]
The square for $\TP$ is identical with $v=\sigma^{-1}$.
Repeating two noninitial vertices identifies their generators
and multiplies. Repeating the initial vertex augments the
corresponding copy. In particular the counit kills every
nonempty list.

\subsubsection{Changing the initial vertex}
We give a coefficient calculation for the other inclusion
$1\otimes\gamma_I$ and for reversal. This distinguishes the
second line of \eqref{eq:all-middle-faces} from the inclusion of
the second factor. For $1\otimes\gamma_I$ use the diagram
\begin{equation}\label{eq:initial-face}
\begin{tikzcd}[column sep=large]
 \mathcal K_{\TC}(z_1,z_2)
       \arrow[r,"\text{insert }z_0"]\arrow[d,"\sim"']&
 \mathcal K_{\TC}(z_0,z_1,z_2)\arrow[d,"\sim"]\\
 \text{complex \eqref{eq:small-cyclic} at }z_2
       \arrow[r,dashed,"1\otimes(-)"']&
 \text{complex \eqref{eq:two-copies}.}
\end{tikzcd}
\end{equation}
The left vertical map evaluates $z_1$ and the right one evaluates
$z_0$. Thus one must lift along the left vertical map. The same
calculation works for $\TP$ and for any number of vertices.

For a single arrow of positive homological degree the closed
formulas \eqref{eq:all-boundary} and \eqref{eq:joint-reduction}
below give the change of vertex directly. We give also a
recursion valid on arbitrary strings of arrows.
Denote the left vertical map by $\varepsilon_1$. It augments
the resolution at $z_1$, specializes the coefficients by
\eqref{eq:one-end}, \eqref{eq:units-before} and \eqref{eq:Yi},
and expresses the remaining tilded generators by the substitutions
in the proof of Proposition~\ref{prop:cyclic-Tate}. Its map on
each circle graded piece is a degreewise surjective
quasi-isomorphism. Indeed the calculation following
\eqref{eq:two-copies} gives exactness of the kernel, and
surjectivity follows by lifting the basis of divided powers of
the differences and the remaining free generators.

For a cycle $y$ of motivic filtration degree $j$ and homological
degree $h$ start with $x=0$. Suppose that $y-\varepsilon_1 x$
and $\partial x$ are in circle filtration $l$, starting at
$l=\max(0,-j)$ for $\TC$ and $l=-j$ for $\TP$. On the circle
graded piece of degree $l$, solve for $b$ of homological degree
$h$ by the two equations
\begin{equation}\label{eq:initial-recursion}
 (\Gr_{\rm circ}^l\varepsilon_1)b
       =[y-\varepsilon_1 x]_l,\qquad
 \partial b=-[\partial x]_l .
\end{equation}
Brackets denote the image modulo circle filtration $l+1$.
First take any preimage for the first equation. Its differential
plus $[\partial x]_l$ is a cycle in the kernel, so subtract a
primitive there. Explicitly the matrices in these two linear
equations are obtained from \eqref{eq:cyclic-Tate} by setting
$V=0$ in the negative cyclic chart and using
\eqref{eq:circle-gr} to factor out $\upsilon^l$. Use the basis of
\eqref{eq:polynomial-chart} in filtration degree $j+l$ and the
exterior and divided power monomials of the prescribed degree.
These are finite matrices over $\cO/\omega^m$, with the
augmentation equations taken modulo $\omega$. They can be
solved by elementary row and column operations over this
principal ideal ring.

Add any lift of $b$ in filtration $l$ to $x$ and increase $l$
by one. This gives a cycle lifting $y$ in the limit. Insert
$z_0$ in this cycle and evaluate there. For the coefficients of
the original difference use the power series in
\eqref{eq:TC-recursion} \emph{before} passing to the quotient,
and for the two vertices use \eqref{eq:units-before} and
\eqref{eq:Yi}. Substitute the two sets of tilded generators
as above. Finally read the coefficients of $M_I$ with
$*\notin I$ and reduce modulo $a_*$ for the combined list.
This gives $1\otimes y$ in homology. For reversal use the
transposition of the variables in place of insertion. Any two
lifts differ by a boundary in the kernel, so the result is
independent of the solutions of \eqref{eq:initial-recursion}.
Each finite circle quotient uses just finitely many steps.

\subsubsection{A coproduct in homological degree one}
The first example already involves a class in the derived
tensor square. In \eqref{eq:two-copies} we have, in motivic
filtration degree $j=1$ and homological degree $h=1$,
\begin{equation}\label{eq:mixed-coproduct}
 \Delta_{\TC}(Z_0)=Z_0\otimes1+1\otimes Z_0
                  +\delta_{m,2}[s e-t e'] .
\end{equation}
Here $\delta_{m,2}$ is $1$ for $m=2$ and $0$ otherwise. In fact
the rows $n=1$ at both vertices give
\[
 \partial(ee')=v(t e'-s e),\qquad
 \partial(s e-t e')=0 .
\]
Their summand in homological degree one is a copy of $k[u]$
generated by $[s e-t e']$, by \eqref{eq:cyclic-pair}.

We calculate the lift in \eqref{eq:initial-face} directly.
On the top left write $z=z_1$, $z'=z_2$ and
$G=(z'-z)\sigma_1=g_0\sigma_1$. The relation $VY_0=z^m$
and the orientation formula give
\[
 Y_0(z')=H(z,z')\left(Y_0(z)+
            G\sum_{a=0}^{m-1}(z')^{m-1-a}z^a\right).
\]
Consequently a cycle lifting $Z_0$ is
\begin{equation}\label{eq:Z-lift}
\begin{aligned}
 \widetilde z'_0-H(z,z')\widetilde z_0
  -H(z,z')G\left((z')^{m-2}\widetilde e'
    +\sum_{a=1}^{m-1}(z')^{m-1-a}z^{a-1}\widetilde e\right).
\end{aligned}
\end{equation}
Indeed its differential is zero by the preceding identity.
Augmenting at $z$ gives
$\widetilde z'_0-H(z')(z')^{m-1}\sigma e'=Z'_0$ in the
one-variable complex.

Instead insert $z_0$ and augment there. Now
$G=H(z)(s-t)$ and $H(z,z')=H(z')/H(z)$.
Substitute $\widetilde z_0=Z_0+H(z)z^{m-2}t e$ and the
corresponding primed expression. The coefficient of $e'$ is
$H(z')(z')^{m-2}(s-(s-t))$. The coefficient of $e$ is
$-H(z')(z')^{m-2}s$, since
\[
 (s-t)\sum_{a=1}^{m-1}(z')^{m-1-a}z^{a-1}
       =(z')^{m-2}s-z^{m-2}t .
\]
Thus the image of \eqref{eq:Z-lift} is
\[
 Z'_0-\frac{H(z')}{H(z)}Z_0+
            H(z')(z')^{m-2}(t e'-s e).
\]
Both $Z_0$ and $t e'-s e$ are killed by $v$ in homology, and
$H(z),H(z')$ reduce to $1$ modulo $v$ by \eqref{eq:H}.
Also $z'=\partial e'$. This proves \eqref{eq:mixed-coproduct},
since $\Delta_{\TC}(Z_0)$ corresponds to $Z'_0$.

For $m=2$ the last term cannot be a sum of elementary tensors
of integral classes. To see this, reduce the common complex
modulo $v$. Its differential becomes zero. By the list in
homological degree $h=1$ following \eqref{eq:higher-coefficients},
the only integral degree-one generator of motivic filtration
degree at most one surviving with no factor of $v$ is $Z_0$.
In this bidegree the elementary tensors therefore span just
$Z_0$ and $Z'_0-Z_0+t e'-s e$ after reduction. The monomials
$Z_0,Z'_0,s e,t e'$ are linearly independent there. This
accounts for the extra term in the derived tensor product.

\subsection{The cyclic Adams spectral sequences}
We return to $R=S/\omega$ as in Proposition~\ref{prop:adams}.
For $\TC$ fix motivic filtration degree $j$ and work modulo
circle filtration $l$. With $h$ the homological degree after
the shift $[-2j]$ and $s$ the Adams descent degree, the spectral
sequence is
\begin{subequations}\label{eq:cyclic-adams}
\begin{equation}\label{eq:cyclic-adams-TC}
\begin{aligned}
 E_1^{2j+h-s,s}(\TC)
 &= N^s\pi_h\!\left(
  \left(\mathcal K_{\TC}(z_0,\ldots,z_s)
         \ctensor_{\eta_L,\TC_*(k)}
         \Gr^\bullet\TC(R)[-2\bullet]\right)_j
                      /F_{\rm circ}^l\right)\\
 &\ \Longrightarrow\ \pi_{2j+h-s}\big(\Gr^j\TC(S)/F_{\rm circ}^l\big).
\end{aligned}
\end{equation}
For $\TP$, again with motivic filtration degree $j$, homological
degree $h$, descent degree $s$ and circle filtration cutoff $l$,
the spectral sequence is
\begin{equation}\label{eq:cyclic-adams-TP}
\begin{aligned}
 E_1^{2j+h-s,s}(\TP)
 &= N^s\pi_h\!\left(
  \left(\mathcal K_{\TP}(z_0,\ldots,z_s)
         \ctensor_{\eta_L,\TP_*(k)}
         \Gr^\bullet\TP(R)[-2\bullet]\right)_j
                      /F_{\rm circ}^l\right)\\
 &\ \Longrightarrow\ \pi_{2j+h-s}\big(\Gr^j\TP(S)/F_{\rm circ}^l\big).
\end{aligned}
\end{equation}
\end{subequations}
In both formulas $\eta_L$ uses the first vertex $z_0$, the
subscript $j$ selects the motivic filtration degree, and the
quotient is a cofiber. Restoring the shift and totalizing in
descent degree $s$ turns homological degree $h$ into topological
degree $2j+h-s$. The second page is the cohomology for the
alternating sum of the cofaces given by
\eqref{eq:derived-diagonal-TC} and \eqref{eq:derived-diagonal-TP},
respectively, and the coaction of
Proposition~\ref{prop:circle-interchange}. For the base alone
use $\mathcal K_{\TC}(z_0,\ldots,z_s)$ in the first formula and
$\mathcal K_{\TP}(z_0,\ldots,z_s)$ in the second.
In both formulas we take the quotient by $F_{\rm circ}^l$ of
the full complex before applying $\pi_h$ in homological degree $h$.

Here is the resulting calculation of the first page for the
base at finite precision. Before applying $N^s$ use the combined
list of \eqref{eq:two-copies} for $s$ remaining vertices. For a
pair of motivic filtration degree $j_I$ and homological degree
$h_I$ at its lower term, put $q=j-j_I$. The lower coefficient
module modulo circle filtration $l$ is
\begin{equation}\label{eq:circle-precision}
\begin{array}{c|c|c}
 & \text{generator}&\text{coefficient}\\ \hline
 \TC\ (l\geq0)&p^{\max(q,0)}\sigma^q&
     \wc/p^{\max(q+l,0)-\max(q,0)}\\
 \TP&\sigma^q&\wc/p^{\max(q+l,0)} .
\end{array}
\end{equation}
For $\TC$ the generator is written using $\can$.
For the upper term replace $q$ by $q-\deg(a_*)$.
Indeed \eqref{eq:circle} for $k$ uses
$\cN^{\geq b}\wc=p^{\max(b,0)}\wc$. In these bases the
differential for $a_*=p$ is multiplication by $p$. For
$a_*=b v$ it is multiplication by
$b p^{\max(q+1,0)-\max(q,0)}$ for $\TC$ and by $b$ for $\TP$.
Take its cokernel in homological degree $h_I$ and its kernel
in homological degree $h_I+1$. Include the empty list only in
homological degree zero. This computes every entry before
normalization. In particular the upper terms can contribute at
finite precision even when they disappear in the complete
calculation. For the smooth module apply the same construction
to \eqref{eq:cyclic-pair} tensored with that module, taking the
circle quotient of the pair before passing to homology.

\begin{proposition}\label{prop:cyclic-bound}
Fix motivic filtration degree $j$ and circle cutoff $l$.
In the tower of fibers from the augmented term to the partial
totalizations in \eqref{eq:cyclic-adams}, a composite of the
following number of transitions is null
\begin{equation}\label{eq:cyclic-bounds}
 \begin{aligned}
   \TC\colon&\qquad m\sum_{\max(0,-j)\leq a<l}(j+a+1),\\
   \TP\colon&\qquad m\sum_{-j\leq a<l}(j+a+1).
 \end{aligned}
\end{equation}
An empty sum means that the quotient is zero. Both spectral
sequences converge strongly at each finite cutoff. The derived
limit over $l$ of their totalizations computes
$\Gr^j\TC(S)$ and $\Gr^j\TP(S)$, respectively, with the
shifts restored.
\end{proposition}
\begin{proof}
For $\TC$ the first possible circle index is $\max(0,-j)$,
and for $\TP$ it is $-j$. By \eqref{eq:circle-gr} the
associated graded of the augmented diagram at circle index
$a$ is \eqref{eq:coherent-nerve} in filtration degree $j+a$
times $\upsilon^a$. Taking a partial totalization and then the
fiber of the augmentation is exact. Proposition~\ref{prop:adams}
therefore gives the bound $m(j+a+1)$ on this layer.

For a triangle of towers, a composite zero on the quotient
factors on the middle term through the subobject at the target
stage. Following this by a composite zero on that subobject
gives zero by naturality. Induction over the layers gives
\eqref{eq:cyclic-bounds}. The exact couple argument of
Proposition~\ref{prop:adams} applies at each cutoff.
Completeness and commutation of limits give, for example,
\[
 \Gr^j\TP(S)[-2j]\simeq
 R\!\lim_l\,\Tot_{[s]\in\Delta}
 \left(\left(\mathcal K_{\TP}(z_0,\ldots,z_s)
    \ctensor_{\eta_L,\TP_*(k)}\Gr^\bullet\TP(R)[-2\bullet]\right)_j
       /F_{\rm circ}^l\right).
\]
The totalization on the right is over all descent degrees $s$.
The same formula holds for $\TC$. We take the derived limit
on complexes, so no uniform bound in $l$ or vanishing of a
$\lim^1$ of homotopy groups is required.
\end{proof}

\begin{corollary}\label{cor:complete-convergence}
Suppose $X/k$ is smooth proper. After derived global sections
the spectral sequences of the complete cosimplicial complexes
for $\TC$ and $\TP$ converge strongly in every motivic filtration
degree $j$. For either theory, let $E_r^{n,s}(l)$ denote the
page at circle cutoff $l$ in \eqref{eq:cyclic-adams}, with
$n=2j+h-s$ for homological degree $h$ and descent degree $s$.
The corresponding page without a cutoff satisfies
\[
  E_r^{n,s}\simeq\lim_l E_r^{n,s}(l)
      \qquad(1\leq r\leq\infty).
\]
The filtration on the abutment is complete and separated.
\end{corollary}
\begin{proof}
We first check finiteness at a fixed circle cutoff. In any
fixed weight the cohomology of the smooth special fiber term
in \eqref{eq:coherent-nerve} is bounded and finite-dimensional
over $k$, by \eqref{eq:conj} and properness. For a fixed number
of vertices, in given homological degree and weight, there
are only finitely many basis monomials of the cooperations
in Theorem~\ref{thm:whole-hopf}. Indeed the weights bound the
indices of the $z_i,c_i$ and the exponent of $b$, and the
homological degree bounds the exponent of $f$. Freeness over
the first vertex therefore gives the same degreewise finiteness
on every string. One may take global sections here using a
finite affine cover as in Section~\ref{subsec:higher-dr}.

All structure maps of each cyclic descent diagram respect
the constants $\wc$ in \eqref{eq:envelope}. By
\eqref{eq:circle-gr} the terms at a finite cutoff have
homotopy groups of finite length over $\wc$ in each degree.
This remains true for partial totalizations by finite limits
and for the abutment by the finite filtration of
Proposition~\ref{prop:cyclic-bound}. In particular all the
$E_r^{n,s}(l)$ have finite length.

Every inverse sequence of finite length $\wc$-modules is
Mittag--Leffler, since the images in each fixed term form
a decreasing sequence of submodules. Thus inverse limit is
exact on these sequences and their first derived limits
vanish. See \cite[Tag 02MY, Lemma 12.31.3]{Stacks} for
exactness. Applying this first to the homotopy groups of each
term, then to the normalized groups and to successive kernels
and images of differentials, proves the assertion for finite
$r$. For $r>s$ no differential enters descent degree $s$.
The successive pages there are nested kernels. Taking their
intersection commutes with $\lim_l$. For fixed topological degree $n$ and
descent degree $s$ the derived limits likewise satisfy
\[
 R\!\lim_{r>s} E_r^{n,s}
  \simeq R\!\lim_{r>s} R\!\lim_l E_r^{n,s}(l)
  \simeq R\!\lim_l R\!\lim_{r>s} E_r^{n,s}(l)
  \simeq \lim_l E_\infty^{n,s}(l).
\]
The last equality uses stabilization at each finite cutoff
and finite length of the resulting groups.

Finally let $H_n(l)$ be the abutment in topological degree
$n$ at cutoff $l$, with $F^sH_n(l)$ the kernel of restriction
to $\Tot_{s-1}$. The same notation without $l$ refers to the
complete diagram. Taking homotopy groups commutes with the
limit over $l$ both for the abutment and for $\Tot_{s-1}$
by the finiteness just proved. Exactness then gives
\[
 F^sH_n=\lim_l F^sH_n(l),\qquad
 F^sH_n/F^{s+1}H_n=\lim_l E_\infty^{n,s}(l).
\]
In particular
\[
 \lim_s H_n/F^sH_n
   \simeq\lim_l\lim_s H_n(l)/F^sH_n(l)
   \simeq\lim_l H_n(l)=H_n ,
\]
since each filtration at finite cutoff is finite. These are
the asserted convergence and completeness statements.
\end{proof}

\subsection{The ordinary periodic coproduct}\label{subsec:witt}
Consider \eqref{eq:TP-zero} in motivic filtration degree $j=0$
and homological degree $h=0$. To describe the coproduct let
$W[p]$ denote the kernel of
multiplication by $p$ on the scheme of $p$-typical Witt vectors
over $\wc$. A coefficient $a\in\wc$ acts on Witt vectors through
the canonical ring map $\wc\to W(\wc)$ associated with the
$\delta$-structure, followed by base change. We denote its image
by $\underline a$. This convention is relevant to the following
formula.

\begin{lemma}\label{lem:witt-dp}
For $W[p]=\ker([p]\colon W\to W)$ and $T$ the first Witt
coordinate, we have
\[
 \Gamma(W[p],\cO_{W[p]})\cong\wc\pd T/(pT).
\]
Here $(pT)$ is the ordinary principal ideal. In these
coordinates Witt addition induces divided power addition.
More generally the law $X+Y+\underline aXY$ induces the coproduct
\begin{equation}\label{eq:W-dp}
 \Delta_{W[p]}(T^{[n]})
       =\sum_{r+s=n}T^{[r]}(1+aT)^s\otimes T^{[s]} .
\end{equation}
\end{lemma}
\begin{proof}
Equip $\wc\pd T$ with $\phi(T)=p^{p-1}T^p$.
This is the $\delta$-structure on $T=z/p$ used in
Lemma~\ref{lem:field-envelope}. We have $\delta(pT)=0$ and
$\delta^i(T)=k_iT^{[p^i]}$ for $k_i\in\Z_p^\times$.
The map from the free $\delta$-ring on $X_0$ to $\wc\pd T/(pT)$
taking $X_0$ to $T$ therefore induces a surjection
\[
 \wc\{X_0\}_\delta/(\delta^i(pX_0)\mid i\geq0)
                       \longrightarrow \wc\pd T/(pT).
\]
The source represents $W[p]$ by the Witt vector adjunction.
Indeed the coordinates $X_i=\delta^i(X_0)$ are polynomial
coordinates on $W$ and multiplication by $p$ is obtained by
substituting $pX_0$ in this free $\delta$-ring.

We check injectivity integrally. In the source
$pX_{i+1}=a_iX_i^p$ for units $a_i\in\Z_p$, where
\[
 a_0=p^{p-1}-1,\qquad
 a_{i+1}=p^{p-1}\frac{\phi(a_i)(1+a_i)^p}{a_i^p}-1 .
\]
The first relation is $\delta(pX_0)=0$. For the induction use
$\delta(pX_{i+1})=pX_{i+2}+(1-p^{p-1})X_{i+1}^p$ and expand
$\delta(a_iX_i^p)$ by the polynomial identity
\[
 \frac{\phi(a_i)(X_i^p+pX_{i+1})^p-a_i^p X_i^{p^2}}p
\]
before substituting $X_i^p=(p/a_i)X_{i+1}$. This calculation
in integral polynomials requires no cancellation in the quotient.
Consequently $p^{i+1}X_i=0$. Every monomial reduces to a multiple
of a monomial $\prod X_i^{r_i}$ with $0\leq r_i<p$. In degree
$n=\sum r_i p^i>0$ its least nonzero index is $v_p(n)$, so it
is killed by $pn$. Its image is a unit times $T^{[n]}$, whose
coefficient module is exactly $\wc/(pn)$. This proves injectivity.

We give the compatibility with divided powers in some detail.
Write $T,S$ for $T\otimes1,1\otimes T$ in the tensor square.
For any polynomial $U$ in $T,S$ with zero constant term,
divided power substitution $T^{[n]}\mapsto U^{[n]}$ descends
modulo $(pT,pS)$. It commutes there with $\delta$. To see this
work before taking the quotient, and put
$V=\phi(U)/p^{p-1}$, an ordinary polynomial. The difference
between $\delta(U^{[n]})$ and the substitution in
$\delta(T^{[n]})$ for $n>0$ is
\begin{equation}\label{eq:delta-sub}
       \frac{p^{(p-1)n-1}}{n!}\big(V^n-U^{pn}\big).
\end{equation}
The scalar is integral, also for $p=2$. Moreover
$V-U^p\in(pT,pS)$ in $\wc\pd{T,S}$. Indeed the pure powers
$T^p,S^p$ coming from the linear part agree modulo $p$.
All other terms of $U^p$ modulo $p$ are multiples of
$T^{2p},T^pS^p$ or $S^{2p}$, which lie in $(pT,pS)$ by
$T^p=p!T^{[p]}$, $S^p=p!S^{[p]}$. In $V$ the terms from
the nonlinear part already have a factor of $p$.
Thus \eqref{eq:delta-sub} vanishes in the quotient. Since
$\delta$ is given on sums by the universal addition formula,
the assertion follows on the entire ring. A $\delta$-map out of
the presented ring is determined by $X_0$. Taking $U=T+S+aTS$
gives the Witt law in the statement. Expansion of
$U^{[n]}$ proves \eqref{eq:W-dp}.
\end{proof}

\begin{theorem}\label{thm:witt}
In motivic filtration degree $j=0$ and homological degree $h=0$,
the isomorphism of Lemma~\ref{lem:witt-dp} gives an isomorphism
of complete Hopf algebras
\[
 \frac{\wc\widehat{\pd T}}{(pT)}
    \xrightarrow{\ \sim\ }
 \frac{\wc\widehat{\pd z}}{(z)},\qquad
 T^{[n]}\longmapsto\frac{(pn)!}{p^n n!}z^{[pn]}.
\]
On the right we use the coproduct for $\TP$ in \eqref{eq:TP-zero}.
On the left we use the coproduct induced by the law
\begin{equation}\label{eq:witt-law}
             X*Y=X+Y+\underline{\phi\!\left(\frac{pE_\omega'(0)}{E_\omega(0)}\right)}XY .
\end{equation}
The topology is the one given by the divided power index in
\eqref{eq:TP-zero}. Write $\Delta_{\TP}$ for the coproduct and
$\delta$ for the $p$-derivation. In the coordinates $X_i=\delta^i X_0$
we have
\begin{equation}\label{eq:witt-delta}
\begin{aligned}
 X_0&=w(\xi)=z^p/p,\\
 \Delta_{\TP}(X_i)&=\delta^i\!\left(X_0\otimes1+1\otimes X_0+
  \phi\!\left(\frac{pE_\omega'(0)}{E_\omega(0)}\right)X_0\otimes X_0\right),\\
 \varepsilon(X_i)&=0,\qquad
 \iota(X_i)=\delta^i\!\left(\frac{-X_0}{1+\phi(pE_\omega'(0)/E_\omega(0))X_0}\right).
\end{aligned}
\end{equation}
Here $X_0$ is the class $x_0$ in Theorem~\ref{thm:cyclic-units}.
The law is additive for a ramified extension. For an unramified
extension $X\mapsto1+\underline{\phi(pE_\omega'(0)/E_\omega(0))}X$ identifies it
with the corresponding law on $(1+W[p])^\times$ in the completion.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:witt-dp} it suffices to identify the
coordinate $T$ with $z^p/p$. In the torsion free one-end chart
$z^p/p$ admits the divided powers
\begin{equation}\label{eq:witt-scaling}
 X_0^{[n]}=\alpha_n z^{[pn]},\qquad
 \alpha_n=\frac{(pn)!}{p^n n!}\in\Z_p^\times .
\end{equation}
It has $\phi(X_0)=p^{p-1}X_0^p$. After imposing $z=0$
the coefficient module of $z^{[n]}$ is $\wc/n$ for $n>0$,
since $z z^{[n-1]}=n z^{[n]}$. Hence the map taking $T$ to
$X_0$ identifies the completed rings, including the
$\delta$-operations, by \eqref{eq:witt-scaling}. Both defining
ideals are stable under $\delta$. In particular the periodic
coefficient ring in filtration degree $j=0$ is
\begin{equation}\label{eq:periodic-basis}
         \wc\ \times\ \prod_{n\geq1}(\wc/n)\, z^{[n]}
\end{equation}
as a module. Only multiples of $p$ contribute to the product.

Apply $w$ to the coproduct in \eqref{eq:untwisted-composition}
and evaluate all the vertices. The calculation is
\[
\begin{tikzcd}[column sep=6em,row sep=large]
 \xi\arrow[r,mapsto,"{\Delta_{\rm pris}}"]
    \arrow[d,mapsto,"{w,\ z_1=z_2=0}"']&
 \xi\otimes1+h(z_1,z_2)\otimes\xi
    \arrow[d,mapsto,"{w,\ z_1=z_2=z_3=0}"]\\
 X_0\arrow[r,mapsto,"{\Delta_{\TP}}"']&
 X_0\otimes1+L\otimes X_0 .
\end{tikzcd}
\]
Indeed the divided difference of $E_\omega$ in \eqref{eq:ratios}
specializes to $E_\omega'(0)$. Applying $w$ acts by Frobenius on
the resulting coefficient of $\xi$. Hence
\[
 w(h(z_1,z_2))\longmapsto
      1+\phi\!\left(\frac{pE_\omega'(0)}{E_\omega(0)}\right)X_0=L.
\]
This proves \eqref{eq:witt-delta} for $i=0$. The ideal of
specialization is a $\delta$-ideal in these coordinates, so
applying $\delta^i$ gives the other formulas. For example, the
addition and product rules for the $p$-derivation give
\[
\begin{aligned}
 \Delta_{\TP}(X_1)
  &=X_1\otimes1+L^p\otimes X_1
       +\delta(L)\otimes X_0^p+p\,\delta(L)\otimes X_1\\
  &\quad-\sum_{a=1}^{p-1}\frac{\binom pa}{p}\,
                   X_0^aL^{p-a}\otimes X_0^{p-a}.
\end{aligned}
\]
All formulas extend continuously. In the divided power filtration
$X_i$ has index $p^{i+1}$ in the $z$-basis, and its coproduct
has total index at least $p^{i+1}$. Alternatively
this follows from the complete filtered maps
\eqref{eq:untwisted-composition}.

If $E_\omega'(0)\in p\wc$, then $\phi(pE_\omega'(0)/E_\omega(0))$
is divisible by $p$ and acts by zero on $W[p]$.
If $E_\omega'(0)$ is a unit the displayed change of variable turns
\eqref{eq:witt-law} into multiplication. In the indicated
completion $1+\phi(pE_\omega'(0)/E_\omega(0))X_0$ is a unit, giving the inverse
in \eqref{eq:witt-delta}.
\end{proof}

\begin{corollary}\label{cor:witt-binomial}
For $\TP$ in filtration degree $j=0$ and homological degree
$h=0$, the coproduct in the original divided power basis is
\begin{equation}\label{eq:TP-closed}
 \Delta_{\TP}(z^{[n]})=\sum_{a+b=n}
        z^{[a]} L^{\lfloor b/p\rfloor}\otimes z^{[b]} .
\end{equation}
\end{corollary}
\begin{proof}
If $p\nmid n$ both sides vanish. For $n=pN$ use
\eqref{eq:W-dp} and \eqref{eq:witt-scaling}. For $a=pi$,
$b=pj$ and $i+j=N$, the formula so obtained has the additional
factor $\alpha_i\alpha_j/\alpha_N$. If $i$ or $j$ is zero the
factor is $1$. Otherwise
\[
 \frac{\alpha_N}{\alpha_i\alpha_j}=
       \prod_{\substack{1\leq l\leq pj\\p\nmid l}}
               \left(1+\frac{pi}{l}\right)\equiv1\pmod{pi}.
\]
Since $pi\,(z^{[pi]}\otimes1)=0$, this factor can be removed. All
other summands are zero, proving \eqref{eq:TP-closed}.
\end{proof}

\subsection{Computing the ordinary negative cyclic coproduct}
We first calculate the change of coordinates by the divided
Frobenius. We then obtain a closed formula for every divided
power in Theorem~\ref{thm:TC-closed}. The first coordinate alone
does not determine these powers in \eqref{eq:TC-zero}.

Evaluate the first vertex in $\mathcal K_{\TC}(z_0,z_1,z_2)$.
Write $z,z'$ for the two remaining variables, and put
$t=z\sigma$ and $s=z'\sigma$ as in Lemma~\ref{lem:field-envelope}.
After evaluating the other two vertices, the ring in homological
degree $h=0$, retaining all motivic filtration degrees $j$, is
\begin{equation}\label{eq:TC-two}
 \left(\wc[u,v]/(uv-p)\right)\widehat{\pd{t,s}}/(vt,vs).
\end{equation}
Indeed before evaluation use the two-variable form of
\eqref{eq:one-end} and then apply Lemma~\ref{lem:extra-equations}
to each variable. The description by \eqref{eq:cyclic-Tate}
also proves this assertion on $\pi_0$. The map from the tensor
product in the lower right corner of \eqref{eq:derived-diagonal-TC}
to the three-variable ring is induced by the two inclusions of
consecutive variables. In the coordinates of \eqref{eq:TC-two},
the inclusion of the first factor and the middle coface give
\begin{equation}\label{eq:TC-coproduct}
 t^{[n]}\otimes1\longmapsto t^{[n]},\qquad
 \Delta_{\TC}(t^{[n]})\longmapsto s^{[n]} .
\end{equation}
In particular $L\otimes1$ maps to
$L=1+\phi(pE_\omega'(0)/E_\omega(0))(p-1)!v^p t^{[p]}$.
To express the coproduct as a sum of elementary tensors it
remains to calculate the image of $1\otimes t^{[n]}$.

Define $k_i\in\Z_p^\times$ by the polynomial identity
$\delta^i(z/p)=k_i(z/p)^{[p^i]}$ with $\delta(z)=0$.
Thus $k_0=1$ and $k_1=(p^{p-1}-1)(p-1)!$.
The unit assertion was checked in Lemma~\ref{lem:field-envelope}.
For $i\geq0$ the inclusion of the second factor gives
\begin{equation}\label{eq:TC-recursion}
 1\otimes t^{[p^i]}
 \longmapsto\frac{H(z)^{p^i}}{k_i}
   \left(\frac{pE_\omega(z)}{E_\omega(0)}\right)^{p^i}
   \delta^i\!\left(\frac{E_\omega(0)}p\frac{z'-z}{E_\omega(z)}\right)\sigma^{p^i}.
\end{equation}
Here are the precise instructions for evaluating the right hand
side. First compute the rational power series in $z,z'$ with
$\phi(z)=z^p$ and $\phi(z')=(z')^p$. Expand it in
$z^{[a]}(z')^{[b]}\sigma^{p^i}$, then replace each such monomial by
$v^{a+b-p^i}t^{[a]}s^{[b]}$, and only then pass to the quotient
\eqref{eq:TC-two}. For $i=0$ we obtain
$1\otimes t\mapsto H(z)(s-t)=s-t$. For $i=1$ the power series to expand is
\[
 \frac{H(z)^p}{p k_1}\left(
     \frac{(pE_\omega(z)/E_\omega(0))^p}{\phi(pE_\omega(z)/E_\omega(0))}
                   \big((z')^p-z^p\big)
                  -(z'-z)^p\right)\sigma^p .
\]
In particular no $\delta$-operation on the quotient
\eqref{eq:TC-two} is required.

To prove \eqref{eq:TC-recursion}, lift $t^{[p^i]}$ on the second
factor by $g_i\sigma_1^{p^i}/k_i$, using the coordinates of a
single arrow in \eqref{eq:divided-fg}. On setting its initial
vertex equal to zero the divided relative Frobenius formula gives
exactly $t^{[p^i]}$. Before this specialization, pull the lift
to the triple and apply the same formula with $z'-z$ as the
relation and $pE_\omega(z)/E_\omega(0)$ as orientation. The change of periodic
generator is $H(z)$, which proves the claim. This proof shows
integrality of the divided power expansion, and the order bound
$a+b\geq p^i$ follows directly from the order of the relation.

\begin{theorem}\label{thm:TC-closed}
In motivic filtration degree $j=n$ and homological degree $h=0$,
the coproduct in \eqref{eq:TC-zero} is
\begin{equation}\label{eq:TC-closed}
 \Delta_{\TC}(t^{[n]})=\sum_{a+b=n}
        t^{[a]} L^{\lfloor b/p\rfloor-b}\otimes t^{[b]} .
\end{equation}
Here the tensor product is over $\wc[u,v]/(uv-p)$ using the
right unit in \eqref{eq:cyclic-units} on the first factor and
the left unit on the second. The counit kills the positive divided powers,
and reversal takes
$t^{[n]}$ to $(-1)^n L^{n-\lfloor n/p\rfloor}t^{[n]}$.
\end{theorem}
\begin{proof}
Use the coordinates $t,s$ of \eqref{eq:TC-coproduct}. In motivic
filtration degree $j=n$ and homological degree $h=0$, filter
expressions by total divided power index in $t,s$. The coefficient
of $t^{[a]}s^{[b]}$ has filtration degree $n-a-b$. Before selecting
this degree its coefficient ring is
\[
        \wc[u,v]/(uv-p,av,bv).
\]
It follows that for $a+b=n$ the coefficients are $\wc/(pa,pb)$.
For $a+b>n$ they are
$(\wc/(a,b))v^{a+b-n}$. In particular $\can$ is injective on
the part of total index strictly larger than $n$. It sends the
latter basis element, including the power of $v$, to
$z^{[a]}(z')^{[b]}\sigma^n$ with precisely the same coefficient
module. In total index $n$ the map need not be injective.

We calculate that remaining part. For every $b$ one has
\begin{equation}\label{eq:initial-TC}
 1\otimes t^{[b]}\longmapsto (s-t)^{[b]}+
    \text{terms of total index strictly larger than }b .
\end{equation}
For $b=p^i$ only the constant terms of $pE_\omega(z)/E_\omega(0)$
and $H(z)$ in \eqref{eq:TC-recursion} affect the part of least
index. These are $p$ and $1$, respectively. Indeed
Frobenius and the $p$-th power multiply the order bound by $p$.
In this homogeneous part set $z=pT$ and $z'=pS$.
Frobenius now takes $T,S$ to $p^{p-1}T^p,p^{p-1}S^p$.
By homogeneity the part of index $p^i$ is
\[
             k_i^{-1}\delta^i(S-T)\big|_{T=t,\ S=s}.
\]
It is taken modulo $(pt,ps)$, by the preceding calculation of
the coefficient module in index $p^i$. Apply
\eqref{eq:delta-sub} to $U=S-T$. Substitution commutes with
$\delta$ in this quotient and $\delta^i(T)=k_iT^{[p^i]}$.
This proves \eqref{eq:initial-TC} for $p^i$. Multiplication using
the base $p$ digits proves it for all $b$.

In particular in \eqref{eq:TC-closed} both sides start in
index $n$. The right hand side in index $n$ is
$\sum_{a+b=n}t^{[a]}(s-t)^{[b]}=s^{[n]}$, since $L$
starts with $1$. It remains to check equality after $\can$.
The right unit for $\TP$ gives $1\otimes\sigma=L\sigma\otimes1$.
Consequently
\[
 \can(t^{[a]}\otimes1)=z^{[a]}\sigma^a\otimes1,\qquad
 \can(1\otimes t^{[b]})=L^b\sigma^b\otimes z^{[b]} .
\]
The factor $L^b$ changes the exponent $\lfloor b/p\rfloor-b$ in
\eqref{eq:TC-closed} to $\lfloor b/p\rfloor$. Thus the resulting
identity is \eqref{eq:TP-closed} multiplied by $\sigma^n\otimes1$.
The injectivity
proved above gives the desired equality. Finally the counit
sets $t=0$. Setting the composite equal to the identity in
\eqref{eq:TC-closed} gives the formula for reversal by the
divided power addition formula with $t$ and $-t$.

For completeness, the canonical map
\[
 \left(\pi_0\mathcal K_{\TC}(z_0,z_1)
   \otimes_{\eta_R,\TC_*(k),\eta_L}
   \pi_0\mathcal K_{\TC}(z_1,z_2)\right)^\wedge
     \longrightarrow \pi_0\mathcal K_{\TC}(z_0,z_1,z_2)
\]
is an isomorphism. Here the tensor product is ordinary, the
completion is in the total divided power index and the target
is \eqref{eq:TC-two}. Indeed $1\otimes v=L^{-1}v\otimes1$ by the
right unit. Thus the relations $vt\otimes1=0$ and $1\otimes vt=0$
become $vt=0$ and $L^{-1}v(s-t)=0$, equivalent to $vt=vs=0$.
On the associated graded for total divided power index, the map
takes $t\otimes1$ to $t$ and $1\otimes t$ to $s-t$, with the
divided power substitution of \eqref{eq:initial-TC}. The inverse
sends $t$ to $t\otimes1$ and $s$ to $t\otimes1+1\otimes t$ by
divided power addition. Completeness proves the assertion.
\end{proof}

\begin{example}\label{ex:first-p}
In motivic filtration degree $j=p$ and homological degree $h=0$
the change of orientation first appears in the coproduct
\begin{equation}\label{eq:TC-deltap}
 \Delta_{\TC}(t^{[p]})=t^{[p]}\otimes1+
     \sum_{a=1}^{p-1}t^{[a]}\otimes t^{[p-a]}
                     +L^{1-p}\otimes t^{[p]} .
\end{equation}
We include the computation because $p$ cannot be cancelled in
\eqref{eq:TC-two}. Use $t,s$ as in \eqref{eq:TC-coproduct}.
In the torsion free ring before the quotient define
\[
 M=(s-t)^{[p]}-s^{[p]}+t^{[p]} .
\]
In the quotient $M$ is killed by $v$ and hence by $p$. Indeed
the mixed terms are products of powers of order less than $p$
in each variable. The remaining term $(1+(-1)^p)t^{[p]}$
is zero for odd $p$ and equals $t^2$ for $p=2$.
We have, reducing integral expressions after expansion,
\[
\begin{aligned}
 \frac{\phi(E_\omega(z))}{\phi(E_\omega(0))}&\equiv L,\\
 \frac1p\left(\frac{pE_\omega(z)}{E_\omega(0)}\right)^p
   &\equiv p^{p-1}+\left(\frac{pE_\omega'(0)}{E_\omega(0)}\right)^p x_0
      =p^{p-1}+L-1 .
\end{aligned}
\]
For the second equality expand the $p$-th power. Mixed terms
with $p$ are multiples of $z$, and $z^N/p$ vanishes in the
quotient for $N>p$. Since $p x_0=0$ we may replace the $p$-th power of the
linear coefficient by its Frobenius in the term containing $x_0$.

In the $i=1$ formula above, first combine
$((z')^p-z^p)\sigma^p/p$ into
$(p-1)!(s^{[p]}-t^{[p]})$ and similarly combine the second
term into $(p-1)!(s-t)^{[p]}$. We obtain
\[
\begin{aligned}
 1\otimes t^{[p]}
   &\longmapsto L^{p-1}(s^{[p]}-t^{[p]})
                -\frac{L^p}{p^{p-1}-1}M\\
   &=L^{p-1}(s^{[p]}-t^{[p]})+M .
\end{aligned}
\]
For the last equality use $pM=vM=0$. Since $1\otimes t$ maps to
$s-t$ and divided powers of orders $<p$ are ordinary powers
divided by factorials, the element
\[
 -\sum_{a=1}^{p-1}t^{[a]}\otimes t^{[p-a]}
\]
maps to $M$ by divided power addition. Solving for $s^{[p]}$
proves \eqref{eq:TC-deltap}, since $LM=M$. Putting $v=0$ gives
the additive divided power formula. Multiplying by
$(p-1)!(v^p\otimes1)$ and using $1\otimes v=L^{-1}v\otimes1$ gives
\[
 \Delta_{\TP}(X_0)=X_0\otimes1+L\otimes X_0
\]
after applying $\can$, in agreement with \eqref{eq:witt-delta}.
\end{example}

\begin{lemma}\label{lem:dp-normalization}
The comparison modulo $v$ takes $t^{[n]}$ of
\eqref{eq:TC-zero} to $b^{[n]}$ of \eqref{eq:whole-ring} for
every $n\geq0$.
\end{lemma}
\begin{proof}
Taking the zeroth circle associated graded in
\eqref{eq:cyclic-arrow} for $\TC$ gives \eqref{eq:derived-arrow}.
On homological degree zero this is ordinary reduction modulo $v$,
as one sees directly in \eqref{eq:small-cyclic}.
First the class $z\sigma$ of the one-end chart reduces to $t_z$.
One can check its normalization using $\wc$ with $z\mapsto p$
and $E_p(z)=z-p$, so that $pE_p(z)/E_p(0)=p-z$.
In the one-variable chart of $\wc$ the image
of $(p-z)\sigma_1$ in degree two of $\THH$ is a unit multiple
of the conormal class of $p-z$. Evaluation at $z=0$ and reduction
to $k$ fixes that unit modulo $p$ by \eqref{eq:perfect-cyclic}.
Hence its image in $\THH(k/\Sp[z])$ is $u-t_z$.
On the other hand \eqref{eq:units-before} gives $u-t$ there,
since $H(z)$ is $1$ modulo $v$. This proves the assertion in
degree one of the divided power algebra.

There is a separate nonnegative grading by the polynomial degree
of $z$ on $\THH(k/\Sp[z])$, with $k$ in degree zero. Indeed the
map $\Sp[z]\to k$ is graded, and one can form relative $\THH$
in graded spectra. The underlying circle action respects this
grading. For the fixed point and Tate constructions one can use
the equivariant projection onto any one degree and its complementary
summand, which only involves a finite direct sum. The equality
$n!z^{[n]}=z^n$ in the torsion free periodic chart shows that
$z^{[n]}$ has polynomial degree $n$. The generator $\sigma$ comes
from $k$ and has polynomial degree zero. In $\THH$ the classes
$t_z^{[n]}$ have polynomial degree $n$ by the integral diagonal
calculation. Thus the image of $t^{[n]}$ has the form
$c_n b^{[n]}$, $c_n\in k^\times$, with $c_1=1$. In particular
there is no term involving a positive power of $u$.

Finally, reduction modulo $v$ in \eqref{eq:TC-closed} gives
the additive divided power law in all orders. Comparing the
coefficients of $b\otimes b^{[n-1]}$ in the two coproducts
gives $c_n=c_1c_{n-1}$ for $n\geq2$, as required.
\end{proof}

\begin{lemma}\label{lem:all-normalization}
Put $s_0=1$ and $s_{i+1}=-s_i^p$. Under the identification of
\eqref{eq:small-cyclic} for $\TC$ modulo $v$ with
\eqref{eq:whole-ring}, the change of generators is
\begin{equation}\label{eq:all-normalization}
\begin{gathered}
 t^{[n]}\longmapsto b^{[n]},\qquad
 e\longmapsto e,\qquad F\longmapsto-f,\\
 Z_i\longmapsto s_i z_i-\delta_{m,2}\delta_{i,0}\,b e,\qquad
 C_i\longmapsto s_{i+1}c_i
       -\delta_{p,2}\delta_{m,2}\delta_{i,0}\,b e z_0 .
\end{gathered}
\end{equation}
The images on the right use the exterior generators $z_i$ of
\eqref{eq:whole-ring}. Extend on $F,C_i$ by the divided power
rule of \eqref{eq:cycles}.
\end{lemma}

\begin{proof}
We check the normalization of $Y_i$ before evaluating the first
vertex. First use an independent polynomial variable $x$ in
place of the equation $z^m$. The relevant map of pairs is
\[
\begin{tikzcd}
 \Sp[z,x]\arrow[r,"x\mapsto z^m"]\arrow[d,"x\mapsto0"']&
       \Sp[z]\arrow[d]\\
 \cO\arrow[r]&\cO/\omega^m .
\end{tikzcd}
\]
Both vertical maps take $z$ to $\omega$. On the left the same
relative calculation uses the regular sequence
$E_\omega(z),x$. The orientation is unchanged, the first
equation for $Y_0$ is $VY_0=x$, and $\delta(x)=0$. By the
proof of Lemma~\ref{comeuu} the reduction modulo $V$ is
$\cO[u_1]\pd{t_x}$, which is $p$-torsion free. The image of
$x\sigma_1$ there is $a t_x$ for some $a\in\cO$. Indeed it has polynomial
degree one in $x$ and motivic filtration degree one. Equivalently,
setting $x=0$ kills the possible $u_1$ term. By specialization
$z\mapsto0$, $\cO\to k$ and Lemma~\ref{lem:dp-normalization},
$a\equiv1\bmod\omega$.

Since $Y_i^p=-pY_{i+1}$ modulo $V$, we may now divide by $p$
inductively on this auxiliary chart. Sending $x$ to $z^m$
takes $t_x^{[b]}$ to $t_{z^m}^{[b]}$ by the base change of the
regular quotient $\Z[x]\to\Z$ along $x\mapsto z^m$, as in
Lemma~\ref{comeuu}. Thus on the original chart
\[
 Y_i\bmod V=s_i a^{p^i}y_i
 \qquad\text{in \eqref{eq:pd-presentation}}.
\]
The map of resolutions from \eqref{eq:cyclic-Tate} modulo $V$
to \eqref{eq:Tate-d} fixes $\widetilde e,\widetilde f$ and
multiplies $\widetilde z_i,\widetilde c_i$ respectively by
$s_i a^{p^i},s_{i+1}a^{p^{i+1}}$. For $\widetilde c_i$ this
follows from $s_i^p=-s_{i+1}$. After evaluating at the first
vertex the factors $a$ become $1$.

It remains to change from the tilded variables to
\eqref{eq:small-cyclic}. The order bound in \eqref{eq:Yi} gives
$B_i\in(v^{(m-1)p^i-1})$, and $B_0=H(z)z^{m-2}t$. Thus
$B_i\bmod v$ is zero except for $i=0$, $m=2$, when it is $b$.
The series $(A_i(z)-A_i(0))/z$ vanishes modulo $v$ since its
constant coefficient $A_i'(0)$ is divisible by $p$. Also
$Y_i$ vanishes modulo $v$. Hence the term $Y_i^{p-2}B_i$
survives only when $p=m=2$ and $i=0$. Substitution gives
\eqref{eq:all-normalization}.
\end{proof}

\subsection{The operators on the special fiber}
We use derived crystalline cohomology with $p$-completion
understood. For smooth $X/k$ the comparison of
\cite[Theorems 1.10 and 8.17]{BMS2} gives, in motivic filtration
degree $j$ and retaining all homological degrees $h$,
\[
\begin{aligned}
 \Gr^j\TC(X)[-2j]&\simeq\cN^{\geq j}R\Gamma_{\crys}(X/\wc)\,\sigma^j,\\
 \Gr^j\TP(X)[-2j]&\simeq R\Gamma_{\crys}(X/\wc)\,\sigma^j .
\end{aligned}
\]
Here $\cN$ is the Nygaard filtration, equal to the whole complex
for $j\leq0$. The canonical map is the inclusion and the cyclotomic
map is divided Frobenius. We may do the coefficient calculations
on complexes of sheaves before applying $R\Gamma$.

\begin{theorem}\label{thm:crystalline}
A smooth model over $\cO/\omega^m$, $m\geq2$, gives the following
operations, functorial in the model.
\begin{enumerate}
\item In motivic filtration degree $j\in\Z$ for $\TC$, the
projection to the single row $n>0$ with lower term in
homological degree $h=0$ gives the composite
$(\on{pr}_{t^{[n]}}\ctensor\id)_j\circ\rho_{\TC,j}$
\begin{equation}\label{eq:Nygaard-op}
\begin{gathered}
 \cN^{\geq j}R\Gamma_{\crys}(X/\wc)\\
 \longrightarrow\on{cofib}\!\left(\cN^{\geq j-n+1}R\Gamma_{\crys}(X/\wc)
       \xrightarrow{\ n\,\mathrm{incl}\ }
       \cN^{\geq j-n}R\Gamma_{\crys}(X/\wc)\right).
\end{gathered}
\end{equation}
\item For $\TP$ in motivic filtration degree $j=0$ put
$P_n=(\on{pr}_{z^{[n]}}\ctensor\id)_0\circ\rho_{\TP,0}$.
For $n>0$ this gives
\begin{equation}\label{eq:crys-op}
\begin{aligned}
 P_n&:R\Gamma_{\crys}(X/\wc)\longrightarrow R\Gamma_{\crys}(X/\wc)/n,\\
 \partial_nP_n&:R\Gamma_{\crys}(X/\wc)\longrightarrow R\Gamma_{\crys}(X/\wc)[1],
\end{aligned}
\end{equation}
where $/n$ denotes derived reduction and $\partial_n$ is the boundary
for multiplication by $n$. Hence there are endomorphisms of
crystalline cohomology with coefficients in $\wc/n$, and integral
operations
\[
 H^a_{\crys}(X/\wc)\longrightarrow H^{a+1}_{\crys}(X/\wc)[n].
\]
The symbol $[n]$ on the last group denotes $n$-torsion. The
coefficients $P_n$ vanish for $p\nmid n$. Their composition and
product rules are given by \eqref{eq:witt-delta} and the divided
power multiplication in \eqref{eq:periodic-basis}.
\item In motivic filtration degree $j=0$ the $\TP$ coaction with
coefficients in $\wc\widehat{\pd z}/(z)$ of homological degree
$h=0$ agrees after reduction modulo $p$ and divided Frobenius
with the de Rham coaction of Theorem~\ref{thm:operator}. More precisely, let
$\overline P_{pn}$ be the endomorphism of
$R\Gamma_{\crys}(X/\wc)/p$ adjoint to
\[
 R\Gamma_{\crys}(X/\wc)\xrightarrow{P_{pn}}
 R\Gamma_{\crys}(X/\wc)/(pn)\longrightarrow R\Gamma_{\crys}(X/\wc)/p .
\]
Under crystalline--de Rham comparison, for every $n\geq1$,
\begin{equation}\label{eq:all-reductions}
          \overline P_{pn}=(-1)^n D_n^{(1)} .
\end{equation}
In particular, on the $j$-th conjugate graded piece the
endomorphism induced by $P_p$ is
\begin{equation}\label{eq:Pp}
                   j\,\overline{p/\omega}^{\,p}\,(p-1)! .
\end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
In the descent isomorphisms of Proposition~\ref{prop:circle-interchange}
apply the canonical projections
\[
\begin{aligned}
 \mathcal K_{\TC}(z_0,\ldots,z_s)&\longrightarrow
        \pi_0\mathcal K_{\TC}(z_0,\ldots,z_s),\\
 \mathcal K_{\TP}(z_0,\ldots,z_s)&\longrightarrow
        \pi_0\mathcal K_{\TP}(z_0,\ldots,z_s).
\end{aligned}
\]
Here $\pi_0$ takes homological degree $h=0$ in each motivic
filtration degree $j$. These projections are compatible with
the maps in \eqref{eq:derived-diagonal} and with reversal.
The tensor product with the smooth complex remains derived.
In particular for $s=2$ we project the complex of all three
vertices to its zeroth homology before tensoring with the smooth
complex. Neither \eqref{eq:TC-zero} nor \eqref{eq:TP-zero} is
assumed flat over the corresponding base.

On each string give the zeroth homology of the resolution
the quotient filtration. Insertion and repetition of vertices
preserve the filtration and hence act on these quotients.
For one arrow the pair $e\,t^{[n-1]}\xrightarrow{nv}t^{[n]}$
of \eqref{eq:cyclic-pair} maps to the $n$-th summand of
\eqref{eq:TC-zero} by sending the source to zero and the target
to the residue class of $t^{[n]}$. It resolves
\eqref{eq:tor-coeff} shifted by motivic filtration degree $n$.
This resolution is
strict if the filtration on the source is shifted by $1+v_p(n)$
relative to the target, since the initial form of $nv$ in
\eqref{eq:circle-diffs} is injective. For $\TP$ in motivic
filtration degree $j=0$ the basis element $z^{[n]}$ in
\eqref{eq:periodic-basis} gives
multiplication by $n$ on $\wc$ with relative filtration $v_p(n)$.
On the original pairs the filtration on each upper basis vector
is the one from the resolution. Passing to the strict resolution
changes this filtration by a finite shift for fixed $n$. The
identity on the two generators therefore induces the same
map after tensoring and forgetting the filtration on the
completed complexes. Indeed the filtrations on corresponding
terms are cofinal, and completion is exact. Thus projection
to either pair followed by tensoring with the complete smooth
module gives the indicated two-term cofiber.
coefficient commutes with completion since, in any fixed motivic filtration degree,
the circle filtration of the omitted terms tends to infinity
with the cutoff in the divided power index.

The counit gives the identity for $n=0$. For $n>0$ in motivic
filtration degree $j$, multiplication by $v$ on the graded
Nygaard complex is the inclusion from step $j-n+1$ to step $j-n$.
This gives \eqref{eq:Nygaard-op}. For $\TP$ in filtration degree
$j=0$, projecting the arrows to homological degree $h=0$ gives
\begin{equation}\label{eq:periodic-coaction}
\begin{gathered}
 R\Gamma_{\crys}(X/\wc)\longrightarrow
 R\Gamma_{\crys}(X/\wc)\times\prod_{n\geq1}R\Gamma_{\crys}(X/\wc)/n,\\
 c\longmapsto (c,(P_n(c))_{n\geq1})
\end{gathered}
\end{equation}
in the derived category. The second line specifies the component
maps. By extension of scalars $P_n$ is adjoint to a $\wc/n$-linear
endomorphism of $R\Gamma_{\crys}(X/\wc)/n$. Composing $P_n$ with
the boundary gives the second map of \eqref{eq:crys-op}, whose
image is killed by $n$ by exactness of the coefficient triangle.

Both cyclic maps extend to completions by Lemma~\ref{lem:continuous}.
In motivic filtration degree $j$ the periodic coaction on $c\sigma^j$ is,
by \eqref{eq:cyclic-units},
$L^j\sigma^j$ times the coaction on $c$. Since $\can$ takes $t^{[n]}$
to $z^{[n]}\sigma^n$, the inclusion into $R\Gamma_{\crys}(X/\wc)/n$
takes \eqref{eq:Nygaard-op} to the coefficient of $z^{[n]}$ in
this coaction. To compute the other map, use $z=vt$ in the
torsion free chart \eqref{eq:one-end}. Since
$\phi^{h\mathbb T}(v)=p\sigma^{-1}$ and Frobenius sends $z$ to
$z^p$, we have
\[
 p\sigma^{-1}\phi^{h\mathbb T}(t)=z^p,\qquad
 \phi^{h\mathbb T}(t)=\frac{z^p}{p}\sigma.
\]
Applying this to $n!t^{[n]}=t^n$ gives
\begin{equation}\label{eq:divided-map}
 \phi^{h\mathbb T}(t^{[n]})
   =\frac{z^{pn}}{p^n n!}\sigma^n
   =\frac{(pn)!}{p^n n!}z^{[pn]}\sigma^n .
\end{equation}
The coefficient is a unit since $v_p((pn)!)=n+v_p(n!)$.
The formula survives evaluation of the right vertex. As
$\phi^{h\mathbb T}(v)=p\sigma^{-1}$, reduction modulo $p$
on the target factors through reduction modulo $v$ on the source.
The possible change of nullhomotopy in this reduction has a
factor of positive homological degree by
Lemma~\ref{lem:change-null}, so it disappears under the indicated
projection. The diagram of coactions becomes
\begin{equation}\label{eq:twisted-compare}
\begin{tikzcd}[column sep=large,row sep=large]
 \big(\Gr^j_{\ev}\THH(R)[-2j]\big)^{(1)}
 \arrow[r]\arrow[d,"\phi_j"']&
 \big(k[u_L]\pd b\Ltensor_{\eta_L,k[u]}
         \Gr^\bullet_{\ev}\THH(R)[-2\bullet]\big)_j^{(1)}
         \arrow[d,"\phi^{h\mathbb T}"]\\
 R\Gamma_{\crys}(X/\wc)/p \arrow[r]&
 \displaystyle\prod_{n\geq0}
        \big(R\Gamma_{\crys}(X/\wc)/p\big)\,z^{[pn]}\sigma^j .
\end{tikzcd}
\end{equation}
Here $X=\Spec R$. Both horizontal arrows are coactions in motivic
filtration degree $j$ with arrow coefficients of homological
degree $h=0$. We have written the lower right corner in the
completed basis over the left unit. Reduction of the ordinary
coefficient ring modulo $p$ retains just the indices divisible
by $p$ by \eqref{eq:periodic-basis}. The right vertical arrow is
induced by the cyclotomic map on both factors followed by
projection to ordinary coefficients after derived reduction.
The top row uses the identification of reduction modulo $v$
with the $\THH$ diagram from \eqref{eq:circle-gr}. The left
vertical arrow $\phi_j$ is the linearized divided Frobenius of
\eqref{eq:conj} followed by inclusion of the $j$-th conjugate
step and crystalline--de Rham comparison.

We compare coefficients in this diagram. By
Lemma~\ref{lem:dp-normalization} we may use $t^{[n]}$ as the
negative cyclic lift of $b^{[n]}$. Since $u_L$ goes to $\sigma$,
\eqref{eq:divided-map} gives the following map on arrow coefficients
in filtration degree $j=0$ and homological degree $h=0$
\[
 \frac{b^{[n]}}{u_L^n}\longmapsto
   \overline{\frac{(pn)!}{p^n n!}}\,z^{[pn]}
       =(-1)^n z^{[pn]} .
\]
Indeed cancellation of the multiples of $p$ in $(pn)!$ leaves
$n$ blocks whose products modulo $p$ are each $(p-1)!=-1$.
In particular the first coordinate goes to $X_0=(p-1)!\,z^{[p]}$.
On the source of the coaction one divides a section of filtration
degree $j$ by $u^j$. Its denominator on the target is therefore
$u_R^j=u_L^j(1-\overline{p/\omega}\,x)^j$. Under divided Frobenius this
becomes $\sigma^j L^j$, precisely the factor in the periodic
coaction on $c\sigma^j$. Cancelling it gives the periodic
coaction on $c$ in filtration degree $j=0$.

Taking the union over the conjugate steps on the left, we now
project to $z^{[pn]}$ on the right. This is the composite
of the component $P_{pn}$ of \eqref{eq:periodic-coaction} with
reduction from coefficients modulo $pn$ to coefficients modulo
$p$. Its adjoint is
$\overline P_{pn}$, giving \eqref{eq:all-reductions}. This
argument compares one coefficient at a time and requires no
interchange of a union with the completed product. By
\eqref{eq:normalization} we have
\[
 \overline{\phi\!\left(\frac{pE_\omega'(0)}{E_\omega(0)}\right)}
     =-\overline{p/\omega}^{\,p}.
\]
Thus the character on the $j$-th conjugate graded piece becomes
$(1-\overline{p/\omega}^{\,p}X_0)^{-j}$. Its coefficient of
$z^{[p]}$ is \eqref{eq:Pp}.
\end{proof}

\subsection{Composition and products with finite coefficients}
We make the rules in Theorem~\ref{thm:crystalline} explicit.
At index zero use the coefficient ring $\wc$ and $P_0=\id$.
If $N>0$ divides $r>0$, denote by $(P_r)_{/N}$ the endomorphism of
$R\Gamma_{\crys}(X/\wc)/N$ adjoint to
\[
 R\Gamma_{\crys}(X/\wc)\xrightarrow{P_r}
 R\Gamma_{\crys}(X/\wc)/r\longrightarrow R\Gamma_{\crys}(X/\wc)/N.
\]
Thus $(P_{pn})_{/p}=\overline P_{pn}$.

\begin{proposition}\label{prop:coefficients}
Let $r,s>0$ and $N=\gcd(r,s)$. Write $a^n_{r,s}\in\wc/N$ for
the coefficient of $z^{[r]}\otimes z^{[s]}$ in
$\Delta_{\TP}(z^{[n]})$, calculated by \eqref{eq:witt-delta}.
Then $na^n_{r,s}=0$. As maps from $R\Gamma_{\crys}(X/\wc)$ to
$R\Gamma_{\crys}(X/\wc)/N$ we have
\begin{equation}\label{eq:compose-coefficients}
 (P_s)_{/N}(P_r)_{/N}\circ\on{red}_N
    =\sum_{n=1}^{r+s} \big(1\otimes a^n_{r,s}\big)\circ P_n.
\end{equation}
Here $\on{red}_N$ is reduction. On the right we tensor the
identity of $R\Gamma_{\crys}(X/\wc)$ with the coefficient map
$\wc/n\to\wc/N$ taking $1$ to $a^n_{r,s}$. Explicitly, for
$r=pi$ and $s=pj$ the only possible nonzero
coefficients are
\begin{equation}\label{eq:composition-explicit}
  a^{p(i+j-l)}_{pi,pj}=
   \left(-\phi\!\left(\frac{pE_\omega'(0)}{E_\omega(0)}\right)\right)^l
             l!\binom il\binom jl,\qquad
                  0\leq l\leq\min(i,j).
\end{equation}
In particular
\[
 (\overline P_p)^2
       =\overline P_{2p}+\overline{p/\omega}^{\,p}\,\overline P_p.
\]
For $n>0$ the product rule is
\begin{equation}\label{eq:product-coefficients}
 P_n(cc')=\sum_{r+s=n}\binom nr P_r(c)P_s(c').
\end{equation}
Each summand uses multiplication on $R\Gamma_{\crys}(X/\wc)$ and the coefficient map
\[
  (\wc/r)\Ltensor_{\wc}(\wc/s)\longrightarrow
        \wc/\gcd(r,s)\xrightarrow{\ 1\mapsto\binom nr\ }\wc/n .
\]
\end{proposition}
\begin{proof}
In motivic filtration degree $j=0$ and homological degree $h=0$
for $\TP$, the coproduct takes values in
\[
  \wc\widehat{\pd{z,z'}}/(z,z'),\qquad
  z^{[r]}\otimes z^{[s]}\longleftrightarrow z^{[r]}(z')^{[s]} .
\]
The coefficient of this monomial lies in $\wc/(r,s)$, since
multiplication by $z$ and $z'$ contributes the factors $r$ and
$s$, respectively. This also follows
by the change from first-vertex to consecutive coordinates in
\eqref{eq:TC-recursion}, with $v$ invertible. More directly the
two copies of the Witt coordinate presentation have separate
relations. The coefficient maps of the derived composition are
calculated by projecting to this ordinary ring. Since
$n z^{[n]}=0$ for $n>0$, we have $na^n_{r,s}=0$.
The coproduct preserves the filtration by total divided power
index. Indeed in the free $\delta$-polynomials give $X_i$
degree $p^{i+1}$. Applying $\delta$ multiplies a positive
lower degree bound by $p$, by $\phi(X_i)=X_i^p+pX_{i+1}$.
Use the base $p$ expansion for the divided powers with index
divisible by $p$. This proves the bound $n\leq r+s$.

Project the coassociativity identity to
$z^{[r]}\otimes z^{[s]}$. Iterating the coaction uses the map
from the derived tensor of the two coefficient modules to
$\wc/\gcd(r,s)$. Hence on this side we first reduce the two
endomorphisms to this ring and compose them. Applying the coproduct
$\Delta_{\TP}$ to the arrow factor gives the right side of
\eqref{eq:compose-coefficients}. Interchanging $r,s$ leaves
this side unchanged since \eqref{eq:witt-law} is commutative.

To compute the coefficient, expand $(1+\phi(pE_\omega'(0)/E_\omega(0))T)^j$
in \eqref{eq:W-dp}. The contribution of the $l$-th power to
$T^{[i]}S^{[j]}$ comes from index $i+j-l$. Its coefficient is
$\phi(pE_\omega'(0)/E_\omega(0))^l\binom jl\,l!\binom il$.
By \eqref{eq:witt-scaling} we must multiply this by
$\alpha_i\alpha_j/\alpha_{i+j-l}$. For $l=0$ the factor may be
omitted as in Corollary~\ref{cor:witt-binomial}. For $l>0$,
$l!\binom il\binom jl$ is divisible by both $i$ and $j$.
Thus modulo $p\gcd(i,j)$ it suffices to know the factor modulo
$p$, where it is $(-1)^l$. This proves
\eqref{eq:composition-explicit}. The case $i=j=1$ agrees with
\eqref{eq:all-reductions} and \eqref{eq:distribution}.
Finally multiplication of divided powers gives
\eqref{eq:product-coefficients}. The second coefficient map
there is well defined, since both $r\binom nr$ and
$s\binom nr$ are divisible by $n$. The formulas are equalities
of maps of complexes, with the notation on elements in
\eqref{eq:product-coefficients} denoting the two maps out of
$R\Gamma_{\crys}(X/\wc)\Ltensor_{\wc} R\Gamma_{\crys}(X/\wc)$.
\end{proof}

\subsection{The operations in all positive homological degrees}
We retain the full descent isomorphism of
Proposition~\ref{prop:circle-interchange}. Denote by $\rho_{\TC,j}$
the following composite in motivic filtration degree $j$
\begin{equation}\label{eq:higher-N-coaction}
\begin{tikzcd}[row sep=large]
 \Gr^j\TC(R)[-2j]\arrow[d,"1\otimes(-)"]\\
 \left(\mathcal K_{\TC}(z_0,z_1)\ctensor_{\eta_R,\TC_*(k)}
                 \Gr^\bullet\TC(R)[-2\bullet]\right)_j
                 \arrow[d,"\sim"]\\
 \left(\mathcal K_{\TC}(z_0,z_1)\ctensor_{\eta_L,\TC_*(k)}
                 \Gr^\bullet\TC(R)[-2\bullet]\right)_j .
\end{tikzcd}
\end{equation}
Denote by $\rho_{\TP,j}$ the analogous composite for $\TP$,
using the periodic base changes and the periodic smooth complex.
We use the same symbols after derived global sections. The
projection $\on{pr}_{\gamma_I}$ of the introduction keeps the
two terms in \eqref{eq:cyclic-pair} and kills all other pairs
and the unit. It acts on the first factor of the \emph{last}
term of \eqref{eq:higher-N-coaction}. This specifies a map
of complexes even when taking homology fails to commute with
the tensor product.

\begin{corollary}\label{cor:higher-crys}
Fix a list in \eqref{eq:cyclic-rows} and $I$ avoiding $*$, of
motivic filtration degree $j_I$ and positive homological degree
$h_I$. In motivic filtration degree $j$ consider
\[
  (\on{pr}_{\gamma_I}\ctensor\id)_j\circ\rho_{\TC,j},\qquad
  (\on{pr}_{\gamma_I}\ctensor\id)_j\circ\rho_{\TP,j}.
\]
\begin{enumerate}
\item If $r>0$ or $p\nmid n$, the map for $\TC$ factors as
\begin{equation}\label{eq:higher-v}
\begin{gathered}
 \cN^{\geq j}R\Gamma_{\crys}(X/\wc)
       \longrightarrow \Gr_{\cN}^j R\Gamma_{\crys}(X/\wc)\\
 \longrightarrow
       \big(\Gr_{\cN}^{j-j_I}R\Gamma_{\crys}(X/\wc)\big)[h_I].
\end{gathered}
\end{equation}
The second map is
$(\on{pr}_{M_I}\otimes\id)_j\circ\rho_{\mathfrak X}$,
where we use the $\THH$ coaction in filtration degree $j$
and the monomial basis of \eqref{eq:small-cyclic} modulo $v$.
There is no corresponding periodic summand.
\item If $r=0$ and $p\mid n$, the canonical map gives a
commutative square
\begin{equation}\label{eq:higher-p}
\begin{tikzcd}[column sep=large]
 \cN^{\geq j}R\Gamma_{\crys}(X/\wc) \arrow[r]\arrow[d]&
 \big(\cN^{\geq j-j_I}R\Gamma_{\crys}(X/\wc)/p\big)[h_I]\arrow[d]\\
 R\Gamma_{\crys}(X/\wc)\arrow[r]&
                           \big(R\Gamma_{\crys}(X/\wc)/p\big)[h_I].
\end{tikzcd}
\end{equation}
The adjoints of the two horizontal maps under reduction
modulo $p$ are, respectively,
\[
  (\on{pr}_{M_I}\ctensor\id)_j\circ(\rho_{\TC,j}/p),
  \qquad
  (\on{pr}_{M_I}\ctensor\id)_j\circ(\rho_{\TP,j}/p).
\]
Here $\on{pr}_{M_I}$ sends $M_I$ to $1$ and every other
monomial of the resolution to zero. In the bottom row use
$\sigma^j$ on the source and $\sigma^{j-j_I}$ on the target.
For $j\leq0$ both vertical maps are equivalences. The lower
map induces operations
\[
 H^a_{\dR}(X/k)\longrightarrow H^{a+h_I}_{\dR}(X/k),\qquad
 H^a_{\crys}(X/\wc)\longrightarrow H^{a+h_I+1}_{\crys}(X/\wc)[p].
\]
\end{enumerate}
Together with the identity and the coefficients of
Theorem~\ref{thm:crystalline}, these give all the components
of the two coactions in the left module decomposition
\eqref{eq:cyclic-pair}.
\end{corollary}

\begin{proof}
We first describe the projection without any flatness hypothesis
on the smooth module. In the basis of \eqref{eq:cyclic-pair}
keep $\gamma_I$ and $(-1)^{\epsilon_I}M_{I\cup\{*\}}$ and send
all other pairs to zero. This is a projection of complexes of
left modules, continuous for the circle filtration. Tensoring
the retained pair with the smooth module gives, in total
motivic filtration degree $j$, the complex
\begin{equation}\label{eq:whole-pair-target}
\begin{gathered}
 \on{cofib}\!\left(
 \cN^{\geq j-j_I-\deg(a_*)}R\Gamma_{\crys}(X/\wc)
 \xrightarrow{\ a_*\ }
 \cN^{\geq j-j_I}R\Gamma_{\crys}(X/\wc)\right)[h_I]
\end{gathered}
\end{equation}
for $\TC$. The shift is the homological degree $h_I$ of the
lower generator. For the usual differential on a shifted cone
one identifies the upper generator with the upper term of the
cone multiplied by $(-1)^{h_I}$. For $\TP$ the two Nygaard
steps in \eqref{eq:whole-pair-target} are replaced by the whole
crystalline complex, with the indicated powers of $\sigma$.
A pair is finite free before taking the differential, so its
tensor product with the complete smooth module is already complete.

If $a_*$ is $v$ or $nv$ with $p\nmid n$, the map in
\eqref{eq:whole-pair-target} is the Nygaard inclusion times
a unit. Its cofiber is the stated graded piece, using the
identity on the lower term. The periodic map is invertible.
Otherwise $a_*=p$ by \eqref{eq:higher-coefficients}, and the
cofiber is derived reduction modulo $p$. The change of basis
commutes with $\can$ by Proposition~\ref{prop:cyclic-all}, giving
\eqref{eq:higher-p}. If $j\leq0$ then $j-j_I\leq0$ as well.

To verify the coefficient prescription, first on the free
resolution send $M_I$ to $1$ modulo $a_*$ and all other
monomials to zero, with the prescribed shifts. This is a chain
map since all entries of the differential in the list are
divisible by $a_*$. By triangularity it takes $\gamma_I$ to
$1$ and every other lower generator to zero. It is the previous
projection followed by the free resolution of the quotient.
Thus it may be applied to the coaction after derived reduction.
For $p$ the two scalar actions agree. For $v$ the right action
is multiplication by $H(z)^{-1}v$ by \eqref{eq:units-before}.
Hence reduction at the left also gives reduction at the right.
By \eqref{eq:circle-gr} this is precisely the $\THH$ diagram.
In particular \eqref{eq:higher-v} uses the original monomial
$M_I$, even when $\gamma_I$ has several terms.

By extension of scalars the bottom map of \eqref{eq:higher-p}
is adjoint to a degree $h_I$ endomorphism with $k$-coefficients.
Crystalline--de Rham comparison gives the first operation on
cohomology. Composing the bottom map with the boundary for
multiplication by $p$ gives the second, whose image is killed
by $p$. The same boundary applied in the top row has target
the integral Nygaard step shifted by $h_I+1$.

Finally, these coefficient projections can be taken locally
before derived global sections. In fixed motivic filtration
degree $j$ and circle graded degree $l$, \eqref{eq:circle-gr}
uses the $\THH$ calculation in filtration degree $j+l$.
Locally on a smooth affine of dimension $d$, the conjugate
steps of the smooth complex have cohomology only in degrees
$0,\ldots,d$ by \eqref{eq:conj}. Thus in each total homological
degree only finitely many resolution degrees contribute.
The finiteness in the proof of Proposition~\ref{prop:cyclic-all}
now applies. Taking the limit over the circle quotients gives
the asserted decomposition, and derived global sections preserve
products.
\end{proof}

For example the row $r=a>0$ by itself gives
\eqref{eq:higher-v} with motivic filtration degree $j_I=1$
and homological degree $h_I=2a-1$. The row $r_i=a>0$ by
itself gives \eqref{eq:higher-p} with $j_I=ap^{i+1}$ and
$h_I=2a-1$. For the mixed class \eqref{eq:even-cycle} the
coefficient to take modulo $p$ is that of
$e\,t^{[p-1]}Z_{i+1}C_i^{[a-1]}$. Its periodic operation has
cohomological degree $2a$ with $k$-coefficients and the
integral boundary has degree $2a+1$. Thus both parities occur.
The vanishing for models which lift further is proved in
Proposition~\ref{prop:longer-lift}.

\subsection{Divided Frobenius in all homological degrees}
The comparison of \eqref{eq:all-reductions} extends to the
higher coefficients of \eqref{eq:higher-p}. The first step is to
lift the cyclotomic map to the resolutions. Here $\phi$ on
power series acts by Witt Frobenius and $z\mapsto z^p$.

\begin{lemma}\label{lem:lift-cyclotomic}
At each vertex $\phi^{h\mathbb T}$ from $\TC$ to $\TP$ is
given on coefficients by
\begin{equation}\label{eq:frob-vertex}
 z\longmapsto z^p,\qquad U\longmapsto V^{-1},\qquad
 V\longmapsto\phi(UV)V,\qquad
 Y_i\longmapsto\ell_i(z)V^{(p-1)p^i}Y_{i+1}.
\end{equation}
In \eqref{eq:cyclic-Tate} a lift is given by
\begin{equation}\label{eq:frob-tate}
\begin{aligned}
 \widetilde e&\longmapsto z^{p-1}\widetilde e,&
 \widetilde z_i&\longmapsto
        \ell_i(z)V^{(p-1)p^i}\widetilde z_{i+1},\\
 \widetilde f&\longmapsto z^{m(p-1)}\widetilde f+V^p\widetilde c_0,&
 \widetilde c_i&\longmapsto
        \ell_i(z)^p V^{(p-1)p^{i+1}}\widetilde c_{i+1}.
\end{aligned}
\end{equation}
The formulas extend by divided powers and commute with insertion,
repetition and permutation of vertices.
\end{lemma}

\begin{proof}
The first three formulas of \eqref{eq:frob-vertex} follow from
\eqref{eq:cyclic-rings}. The last one is
\cite[Lemma 3.26(1)]{AKNfinite} applied to $z^m$, since
$\delta(z^m)=0$. Indeed the divided Frobenius of $f_i$ is
$\ell_i f_{i+1}$, and
$f_{i+1}\sigma_1^{p^i}=V^{(p-1)p^i}Y_{i+1}$.
The recursion preceding \eqref{eq:cyclic-presentation} gives
\begin{equation}\label{eq:A-identities}
 A_0=-\ell_0\phi(UV),\qquad
 \phi(A_i)\ell_{i+1}=\ell_i^p A_{i+1}.
\end{equation}
For the second identity write
\[
 \phi(A_i)=p\big(1-\delta((UV)^{p^{i+1}}\ell_i)\big)
                     -(UV)^{p^{i+2}}\ell_i^p
\]
and multiply by $\ell_{i+1}$. The first two differentials in
\eqref{eq:frob-tate} are immediate. For the third we obtain
\[
\begin{aligned}
 \partial\big(z^{m(p-1)}\widetilde f+V^p\widetilde c_0\big)
 &=z^{mp-1}\widetilde e+V^p A_0\widetilde z_1
    +V\big((VY_0)^{p-1}-z^{m(p-1)}\big)\widetilde z_0\\
 &=z^{mp-1}\widetilde e-\phi(UV)\ell_0 V^p\widetilde z_1.
\end{aligned}
\]
This is the image of $\partial\widetilde f$. The image of
$\partial\widetilde c_i$ is
\[
 V^{(p-1)p^{i+1}}\!
 \left(\phi(A_i)\ell_{i+1}\widetilde z_{i+2}
                 +\ell_i^p Y_{i+1}^{p-1}\widetilde z_{i+1}\right),
\]
which is the required differential by \eqref{eq:A-identities}.
The map respects the augmentations, hence computes the induced
map of derived tensors. Each formula uses only the indicated
vertex and is continuous by Lemma~\ref{lem:continuous}.
\end{proof}

The lemma also computes the integral map on
\eqref{eq:intro-cyclic-all}. Expand \eqref{eq:cyclic-cycle} in
the tilded generators by Proposition~\ref{prop:cyclic-Tate},
apply \eqref{eq:divided-map} and \eqref{eq:frob-tate}, and
substitute $V=H(z)^{-1}\sigma^{-1}$ at the remaining vertex.
Use the coefficient rule of Proposition~\ref{prop:cyclic-all}
in the result. For positive homological degree the following
simplification computes the answer entirely over $k$.

\begin{proposition}\label{prop:all-frobenius}
Take the periodic complex in \eqref{eq:small-cyclic} and reduce
it in the derived sense modulo $p$. Its homology, in motivic
filtration degree zero and all homological degrees, has the
following basis. Take products of
\begin{equation}\label{eq:periodic-mod-p-basis}
 z^{[pa]}\ (a\geq0),\qquad
 z^{p-1}e,\qquad
 \frac{Z_{i+1}}{\sigma^{p^{i+1}}},\qquad
 \frac{C_i^{[b]}}{\sigma^{bp^{i+1}}}\ (i\geq0,\ b\geq0).
\end{equation}
Use one choice of $a$, exterior exponents on the two types of
odd generators, and one divided power index for each $C_i$,
of finite support. Complete by taking products over the basis
in each homological degree. Multiplication is exterior and
divided power multiplication, with
$z^{[pa]}z^{[pb]}=\binom{a+b}{a}z^{[p(a+b)]}$ over $k$.
Other motivic filtration degrees $j$ are obtained by multiplying
by $\sigma^j$.

On the negative cyclic side reduce modulo $v$, invert $u=u_L$
and take motivic filtration degree zero. After the scalar twist
$^{(1)}$, divided Frobenius takes the following values on the
generators, written before scalar extension on the left.
\begin{equation}\label{eq:frob-all}
\begin{aligned}
 \frac{t^{[a]}}{u^a}&\longmapsto (-1)^a z^{[pa]},
     & e&\longmapsto z^{p-1}e,\\
 \frac{Z_i}{u^{p^i}}&\longmapsto
      -L^{p^i}\frac{Z_{i+1}}{\sigma^{p^{i+1}}},
     &\frac{C_i}{u^{p^{i+1}}}&\longmapsto
      -\frac{C_{i+1}}{\sigma^{p^{i+2}}},\\
 F&\longmapsto
 -\frac{C_0-\overline{p/\omega}^{\,p}z^{p-1}e Z_1}{\sigma^p}.
\end{aligned}
\end{equation}
Here $L$ is reduced modulo $p$. Use divided power expansion
for $F,C_i$. These formulas induce an isomorphism after
completion on the left in the motivic filtration degrees of the
numerators, for each homological degree. The comparison of
the two coproducts requires the change of initial vertex in
Lemma~\ref{lem:change-null}.
\end{proposition}

\begin{proof}
All terms of \eqref{eq:small-cyclic} for $\TP$ are $p$-torsion
free, so we can reduce the complex term by term. First discard
the contractible pairs $F^{[r]}\to Z_0F^{[r-1]}$ for $r>0$ by
the quotient which kills $Z_0$ and all positive divided powers
of $F$. The remaining nonzero differentials modulo $p$ are
\[
          \partial(e z^{[n-1]})=n z^{[n]}\quad (n\geq1).
\]
For $p\nmid n$ these pairs are contractible. For $n=pa>0$
both terms survive, and
\[
 z^{p-1}e\,z^{[p(a-1)]}=(p-1)!\,e z^{[pa-1]}\pmod p .
\]
Indeed $\binom{pa-1}{p-1}\equiv1\bmod p$. Similarly
$\binom{p(a+b)}{pa}\equiv\binom{a+b}a\bmod p$ by expanding
$(1+X)^{p(a+b)}$. This proves the assertion about the algebra.
In particular the factor $z^{p-1}e$ comes from a kernel in
the reduced resolution. It does not occur in the ordinary
reduction of the integral homology in homological degree one.

The map to this complex factors through reduction modulo $v$
since $\phi^{h\mathbb T}(v)=p\sigma^{-1}$. On $t^{[a]}$ use
\eqref{eq:divided-map}, and on $e$ use \eqref{eq:frob-tate}.
Before reducing, the image of $Z_i$ is exactly
$\ell_i V^{(p-1)p^i} Z_{i+1}$. Indeed
\[
 z^p\phi^{h\mathbb T}(B_i)=
       \ell_i V^{(p-1)p^i}z B_{i+1},
\]
and $z$ is regular before reduction. In the periodic chart
$V=H(z)^{-1}\sigma^{-1}$. Modulo $p$ we have $H(z)^p=1$,
since each positive divided power has $p$-th power zero.
Moreover $H(z)$ represents $L$ modulo $z$ and
$\ell_i(0)\equiv-1\bmod p$ by the recursion. Since
$z=\partial e$, this proves the formula for $Z_i$.

We detail the correction terms for $C_i$. Apply
\eqref{eq:frob-tate} to the expression for $(A_i(0)/p)C_i$
in the proof of Proposition~\ref{prop:cyclic-Tate}.
The terms involving $Z_{i+1}$ cancel because
\[
 z^{p-1}\phi^{h\mathbb T}(Y_i^{p-2}B_i)\,
                  \ell_i V^{(p-1)p^i}
   =\ell_i^p V^{(p-1)p^{i+1}} Y_{i+1}^{p-2} B_{i+1}.
\]
For the terms involving $Z_{i+2}$ use \eqref{eq:A-identities}.
The result before reduction is
\begin{equation}\label{eq:frob-C}
\begin{aligned}
 \phi^{h\mathbb T}\!\left(\frac{A_i(0)}p C_i\right)
 = V^{(p-1)p^{i+1}}\bigg(
 &\ell_i^p\frac{A_{i+1}(0)}p\, C_{i+1}\\
 &+\frac{\ell_{i+1}\phi(A_i(0))-\ell_i^p A_{i+1}(0)}z
                         \,e Z_{i+2}\bigg).
\end{aligned}
\end{equation}
The numerator of the last fraction is in $p\wc[[z]]$ and its
constant term vanishes. Hence the quotient is still divisible
by $p$. Since $A_i(0)/p\equiv1\bmod p$, this gives the formula
for $C_i$ in homology.

Finally $\phi^{h\mathbb T}(H(z))\equiv1\bmod p$, as the
coefficient $(pa)!/a!$ in the image of $z^{[a]}$ is divisible
by $p$ for $a>0$. Also $z^{m(p-1)}=0$ modulo $p$ in the
divided power algebra. Therefore $F=-H(z)\widetilde f$ maps,
after discarding the pair containing $Z_0$, to
\[
 -\sigma^{-p}\left(C_0+
       \frac{A_0(z)-A_0(0)}z\,eZ_1\right)\pmod p .
\]
The series in the coefficient of $eZ_1$ must be divided by $z$
\emph{before} reduction. In $\wc[[z]]/(p,z^p)$ it is
\[
 -\ell_0(0)\left(\frac{pE_\omega'(0)}{E_\omega(0)}\right)^p
        z^{p-1}=-\overline{p/\omega}^{\,p}z^{p-1}.
\]
This follows by expanding $A_0(z)=p-\ell_0(z)(UV)^p$ and
using \eqref{eq:normalization}. Higher terms die in the
divided power algebra modulo $p$. This proves the last formula
of \eqref{eq:frob-all}. All the substitutions above extend to
divided powers, since the correction term is a product of two
exterior generators times a scalar.

To invert \eqref{eq:frob-all}, first recover the divided powers
$z^{[pa]}$ and $z^{p-1}e$, then the exterior generators with
index at least one, since $L$ is a unit. The last line gives
$C_0/\sigma^p$ and its divided powers by subtraction of the
exterior term. The remaining divided powers are obtained from
the $C_i$ on the left. These substitutions and their inverses
are continuous. Indeed in fixed homological degree there are
boundedly many exterior and $F,C_i$ factors counted with
multiplicity. Apart from factors of bounded weight and powers
of the unit $L$, the weights of the numerators are multiplied
by $p$. Both $L$ and $L^{-1}$ are polynomials modulo $p$.
This proves the completed isomorphism.

The same calculation applies to each of the remaining vertices
in \eqref{eq:two-copies}. For the middle coface this gives the
substitution in \eqref{eq:all-middle-faces}. The change to
consecutive vertices after reduction is computed below.
\end{proof}

\subsubsection{The integral classes inside the reduction modulo $p$}
We use $\beta$ for the mod $p$ Bockstein, namely the boundary
for multiplication by $p$ followed by reduction modulo $p$.
It lowers homological degree by one. Our sign convention sends
a class with lift $x$ satisfying $\partial x=p y$ to $[y\bmod p]$.
Thus in \eqref{eq:periodic-mod-p-basis} we have
\begin{equation}\label{eq:periodic-bockstein}
\begin{aligned}
 \beta(z^{[pa]})&=0,&
 \beta(z^{p-1}e)&=(p-1)!\,z^{[p]},\\
 \beta(Z_{i+1})&=0,&
 \beta(C_i^{[b]})&=Z_{i+1}C_i^{[b-1]}\quad(b>0).
\end{aligned}
\end{equation}
Also $\beta(\sigma)=0$. These formulas and the graded Leibniz
rule follow by lifting each monomial integrally and using
\eqref{eq:small-cyclic}. In particular $\beta^2=0$.

There is a second description of the entire positive part of
\eqref{eq:intro-TP-all}. For each motivic filtration degree $j$
and homological degree $h>0$, reduction identifies it with
\begin{equation}\label{eq:image-bockstein}
 \on{im}\!\left(
 \pi_{h+1}\big(\mathcal K_{\TP}(z_0,z_1)/p\big)_j
 \xrightarrow{\ \beta\ }
 \pi_h\big(\mathcal K_{\TP}(z_0,z_1)/p\big)_j\right).
\end{equation}
Indeed multiplication by $p$ on the integral group is zero
by \eqref{eq:higher-coefficients}. Hence reduction is injective
and the preceding integral boundary is surjective. This proves
\eqref{eq:image-bockstein}, with multiplication inherited from
\eqref{eq:periodic-mod-p-basis}. Homological degree zero acts
on this image by its reduction modulo $p$. For instance
\eqref{eq:even-cycle} reduces, up to sign, to the Bockstein
of $e\,t^{[p-1]} C_i^{[a]}$. In homological degree one it is
important to take the image. The class $e z^{[p^2-1]}$ has
zero mod $p$ Bockstein, but its integral boundary
$p z^{[p^2]}$ is nonzero in \eqref{eq:periodic-basis}.

\subsubsection{The Bockstein term for the other initial vertex}
Write $\Psi$ for the isomorphism of graded algebras
\eqref{eq:frob-all}, using \eqref{eq:all-normalization} to
express the source in the generators of
Section~\ref{subsec:higher-dr}. It uses the \emph{first} vertex
to pass from reduction modulo $v$ to reduction modulo $p$.
For the inclusion of the second factor in
\eqref{eq:initial-face} we must compare two maps of resolutions.

\begin{lemma}\label{lem:change-null}
Let $d^0$ denote insertion of the initial vertex. Use the
Frobenius twist on the $\THH$ side and normalize to motivic
filtration degree zero. In all homological degrees the two
maps satisfy
\begin{equation}\label{eq:change-null}
 \Psi(d^0 y)
  =d^0(\Psi y)-\overline{p/\omega}^{\,p}
                 (z^{p-1}e)\,d^0(\beta\Psi y).
\end{equation}
On the left $\Psi$ acts on all the copies at the common
initial vertex, as in \eqref{eq:two-copies}. On the right
$z^{p-1}e$ belongs to the first copy. The same formula holds
on cohomology for the insertion from the smooth module to the
coaction target, with $\beta$ there the mod $p$ Bockstein of
the crystalline complex.
\end{lemma}

\begin{proof}
In this proof $z_i$ denotes the variable of vertex $i$. Work
before augmenting any vertex. At vertex $i$ the negative cyclic
parameter is $V_i=\sigma_i^{-1}$ and
$U_iV_i=pE_\omega(z_i)/E_\omega(0)$. Resolve reduction modulo
$V_i$ by an exterior generator $\theta_i$ with
$\partial\theta_i=V_i$, and reduction modulo $p$ by an exterior
generator $\tau$ with $\partial\tau=p$. Both generators have
homological degree one. Their motivic filtration degrees are
$-1$ and $0$ respectively. The map extending \eqref{eq:frob-tate}
is
\begin{equation}\label{eq:frob-null}
 \theta_i\longmapsto
 V_i\left(\tau+\frac{\phi(U_iV_i)-p}{z_i}\,\widetilde e_i\right).
\end{equation}
The quotient is a power series since $U_iV_i$ has constant
term $p$. Differentiating gives $\phi(U_iV_i)V_i$, precisely
the image of $V_i$. After augmentation at $i$ the formula becomes
$\theta_i\mapsto\sigma^{-1}\tau$. Thus it induces $\Psi$ when
$i$ is the initial vertex.

Consider now the two paths in the diagram
\begin{equation}\label{eq:two-nulls}
\begin{tikzcd}[column sep=large,row sep=large]
 \mathcal K_{\TC}(z_1,z_2)\otimes\Lambda(\theta_1)
 \arrow[r,"d^0"]\arrow[d,"\eqref{eq:frob-null}"']&
 \mathcal K_{\TC}(z_0,z_1,z_2)\otimes\Lambda(\theta_0)
 \arrow[d,"\eqref{eq:frob-null}"]\\
 \mathcal K_{\TP}(z_1,z_2)\otimes\Lambda(\tau)
 \arrow[r,"d^0"']&
 \mathcal K_{\TP}(z_0,z_1,z_2)\otimes\Lambda(\tau).
\end{tikzcd}
\end{equation}
The top map sends $\theta_1$ to
$H(z_0,z_1)^{-1}\theta_0$, since $V_1=H(z_0,z_1)^{-1}V_0$.
This computes the usual insertion modulo $V$ by projecting the
exterior resolutions to their quotients. The bottom map fixes
$\tau$. The two paths agree on the original complexes, by
Lemma~\ref{lem:lift-cyclotomic}.

To compute the difference write a cycle in the upper left corner
as $x-\theta_1 x'$. Thus $\partial x=V_1 x'$ and
$\partial x'=0$. In the lower right corner augment at $z_0$
and project the resolution of $p$ to its quotient. The top path
sends $\theta_1$ to zero, and the bottom path sends it to
$V_1(\phi(U_1V_1)-p)\widetilde e_1/z_1$. Consequently the top
path minus the bottom path on this cycle is
\[
 \frac{\phi(U_1V_1)-p}{z_1}\,\widetilde e_1
             \cdot V_1\phi^{h\mathbb T}(x') .
\]
The second factor represents $d^0(\beta\Psi y)$. Indeed in the
lower left corner an integral lift after setting $\tau=0$ is
\[
 \phi^{h\mathbb T}(x)-
       V_1\frac{\phi(U_1V_1)-p}{z_1}
                     \widetilde e_1\,\phi^{h\mathbb T}(x'),
\]
and its differential is $pV_1\phi^{h\mathbb T}(x')$.
In the first factor set $z_1=z$. In the divided power algebra
modulo $p$ we have $z^p=0$, so
\[
 \frac{\phi(U_1V_1)-p}{z}\,\widetilde e_1
   =\overline{\phi\!\left(\frac{pE_\omega'(0)}{E_\omega(0)}\right)}
             z^{p-1}e
   =-\overline{p/\omega}^{\,p} z^{p-1}e .
\]
This proves \eqref{eq:change-null}.

For a smooth module use the same diagram with the single
vertex $z_1$ above the source of the coaction and the vertices
$z_0,z_1$ above its target. Tensor the resolutions at the
vertices with the corresponding smooth charts in
Proposition~\ref{prop:circle-interchange}. The horizontal maps
are the insertion and base change of \eqref{eq:higher-N-coaction}.
The two paths still agree before adjoining $\theta_1$ and the
calculation with $x-\theta_1 x'$ is unchanged. One may do this
on the polynomial charts and totalize with the exterior
generators on the left, since their complexes are finite free.
The vertical map on the smooth complex is $\phi_j$ of
\eqref{eq:twisted-compare} in motivic filtration degree $j$.
Under normalization the right denominator $u_R^j$ goes to
$\sigma^j L^j$ and has zero Bockstein. Passing to the union
of the conjugate steps gives the assertion on de Rham cohomology.
\end{proof}

We can now express the periodic coproduct modulo $p$ in
consecutive coordinates. If the twisted coproduct computed in
Section~\ref{subsec:higher-dr} takes $w$ to
$\sum_a w'_a\otimes w''_a$, then
\begin{equation}\label{eq:periodic-consecutive}
\begin{aligned}
 \Delta_{\TP/p}(\Psi w)
  ={}&\sum_a\Psi w'_a\otimes\Psi w''_a\\
    &-\overline{p/\omega}^{\,p}
      \sum_a(\Psi w'_a)\,z^{p-1}e\otimes\beta(\Psi w''_a).
\end{aligned}
\end{equation}
Here $\Delta_{\TP/p}$ is the middle coface on the derived
reduction of \eqref{eq:derived-diagonal-TP}. Indeed write each
tensor as $(w'_a\otimes1)d^0(w''_a)$, apply
\eqref{eq:all-middle-faces} and \eqref{eq:change-null}, and
keep the factors in the indicated order. For example
\begin{equation}\label{eq:epsilon-delta}
 \Delta_{\TP/p}(z^{p-1}e)
    =z^{p-1}e\otimes L+1\otimes z^{p-1}e .
\end{equation}
Applying $\beta$ recovers the coproduct of $(p-1)!z^{[p]}$
since $L=1-\overline{p/\omega}^{\,p}(p-1)!z^{[p]}$ modulo $p$.
In particular the first Bockstein already detects the change
of vertex.

\begin{corollary}\label{cor:all-adjoints}
Let $\rho_{\dR}$ be the coaction on $H^*_{\dR}(X/k)$ in
\eqref{eq:all-B} and let $\beta$ be the Bockstein for the
crystalline complex.
In motivic filtration degree $j=0$ the periodic coaction modulo
$p$ is
\begin{equation}\label{eq:corrected-coaction}
\begin{aligned}
 \rho_{\TP/p}(c)={}&(\Psi\otimes\id)\rho_{\dR}(c)\\
   &+\overline{p/\omega}^{\,p}
       (z^{p-1}e\otimes1)(\Psi\otimes\id)\rho_{\dR}(\beta c).
\end{aligned}
\end{equation}
For a list with $r=0$, $p\mid n$ and positive homological
degree $h_I$, the adjoint in \eqref{eq:higher-p} on de Rham
cohomology sends
\[
 c\longmapsto
  (\on{pr}_{M_I/\sigma^{j_I}}\otimes\id)
                    \big(L^j\rho_{\TP/p}(c)\big),
\]
using the basis \eqref{eq:periodic-mod-p-basis}. Here $j$ is
the motivic filtration degree of the input and $j_I$ that of $M_I$.
\end{corollary}
\begin{proof}
In the smooth case of Lemma~\ref{lem:change-null}, the top path
is $(\Psi\otimes\id)\rho_{\dR}$ by the comparison at the first
vertex and the bottom path is $\rho_{\TP/p}$. Their difference
on $c$ is $-\overline{p/\omega}^{\,p}(z^{p-1}e\otimes1)
\rho_{\TP/p}(\beta c)$. Applying the same equality to $\beta c$
and using $\beta^2=0$ gives \eqref{eq:corrected-coaction}.
The correction vanishes on projection to homological degree
zero, as used in \eqref{eq:twisted-compare}.

All entries of the differential in the indicated list are
divisible by $p$. Hence the projection in
Corollary~\ref{cor:higher-crys} is the monomial coefficient on
\eqref{eq:periodic-mod-p-basis}. If the monomial contains
$e\,t^{[pa-1]}$, first expand
$z^{p-1}e\,z^{[p(a-1)]}=(p-1)!\,e z^{[pa-1]}$ modulo $p$.
Finally $\eta_R(\sigma)=L\sigma$ gives the factor $L^j$.
\end{proof}

For example, use the operators $B_w$ of \eqref{eq:all-B}.
For the single row $r_0=1$, the adjoint in motivic
filtration degree $j=0$ and homological degree $h_I=1$ is
$-B_{z_0/u_L}^{(1)}$. For the list $n=p$, $r_0=1$ with the
first row upper in \eqref{eq:even-cycle}, the adjoint in motivic
filtration degree $j=0$ and homological degree $h_I=2$ is
\begin{equation}\label{eq:first-even-adjoint}
 B_{e z_0/u_L}^{(1)}+\overline{p/\omega}^{\,p}
         \left(B_f^{(1)}+B_{z_0/u_L}^{(1)}\circ\beta\right).
\end{equation}
Indeed, first take the coefficient of $z^{p-1}e Z_1/\sigma^p$.
By \eqref{eq:all-normalization} and \eqref{eq:frob-all} the
contributions from the two lines of \eqref{eq:corrected-coaction}
are respectively
\[
 -B_{e z_0/u_L}^{(1)}-\overline{p/\omega}^{\,p}B_f^{(1)},
 \qquad
 -\overline{p/\omega}^{\,p}B_{z_0/u_L}^{(1)}\circ\beta .
\]
In the first line use $e Z_0=e z_0$ and $F=-f$ modulo $v$.
In the second, $z^{p-1}e$ multiplies the $Z_1/\sigma^p$
term on the left. The requested monomial is
$e z^{[p-1]}Z_1/\sigma^p$. Thus the \emph{sum} of the two
contributions is multiplied by $(p-1)!=-1$ in $k$, giving
\eqref{eq:first-even-adjoint}.

For composition of the periodic coefficients modulo $p$ use
\eqref{eq:periodic-consecutive} with the order and sign of
\eqref{eq:dr-composition}. Indeed $d^0$ again puts the old
cooperation on the second edge. Thus extracting $w\otimes w'$
on the coproduct side gives $(-1)^{h(w)h(w')}$ times the
operation obtained by first taking $w'$ and then $w$, where
$h(w),h(w')$ are their homological degrees. Products are
computed in \eqref{eq:periodic-mod-p-basis} as in
\eqref{eq:dr-product}.

\subsubsection{The crystalline Bockstein and the de Rham operators}
The fact that the periodic coaction is defined integrally
relates the degree-one and degree-two operations on de Rham
cohomology. We use the sign convention of
\eqref{eq:periodic-bockstein} on both factors.

\begin{proposition}\label{prop:dr-bockstein}
On $H^*_{\dR}(X/k)$ the crystalline Bockstein $\beta$ satisfies
\begin{equation}\label{eq:dr-bockstein}
\begin{aligned}
 D_1^{(1)}\beta-\beta D_1^{(1)}
       &=B_e^{(1)}+\overline{p/\omega}^{\,p}\beta,\\
 \beta B_{z_0/u_L}^{(1)}+B_{z_0/u_L}^{(1)}\beta
       &=-B_f^{(1)},\\
 \beta B_{z_{i+1}/u_L^{p^{i+1}}}^{(1)}
        +B_{z_{i+1}/u_L^{p^{i+1}}}^{(1)}\beta
       &=B_{c_i/u_L^{p^{i+1}}}^{(1)}
               \qquad(i\geq0).
\end{aligned}
\end{equation}
In particular $\beta B_e^{(1)}+B_e^{(1)}\beta=0$.
\end{proposition}
\begin{proof}
In motivic filtration degree zero naturality of the boundary
for multiplication by $p$ gives the square
\[
\begin{tikzcd}[column sep=large,row sep=large]
 H^a_{\dR}(X/k)\arrow[r,"\rho_{\TP/p}"]\arrow[d,"\beta"']&
 \displaystyle\prod_w\big(k w\otimes_k H^{a+h(w)}_{\dR}(X/k)\big)
                   \arrow[d,"\beta_{\rm tot}"]\\
 H^{a+1}_{\dR}(X/k)\arrow[r,"\rho_{\TP/p}"']&
 \displaystyle\prod_w\big(k w\otimes_k H^{a+1+h(w)}_{\dR}(X/k)\big).
\end{tikzcd}
\]
On the right $w$ runs over the monomials of
\eqref{eq:periodic-mod-p-basis} and $h(w)$ is the homological
degree. For $h=h(w)$ the differential of a tensor of integral
lifts gives
\[
 \beta_{\rm tot}(w\otimes c)=\beta(w)\otimes c+
                                      (-1)^h w\otimes\beta(c).
\]
This can be checked one coefficient at a time in the free
complex \eqref{eq:small-cyclic}.

Recall $X_0=(p-1)!\,z^{[p]}$ and $s_0=1$, $s_{i+1}=-s_i^p$.
Here are the coefficients of $\rho_{\TP/p}$ needed in the
square. In the first row we use $X_0$ in place of $z^{[p]}$
as basis element.
\begin{equation}\label{eq:dr-bockstein-table}
\begin{array}{c|l}
 \text{monomial} & \text{coefficient as an operator}\\ \hline
 X_0 & D_1^{(1)}\\
 z^{p-1}e & B_e^{(1)}+\overline{p/\omega}^{\,p}\beta\\
 Z_{i+1}/\sigma^{p^{i+1}}\quad(i\geq0)
    & -s_i^{-1}B_{z_i/u_L^{p^i}}^{(1)}\\
 C_0/\sigma^p & B_f^{(1)}\\
 C_{i+1}/\sigma^{p^{i+2}}\quad(i\geq0)
    & -s_{i+1}^{-1}B_{c_i/u_L^{p^{i+1}}}^{(1)}
\end{array}
\end{equation}
Indeed, by \eqref{eq:frob-all}, $x^{(1)}$ maps to $X_0$
and $e^{(1)}$ to $z^{p-1}e$. The second summand of
\eqref{eq:corrected-coaction} adds precisely
$\overline{p/\omega}^{\,p}\beta$ to this last coefficient.
For the remaining rows use \eqref{eq:all-normalization} first.
The change $F\mapsto-f$ cancels the minus sign in the last
line of \eqref{eq:frob-all}. The $s_i$ are in the prime field,
$L$ has constant term one, and the extra terms containing
$be$, $bez_0$ or $z^{p-1}e Z_1$ do not contribute to any of
these single generators.

For $w=X_0$ or $Z_{i+1}/\sigma^{p^{i+1}}$ there is exactly
one monomial $w'$ whose Bockstein contributes to $w$. By
\eqref{eq:periodic-bockstein} it is respectively $z^{p-1}e$
or $C_i/\sigma^{p^{i+1}}$, with $\beta(w')=w$.
Thus the square says
\[
 ([w]\rho_{\TP/p})\beta-(-1)^{h(w)}\beta([w]\rho_{\TP/p})
                  =[w']\rho_{\TP/p},
\]
where $[w]$ extracts the coefficient of $w$.
Substitute \eqref{eq:dr-bockstein-table}. For $X_0$ we get
the first identity. For $Z_1/\sigma^p$ the two coefficients
are $-B_{z_0/u_L}^{(1)}$ and $B_f^{(1)}$, giving the second.
For $i>0$ the common factor $-s_i^{-1}$ cancels, giving
the third. Finally apply $\beta^2=0$ to the first identity.
\end{proof}

In particular the mixed operator \eqref{eq:first-even-adjoint}
simplifies to
\[
\begin{aligned}
 B_{e z_0/u_L}^{(1)}
   +\overline{p/\omega}^{\,p}
     \big(B_f^{(1)}+B_{z_0/u_L}^{(1)}\beta\big)
 &= B_{z_0/u_L}^{(1)}B_e^{(1)}
       -\overline{p/\omega}^{\,p}\beta B_{z_0/u_L}^{(1)}\\
 &=-[D_1^{(1)},\beta]\,B_{z_0/u_L}^{(1)} .
\end{aligned}
\]
Here we used \eqref{eq:dr-ordered} and the anticommutation
of $B_e$ and $B_{z_0/u_L}$ in Corollary~\ref{cor:dr-relations}.
In particular this operator kills conjugate step zero.

\begin{example}\label{ex:mixed-periodic}
We give also the integral periodic counterpart of
\eqref{eq:mixed-coproduct}. Put $z,z'$ as in
\eqref{eq:two-copies}. In motivic filtration degree $j=1$ and
homological degree $h=1$ one has
\begin{equation}\label{eq:mixed-periodic}
\begin{aligned}
 \Delta_{\TP}(-L\sigma^{1-p}Z_1)
   ={}&(-L\sigma^{1-p}Z_1)\otimes1+
              1\otimes(-L\sigma^{1-p}Z_1)\\
     &+\delta_{m,2}\,\sigma (p-1)!^2
       \big[(z')^{[p]}z^{[p-1]}e-z^{[p]}(z')^{[p-1]}e'\big].
\end{aligned}
\end{equation}
In fact the image of $Z_0$ under \eqref{eq:frob-tate} is
$\ell_0 H(z)^{1-p}\sigma^{1-p}Z_1$. Both $p$ and $z$ kill
$Z_1$ in homology, so this is $-L\sigma^{1-p} Z_1$ even
integrally. Apply the same map to $[s e-t e']$, using
\eqref{eq:divided-map} on $s,t$. This proves the formula.
The class in brackets generates the summand with $n=p$ at
both vertices and homological degree one. Its annihilator in
$\wc$ is $(p)$.

For $m=2$ the last term is again outside the image of the
ordinary tensor product. Divide the last term by $\sigma$
and reduce modulo $p$. Recall $X_0=(p-1)!z^{[p]}$. The result is
\[
 (z^{p-1}e\otimes1)\Delta_{\TP/p}(X_0)
                 -(X_0\otimes1)\Delta_{\TP/p}(z^{p-1}e)
  =z^{p-1}e\otimes X_0-X_0\otimes z^{p-1}e .
\]
Indeed use $\Delta_{\TP/p}(X_0)=X_0\otimes L+1\otimes X_0$
and \eqref{eq:epsilon-delta}.
The coefficient of $z^{p-1}e\otimes z^{[p]}$ is a unit.
Every integral elementary tensor of total homological degree
one has this coefficient zero, by the degree-one list after
\eqref{eq:higher-coefficients}. In particular the use of the
derived target in \eqref{eq:derived-diagonal-TP} is essential.
\end{example}

\subsection{Integral coproducts from the coefficients modulo $p$}
We finish the calculation by giving formulas for the three
cofaces on every integral generator in positive homological
degree. In particular we can avoid the lifting recursion
\eqref{eq:initial-recursion} for a single arrow. Throughout this
subsection $\partial_p$ is the \emph{integral} coefficient
boundary and $\beta$ is its reduction modulo $p$.

For each nonzero summand of \eqref{eq:intro-cyclic-all} with
$h_I>0$ the element $a_*$ divides $p$. Define
\begin{equation}\label{eq:primitive-p}
 \xi_I=(-1)^{\epsilon_I}\frac{p}{a_*}\,M_{I\cup\{*\}},
 \qquad
 \partial\xi_I=p\gamma_I .
\end{equation}
Here $p/a_*$ is $u$, $u/n$ or $1$ according as $a_*=v$,
$a_*=nv$ with $p\nmid n$, or $a_*=p$. Only the last case
occurs for a surviving periodic summand. The motivic filtration
degree of $\xi_I$ is $j_I$ and its homological degree is $h_I+1$.
Write $[\xi_I\bmod p]$ for its class in the reduced complex.
Naturality of the boundary gives
\begin{equation}\label{eq:all-boundary}
\begin{aligned}
 \Delta_{\TC}(\gamma_I)
       &=\partial_p\Delta_{\TC/p}([\xi_I\bmod p]),\\
 \Delta_{\TP}(\gamma_I)
       &=\partial_p\Delta_{\TP/p}([\xi_I\bmod p]).
\end{aligned}
\end{equation}
The subscripts on the right mean derived reduction of the
diagrams in \eqref{eq:derived-diagonal}. The same formula holds
for both outside cofaces and reversal. In common coordinates
the boundary is calculated by lifting the coefficients of a
cycle, applying \eqref{eq:two-copies}, dividing by $p$, and
using the multiplication and coefficient rule of
Proposition~\ref{prop:cyclic-all}. Indeed these complexes are
termwise $p$-torsion free. Two lifts differ by $p$ times a
chain, so the result changes by a boundary. This last division
takes place integrally. For example when both first indices
are $p^2$ the two rows in \eqref{eq:two-copies} give a
periodic summand of order $p^2$ in homological degree one.
Reduction modulo $p$ alone cannot detect its subgroup of order $p$.

\begin{example}\label{ex:even-periodic}
Consider the last row of \eqref{eq:degree-two-list} with
$n=p$, $i=0$. Normalize to motivic filtration degree $j=0$
and denote the resulting class of homological degree $h=2$ by
\[
 \gamma=\frac{e z^{[p-1]} Z_1-z^{[p]} C_0}{\sigma^p}.
\]
Its integral periodic coproduct is
\begin{equation}\label{eq:even-periodic-delta}
\begin{aligned}
 \Delta_{\TP}(\gamma)
   ={}&\gamma\otimes L+1\otimes\gamma\\
     &-\frac1{(p-1)!}\partial_p\left(
       \frac{C_0-\overline{p/\omega}^{\,p}z^{p-1}e Z_1}{\sigma^p}
                  \otimes z^{p-1}e
         +z^{p-1}e\otimes\frac{L C_0}{\sigma^p}\right).
\end{aligned}
\end{equation}
The expression inside $\partial_p$ belongs to the homology of
the derived tensor square modulo $p$. To see the formula, first
compute in one copy
\[
 \partial_p\!\left(z^{p-1}e\,\frac{C_0}{\sigma^p}\right)
      =\frac{(p-1)!\,z^{[p]} C_0-z^{p-1}e Z_1}{\sigma^p}
      =-(p-1)!\,\gamma .
\]
By \eqref{eq:all-normalization} and \eqref{eq:frob-all},
$\Psi(f^{(1)})=(C_0-\overline{p/\omega}^{\,p}z^{p-1}e Z_1)/\sigma^p$
and $\beta\Psi(f^{(1)})=L Z_1/\sigma^p$.
Hence \eqref{eq:whole-coprod} and \eqref{eq:periodic-consecutive}
give
\[
\begin{aligned}
 \Delta_{\TP/p}(\Psi(f^{(1)}))={}&
       \Psi(f^{(1)})\otimes1+1\otimes\Psi(f^{(1)})\\
   &+\delta_{m,2}\,z^{p-1}e\otimes z^{p-1}e
      -\overline{p/\omega}^{\,p} z^{p-1}e\otimes\frac{L Z_1}{\sigma^p}.
\end{aligned}
\]
Multiply on the left by \eqref{eq:epsilon-delta}.
The term involving $\delta_{m,2}$ vanishes. Since both copies
of $z^{p-1}e$ are odd, the last term contributes
$+\overline{p/\omega}^{\,p}z^{p-1}e\otimes Lz^{p-1}e Z_1/\sigma^p$.
This cancels the correction in $z^{p-1}e\otimes L\Psi(f^{(1)})$.
Applying the integral boundary gives \eqref{eq:even-periodic-delta},
since $L$ lifts integrally. The boundary term is nonzero, as
its reduction has a nonzero coefficient of
$(C_0/\sigma^p)\otimes z^{[p]}$ by \eqref{eq:periodic-bockstein}.
\end{example}

We describe the reduced maps on the right of
\eqref{eq:all-boundary}. For $\TP$ they are already given by
\eqref{eq:periodic-consecutive}. For $\TC$ there is a useful
joint injectivity statement.

\begin{proposition}\label{prop:joint-reduction}
For any number of vertices, in each motivic filtration degree
$j$ and homological degree $h$, the following map is injective,
\begin{equation}\label{eq:joint-reduction}
\begin{gathered}
 \pi_h\big(\mathcal K_{\TC}(z_0,\ldots,z_d)/p\big)_j\\
 \xrightarrow{\ (\on{red}_v,\can)\ }
 \pi_h\big(\mathcal K_{\THH}(z_0,\ldots,z_d)\big)_j
  \ \oplus\
 \pi_h\big(\mathcal K_{\TP}(z_0,\ldots,z_d)/p\big)_j .
\end{gathered}
\end{equation}
For $\on{red}_v$ evaluate the first vertex, then set $v=0$
and use \eqref{eq:all-normalization}. The map $\can$ is the
substitution in Proposition~\ref{prop:cyclic-all} modulo $p$.
For $d^0$ inserting the first vertex one has
\begin{equation}\label{eq:red-v-change}
 \on{red}_v(d^0 y)=d^0(\on{red}_v y)
        +\overline{p/\omega}\, e\,d^0(\on{red}_v\beta y).
\end{equation}
All cofaces preserving the first vertex commute with
$\on{red}_v$, and all cofaces commute with $\can$.
\end{proposition}
\begin{proof}
Use \eqref{eq:cyclic-pair} for the combined list. Modulo $p$
the coefficient ring is $k[u,v]/(uv)$. When $a_*$ vanishes
modulo $p$, both terms of the pair have zero differential.
On each term the map in question is
\[
 k[u,v]/(uv)\longrightarrow k[u]\oplus k[\sigma^{\pm1}],
 \qquad f\longmapsto\big(f(u,0),f(0,\sigma^{-1})\big).
\]
This is injective. One recovers the coefficient by retaining
the first polynomial and adding the positive powers of $v$ in
the second. The same calculation applies to the empty list.
Otherwise $a_*$ is a unit times $v$. The lower homology is
$k[u]$, the upper homology is $u k[u]$, and both inject
under reduction modulo $v$. This proves the assertion and
gives the inverse on the image. In these coordinates the
Bockstein sends the lower term to zero. When $p\mid a_*$
it sends the signed upper term of \eqref{eq:cyclic-pair} to
$(a_*/p)\gamma_I$ modulo $p$. For $a_*=b v$ with $b$ a unit
it sends $u$ times that upper term to $b\gamma_I$ modulo $p$.

For \eqref{eq:red-v-change} work before evaluation. Use again
the exterior resolution $\partial\tau=p$. At vertex $i$ the
projection to the complex modulo $V_i$ extends by
\[
                  \tau\longmapsto
          \frac{p-U_iV_i}{z_i}\widetilde e_i .
\]
Its differential is $p$ modulo $V_i$, and after evaluation at
$i$ it is zero, giving $\on{red}_v$. For a cycle $x-\tau x'$
with $\partial x=p x'$ the same two paths as in
\eqref{eq:two-nulls} differ after evaluation at $z_0$ by
\[
    \left.\frac{p-U_1V_1}{z_1}\right|_{z_1=0}
        e\,d^0(\on{red}_v [x'])
       =\overline{p/\omega}\,e\,d^0(\on{red}_v\beta y)
\]
by \eqref{eq:normalization}. Here $z_1=vt$ becomes zero
modulo $v$. When the initial vertex is preserved the two
paths coincide. For $\can$ the resolution generator $\tau$
is unchanged at every vertex.
\end{proof}

For clarity we make the computation of $1\otimes y$ in these
formulas explicit. In the $\THH$ calculation write
$\Delta(w)=\sum_a w'_a\otimes w''_a$ by \eqref{eq:whole-coprod}.
In common coordinates the value of $d^0(w)$ is
$\sum_a\iota(w'_a)\otimes w''_a$, using reversal in
Theorem~\ref{thm:whole-hopf} on the first copy. Indeed the
arrow from the middle to the last vertex is the composite of
the reversed first arrow and the arrow from the initial to the
last vertex. For $\TP$ modulo $p$ in motivic filtration degree
zero, \eqref{eq:change-null} gives
\[
 d^0 y=\Psi\big(d^0(\Psi^{-1}y)\big)
    +\overline{p/\omega}^{\,p} z^{p-1}e\,
               \Psi\big(d^0(\Psi^{-1}\beta y)\big)
\]
because $\beta^2=0$. For motivic filtration degree $j$ apply
this to $y/\sigma^j$ and multiply the result by $L^j\sigma^j$.
For $\TC$ modulo $p$ use \eqref{eq:red-v-change} and this
periodic formula on the two components of
\eqref{eq:joint-reduction}. Reconstruct the coefficient of
each pair by the proof of Proposition~\ref{prop:joint-reduction}.
To reverse an arrow set the last vertex equal to the initial
one after this calculation. Together with
\eqref{eq:all-middle-faces} and \eqref{eq:all-boundary} these
rules give all three cofaces and reversal on the integral
generators, including the mixed terms. No choice of a splitting
of a K\"unneth sequence is involved.

\begin{remark}\label{rem:torsion}
The completion in Theorem~\ref{thm:witt} and the targets in
\eqref{eq:crys-op} are significant. Every continuous
$\wc$-linear functional on \eqref{eq:periodic-basis} with values
in $\wc$ kills the positive divided power terms. This follows
first on each finite sum by torsion freeness and then by density.
Thus every such functional on $\wc\widehat{\pd z}/(z)$ is a
multiple of the counit. Extracting coefficients in $\wc$ gives
only scalar multiples of the identity. Formula \eqref{eq:crys-op} gives finite-coefficient
endomorphisms and integral degree-one operations. The subgroup
\eqref{eq:subgroup} is used on the graded de Rham calculation,
where the coefficients are finite in each weight. No extension
of its evaluation to arbitrary infinite divided power expansions
is implicit.
\end{remark}

\section{Dependence on the model and examples}\label{sec:examples}

\subsection{Changing the length}
For $m\geq m'\geq2$ reduction modulo $\omega^{m'}$ induces
a map between the descent diagrams for lengths $m$ and $m'$. In homological degree $h=0$ the induced maps
on $k[u_L]\pd b$ and on the two algebras in \eqref{eq:TC-zero}
and \eqref{eq:TP-zero} are the identity in the displayed
coordinates. Indeed after
evaluation at the left vertex the map is the identity on the
relative theory of $k/\Sp[z]$, and Lemma~\ref{lem:extra-equations}
imposes the same equations at the right vertex. In the $\THH$
calculation the conormal of $z^m$ vanishes at the second vertex
for every $m\geq2$. Thus the ordinary actions constructed here
depend only on the model modulo $\omega^2$. The higher cooperations
do retain other information, as is visible in
\eqref{eq:whole-coprod} and \eqref{eq:cyclic-Tate}.

\begin{proposition}\label{prop:longer-lift}
Let $m>m'\geq2$. The map from the Hopf algebroid in
Theorem~\ref{thm:whole-hopf} for length $m$ to the one for
length $m'$ fixes $u_L,b^{[n]},e$ and kills all $z_i$ and
all positive divided powers of $f,c_i$. If a model of length $m'$
lifts smoothly to length $m'+1$, its operations from classes
in positive homological degree involving $f,z_i,c_i$ in
Section~\ref{subsec:higher-dr} vanish, as do the operations of
Corollary~\ref{cor:higher-crys}.
\end{proposition}
\begin{proof}
Put $a=m-m'$. In the conormal module for length $m'$ the
class of $z_1^m$ becomes $\omega^a$ times the class of
$z_1^{m'}$. The same calculation on divided powers before
specialization, over $\Z[z]/z^{m'}$, shows that $y_i$ maps to
$\omega^{ap^i}y_i$ in the shorter chart. In
\eqref{eq:Tate-d} the resulting map of resolutions is
\[
 \widetilde e\mapsto\widetilde e,\quad
 \widetilde f\mapsto\omega^a\widetilde f,\quad
 \widetilde z_i\mapsto\omega^{ap^i}\widetilde z_i,\quad
 \widetilde c_i\mapsto\omega^{ap^{i+1}}\widetilde c_i .
\]
Here a symbol on the right stands for the generator for length
$m'$ and the map extends by divided powers. Each equality
commutes with the differential. Evaluating the first vertex
sets $\omega=0$, which proves the assertion on homotopy groups.

For the cyclic resolutions replace $\omega$ in this formula by
$z$. Indeed $Y_i$ maps to $z^{ap^i}Y_i$ by
\eqref{eq:deltatilde}, since $\delta(z)=0$, and $A_i(z)$
is independent of the length. This gives a map of
\eqref{eq:cyclic-Tate}. In the small resolution
\eqref{eq:small-cyclic} the same factors multiply $F,Z_i,C_i$,
respectively. For instance $B_i=Y_i/z$ scales by $z^{ap^i}$
before quotienting by $z$. The formulas defining $Z_i,C_i$
then give the assertion term by term. Fix $r,(r_i)$ in
\eqref{eq:cyclic-rows} and allow all $n$. Every monomial in
these rows is multiplied by the same power $z^N$, where
\[
       N=a\left(r+\sum_{i\geq0}p^{i+1}r_i\right).
\]
If $N>0$, multiplication by $e z^{N-1}$ is a homotopy to zero
since $\partial e=z$. We allow all $n$ here because multiplication
by $z$ changes the first index. The homotopy is continuous over
the left coefficients and can be tensored with the smooth
complex. Every list of positive homological degree in
\eqref{eq:intro-cyclic-all} has $N>0$.

Use the second subscript $m$ or $m'$ in \eqref{eq:derived-diagonal}
for the length of the model. The coaction squares for $\TC$ and
$\TP$ are
\[
\begin{gathered}
\begin{tikzcd}[column sep=large,row sep=1.2em]
 \Gr^\bullet\TC(R)[-2\bullet]\arrow[d,equal]\arrow[r]&
 \mathcal K_{\TC,m}(z_0,z_1)\ctensor_{\eta_L,\TC_*(k)}
       \Gr^\bullet\TC(R)[-2\bullet]\arrow[d]\\
 \Gr^\bullet\TC(R)[-2\bullet]\arrow[r]&
 \mathcal K_{\TC,m'}(z_0,z_1)\ctensor_{\eta_L,\TC_*(k)}
       \Gr^\bullet\TC(R)[-2\bullet],
\end{tikzcd}\\[2mm]
\begin{tikzcd}[column sep=large,row sep=1.2em]
 \Gr^\bullet\TP(R)[-2\bullet]\arrow[d,equal]\arrow[r]&
 \mathcal K_{\TP,m}(z_0,z_1)\ctensor_{\eta_L,\TP_*(k)}
       \Gr^\bullet\TP(R)[-2\bullet]\arrow[d]\\
 \Gr^\bullet\TP(R)[-2\bullet]\arrow[r]&
 \mathcal K_{\TP,m'}(z_0,z_1)\ctensor_{\eta_L,\TP_*(k)}
       \Gr^\bullet\TP(R)[-2\bullet].
\end{tikzcd}
\end{gathered}
\]
For $\THH$ use \eqref{eq:explicit-middle} and the ordinary derived
tensor in the same square. Commutativity follows from functoriality
of the two maps defining \eqref{eq:comodule}. Projecting onto
the indicated summands proves the vanishing. Thus a nonzero
operation of one of these types obstructs further lifting.
\end{proof}

\subsection{The first operator in the ramified case}
Suppose that $K$ is ramified. Since $p\in(\omega^2)$, the map
$\wc\to\cO/\omega^2$ factors through $k$ and identifies
$\cO/\omega^2$ with $k[\omega]/\omega^2$. The same divisibility gives
$\overline{p/\omega}=0$ in \eqref{eq:normalization}. Thus $u_R=u_L$
by \eqref{eq:b-units}, and the coefficient of $b$ can be read
modulo $u$. Write $\mathfrak X_2$ for the reduction of the model
to $\cO/\omega^2$. There is an exact sequence on $X$
\begin{equation}\label{eq:ks}
 0\longrightarrow\mathcal O_X\,d\omega
 \longrightarrow \Omega^1_{\mathfrak X_2/k}|_X
 \longrightarrow\Omega^1_{X/k}\longrightarrow0 .
\end{equation}
Exactness can be checked on a smooth coordinate chart. For
$j\geq1$ take its $j$-th exterior power, giving
\begin{equation}\label{eq:ks-all}
 0\longrightarrow\Omega^{j-1}_{X/k}
 \xrightarrow{\ d\omega\wedge\ }\Omega^j_{\mathfrak X_2/k}|_X
 \longrightarrow\Omega^j_{X/k}\longrightarrow0 .
\end{equation}
The first arrow wedges $d\omega$ with any local lift.
We use the convention for the boundary in which
$\Omega^j_{X/k}[-j]$ is resolved by the first two terms in
degrees $j-1,j$ with differential $-d\omega\wedge$, and the
boundary is projection to the first term. This fixes also our
sign for the Kodaira--Spencer map.

\begin{proposition}\label{prop:ks}
Let $\partial$ denote the boundary of \eqref{eq:ks-all}.
For each $j\geq1$ the following diagram commutes, where the
vertical arrows are the Cartier isomorphisms
\[
\begin{tikzcd}[column sep=huge,row sep=large]
 \Gr^{\rm conj}_j\Omega^\bullet_{X/k}
     \arrow[r,"{D_1^{(1)}}"]\arrow[d,"\sim"']&
 \Gr^{\rm conj}_{j-1}\Omega^\bullet_{X/k}\arrow[d,"\sim"]\\
 \Omega^j_{X^{(1)}/k}[-j]
     \arrow[r,"{\partial^{(1)}[-j]}"']&
 \Omega^{j-1}_{X^{(1)}/k}[-(j-1)] .
\end{tikzcd}
\]
In degree one the bottom arrow is the Frobenius twist of the
Kodaira--Spencer map of \eqref{eq:ks}, shifted by $[-1]$.
\end{proposition}
\begin{proof}
Work first before the Frobenius base change. In filtration degree
$j$, division by $u^j$ sends $b$ times a numerator of filtration
degree $j-1$ to $x$ times that numerator divided by $u^{j-1}$.
Thus the desired map is induced by
$(\on{pr}_b\otimes\id)\circ\rho_{\mathfrak X_2}$ after projection
to homological degree zero on the cooperations and reduction
modulo $u$. Here $\on{pr}_b(b^{[n]})=\delta_{1,n}$, so the
source has filtration degree $j$ and the target has filtration
degree $j-1$.

\smallskip\noindent
\emph{Linearization.}
Write $S$ for the ring of an affine open of $\mathfrak X_2$
and $R=S/\omega$. In this calculation the comparison maps are
\[
 \THH(S/\Sp[z_1,\ldots,z_r])
       \longrightarrow\HH(S/k[z_1,\ldots,z_r]),\qquad r=1,2.
\]
After descent in the smooth coordinates of \eqref{eq:smooth-chart}
the graded algebra on the right, with the shifts $[2j]$ removed, is
\begin{equation}\label{eq:exterior}
    \bigoplus_{j\geq0}
    {\mathbb L}\!\bigwedge\nolimits_S^j
                 L_{S/k[z_1,\ldots,z_r]}[-j].
\end{equation}
Indeed on adjoining the coordinate sets the cotangent complex
is locally a projective module in homological degree one.
Thus the calculation on each chart is the regular quotient
calculation of Lemma~\ref{comeuu} by the Hochschild--Kostant--Rosenberg
filtration. To see that it gives \eqref{eq:exterior} after
totalization, use transitivity for the extra coordinates.
The cofiber of the map from the original cotangent complex to
the one with the extra coordinates is the sum of the modules on
their differentials shifted by $[1]$. In degree $q$ there are
$q+1$ copies, with cofaces inserting zero and codegeneracies
adding adjacent entries. This diagram has an extra codegeneracy
deleting the first entry and is split augmented by zero.
In the exterior power filtration for transitivity the terms of
positive degree in this cofiber still have this contraction.
Only the original exterior power survives. This proves the
assertion and its naturality for both vertex maps.

On the special fiber the comparison kills $u$ and preserves the
conormal differences. This can be checked before totalization on
the same polynomial charts. Thus on the absolute special fiber
it identifies the quotient modulo $u$ with
$\bigoplus_j\Omega^j_{R/k}[-j]$. In homological degree $h=0$ of
\eqref{eq:derived-arrow} it induces the identification
$k[u_L]\pd b/(u_L)\cong k\pd b$, since $z_1^2$ maps to zero and $z_2-z_1$ maps
to $b$ on both sides. The linearization is compatible with the
two vertex maps in \eqref{eq:comodule}. We can consequently
compute the desired coefficient using \eqref{eq:exterior}.

\smallskip\noindent
\emph{The two maps of complexes.}
For connective modules, the direct sum of shifted derived
exterior powers in \eqref{eq:exterior} takes direct sums to
tensor products and commutes with geometric realizations.
Both facts follow by resolving by simplicial free modules.
It therefore takes pushouts of modules to derived pushouts
of graded algebras. The construction commutes also with
extension of the coefficient ring. Hence we may do the
evaluation of the vertices on cotangent complexes first.

At the first vertex the coefficient ring becomes $R$ by
flatness. The conormal equation $z_1^2$ is killed. To be
explicit, in $L_{k[\omega]/\omega^2\,/\,k}|_k$ the relation
$\omega^2$ gives a summand in homological degree one, since
$2\omega\,d\omega$ becomes zero. By transitivity and smoothness
its image accounts for the whole first homology of $L_{S/k}|_R$,
and taking its cofiber leaves $\Omega^1_{S/k}|_R$.
The relative version of this relation is $z_1^2$. For two
vertices its image from either vertex agrees after reducing to
$R$, since their difference in the conormal module is
$2\omega(z_2-z_1)$. The other relation $z_2-z_1$ is retained.
Both $z_1$ and $z_2$ act on $S$ by $\omega$. Thus each $dz_i$
maps to $d\omega$ in the transitivity sequence, with a minus
sign after shifting. This gives the two maps of complexes
\[
\begin{tikzcd}[column sep=large]
 R\,dz \arrow[r,"dz\mapsto-d\omega"]\arrow[d,shift left,"dz_1"]
    \arrow[d,shift right,"dz_2"']&
 \Omega^1_{S/k}|_R\arrow[d,equal]\\
 R\,dz_1\oplus R\,dz_2\arrow[r,"dz_i\mapsto-d\omega"']&
 \Omega^1_{S/k}|_R .
\end{tikzcd}
\]
The columns are in cohomological degrees zero and one.
In the lower row use $dz_1,dz_2-dz_1$ as basis. The second
element is the class $b$ and has differential zero.

We spell out the exterior power calculation. Denote the formal
generator $dz_1$ of degree zero by $w_1$. In filtration degree $j$ the
upper row, after applying \eqref{eq:exterior}, has terms
\[
 w_1^{[a]}\,\Omega^{j-a}_{S/k}|_R
       \quad\text{in degree }j-a,\quad 0\leq a\leq j,\qquad
 d(w_1^{[a]}\eta)=-w_1^{[a-1]}d\omega\wedge\eta
                     \quad(a>0).
\]
This is the divided power formula for the derived exterior
power of a two-term complex of vector bundles, with the divided
power factor on the left as in
\cite[Definition 2.4 and Proposition 2.5]{AchingerSuh}. Exactness can be
checked locally by splitting \eqref{eq:ks}, since the factors
$w_1^{[a]}\mapsto-w_1^{[a-1]}d\omega$ are contractible in
positive weight. The lower row adjoins $b$ with divided powers.
The left and right substitutions are respectively
\[
 w_1^{[a]}\longmapsto w_1^{[a]},\qquad
 w_1^{[a]}\longmapsto
           \sum_{i=0}^a w_1^{[a-i]}b^{[i]} .
\]
After projecting the target complex in filtration degree $j-1$ onto
$\Omega^{j-1}_{R/k}[-(j-1)]$, the coefficient of $b$ is zero
except on $w_1\eta$, where it is the image of $\eta$.
The projection of the source to the two-term resolution in
\eqref{eq:ks-all} keeps the term $a=0$, takes $w_1\eta$ to
the image of $\eta$ for $a=1$, and kills all $a>1$.
It is a quasi-isomorphism, since both complexes resolve
$\Omega^j_{R/k}[-j]$. This proves the boundary formula globally,
as these projections are maps of complexes of sheaves on $X$.

\smallskip\noindent
\emph{Cartier normalization.}
We check that the identification with forms used here agrees
after scalar extension with the Cartier identification in
\eqref{eq:conj}. By multiplicativity and naturality it suffices
to check $dx$ for the affine line $k[x]$. In the polynomial
cover with variables $x_1,x_2$ the class $dx$ corresponds to
$t_{x_2-x_1}$ in column one. Indeed in the shifted cotangent
complex the total differential of $dx_1$ in column zero is
$-dx+(dx_2-dx_1)$.

In the negative cyclic chart $x_2-x_1$ reduces to zero on
$\THH$, so there is a unique class of weight one whose product
by $v$ is $x_2-x_1$, by evenness and the circle filtration.
Its reduction is $c(x)t_{x_2-x_1}$ for some $c(x)\in k[x]$,
since repetition of the vertex kills it. Its image under
cyclotomic Frobenius, divided by $\sigma$, multiplied by $p$,
is $x_2^p-x_1^p$. Thus its class modulo $p$ is the Bockstein
of the degree-zero cocycle $x^p$ in crystalline descent.
By the crystalline comparison with the de Rham complex of the
lift $\wc[x]$, this Bockstein is represented by $x^{p-1}dx$.
It generates the first de Rham cohomology over $k[x^p]$.
Consequently $c(x)$ is a unit, since the comparison is an
isomorphism and is Frobenius on degree zero. Specialization
$x_1\mapsto0$, $x_2\mapsto z$, $x\mapsto0$ gives $c(0)=1$
by Lemma~\ref{lem:dp-normalization} on the one-end chart.
This proves the required normalization and finishes the proof.
\end{proof}

\begin{example}
Let $p>3$ and choose $a\in k^\times$ with $4+27a^2\ne0$.
Let $\widetilde a$ be its Teichm\"uller lift. Over the ramified
base consider the smooth projective Weierstrass cubic with affine
equation
\[
       y^2=x^3+x+\widetilde a+\omega .
\]
Its $j$-invariant modulo $\omega^2$ is
$1728\cdot4/(4+27(a+\omega)^2)$, whose linear coefficient is
nonzero. Therefore the first order deformation is nontrivial.
Indeed a splitting of \eqref{eq:ks} would make the deformation
trivial. Differences between local algebra splittings divided
by $\omega$ are derivations, representing the extension in
\eqref{eq:ks}. If this class is zero, modifying the local
splittings by derivations makes them agree. A trivial family has
constant $j$-invariant. Since the invariant differential
trivializes $\Omega^1_{X/k}$, the resulting map
$H^0(X,\Omega^1_{X/k})\to H^1(X,\mathcal O_X)$ is nonzero.
For a curve the first two conjugate graded pieces give the exact
sequence for $H^1_{\dR}$, since $H^2(X,\mathcal O_X)=0$.
Thus $D_1$ is nonzero on $H^1_{\dR}(X/k)$ and has square zero
there. By \eqref{eq:all-reductions} the corresponding operator
$\overline P_p$ on crystalline cohomology modulo $p$ is nonzero as well.
\end{example}

\subsection{Calculation on the conjugate quotients}
We give one resolution for all the coefficients on the
successive quotients. In particular it computes the maps for
$z_i/u_L^{p^i}$ and $c_i/u_L^{p^{i+1}}$ for every $i$.
The case of $z_0/u_L$ on conjugate step one has a description
in terms of $\operatorname{ob}(\mathfrak X)$ below.

Let $v$ be a basis monomial in $e,f,z_i,c_i$ before
localization. Write $d$ for its filtration degree and $h$
for its homological degree, as in \eqref{eq:dr-monomial}
with $n=0$. In filtration degree $j\geq d$ extract the coefficient of
$b^{[0]}v$ over $k[u_L]$ in $\rho_{\mathfrak X}$. After
twisting this maps step $j$ to step $j-d$. Its composite
with passage to de Rham cohomology agrees with
$B_{v/u_L^d}^{(1)}$ on the image of step $j$, since only
the constant term of the prefactor in
\eqref{eq:positive-localization} contributes.
Here the notation $v/u_L^d$ includes the specified divided
powers. The factors $x^{[n]}$ are accounted for separately
by \eqref{eq:dr-ordered}.

Take a polynomial presentation
$\mathcal P\twoheadrightarrow\cO_{\mathfrak X}$ over $\cO$
with kernel $\mathcal I$, allowing sheaves of polynomial
algebras. Concretely, on an affine open $U$ use one variable
for every pair $(V,s)$ with $V$ affine containing $U$ and
$s\in\cO_{\mathfrak X}(V)$. Send it to $s|_U$ and use the
same variable on smaller opens. Sheafify this presentation.
This choice lets us use the same presentation on all overlaps.

Consider the following graded complex on $\mathfrak X$, with
all factors over $\cO_{\mathfrak X}$, in the order written
\begin{equation}\label{eq:dr-all-quotients}
\begin{gathered}
 \Lambda(\widetilde e,\widetilde z_i\mid i\geq0)
       \otimes\Gamma(\widetilde f,\widetilde c_i\mid i\geq0)\\
 \otimes\ \Gamma(\mathcal I/\mathcal I^2)
       \otimes\Lambda(\Omega^1_{\mathcal P/\cO}|_{\mathfrak X}) .
\end{gathered}
\end{equation}
The first two factors use the degrees and differential of
\eqref{eq:Tate-d}, with $\pi_h=H^{-h}$ and with
\[
 y_i=\frac{(p^i)!}{p^{(p^i-1)/(p-1)}}
                [\omega^m]^{[p^i]} .
\]
Here $[\omega^m]\in\mathcal I/\mathcal I^2$ is the class
of the relation $\omega^m$. The generators of the last two
factors have filtration degree one and cohomological degrees
zero and one, respectively. Their differential is
\[
 \partial([F]^{[r]})=[F]^{[r-1]}d_{\mathcal P/\cO}F
       \quad(F\in\mathcal I,\ r>0),\qquad
 \partial(\eta)=0
       \quad(\eta\in\Omega^1_{\mathcal P/\cO}|_{\mathfrak X}).
\]
In each filtration degree $j$ we have two maps from this
complex. In both of them reduce functions to $X$, kill all
positive divided powers of conormal classes, and map
differentials to $\Omega^1_{X/k}$. In the first two factors
extract $1$ for the first map and the monomial $\widetilde v$
corresponding to $v$ for the second map. This gives
\begin{equation}\label{eq:quotient-roof}
 \Omega^j_{X/k}[-j]
   \xleftarrow{\ \operatorname{pr}_1\ }
   \text{filtration degree $j$ of \eqref{eq:dr-all-quotients}}
   \xrightarrow{\ \operatorname{pr}_{\widetilde v}\ }
   \Omega^{j-d}_{X/k}[-(j-d)][h].
\end{equation}
These are maps of complexes, since each term of a differential
is killed by the indicated reductions.

\begin{proposition}\label{prop:all-quotients}
The map $\operatorname{pr}_1$ of \eqref{eq:quotient-roof}
is a quasi-isomorphism. The composite
$\operatorname{pr}_{\widetilde v}\circ\operatorname{pr}_1^{-1}$
induces the bottom map of the following commutative square
before twisting by Frobenius.
\[
\begin{tikzcd}[column sep=large,row sep=large]
 H^a(X,\Gr^j_{\ev}\THH(X)[-2j])
   \arrow[r,"{(\operatorname{pr}_v\otimes\id)\rho_{\mathfrak X}}"]
   \arrow[d]&
 H^{a+h}(X,\Gr^{j-d}_{\ev}\THH(X)[-2(j-d)])\arrow[d]\\
 H^{a-j}(X,\Omega^j_{X/k})\arrow[r]&
 H^{a+h-j+d}(X,\Omega^{j-d}_{X/k}).
\end{tikzcd}
\]
After twisting, the vertical arrows are the maps of
hypercohomology induced by passage from a conjugate step
to its Cartier quotient. In particular, for $z_i$ the
bottom map lowers the degree of forms by $p^i$ and raises
the sheaf cohomology degree by $1+p^i$. For $c_i$ the
corresponding changes are $-p^{i+1}$ and $2+p^{i+1}$.
\end{proposition}

\begin{proof}
\emph{The change of base.}
Send $z$ to $\omega$ in $\cO$. We use the square
\[
\begin{tikzcd}[column sep=huge,row sep=large]
 \THH_*(\cO/\omega^m\,/\,\Sp[z])
      \arrow[r]\arrow[d]& k[u]\arrow[d,"{u\mapsto0}"]\\
 \HH_*(\cO/\omega^m\,/\,\cO)
      \arrow[r]&k .
\end{tikzcd}
\]
The lower left ring is $(\cO/\omega^m)\pd{[\omega^m]}$.
By Lemma~\ref{comeuu} the left map takes $u_1$ to zero,
since $E_\omega(\omega)=0$ in $\cO$. It takes the divided
powers of $t_{z^m}$ to those of $[\omega^m]$ by base change
of the regular quotient $\Z[z]\to\Z[z]/z^m$ along
$\Z[z]\to\cO$. On two vertices send both variables to
$\omega$, so all positive divided powers of $b$ map to zero.
The lower arrow has the resolution \eqref{eq:Tate-d} with
the above values of $y_i$, by the same proof as
Lemma~\ref{lem:Tate}. The map of resolutions fixes the
tilded generators. After augmenting the first vertex the
map on cooperations is consequently the projection killing
$u_L$ and the positive divided powers of $b$, and preserving
the entire basis in $e,f,z_i,c_i$.

On smooth algebras the comparison uses
$\THH(S/\Sp[z])\to\HH(S/\cO)$ and
$\THH(R)\to\HH(R/k)$. Use the shifted Hochschild--Kostant--Rosenberg
graded pieces on the bottom. These maps commute with the
two vertex maps of \eqref{eq:comodule} on the polynomial
charts. On $X$ the comparison kills $u$ and identifies the
quotient by $u$ in filtration degree $j$ with
$\Omega^j_{X/k}[-j]$, by the linearization and Cartier
calculation in Proposition~\ref{prop:ks}. That calculation
on the special fiber is independent of the model.

\smallskip\noindent
\emph{The last two factors of \eqref{eq:dr-all-quotients}.}
We explain the model for the shifted Hochschild--Kostant--Rosenberg
graded pieces of $\mathfrak X/\cO$, including its module
structure over $(\cO/\omega^m)\pd{[\omega^m]}$. In filtration
degree one it is
\[
 \mathcal I/\mathcal I^2\xrightarrow{\ d_{\mathcal P/\cO}\ }
        \Omega^1_{\mathcal P/\cO}|_{\mathfrak X}.
\]
On each affine take first a finite set of polynomial variables
presenting the ring. The immersion is a local complete
intersection \cite[Tag 069G]{Stacks}. With one set of variables
the relative term in filtration degree one is the conormal
module. With two sets, the normalized term is free on the
differences $x_{\nu,2}-x_{\nu,1}$. The sign of the differential
is fixed by the alternating sum of the two faces on an equation
$F$, which modulo the square of the ideal of relations is
\[
 F(x_2)-F(x_1)=
   \sum_\nu\frac{\partial F}{\partial x_\nu}
                      (x_{\nu,2}-x_{\nu,1}).
\]

In cosimplicial degree $s$ the normalized terms have positive
divided power degree in each of the $s$ sets of consecutive
differences. Project each set onto degree one and wedge in
order. Thus for a conormal monomial $\xi$ in the first set
of variables the map is
\[
 \xi\prod_{a=1}^s t_{x_{\nu_a,a+1}-x_{\nu_a,a}}
    \longmapsto
 \xi\otimes dx_{\nu_1}\wedge\cdots\wedge dx_{\nu_s}.
\]
It is linear over the divided powers of the constant equation
$\omega^m$. The first face gives the differential of
\eqref{eq:dr-all-quotients} by the preceding calculation.
An interior face can contribute only by splitting degree
two into $(1,1)$. The resulting wedge is zero, either
$dx\wedge dx$ or $dx\wedge dy+dy\wedge dx$, also for $p=2$.

To check the map, use the conormal sequence
\begin{equation}\label{eq:dr-conormal}
 0\longrightarrow\cO_{\mathfrak X}
 \xrightarrow{\,1\mapsto[\omega^m]\,}\mathcal I/\mathcal I^2
 \longrightarrow\Omega^1_{\mathcal P/\cO}|_{\mathfrak X}
 \longrightarrow\Omega^1_{\mathfrak X/(\cO/\omega^m)}
 \longrightarrow0 .
\end{equation}
This is exact by cotangent transitivity and smoothness.
For a finite presentation split it locally. In the last two
factors of \eqref{eq:dr-all-quotients} every basis element
$[F]$ complementary to $[\omega^m]$ gives contractible pairs
$[F]^{[r]}\mapsto[F]^{[r-1]}d_{\mathcal P/\cO}F$ for $r>0$.
The remaining graded algebra is
\[
  \cO_{\mathfrak X}\pd{[\omega^m]}
       \otimes_{\cO_{\mathfrak X}}
       \bigoplus_{b\geq0}\Omega^b_{\mathfrak X/(\cO/\omega^m)}[-b].
\]
The source has cohomology of these same ranks, by
\eqref{eq:exterior} and the corresponding local splitting of
$L_{\mathfrak X/\cO}$. The indicated monomials are hit on
cohomology, since a divided power of the constant relation
times one coordinate difference in every slot is a cocycle
by additivity of differences. This proves the quasi-isomorphism.
In filtration degree $j$ the normalized terms vanish for
$s>j$, since each set of differences has positive degree.
Thus only a finite totalization is needed, and it commutes
with filtered colimits. On each affine pass to the filtered
colimit over finite sets of variables presenting the ring.
The formula respects restriction and inclusion of variables,
so sheafification gives the asserted comparison.

\smallskip\noindent
\emph{The two projections.}
Tensor with the resolution of the bottom arrow in the square.
In the local splitting just used, the contraction of the
matched pairs is linear over $(\cO/\omega^m)\pd{[\omega^m]}$.
The remaining forms are flat over $\cO/\omega^m$. Thus
tensoring simply reduces the relative forms to $X$, proving
that $\operatorname{pr}_1$ is a quasi-isomorphism.

To coact, insert the left vertex and augment its resolution.
In the resulting cooperation factor the tilded generators
now have zero differential and give $e,f,z_i,c_i$.
The smooth factor is reduced by the quotient on forms just
described. Thus on a monomial in the first two factors of
\eqref{eq:dr-all-quotients} tensored with a conormal and
exterior monomial $\eta$ this map is
\[
  \widetilde v\otimes\eta\longmapsto
            v\otimes\operatorname{pr}_1(1\otimes\eta).
\]
Extraction of $v$ gives the second arrow of
\eqref{eq:quotient-roof}. This proves the square. In
particular we have used the cohomology of each conjugate
quotient, without identifying it with a graded piece of
the filtration on cohomology.
\end{proof}

For $v=e,f$ both arrows of \eqref{eq:quotient-roof}
factor through the resolution on $\widetilde e,\widetilde f$
tensored with $\Omega^j_{\mathfrak X/(\cO/\omega^m)}[-j]$.
Indeed pass to relative forms and kill $\widetilde z_i$
and all positive divided powers of $\widetilde c_i$ and of
conormals. This quotient still resolves $\Omega^j_{X/k}[-j]$
by flatness. Apply \eqref{eq:two-obstructions} with the
shifted \Cech\ differential $(-1)^j\check d$, placing
internal degree first. Thus on $H^{a-j}(X,\Omega^j_{X/k})$
the $e$ coefficient is $(-1)^{j+1}$ times the boundary for
lifting forms to $\mathfrak X_2$. The $f$ coefficient is
minus the composite of the two boundaries for forms as in
Proposition~\ref{prop:step-zero-operations}.

\subsection{The obstruction to extending the model}
We identify $B_{z_0/u_L}^{(1)}$ on the first conjugate step,
then deduce the formula for $B_f^{(1)}$ on step zero by the
Bockstein. We first fix the sign of the obstruction
$\operatorname{ob}(\mathfrak X)\in H^2(X,T_{X/k})$, where
$T_{X/k}$ is the sheaf of $k$-derivations.

Choose a finite affine cover $(U_\alpha)$ on which the model
has standard smooth presentations. Lift the presentations to
$\cO/\omega^{m+1}$, obtaining $\mathfrak U_\alpha^+$. On
overlaps lift the transition maps on functions to
\[
 \psi_{\alpha\gamma}\colon
 \cO_{\mathfrak U_\gamma^+}|_{U_\alpha\cap U_\gamma}
   \longrightarrow
 \cO_{\mathfrak U_\alpha^+}|_{U_\alpha\cap U_\gamma}.
\]
This is possible by formal smoothness since the overlaps
remain affine \cite[Tags 06AD and 02H6]{Stacks}. The lifts
are isomorphisms by flatness, as one sees modulo successive
powers of $\omega$. Identify the kernel of reduction with
$\cO_X$ by multiplication by $\omega^m$. Define $o$ by
\begin{equation}\label{eq:ob-cocycle}
 (\psi_{\alpha\gamma}\psi_{\gamma\delta}
                 -\psi_{\alpha\delta})(s)
       =\omega^m o_{\alpha\gamma\delta}(\bar s),
 \qquad \operatorname{ob}(\mathfrak X)=[o].
\end{equation}
The square-zero ideal gives the derivation rule, and
associativity on four opens gives the cocycle condition.
Any two local lifts are isomorphic by the same lifting
argument. Changing the comparisons by $\omega^m$ times a
cochain of derivations changes $o$ by its coboundary.
Hence $[o]$ is independent of the choices and vanishes
exactly when the local lifts can be glued.

Write $\smile$ for cup product followed by evaluation of
vector fields on one-forms. Let $q$ denote the Cartier
quotient on the first conjugate step and $\iota_a$ the map
from step zero as in Proposition~\ref{prop:step-zero-operations}.

\begin{proposition}\label{prop:first-step-z}
For each $a$ the following diagram commutes, where the
unlabelled arrow is induced by the inclusion of the first
conjugate step.
\[
\begin{tikzcd}[column sep=small,row sep=large]
 H^a(X^{(1)},\tau_{\leq1}F_{X/k,*}\Omega^\bullet_{X/k})
    \arrow[rr]\arrow[d,"q"']&&
 H^a_{\dR}(X/k)\arrow[d,"B_{z_0/u_L}^{(1)}"]\\
 H^{a-1}(X,\Omega^1_{X/k})^{(1)}
    \arrow[r,"{(\operatorname{ob}(\mathfrak X)\smile -)^{(1)}}"']&
 H^{a+1}(X,\cO_X)^{(1)}
    \arrow[r,"\iota_{a+1}"']&
 H^{a+1}_{\dR}(X/k).
\end{tikzcd}
\]
\end{proposition}
\begin{proof}
Apply Proposition~\ref{prop:all-quotients} to $j=1$ and
$v=z_0$. We first compute the bottom arrow before twisting.
In \eqref{eq:dr-all-quotients} the part on $\widetilde e$,
$\widetilde f$ resolves reduction modulo $\omega$.
The remaining terms are flat over $\cO/\omega^m$, so we may
perform this reduction first. In filtration degree one we
are left with
\begin{equation}\label{eq:ob-cone}
 \underbrace{\cO_X\widetilde z_0}_{-1}
 \xrightarrow{\ \widetilde z_0\mapsto[\omega^m]\ }
 \underbrace{(\mathcal I/\mathcal I^2)|_X}_{0}
 \xrightarrow{\ d_{\mathcal P/\cO}\ }
 \underbrace{\Omega^1_{\mathcal P/\cO}|_X}_{1}.
\end{equation}
The subscripts give cohomological degrees. By
\eqref{eq:dr-conormal} restricted to $X$, this complex
resolves $\Omega^1_{X/k}[-1]$. In \eqref{eq:quotient-roof}
the left arrow is the quotient of
the last term onto $\Omega^1_{X/k}[-1]$. The right arrow
projects the first term onto $\cO_X[1]$. We show that this
projection represents cup product with $[o]$.

\smallskip\noindent
\emph{Identification with the obstruction.}
Over $U_\alpha$ lift the presentation map to
$\pi_\alpha:\mathcal P|_{U_\alpha}\to\cO_{\mathfrak U_\alpha^+}$.
For the variable indexed by $(V,s)$ choose a lift on
$V\cap U_\alpha$, which is possible by affineness.
Define maps on the middle and last terms of
\eqref{eq:ob-cone} by
\[
\begin{aligned}
 \omega^m r_\alpha([F])&=\pi_\alpha(F)
                         &&(F\in\mathcal I),\\
 \omega^m \theta_{\alpha\gamma}(d_{\mathcal P/\cO}s)
   &=\psi_{\alpha\gamma}\pi_\gamma(s)-\pi_\alpha(s)
                         &&(s\in\mathcal P).
\end{aligned}
\]
The right sides belong to the ideal identified with $\cO_X$
by $\omega^m$. The first vanishes on $\mathcal I^2$ and the
second comes from a derivation. Write $\check d$ for the
\Cech\ differential. Then
\[
 r_\alpha([\omega^m])=1,\qquad
 \check d r=\theta\,d_{\mathcal P/\cO},\qquad
 (\check d \theta)_{\alpha\gamma\delta}(d_{\mathcal P/\cO}s)
       =o_{\alpha\gamma\delta}(\bar s).
\]
For the last equality transport all terms to the first open.
The remaining difference is
$(\psi_{\alpha\gamma}\psi_{\gamma\delta}
 -\psi_{\alpha\delta})\pi_\delta(s)$ divided by $\omega^m$.

These identities give a homotopy into the shifted \Cech\
resolution of $\cO_X[1]$. Its two components are $r$ on
the middle term and $\theta$ on the last term of \eqref{eq:ob-cone}.
Indeed the differential in the target is $-\check d$, so
the three components of the differential of this homotopy are
\[
        1,\qquad -\check d r+\theta\,d_{\mathcal P/\cO}=0,
          \qquad -\check d \theta .
\]
Thus projection onto $\widetilde z_0$ agrees with the quotient
to $\Omega^1_{X/k}[-1]$ followed by evaluation against $o$.
On cohomology this is cup product with $[o]$. Twisting and
mapping step zero into de Rham cohomology proves the diagram.
\end{proof}

\begin{corollary}\label{prop:dr-obstruction}
Let $d_{X/k}\colon H^a(X,\cO_X)\to H^a(X,\Omega^1_{X/k})$
be induced by the universal derivation.
For $c\in H^a(X,\cO_X)$ we have
\begin{equation}\label{eq:dr-obstruction}
\begin{aligned}
 B_{z_0/u_L}^{(1)}\beta\,\iota_a(c^{(1)})
       &=-B_f^{(1)}\iota_a(c^{(1)})\\
       &=\iota_{a+2}\big(
          (\operatorname{ob}(\mathfrak X)\smile d_{X/k}c)^{(1)}
                    \big).
\end{aligned}
\end{equation}
In particular for a global function $t$ on $X$ one has
\[
 B_{z_0/u_L}^{(1)}([t^{p-1}dt])
  =-B_f^{(1)}(t^p)
  =\iota_2\big((\operatorname{ob}(\mathfrak X)\smile dt)^{(1)}\big).
\]
\end{corollary}
\begin{proof}
The first equality follows from \eqref{eq:dr-bockstein},
since $B_{z_0/u_L}^{(1)}$ kills step zero. To apply
Proposition~\ref{prop:first-step-z} to the left side we
only need the Cartier quotient of the Bockstein.

Work in the derived category of sheaves of abelian groups
on $X^{(1)}$. The composite from step zero with the crystalline
Bockstein factors canonically through
$(\tau_{\leq1}F_{X/k,*}\Omega^\bullet_{X/k})[1]$, by truncation
in degree zero. We have a commutative diagram
\[
\begin{tikzcd}[column sep=large,row sep=large]
 \cO_{X^{(1)}} \arrow[r,"\text{step zero}"]
       \arrow[d,"d_{X^{(1)}/k}"']\arrow[dr,dashed]&
 F_{X/k,*}\Omega^\bullet_{X/k} \arrow[r,"\beta"]&
 (F_{X/k,*}\Omega^\bullet_{X/k})[1]\\
 \Omega^1_{X^{(1)}/k}&
 (\tau_{\leq1}F_{X/k,*}\Omega^\bullet_{X/k})[1]
      \arrow[l,"{q[1]}"]\arrow[ur,hook].
\end{tikzcd}
\]
Indeed the two maps to $\Omega^1_{X^{(1)}/k}$ are maps
of sheaves in degree zero. For a local function $t$, step
zero sends $t^{(1)}$ to $t^p$. On the affine line over
$W_2(k)$ the identity $d(t^p)=p t^{p-1}dt$ computes its
Bockstein by crystalline comparison
\cite[Tag 07MW]{Stacks}. By functoriality on $X$ this gives
$[t^{p-1}dt]$, whose Cartier image is $d(t^{(1)})$.
Applying $H^a$ to the diagram and using
Proposition~\ref{prop:first-step-z} proves the formula.
\end{proof}

\subsection{Nonzero operations on de Rham cohomology}
We use \eqref{eq:dr-obstruction} and products of classes
from curves to obtain every positive shift in cohomological
degree, for every length $m$.

\begin{proposition}\label{prop:nonzero-dr}
Fix $m\geq2$ and $l\geq1$. For any $\cO$ as in the
introduction there is a smooth $\cO/\omega^m$-model with
special fiber
\[
           X=E^l\times_k\mathbb A^{l+1}_k
\]
for an elliptic curve $E/k$, and a coordinate $t_0$ on the
affine space such that, for $1\leq 2r+\epsilon\leq l$ and
$\epsilon\in\{0,1\}$,
\[
  B_{e^\epsilon f^{[r]}}^{(1)}(t_0^p)\ne0
            \quad\text{in }H^{2r+\epsilon}_{\dR}(X/k).
\]
For $l\geq2$ one also has
\[
 B_{z_0/u_L}^{(1)}\big([t_0^{p-1}dt_0]\big)
        =-B_f^{(1)}(t_0^p)\ne0
            \quad\text{in }H^2_{\dR}(X/k).
\]
In particular the model for $l\geq2$ does not extend smoothly
to $\cO/\omega^{m+1}$.
\end{proposition}
\begin{proof}
Lift a smooth Weierstrass equation of $E$ to $\cO/\omega^{m+1}$
and take the $l$-fold product of this lift. Let $\mathfrak Y$
be its reduction modulo $\omega^m$ and $Y=E^l$ its special
fiber. For $1\leq i\leq l$ take a nonzero class of
$H^1(E,\cO_E)$ and denote its pullback from the $i$-th factor
by $\xi_i$. Since $H^2(E,\cO_E)=0$, these classes lift
on their respective factors one order at a time. Choose
\Cech\ cocycles $g_i$ lifting them modulo $\omega^{m+1}$,
pulled back to a common finite affine cover.

Over $\mathfrak Y$ glue affine spaces with coordinates
$t_0,\ldots,t_l$ by the following rule modulo $\omega^m$
\begin{equation}\label{eq:glue-dr}
\begin{aligned}
 t_{i-1,\gamma}
  &=t_{i-1,\alpha}+\omega^{a_i}(g_i)_{\alpha\gamma}\,t_{i,\alpha}
                              &&(1\leq i\leq l),\\
 t_{l,\gamma}&=t_{l,\alpha},&
 a_i&=\begin{cases}1&i\text{ odd},\\ m-1&i\text{ even}.\end{cases}
\end{aligned}
\end{equation}
All cross terms in a composite of two changes of coordinates
have a factor $\omega^{a_i+a_{i+1}}=\omega^m$. Thus the
cocycle condition follows from $\check d g_i=0$. This gives the total
space $\mathfrak X$ of a vector bundle over $\mathfrak Y$,
with the asserted special fiber. We also write $\xi_i$ for
its pullback to $X$.

For even $j<l$ the boundary for $\mathfrak X_2$ sends $t_j$
to $t_{j+1}\xi_{j+1}$. To compute the obstruction use the
same transitions modulo $\omega^{m+1}$ on ordered overlaps.
For $j+2\leq l$ the two ways of transporting $t_j$ on a
triple intersection differ by the cross term
\[
  \omega^m(g_{j+2})_{\alpha\gamma}
           (g_{j+1})_{\gamma\delta}\,t_{j+2,\alpha}.
\]
Thus \eqref{eq:step-zero-operations}, \eqref{eq:ob-cocycle}
and Corollary~\ref{prop:dr-obstruction} give
\[
\begin{aligned}
 B_e^{(1)}(t_j^p)&=-\iota_1\big((t_{j+1}\xi_{j+1})^{(1)}\big)
                                  &&(j+1\leq l),\\
 B_f^{(1)}(t_j^p)&=-\iota_2\big((t_{j+2}\xi_{j+2}\xi_{j+1})^{(1)}\big)
                                  &&(j+2\leq l).
\end{aligned}
\]
Both derivations kill $\iota_1(\xi_i^{(1)})$, since we
can take $y=z=0$ in \eqref{eq:two-obstructions} for the
cocycle lift $g_i$. Thus at each iteration only the coordinate
changes. By multiplicativity of the step-zero map and
\eqref{eq:dr-ordered}, for $1\leq h=2r+\epsilon\leq l$ we get
\begin{equation}\label{eq:glue-value}
 B_{e^\epsilon f^{[r]}}^{(1)}(t_0^p)
  =\big(B_e^{(1)}\big)^\epsilon\big(B_f^{(1)}\big)^r(t_0^p)
  =(-1)^{r+\epsilon}\iota_h\big((t_h\xi_h\cdots\xi_1)^{(1)}\big).
\end{equation}
To see that this class is nonzero, restrict to the section of
$X\to Y$ given by $t_h=1$ and all other coordinates zero.
On $E$ the map $H^1(E,\cO_E)^{(1)}\to H^1_{\dR}(E/k)$ is
injective, since the quotient by conjugate step zero has
cohomology sheaves in degrees at least one. The product of
the resulting nonzero classes on distinct factors of $Y$
is nonzero by the de Rham K\"unneth formula
\cite[Tag 0FM9]{Stacks}.

For $l\geq2$, Corollary~\ref{prop:dr-obstruction} applied to
$t_0$ now gives the formula on the one-form and proves
nonextendibility.
\end{proof}

For $l=1$ the gluing \eqref{eq:glue-dr} extends one order
further by lifting the equation of the curve and the cocycle
$g_1$. Thus even a liftable model may have $B_e^{(1)}\ne0$.
For $l\geq2$ the formula \eqref{eq:glue-value} attains the
bound $h+d\leq l$ of Proposition~\ref{prop:dr-filtration}
at $h=l$ and $d=0$, since $X$ is affine over the $l$-dimensional
scheme $Y$.

\begin{corollary}\label{cor:distinguish-last-order}
For each $m\geq3$ there are two smooth marked models over
$\cO/\omega^m$ which agree modulo $\omega^{m-1}$ and have
the same $D_n^{(1)}$ and $B_e^{(1)}$ on de Rham cohomology.
Their $B_f^{(1)}$ and $B_{z_0/u_L}^{(1)}$ are different.
\end{corollary}
\begin{proof}
Take $l=2$ in \eqref{eq:glue-dr}. For the second model set
$g_2=0$. This removes a term divisible by $\omega^{m-1}$.
The two models agree modulo $\omega^2$, so
Theorem~\ref{thm:intro-dr} gives identical $D_n^{(1)}$ and
\eqref{eq:dr-bockstein} gives identical $B_e^{(1)}$.
The second model lifts one order further, since the sole
remaining transition only requires a lift of $g_1$ on the
lifted product of curves. Thus its $B_f^{(1)}$ and
$B_{z_0/u_L}^{(1)}$ vanish by Proposition~\ref{prop:longer-lift}.
For the first model both are nonzero by
Proposition~\ref{prop:nonzero-dr}.
\end{proof}

\begin{example}\label{ex:proper-degree-one}
There is also a smooth proper example in every characteristic
in which
\[
 B_e^{(1)}\colon H^1_{\dR}(X/k)\longrightarrow H^2_{\dR}(X/k)
\]
is nonzero. Take $k$ algebraically closed, $\cO=\wc$ and
$\omega=p$. We construct a free action of the constant group
$G=\Z/p$ on a smooth complete intersection $Y$ of dimension
three, together with a lift of the action.

Act on $\mathbb P^{5p-1}_k$ by cyclically permuting each of
five blocks of $p$ coordinates. On geometric points the fixed
locus is $\mathbb P^4$. The invariant forms of degree $2p$
have no base points, by taking squares of products of
translates of a linear form. They realize every first jet at
a free point. Indeed multiply a quadric by the squares of
$p-1$ linear forms vanishing respectively at the other
points of the orbit and nonzero at the chosen point. The sum
of the translates has the prescribed jet for a suitable
choice of the quadric.

Put $N=5p-1$. Thus $N-3>4$ general invariant equations
avoid the fixed locus and cut out a smooth threefold $Y$.
Indeed at a given free point the conditions to vanish and
have dependent differentials have total codimension
$(N-3)+4=N+1$ by the rank formula. Lift the coefficients
of each orbit of monomials together to $\wc$. Smoothness and
freeness persist by the Jacobian criterion and properness.
The quotient is a smooth proper scheme, and the quotient map
is a finite \'etale $G$-torsor \cite[Tag 07S7]{Stacks}.
Let $\mathfrak X$ be its reduction modulo $p^m$ and $X=Y/G$.

The Koszul resolution gives $H^0(Y,\cO_Y)=k$ and
$H^1(Y,\cO_Y)=0$, and similarly for the lift modulo $p^2$.
Hence descent along this torsor gives the square
\[
\begin{tikzcd}[column sep=large,row sep=large]
 \operatorname{Hom}(G,W_2(k))\arrow[r]\arrow[d,"\sim"']&
 \operatorname{Hom}(G,k)\arrow[d,"\sim"]\\
 H^1(\mathfrak X_2,\cO_{\mathfrak X_2})\arrow[r]&
 H^1(X,\cO_X).
\end{tikzcd}
\]
Indeed in degree one of the descent spectral sequence only
the group cohomology of the constants contributes. The top
map is zero since every homomorphism has image in
$W_2(k)[p]=pW_2(k)$. Thus the class $\xi$ corresponding to
$g^i\mapsto i\bmod p$ for a generator $g$ of $G$ has nonzero
boundary in $H^2(X,\cO_X)$. Lifting the values to
$0,\ldots,p-1$ gives the explicit cocycle
\begin{equation}\label{eq:proper-carry}
 \partial\xi\colon(g^i,g^j)\longmapsto
           \left\lfloor\frac{i+j}{p}\right\rfloor ,
            \qquad 0\leq i,j<p.
\end{equation}

Since $X$ lifts to $W_2(k)$, the two weights $0,1$ of
Theorem~\ref{thm:intro-dr} split conjugate step zero off
step one, also when $p=2$. The quotient by step one has
no hypercohomology in degree one. Hence $\iota_2$ is
injective, and \eqref{eq:step-zero-operations} gives
\[
 B_e^{(1)}\iota_1(\xi^{(1)})
       =-\iota_2\big((\partial\xi)^{(1)}\big)\ne0 .
\]
\end{example}

\begin{example}\label{ex:proper-z}
The operator $B_{z_0/u_L}^{(1)}$ can also be nonzero on
a smooth proper scheme, for every $m\geq2$. We continue
with the free action of $G=\Z/p$ on $Y$ in
Example~\ref{ex:proper-degree-one}. Write $\mathfrak Y$
for the lift of $Y$ to $\wc$ constructed there. Take an
elliptic curve $\mathfrak E$ over $\wc$ with special fiber $E$.

We first choose a point $P$ of $\mathfrak E(W_m(k))$ killed
by $p$ which reduces to the identity modulo $p^{m-1}$.
Take a parameter $s$ at the identity of the formal group.
In this parameter multiplication by $p$ is
\[
           [p](s)=ps+a_2s^2+\cdots .
\]
Choose $P^+$ modulo $p^{m+1}$ with parameter $p^{m-1}c$,
$c\in\wc$. For $m\geq3$ the parameter of $[p]P^+$ is
$p^m c$ modulo $p^{m+1}$. For $m=2$ it is
$p^2(c+a_2c^2)$ modulo $p^3$. Since $k$ is infinite we may
choose $c$ so that this parameter is nonzero. Thus the
reduction $P$ of $P^+$ has the required properties and
$[p]P^+$ corresponds to a nonzero tangent vector $v$ at the
identity of $E$, using $1\mapsto p^m$ on the square-zero
ideal. Choose an invariant differential $\eta$ with $\eta(v)=1$.

Let a generator $g$ of $G$ act on
$\mathfrak Y_m\times_{W_m(k)}\mathfrak E_m$ by
\[
                       (y,x)\longmapsto(gy,x+P).
\]
The action is free. Its quotient $\mathfrak X$ is smooth and
proper with special fiber $X=(Y/G)\times_k E$. We compute
the pairing of its obstruction with the pullback of $\eta$.
On the \'etale cover $Y\times E\to X$ use the product lift
modulo $p^{m+1}$. On the component indexed by $g^i$,
$0\leq i<p$, take the pullback on functions by $g^i$ on the
first factor and translation by $[i]P^+$ on the second.
Formula \eqref{eq:ob-cocycle} applies to this cover. Indeed
\'etale maps lift uniquely up to unique isomorphism through
nilpotent thickenings. On a common affine refinement the
comparisons differ by a cochain of derivations as above,
and \'etale and Zariski cohomology agree for quasi-coherent
sheaves \cite[Tags 04DY and 03OY]{Stacks}.

For two successive transitions the difference on the
elliptic factor is translation by
$\lfloor(i+j)/p\rfloor[p]P^+$. Dividing the difference on
functions by $p^m$ and evaluating against $\eta$ therefore
gives exactly \eqref{eq:proper-carry}, since $\eta(v)=1$.
Thus $\operatorname{ob}(\mathfrak X)\smile\eta$ is the
pullback of $\partial\xi$ from $Y/G$.

Choose $\alpha\in H^1_{\dR}(E/k)$ with Cartier quotient
$\eta^{(1)}$, possible since $H^2(E,\cO_E)=0$. Write
$\operatorname{pr}_{Y/G},\operatorname{pr}_E$ for the projections
of $X=(Y/G)\times_k E$. Proposition~\ref{prop:first-step-z}
gives
\[
 B_{z_0/u_L}^{(1)}(\operatorname{pr}_E^*\alpha)
     =\operatorname{pr}_{Y/G}^*\iota_2\big((\partial\xi)^{(1)}\big)
     \ne0 ,
\]
since $\operatorname{pr}_{Y/G}$ has a section. For the product
lift this operator vanishes by Proposition~\ref{prop:longer-lift}.
For $m\geq3$ the two marked proper lifts agree modulo
$p^{m-1}$, so have identical $D_n^{(1)}$ and $B_e^{(1)}$
as in Corollary~\ref{cor:distinguish-last-order}.
\end{example}

\subsection{Finite crystalline coefficients}
For $r\geq2$ the endomorphism specified by $P_{p^r}$ has
coefficients in $\wc/p^r$. Its reduction modulo $p$ has a useful
description. In the unramified case
\begin{equation}\label{eq:theta-lifts}
   \overline P_{p^r}=
   -\overline{p/\omega}^{\,p^r}\,
                    (\Theta^p-\Theta)^{p^{r-2}} .
\end{equation}
Indeed apply \eqref{eq:all-reductions} with $n=p^{r-1}$ and
group the factors of \eqref{eq:distribution} in blocks of $p$.
Use $\prod_{i\in\F_p}(T-i)=T^p-T$ and the definition of $\Theta$
in Corollary~\ref{cor:projectors}. In the ramified case the
same calculation gives
$\overline P_{p^r}=(-D_1^{(1)})^{p^{r-1}}$. Thus the periodic
calculation supplies lifts with finite coefficients of these
powers, including the nilpotent part detected by
$\Theta^p-\Theta$.

As an illustration of the integral law take $r\geq2$ and
$c\in\wc/p^r$. The point with $X_0=p^{r-1}c$ and $X_i=0$ for
$i>0$ is the Teichm\"uller vector $[p^{r-1}c]$ in $W[p]$.
Indeed $pX_0=0$ and $X_0^2=0$, and multiplication of a Witt
vector by a Teichm\"uller vector multiplies its $i$-th Witt
coordinate by $X_0^{p^i}$. Evaluation is continuous on this
point. The resulting automorphism of $R\Gamma_{\crys}(X/\wc)/p^r$
is the identity plus the composite of the three arrows
\[
\begin{tikzcd}[column sep=huge,row sep=large]
 R\Gamma_{\crys}(X/\wc)/p^r\arrow[r,"\mathrm{red}"]&
 R\Gamma_{\crys}(X/\wc)/p
                 \arrow[d,"{\overline P_p/(p-1)!}"]\\
 R\Gamma_{\crys}(X/\wc)/p^r&
 R\Gamma_{\crys}(X/\wc)/p\arrow[l,"{p^{r-1}c}"] .
\end{tikzcd}
\]
The final arrow is induced by the map of coefficient modules.
This follows from $X_0=(p-1)!\,z^{[p]}$ and the base $p$
expansion, since every other positive monomial either uses some
$X_i$ with $i>0$ or has a factor $X_0^2$.

\section{What the operators determine about the lift}\label{sec:reconstruction}

We fix $X/k$ and $m\geq2$. A lift is \emph{marked} if it is
equipped with an identification of its special fiber with $X$.
An isomorphism of marked lifts induces the identity on $X$.
All the thickenings have the same underlying topological space.
We first keep the complexes of sheaves on this space. We will
then examine the effect of taking global sections.

\subsection{One coaction in all degrees}\label{subsec:total-coaction}
There are two ways to assemble the operators, according to
whether one has already taken cohomology. For the de Rham
cohomology of a quasi-compact separated $X$, put the
cooperations in homological degree $h$ in cohomological degree
$-h$. The graded Hopf algebra acting by coaction is
\begin{equation}\label{eq:all-coefficients}
 \left(
 k\pd{x,f,c_i/u_L^{p^{i+1}}\mid i\geq0}
       \otimes_k\Lambda_k(e,z_i/u_L^{p^i}\mid i\geq0)
 \right)^{(1)} .
\end{equation}
Use $\Delta$ as in Section~\ref{subsec:higher-dr}. Over this
graded algebra the scalar extension of $H^*_{\dR}(X/k)$ has
a single degree-zero automorphism given by
\begin{equation}\label{eq:universal-operator}
 a\otimes y\longmapsto(a\otimes1)\rho_{\dR}(y)
       =\sum_w a\,w^{(1)}\otimes B_w^{(1)}(y).
\end{equation}
The sum runs over the basis \eqref{eq:dr-monomial}, including
$1$. It is finite on each input by
Proposition~\ref{prop:dr-filtration}.
The inverse of \eqref{eq:universal-operator} applies reversal of
the two vertices to the first factor of $\rho_{\dR}(y)$ before
multiplication by $a$. The two composites are the identity by
coassociativity and the counit. Taking $a=1$ and applying the
projections of \eqref{eq:all-B} recovers every operation.
In particular $w=x^{[n]}$ gives $D_n^{(1)}$ on cohomology.

\begin{corollary}\label{cor:positive-liftable}
Suppose $\mathfrak X$ extends smoothly to $\cO/\omega^{m+1}$.
Then the action on all de Rham cohomology is determined by
$D_1^{(1)}$ and the crystalline Bockstein of $X$. If
$H^{a+1}_{\crys}(X/\wc)$ has no $p$-torsion, every coefficient
of positive homological degree vanishes on $H^a_{\dR}(X/k)$.

Even without an extension, if $m=2$, $p>2$ and $\dim X\leq p$,
then $D_1^{(1)}$ and the crystalline Bockstein determine all
the coefficients on de Rham cohomology.
\end{corollary}
\begin{proof}
In the first case Proposition~\ref{prop:longer-lift} leaves
only $x^{[n]}$ and $x^{[n]}e$. By \eqref{eq:dr-ordered}
and \eqref{eq:dr-bockstein} the latter coefficient is
\[
 D_n^{(1)}
   \big(D_1^{(1)}\beta-\beta D_1^{(1)}
                         -\overline{p/\omega}^{\,p}\beta\big).
\]
The integral boundary out of $H^a_{\dR}(X/k)$ lands in
$H^{a+1}_{\crys}(X/\wc)[p]$, proving the vanishing.
In the second case quasi-coherent cohomology vanishes above
$\dim X$ by Grothendieck's vanishing theorem. Hence
Proposition~\ref{prop:dr-filtration} excludes $z_i$ for $i>0$
and every $c_i$, since the sum of homological degree and
numerator filtration degree is then greater than $p$.
By \eqref{eq:dr-brackets} we have
\[
 B_f^{(1)}=-(B_e^{(1)})^2,\qquad
 B_{z_0/u_L}^{(1)}
        =-\tfrac12[D_1^{(1)},B_e^{(1)}].
\]
Now use \eqref{eq:dr-ordered}, \eqref{eq:distribution} and
the first identity of \eqref{eq:dr-bockstein}.
\end{proof}

For the integral operations we use the descent isomorphism
itself. Write $\cN^{\geq j}R\Gamma_{\crys}(-/\wc)$ for the
complex of sheaves on $X$ obtained by varying the open set.
By Proposition~\ref{prop:circle-interchange} there is one
isomorphism of circle-filtered graded complexes
\begin{equation}\label{eq:one-stratification}
\begin{tikzcd}[row sep=large]
 \displaystyle\mathcal K_{\TC}(z_0,z_1)
   \ctensor_{\eta_R,\TC_*(k)}
   \left(\bigoplus_{j\in\Z}\cN^{\geq j}R\Gamma_{\crys}(-/\wc)
                   \,\sigma^j\right)
                    \arrow[d,"\sim"]\\
 \displaystyle\mathcal K_{\TC}(z_0,z_1)
   \ctensor_{\eta_L,\TC_*(k)}
   \left(\bigoplus_{j\in\Z}\cN^{\geq j}R\Gamma_{\crys}(-/\wc)
                   \,\sigma^j\right).
\end{tikzcd}
\end{equation}
The sum denotes the graded object, with completion in each
motivic filtration degree $j$. In degree $j=0$ the smooth
coefficient is the whole crystalline complex. Multiplication by
$v$ records the inclusions of successive Nygaard steps.
The two base changes in \eqref{eq:one-stratification} use
the different units of \eqref{eq:cyclic-units}. Preceding the
isomorphism by $y\mapsto1\otimes y$ gives all the maps
$\rho_{\TC,j}$.

For clarity, over $\mathcal K_{\TC}(z_0,z_1,z_2)$ let
$\eta_{z_i}^*$ denote completed base change from $\TC_*(k)$
at the vertex $z_i$. Pulling \eqref{eq:one-stratification}
back along the three inclusions of two vertices gives the
commutative triangle
\[
\begin{tikzcd}[row sep=large,column sep=huge]
 \eta_{z_2}^*\Gr^\bullet\TC(X)[-2\bullet]
     \arrow[r,"\text{omit }z_1"]\arrow[d,"\text{omit }z_0"']&
 \eta_{z_0}^*\Gr^\bullet\TC(X)[-2\bullet]\\
 \eta_{z_1}^*\Gr^\bullet\TC(X)[-2\bullet]
        \arrow[ur,"\text{omit }z_2"']&
\end{tikzcd}
\]
in which the top arrow uses $\Delta_{\TC}$ in
\eqref{eq:derived-diagonal-TC}. Repeating a vertex gives
the identity. We retain this homotopy and its higher
compatibilities, furnished by the Amitsur diagram. Precisely,
the coherent coaction is a cosimplicial algebra over
$\mathcal K_{\TC}(z_0,\ldots,z_s)$ with given zeroth term
$\Gr^\bullet\TC(X)[-2\bullet]$ and with the base change along
each map of strings an equivalence. The isomorphism
\eqref{eq:one-stratification} is the change of vertex in
degree one.

\begin{proposition}\label{prop:one-coaction}
Taking circle graded degree zero of \eqref{eq:one-stratification}
and its compatibilities gives $\rho_{\mathfrak X}$ on the
unlocalized graded complex of $\THH$. Inverting $v$ with its
circle filtration degree $1$ and completing in the resulting
circle filtration gives the corresponding coherent coaction
for $\TP$ along $\can$. In particular the single datum
\eqref{eq:one-stratification} with its compatibilities gives all
the operations of Theorems~\ref{thm:intro-dr}
and~\ref{thm:intro-crys} and \eqref{eq:universal-operator}.
\end{proposition}
\begin{proof}
The first assertion follows term by term from
\eqref{eq:circle-gr} and Proposition~\ref{prop:circle-interchange}.
In particular we take circle graded degree zero \emph{before}
projecting the derived cooperations to homological degree zero.

For the second assertion let $C^s_{\mathfrak X,\TC}$ and
$C^s_{\mathfrak X,\TP}$ denote the graded complexes inside
\eqref{eq:cyclic-adams-TC} and \eqref{eq:cyclic-adams-TP},
respectively, before taking weight $j$ and the circle quotient.
In motivic filtration degree $j$ and circle step $a$, choose
$r\geq\max(0,-a)$. Using the first vertex we have
\begin{equation}\label{eq:filtered-inversion}
\begin{tikzcd}[column sep=large]
 F_{\rm circ}^{a+r}(C^s_{\mathfrak X,\TC})_{j-r}
       \arrow[r,"\can"]&
 F_{\rm circ}^{a+r}(C^s_{\mathfrak X,\TP})_{j-r}
       \arrow[r,"\sigma^r"]&
 F_{\rm circ}^{a}(C^s_{\mathfrak X,\TP})_j .
\end{tikzcd}
\end{equation}
On the circle layer $a+r+i$, for $i\geq0$, the first map
identifies two copies of $(C^s_{\mathfrak X})_{j+a+i}$ times
$\upsilon^{a+r+i}$. It is an equivalence on these steps by
completeness. The second map multiplies by $\can(v)^{-r}$.
Increasing $r$ by one on the left amounts to multiplication
by $v$, so the formula is independent of $r$ under the
transition maps of filtered localization.

Equivalently, on each string one can invert the images of $v$
at all vertices, placing their inverses in circle step $-1$,
and then complete. This construction commutes with the maps
of strings. On circle graded pieces all these images are the
same $\upsilon$, so the comparison with the periodic diagram
is an equivalence by \eqref{eq:circle-gr} and completeness.
This also explains how to change the vertex in
\eqref{eq:filtered-inversion}. In homological degree zero one
uses $\eta_R(\sigma)=L\sigma$ as in \eqref{eq:cyclic-units}.

Applying the pair projections of \eqref{eq:cyclic-pair}
now recovers the individual maps, including those with
finite coefficients. On the $\THH$ side localize by $u$,
take weight zero, and twist as in \eqref{eq:conj}. This gives
\eqref{eq:universal-operator} and its ordinary part
\eqref{eq:intro-dr-proj}. The comparison of these operations
in \eqref{eq:all-reductions} uses in addition the cyclotomic
Frobenius.
\end{proof}

\subsection{An automorphism on the crystalline complex}
We can also start with the whole crystalline complex in
motivic filtration degree $j=0$. Give it the Nygaard filtration
and give $\wc$ the filtration $p^{\max(a,0)}\wc$ in step $a$.
As before we work on opens and can take derived global
sections afterwards. The subscript $0$ on
$\mathcal K_{\TP}(z_0,z_1)_0$ selects the motivic filtration
degree and retains \emph{all} homological degrees.

\begin{proposition}\label{prop:total-crystalline}
The periodic descent isomorphism in motivic filtration degree
zero is a filtered $\mathcal K_{\TP}(z_0,z_1)_0$-linear
automorphism $\mathcal U_{\mathfrak X}$ of
\[
  \mathcal K_{\TP}(z_0,z_1)_0
                     \ctensor_{\wc}R\Gamma_{\crys}(X/\wc).
\]
Its formula and the recovery of the coaction in any motivic
filtration degree $j\in\Z$ are
\begin{equation}\label{eq:total-periodic}
 \begin{aligned}
 \mathcal U_{\mathfrak X}(a\otimes c)
     &=(a\otimes1)\rho_{\TP,0}(c),\\
 \sigma^{-j}\rho_{\TP,j}(c\,\sigma^j)
     &=\big(\sigma^{-1}\eta_R(\sigma)\big)^j
             \mathcal U_{\mathfrak X}(1\otimes c)
       =L^j\mathcal U_{\mathfrak X}(1\otimes c).
 \end{aligned}
\end{equation}
The $\sigma$ outside the coaction is at the left vertex.
With its multiplicative compatibilities on strings this
automorphism determines the three descent diagrams.
\end{proposition}
\begin{proof}
Both maps on filtered constants $\wc$ coincide already on
the charts of \eqref{eq:envelope}. Indeed every vertex map
is over $\wc$ and $p^a$ lies in circle step $a$ for $a\geq0$.
This gives a common filtered map through the base of the
derived tensor product. On the smooth periodic complex,
multiplication by $\sigma^j$ gives, for any circle step $a$,
\[
 \cN^{\geq j+a}R\Gamma_{\crys}(X/\wc)
   \xrightarrow{\ \sim\ }
 F_{\rm circ}^a\big(\Gr^j\TP(X)[-2j]\big),\qquad
      c\longmapsto c\,\sigma^j ,
\]
by \eqref{eq:circle}. Thus extension from the weight-zero
complex along $\wc\to\TP_*(k)$ gives the whole filtered
graded complex. Explicitly, in degree $j$ the extension
translates the filtration by $j$, with inverse multiplication
by $\sigma^{-j}$. The formula is valid on affine opens and
on derived global sections for quasi-compact separated $X$
by a finite affine cover.

It follows by associativity that for either vertex the
weight-zero base change has the same source
\[
\begin{tikzcd}[row sep=large]
 \mathcal K_{\TP}(z_0,z_1)_0\ctensor_{\wc}R\Gamma_{\crys}(X/\wc)
       \arrow[d,"\sim"']\\
 \left(\mathcal K_{\TP}(z_0,z_1)
       \ctensor_{\eta_i,\TP_*(k)}\Gr^\bullet\TP(X)[-2\bullet]\right)_0,
 \qquad i=L,R .
\end{tikzcd}
\]
The arrow sends $a\otimes c$ to $a\otimes(c\,\sigma^0)$.
Using the right vertex on the source of descent and the
left vertex on its target gives $\mathcal U_{\mathfrak X}$
and the first equality of \eqref{eq:total-periodic}.
The inverse is given by the reversed descent isomorphism.
Keeping the derived coefficient complex here is essential.
Already on its zeroth homology, every continuous $\wc$-linear
functional to $\wc$ kills the positive divided powers by
Remark~\ref{rem:torsion}.
Moving $\sigma^j$ across the tensor product at the right
vertex gives $\eta_R(\sigma)^j$. Now divide by $\sigma^j$
at the left vertex and use \eqref{eq:cyclic-units}.
Multiplication by $L$ in homological degree zero acts on
the entire derived target. These equalities on tensors
specify maps of complexes.

The same translation by the period at a chosen vertex works
on every string. For compatibility with all faces one uses
the images of the period at the respective vertices.
Taking $a=r=0$ in \eqref{eq:filtered-inversion} identifies
$\TC$ with circle step zero of $\TP$ in each motivic
filtration degree $j$. For example, the following square
recovers the negative cyclic coaction
\begin{equation}\label{eq:recover-negative}
\begin{tikzcd}[column sep=huge,row sep=huge]
 \cN^{\geq j}R\Gamma_{\crys}(X/\wc)
    \arrow[r,"\sigma^j","\sim"']
    \arrow[d,"{L^j\mathcal U_{\mathfrak X}(1\otimes-)}"']&
 \Gr^j\TC(X)[-2j]\arrow[d,"{\rho_{\TC,j}}"]\\
 F_{\rm circ}^j\big((C^1_{\mathfrak X,\TP})_0\big)
    \arrow[r,"\sigma^j","\sim"']&
 (C^1_{\mathfrak X,\TC})_j .
\end{tikzcd}
\end{equation}
Both horizontal arrows use $\can$ to identify the right side
with circle step zero. They multiply by the $j$-th power
of the period at the left vertex.
For $\THH$ in weight $j\geq0$, \eqref{eq:circle-gr}
directly gives isomorphisms
of cosimplicial complexes
\begin{equation}\label{eq:periodic-graded-recovery}
 \Gr_{\rm circ}^j\big((C^\bullet_{\mathfrak X,\TP})_0\big)
           \simeq (C^\bullet_{\mathfrak X})_j\,\upsilon^j .
\end{equation}
They respect multiplication in $j$, since $\upsilon$ is
common to all vertices. In particular we need only circle
graded degree zero of this filtered diagram to obtain
$(C^\bullet_{\mathfrak X})_0$.
\end{proof}

\subsection{The successive thickenings}\label{subsec:partial-lift}
We use weight zero of \eqref{eq:coherent-nerve} before
localization. Inverting $u$ would replace the original
weight-zero complex by the colimit over all conjugate steps.
At the original zeroth vertex in filtration degree $j=0$
the smooth coefficient is simply $\cO_X$. We keep both unit maps on
the derived tensor powers of $k$ over $\cO/\omega^m$.
In particular the cosimplicial diagram is a diagram of
$\cO/\omega^m$-algebras, with the structure maps supplied by the
base diagram. Choosing a single $k$-algebra structure on each
term need not make all its cofaces $k$-linear.

\begin{theorem}\label{thm:recover-sheaf}
Let $C^\bullet_{\mathfrak X}$ be constructed from the coherent
coaction on $X$ by \eqref{eq:coherent-nerve}. For every $s\geq0$
there is a natural isomorphism of sheaves of $\cO/\omega^m$-algebras
\begin{equation}\label{eq:adams-thickening}
 \pi_0\Tot_s (C^\bullet_{\mathfrak X})_0
        \ \cong\ \cO_{\mathfrak X}/\omega^{s+1}\cO_{\mathfrak X}.
\end{equation}
The subscript $0$ means filtration degree $j=0$ before
localization. The isomorphisms take restriction in the tower
to reduction of the lift. In particular the unaugmented
diagram through descent degree $m-1$ determines the marked
lift up to isomorphism. The same holds for the coherent
negative cyclic coaction, or for $\mathcal U_{\mathfrak X}$
with its filtered multiplicative descent data.
\end{theorem}

\begin{proof}
We use the lift to verify what the construction on the left
of \eqref{eq:adams-thickening} computes. Here unlabelled
tensor products and powers are derived over $\cO/\omega^m$.
All weights in \eqref{eq:amitsur-lift} are nonnegative, so its weight zero is
\begin{equation}\label{eq:reduction-nerve}
\begin{aligned}
 (C^s_{\mathfrak X})_0
    &=\underbrace{(k\Ltensor\cdots\Ltensor k)}_{s+1\ \mathrm{copies}}
                         \Ltensor_{\eta_L,k}\cO_X\\
    &\simeq\cO_{\mathfrak X}\Ltensor
           \underbrace{k\Ltensor\cdots\Ltensor k}_{s+1\ \mathrm{copies}} .
\end{aligned}
\end{equation}
The first line uses the marked special fiber, the known
cooperations of the base and the coaction specifying the
first coface. The second uses the augmentation. Indeed $\Gr^0_{\ev}\THH(\mathfrak X)=\cO_{\mathfrak X}$ by
\eqref{eq:smooth-chart}, and smoothness makes
$\cO_{\mathfrak X}\Ltensor_{\cO/\omega^m}k=\cO_X$.
The fiber of $\cO/\omega^m\to k$ is the ordinary ideal $(\omega)$.
Thus \eqref{eq:adams-cubes}, with $s$ replaced by $s+1$, gives
\[
 (\omega)^{\Ltensor(s+1)}\Ltensor\cO_{\mathfrak X}
 \xrightarrow{\ \mathrm{mult}\ }\cO_{\mathfrak X}
 \longrightarrow\Tot_s(C^\bullet_{\mathfrak X})_0 .
\]
The left term is connective. Its $\pi_0$ is the ordinary
tensor product, and the image of multiplication on $\pi_0$
is $\omega^{s+1}\cO_{\mathfrak X}$. The augmentation is
therefore surjective on $\pi_0$ with this kernel. Since it
preserves multiplication, \eqref{eq:adams-thickening} is an
isomorphism of algebras. Naturality in the cube gives
\[
\begin{tikzcd}[column sep=large,row sep=large]
 \pi_0\Tot_s(C^\bullet_{\mathfrak X})_0
   \arrow[r]\arrow[d,"\sim"']&
 \pi_0\Tot_{s-1}(C^\bullet_{\mathfrak X})_0
   \arrow[r]\arrow[d,"\sim"']&
 \pi_0(C^0_{\mathfrak X})_0\arrow[d,equal]\\
 \cO_{\mathfrak X}/\omega^{s+1}
    \arrow[r]&\cO_{\mathfrak X}/\omega^s\arrow[r]&\cO_X
\end{tikzcd}
\qquad (s\geq1).
\]
At $s=m-1$ this gives the structure sheaf, its base algebra
structure and its reduction to $\cO_X$. These data on the
space $|X|$ give the marked scheme. Conversely an isomorphism
of marked lifts induces an equivalence of their diagrams,
compatible with the marking. For $\TC$ apply
Proposition~\ref{prop:one-coaction} in circle graded degree
zero and then the argument above. In terms of the one
periodic automorphism, \eqref{eq:periodic-graded-recovery}
gives the identical formula
\[
 \pi_0\Tot_s\!\left(
   \Gr_{\rm circ}^0\big((C^\bullet_{\mathfrak X,\TP})_0\big)
              \right)\simeq\cO_{\mathfrak X}/\omega^{s+1}.
\]
Thus only the first circle quotient is required, with its
derived tensor products and all the indicated cofaces.
\end{proof}

In particular the Adams filtration on the structure sheaf
is exactly the filtration by powers of the ideal of $X$.
For $s\geq1$ one has
\[
 \ker\big(\cO_{\mathfrak X}\longrightarrow
       \pi_0\Tot_{s-1}(C^\bullet_{\mathfrak X})_0\big)
           =\omega^s\cO_{\mathfrak X}.
\]
For $1\leq s<m$ the kernel of the map from stage $s$ to
stage $s-1$ in \eqref{eq:adams-thickening} is canonically
identified with $\cO_X$ by multiplication by $\omega^s$,
using flatness and the chosen uniformizer. It is square-zero.
Thus each transition on $\pi_0$ gives the actual extension
of ringed spaces at that order. For example, when $\omega=p$
and $m=2$, already the first partial totalization for the
point has $\pi_0=W_2(k)$, although every term is a module
over $k$ via its first vertex. The higher homotopy sheaves
give a useful check on the convergence assertion. For example
the same fiber sequence gives
\[
 \pi_1\Tot_s(C^\bullet_{\mathfrak X})_0
    \cong
 \ker\!\left(\cO_{\mathfrak X}/\omega^{m-1}
         \xrightarrow{\ \omega^{s+1}\ }\cO_{\mathfrak X}\right)
   =\frac{\omega^{\max(m-s-1,0)}\cO_{\mathfrak X}}
          {\omega^{m-1}\cO_{\mathfrak X}} .
\]
Indeed $1\mapsto\omega$ identifies $\cO/\omega^{m-1}$ with
$(\omega)$, and the same cyclic module is obtained on $\pi_0$
of each positive tensor power. In these coordinates the
transition on $\pi_1$ is multiplication by $\omega$. Thus the
groups can be nonzero at every positive stage even though their
inverse limit vanishes.

\begin{corollary}\label{cor:adams-edge}
On applying derived global sections, the edge in filtration
degree $j=0$ is
\begin{equation}\label{eq:global-edge}
 E_\infty^{-a,0}=
 \on{im}\big(H^a(\mathfrak X,\cO_{\mathfrak X})
                  \longrightarrow H^a(X,\cO_X)\big)
 \ \subseteq\ E_1^{-a,0}=H^a(X,\cO_X).
\end{equation}
In particular a class of $H^a(X,\cO_X)$ survives all the
differentials from the edge if and only if it lifts to
$H^a(\mathfrak X,\cO_{\mathfrak X})$.
\end{corollary}
\begin{proof}
Derived global sections preserve limits and the null composites
of Proposition~\ref{prop:adams}. Thus the spectral sequence
of the resulting tower converges strongly to the cohomology
of $\cO_{\mathfrak X}$. Its first filtration step on the
abutment is the kernel of restriction to the zeroth partial
totalization. This proves \eqref{eq:global-edge}. For instance
the $e$-component of the first differential is $B_e$, the
negative of the boundary for $\mathfrak X_2$ calculated in
Section~\ref{subsec:higher-dr}.
\end{proof}

There is an important distinction between \eqref{eq:global-edge}
and \eqref{eq:adams-thickening}. An individual differential
tests a cohomology class. The partial totalizations on opens,
with their products and restriction maps, recover the extension
of the structure sheaf. Even for the point the higher
differential in Example~\ref{ex:adams0} for $m>2$ involves
information beyond the coproduct on homotopy groups.

\subsection{Which crystalline classes lift?}
The same edge calculation has an interpretation for the
crystalline complex. In this subsection we take derived
global sections throughout. For clarity write
$C^\bullet_{\mathfrak X,\TP}$ and $C^\bullet_{\mathfrak X,\TC}$
for their derived global sections as well.

\begin{corollary}\label{cor:prismatic-edge}
Suppose $X/k$ is smooth proper. In motivic filtration degree
$j$ and cohomological degree $a$ the two edges are
\begin{equation}\label{eq:prismatic-edge}
\begin{aligned}
 E_\infty^{2j-a,0}(\TP)
  &=\on{im}\big(H^a(\Gr^j\TP(\mathfrak X)[-2j])
               \longrightarrow H^a_{\crys}(X/\wc)\,\sigma^j\big),\\
 E_\infty^{2j-a,0}(\TC)
  &=\on{im}\big(H^a(\Gr^j\TC(\mathfrak X)[-2j])\\[-1mm]
  &\hspace{25mm}\longrightarrow
           H^a(\cN^{\geq j}R\Gamma_{\crys}(X/\wc))\,\sigma^j\big).
\end{aligned}
\end{equation}
In particular in motivic filtration degree $j=0$ a crystalline
class survives if and only if it is the restriction of a class
in the Nygaard-completed absolute prismatic cohomology of
$\mathfrak X$. Its first test is invariance under
$\mathcal U_{\mathfrak X}$ on cohomology.
\end{corollary}
\begin{proof}
For $\TP$ the two cofaces out of the zeroth vertex are the
coaction and extension by the left unit. For
$c\in H^a_{\crys}(X/\wc)$ formula \eqref{eq:total-periodic}
therefore gives
\[
 \sigma^{-j}d_1(c\,\sigma^j)
   =L^j\mathcal U_{\mathfrak X}(1\otimes c)-1\otimes c
    \quad\text{in }H^a\big((C^1_{\mathfrak X,\TP})_0\big).
\]
Here the normalized group is included in the group on the
right by \eqref{eq:descent-index}. For $\TC$ use the same
calculation on the circle steps in \eqref{eq:recover-negative}.

More generally for $r\geq0$ one has
\[
 E_{r+1}^{2j-a,0}(\TP)
 =\on{im}\!\left(
  H^a\big(\Tot_r(C^\bullet_{\mathfrak X,\TP})_j\big)
       \longrightarrow H^a_{\crys}(X/\wc)\,\sigma^j\right).
\]
Indeed, let $F^s$ be the fiber of the map from the totalization
of the shifted weight $j$ diagram to $\Tot_{s-1}$. There is
no incoming differential in descent degree zero. As usual the quotient of two filtration steps denotes
their cofiber. By the derived exact couple a class of
$H^a(F^0/F^1)$ survives to
page $r+1$ precisely when its boundary in $H^{a+1}(F^1)$
comes from $H^{a+1}(F^{r+1})$. Equivalently its boundary in
$H^{a+1}(F^1/F^{r+1})$ vanishes. This is the condition to lift
to $H^a(F^0/F^{r+1})$, giving the formula. Thus the later
differentials test whether the class admits compatible lifts
over longer strings. The proof for $\TC$ is identical.

Strong convergence in Corollary~\ref{cor:complete-convergence}
identifies the limiting edges with \eqref{eq:prismatic-edge}.
Finally $\Gr^0\TP(\mathfrak X)$ is the Nygaard-completed
absolute prismatic complex. More generally the shifted periodic
piece in weight $j$ is its Breuil--Kisin twist by $j$,
and the shifted negative cyclic piece is Nygaard step $j$
of this twist. These comparisons follow from
\cite[Theorem 1.12]{BMS2} and
\cite[Definition 6.2.5 and Theorem 6.2.8]{Bhatt-Lurie1}
on the quasisyntomic affine opens of $\mathfrak X$.
On $X$ they give the crystalline targets with the chosen
period $\sigma$.
\end{proof}

\subsection{The first operator and the first thickening}
\label{subsec:first-recovery}
We next ask how much can be read from a single endomorphism
of the de Rham complex. In this subsection all morphisms of
complexes on $X$ are taken in $D(\cO_X)$, and after twisting
in $D(\cO_{X^{(1)}})$.

\begin{lemma}\label{lem:first-linearization}
For $r=1,2$ linearization gives natural equivalences
\[
  \Gr^1_{\ev}\THH(\mathfrak X_r)[-2]
    \ \xrightarrow{\ \sim\ }\
  \Gr^1_{\ev}\HH(\mathfrak X_r/\wc)[-2]
    \ \xrightarrow{\ \sim\ }\ L_{\mathfrak X_r/\wc}[-1].
\]
They commute with reduction. For $r=1$ the inclusion of the
class $u$ is the first arrow of the transitivity triangle
\begin{equation}\label{eq:first-triangle}
 \cO_X\xrightarrow{\,u\,}L_{X/\wc}[-1]
    \xrightarrow{\ q\ }\Omega^1_{X/k}[-1]\longrightarrow\cO_X[1].
\end{equation}
\end{lemma}
\begin{proof}
The morphism to $\Spec\wc$ is a local complete intersection,
since $\cO/\omega^r=\wc[z]/(E_\omega(z),z^r)$ and
$\mathfrak X_r$ is smooth over it. Thus the second equivalence
is the weight-one part of the Hochschild--Kostant--Rosenberg
filtration by \cite[Theorem 5.0.2]{Evenfil}.

For the first map take the same polynomial variables on both
sides of \eqref{eq:smooth-chart}, over $\Sp$ on the left and
over $\wc$ on the right. The polynomial covers and their
iterated diagonals correspond by linearization. On the right
this follows by the pushout of Lemma~\ref{comeuu} applied to
$\HH(-/\wc)$, or by base change of the spherical polynomial
cover. Both diagrams are even, so it suffices to compare their
groups in topological degree two. In the coordinates of
\eqref{eq:smooth-chart} the comparison takes the generators
to the conormal classes of
\[
 E_\omega(z_1),\qquad z_1^r,\qquad z_{i+1}-z_i,\qquad
 x_{\nu,h+1}-x_{\nu,h}.
\]
The first two maps are the degree-two maps of Lemma~\ref{comeuu}.
The others are the conormal maps for the polynomial diagonals.
These equations form a regular sequence in the polynomial
case, so their classes give a basis on both sides. The same
holds after the \'etale base change of \eqref{eq:smooth-chart}.
This proves the assertion by totalization. The map checked on
these covers is the natural linearization map, hence the
identifications are compatible on overlaps and with reduction.
For $r=1$ the class $[p]$ comes from $L_{k/\wc}[-1]$, giving
\eqref{eq:first-triangle}.
\end{proof}

\begin{theorem}\label{thm:first-recovery}
Two marked smooth lifts give the same $D_1^{(1)}$ on
$\tau_{\leq1}F_{X/k,*}\Omega^\bullet_{X/k}$ if and only if their
reductions modulo $\omega^2$ are isomorphic as marked lifts.
In the unramified case the weight-one projector of the
$\mu_p$-action on this truncation suffices. In either case
one may equivalently use the restriction of $\overline P_p$
to this truncation under crystalline--de Rham comparison.
\end{theorem}
\begin{proof}
The implication from isomorphic reductions follows from
Section~\ref{sec:examples}. Conversely we may replace the lift
by $\mathfrak X_2$. Since $k$ is perfect we can undo the twist
in \eqref{eq:conj}. We work first in weight $j=1$ before
localizing. Project the first factor of $\rho_{\mathfrak X_2}$
to $k[u_L]\pd b$ and then project to $b^{[1]}$ over $k[u_L]$.
By Lemma~\ref{lem:first-linearization} this gives a map
\[
  \ell_{\mathfrak X_2}\colon L_{X/\wc}[-1]\longrightarrow\cO_X .
\]
It is $\cO_X$-linear because the projection to homological
degree zero is multiplicative and is the identity on the
weight-zero algebra $\cO_X$. The entire projected coaction
in weight one is $y\mapsto 1\otimes y+b\otimes\ell_{\mathfrak X_2}(y)$.
Applying it to $u$ and then applying \eqref{eq:localized-coaction}
to a general $y$ gives
\begin{equation}\label{eq:linear-projection}
 \ell_{\mathfrak X_2}u=-\overline{p/\omega}\,\id,\qquad
 D_1|_{L_{X/\wc}[-1]}=
      \overline{p/\omega}\,\id+u\ell_{\mathfrak X_2}.
\end{equation}
Indeed, after division by $u_R$ the numerator is
$y/u+x\ell_{\mathfrak X_2}(y)$ and the additional factor
is $(1-\overline{p/\omega}x)^{-1}$. On step one the second
summand is included from step zero by $u$.
Postcomposition with $u$ on maps from $L_{X/\wc}[-1]$ to
$\cO_X$ is injective by \eqref{eq:first-triangle}, since
\[
 \on{Hom}_{D(\cO_X)}
       (L_{X/\wc}[-1],\Omega^1_{X/k}[-2])=0 .
\]
The source has cohomology in degrees $0,1$ and the target
in degree $2$. Thus $D_1$ determines $\ell_{\mathfrak X_2}$.

\smallskip\noindent
\emph{The unramified case.}
Identify $\omega\cO_{\mathfrak X_2}$ with $\cO_X$ by
$\omega y\mapsto y\bmod\omega$. Consider the composite
\begin{equation}\label{eq:extension-character}
 \begin{tikzcd}[column sep=large]
 L_{X/\wc}[-1]\arrow[r]&
 L_{X/\mathfrak X_2}[-1]\arrow[r,two heads]&
 \pi_0(L_{X/\mathfrak X_2}[-1])=\omega\cO_{\mathfrak X_2}
       \arrow[r,"\sim"]&\cO_X .
 \end{tikzcd}
\end{equation}
It represents the square-zero extension
$0\to\cO_X\xrightarrow{\omega}\cO_{\mathfrak X_2}\to\cO_X\to0$
as sheaves of $\wc$-algebras. Indeed, take a polynomial
presentation of $\cO_X$ with generators lifted to
$\cO_{\mathfrak X_2}$. The first two arrows send a relation to
its value on these lifts in the square-zero ideal. This is
the description of the extension class in
\cite[Tag 08U6, Lemma 91.7.4 and Remark 91.7.5]{Stacks}.
The naive cotangent complex there is the truncation in
degrees $-1,0$, which here is $L_{X/\wc}$ itself.
In particular \eqref{eq:extension-character} sends $[p]$
to $\overline{p/\omega}$.

We claim that $\ell_{\mathfrak X_2}$ is the negative of
\eqref{eq:extension-character}. To see the factorization,
consider the augmented diagram of \eqref{eq:amitsur-lift}.
Its two composites from the augmentation to descent degree
one agree. After projection of the cooperations to homological
degree zero and restriction to weight one this says
\[
\begin{tikzcd}[column sep=large,row sep=large]
 L_{\mathfrak X_2/\wc}[-1]\arrow[r,"\mathrm{red}"]
       \arrow[d,"\mathrm{red}"']&
 L_{X/\wc}[-1]\arrow[d,"{(\id,\ell_{\mathfrak X_2})}"]\\
 L_{X/\wc}[-1]\arrow[r,"{(\id,0)}"']&
 L_{X/\wc}[-1]\oplus b\cO_X .
\end{tikzcd}
\]
This square is over $\cO_{\mathfrak X_2}$, acting on the
other terms through reduction. By adjunction the composite
\[
 L_{\mathfrak X_2/\wc}|^{\mathbb L}_X[-1]\longrightarrow
 L_{X/\wc}[-1]\xrightarrow{\ell_{\mathfrak X_2}}\cO_X
\]
is zero, where the restriction is derived. Transitivity now
factors $\ell_{\mathfrak X_2}$ through $L_{X/\mathfrak X_2}[-1]$.
This complex is connective in homological degrees, so every map
from it to $\cO_X$ factors uniquely in the derived category
through its $\pi_0$. The remaining multiplier is a function
on $X$. Since $\overline{p/\omega}$ is a unit, evaluation at
$[p]$ in \eqref{eq:linear-projection} makes it $-1$.
This proves the claim. The extension class determines the
marked lift since $\cO/\omega^2=\wc/p^2$.

Moreover \eqref{eq:linear-projection} gives
$D_1^2=\overline{p/\omega}\,D_1$ on this step. The projector
$\overline{\omega/p}\,D_1$ kills the copy of $\cO_X$ and
induces the identity on $\Omega^1_{X/k}[-1]$. It commutes
with the $\mu_p$-action by commutativity of the acting group.
The two summands have characters $1,T$, respectively, by
Theorem~\ref{thm:intro-dr}. Thus its twist is exactly the
weight-one projector, also for $p=2$.

\smallskip\noindent
\emph{The ramified case.}
Here $\ell_{\mathfrak X_2}u=0$. Hence
$\ell_{\mathfrak X_2}$ comes from a unique map
$\Omega^1_{X/k}[-1]\to\cO_X$ by precomposition with $q$ in
\eqref{eq:first-triangle}. Uniqueness follows from
$\on{Hom}_{D(\cO_X)}(\cO_X[1],\cO_X)=0$. This is precisely
the adjacent-step map of Proposition~\ref{prop:ks} before the
twist. Its extension class determines the marked deformation
over $k[\omega]/\omega^2$. Indeed smoothness gives local
$k$-algebra sections of reduction. On an overlap the difference
of two sections divided by $\omega$ is a derivation into
$\cO_X$. Applying the universal differential shows that the
same derivations give the differences of the splittings of
\eqref{eq:ks}. Equality of the classes lets us change the local
sections by derivations so that the gluing maps agree.

Finally $\overline P_p=-D_1^{(1)}$ by \eqref{eq:all-reductions},
applied on opens before taking global sections. Here we retain
the $\cO_{X^{(1)}}$-linear structure supplied by
\eqref{eq:twisted-compare}. Indeed on conjugate step zero its
top coaction is trivial on functions, and the vertical comparison
on functions is pullback along $F_{X/k}$. Multiplicativity
makes the comparison on every step linear over this copy of
$\cO_{X^{(1)}}$.
\end{proof}

\begin{corollary}\label{cor:first-global}
Let $\mathfrak X$ and $\mathfrak X'$ be two marked lifts and
use a prime for the operators of the second. There is a
unique $\xi\in H^1(X,\mathcal T_{X/k})$ with
\[
  \ell_{\mathfrak X'_2}-\ell_{\mathfrak X_2}=\xi\circ q,
  \qquad
  (D'_1-D_1)|_{L_{X/\wc}[-1]}=u\circ\xi\circ q .
\]
Here $\mathcal T_{X/k}$ is the tangent sheaf and $\xi$ is
viewed as a map $\Omega^1_{X/k}[-1]\to\cO_X$. It vanishes
exactly when the marked first thickenings are isomorphic.
On $H^1_{\dR}(X/k)$ the two operators agree if and only if
contraction with $\xi$ vanishes on
\begin{equation}\label{eq:first-global}
 \ker\big(H^0(X,\Omega^1_{X/k})\longrightarrow H^2(X,\cO_X)\big),
\end{equation}
where the arrow is the boundary in \eqref{eq:first-triangle}.
In particular for an elliptic curve $H^1_{\dR}$ with its first
operator determines the marked first thickening.
\end{corollary}
\begin{proof}
Both maps $\ell$ have the same composite with $u$ by
\eqref{eq:linear-projection}. The triangle \eqref{eq:first-triangle}
therefore gives existence and uniqueness, using the same
vanishing of $\on{Hom}(\cO_X[1],\cO_X)$ as above. Apply
Theorem~\ref{thm:first-recovery}. By \eqref{eq:conj}, taking
first hypercohomology of the triangle and twisting gives the
exact sequence
\[
 0\longrightarrow H^1(X,\cO_X)^{(1)}
 \xrightarrow{u^{(1)}} H^1_{\dR}(X/k)
 \xrightarrow{q^{(1)}} H^0(X,\Omega^1_{X/k})^{(1)}
 \longrightarrow H^2(X,\cO_X)^{(1)} .
\]
The middle term is unchanged by truncation at one.
The map induced by $\xi$ sends a form to its contraction with
a cocycle of derivations representing $\xi$. Exactness gives
the stated criterion. On an elliptic curve $H^2(X,\cO_X)=0$
and a nonzero invariant differential identifies the tangent
sheaf with $\cO_X$, so this test detects every $\xi$.
\end{proof}

\subsection{Forgetting the multiplicative descent data}
The distinction between the linear map and its coherent
multiplicative structure already matters on sheaves.

\begin{proposition}\label{prop:linear-information}
Fix the length $m\geq2$. Regard $\mathcal U_{\mathfrak X}$ as
a morphism of filtered $\mathcal K_{\TP}(z_0,z_1)_0$-modules
on $X$, forgetting its multiplicative descent compatibilities. On marked lifts which
extend smoothly to $\cO/\omega^{m+1}$, the homotopy class of
this morphism depends only on the marked first thickening.
\end{proposition}
\begin{proof}
It suffices to compare $\rho_{\TP,0}$ as a filtered
$\wc$-linear map, since extending scalars and multiplying
gives $\mathcal U_{\mathfrak X}$ by \eqref{eq:total-periodic}.
In \eqref{eq:small-cyclic} project onto the subcomplex
$r=r_i=0$ for all $i$, retaining the empty list and all the
rows indexed by $n$ alone. In motivic filtration degree $j=0$
this subcomplex is
\[
  \wc\ \times\ \prod_{n>0}
       \big(e\,z^{[n-1]}\xrightarrow{\,n\,}z^{[n]}\big)
\]
over $\wc$, with the induced circle filtration.
It is the same at every length $m\geq2$. The map to length
two in Proposition~\ref{prop:longer-lift} is the identity here
and takes the complementary subcomplex into the complement.
Naturality of the coaction therefore identifies the projection
of $\rho_{\TP,0}$ with the same projection for $\mathfrak X_2$.

Now use a lift to length $m+1$ and the map back to length $m$.
For fixed $r,(r_i)$ in the complement this map is multiplication
by $z^N$, where $N=r+\sum_i p^{i+1}r_i>0$, allowing all $n$.
The homotopy from Proposition~\ref{prop:longer-lift} satisfies
\[
 \partial(ez^{N-1}\cdot -)+(ez^{N-1}\cdot -)\partial
       =z^N\cdot - .
\]
It respects the circle filtration since $e$ has circle
filtration zero and $z$ has filtration at least one.
It acts separately on each fixed $r,(r_i)$ and therefore
extends to the completion and through the tensor with the
smooth complex. The complementary projection of $\rho_{\TP,0}$
is consequently null as a filtered linear map. The two
projections prove the assertion. This homotopy is only used
on a single arrow as a map of modules. It supplies no
identification of the multiplicative diagrams on strings.
\end{proof}

\begin{example}\label{ex:long-cubics}
Let $m\geq3$, $p>3$, and choose $a\in k^\times$ with
$4+27a^2\ne0$. Let $\widetilde a$ be its Teichm\"uller lift.
Consider the smooth projective cubics over $\cO/\omega^m$
given on the affine chart by
\[
 y^2=x^3+x+\widetilde a,\qquad
 y^2=x^3+x+\widetilde a+\omega^{m-1}.
\]
They agree over $\cO/\omega^{m-1}$, and both equations
give smooth lifts over $\cO$. Their $j$-invariants differ by
\[
 -\frac{1728\cdot4\cdot54\widetilde a}
        {(4+27\widetilde a^2)^2}\,\omega^{m-1}
         \pmod{\omega^m},
\]
which is nonzero. Thus these are distinct even as unmarked
lifts. Proposition~\ref{prop:linear-information} shows that
their filtered linear automorphisms $\mathcal U_{\mathfrak X}$
agree up to homotopy. The formula \eqref{eq:total-periodic},
restriction to circle step zero and passage to the circle
graded pieces give the same individual operations in
Theorem~\ref{thm:intro-crys} and \eqref{eq:universal-operator}.
One can also check this directly for $\THH$. By
Proposition~\ref{prop:longer-lift} the components involving
$f,z_i,c_i$ vanish, and reduction to length two fixes
$u_L,b^{[n]},e$. Nevertheless \eqref{eq:adams-thickening}
distinguishes the two structure sheaves at stage $m-1$.
\end{example}

\subsection{The loss of information on taking global sections}
\label{subsec:global-loss}
Even if we keep all the coherences, taking derived global
sections can lose the marked first thickening. We first give a
criterion which applies to all three theories.

\begin{lemma}\label{lem:hodge-test}
Let $\mathfrak X\to\mathfrak Y$ be a morphism between
quasi-compact separated smooth schemes over $\cO/\omega^m$.
If the pullback on the special fibers induces isomorphisms
\[
 R\Gamma(Y,\Omega^i_{Y/k})\longrightarrow
 R\Gamma(X,\Omega^i_{X/k})\qquad (i\geq0),
\]
it induces equivalences on derived global sections of the
multiplicative diagrams \eqref{eq:coherent-nerve} and
\eqref{eq:cyclic-adams}, with their filtrations, in every
descent degree.
\end{lemma}
\begin{proof}
For the zeroth vertex in \eqref{eq:coherent-nerve} apply
\eqref{eq:conj} and the finite conjugate filtration in each
weight, then undo the twist. For a string of length $s$ use
\eqref{eq:coherent-nerve} over the first vertex. The cooperations
on that string are free on homotopy groups over the first
$k[u]$ by Theorem~\ref{thm:whole-hopf}, iterating the tensor
product over consecutive vertices. As a left module the string
is therefore a sum of shifts of $k[u]$. Indeed choose the
maps from the shifted free modules given by the homogeneous
basis elements and test on homotopy groups. Tensoring this
sum with the complex on the first vertex commutes with derived
global sections. One can use the finite alternating \Cech\
complex of an affine cover, since the shifted graded pieces
are quasi-coherent by \eqref{eq:conj}. This proves the assertion
on every string. The actual comparison maps are pullbacks,
so they respect products and all the maps of strings.
For \eqref{eq:cyclic-adams} apply \eqref{eq:circle-gr} to
the finite circle quotients and pass to the derived inverse
limit. All these equivalences commute with $\can$ and the
cyclotomic Frobenius by naturality.
\end{proof}

\begin{proposition}\label{prop:global-surface}
For $p>3$ and every $m\geq2$ there is a smooth proper surface
$X/k$ with two marked lifts which are nonisomorphic already
modulo $\omega^2$, yet have equivalent multiplicative descent
diagrams after derived global sections. The equivalences induce
the identity on the marked special fiber complexes.
\end{proposition}
\begin{proof}
Over $\cO/\omega^m$ take the elliptic curve $\mathfrak E$
with equation $y^2=x^3-x$ and origin at infinity. Then
$P=(0,0)$ is a section of order two. Take two more elliptic curves $\mathfrak F_0$ and
$\mathfrak F_1$ with the same special fiber $F$, given by
\[
  \mathfrak F_i\colon\quad
  y^2=x^3+x+\widetilde a+i\omega,\qquad i=0,1 ,
\]
where $a\in k^\times$ and $4+27a^2\ne0$. Such an $a$ exists
since $p>3$. The calculation of Example~\ref{ex:long-cubics}
with perturbation $\omega$ shows that their $j$-invariants
differ modulo $\omega^2$. For instance with $k=\F_5$,
$\cO=\Z_5$, $\omega=5$ and $a=1$, the invariants modulo
$25$ are $6912/31=2$ and $6912/976=12$, respectively.

Let $\iota$ act on $\mathfrak E\times\mathfrak F_i$ by
$(Q,U)\mapsto(Q+P,-U)$. Form the diagram
\begin{equation}\label{eq:proper-quotient}
\begin{tikzcd}[row sep=large,column sep=large]
 \mathfrak E\times\mathfrak F_i
   \arrow[r,"{\mathrm{quot}\times x}"]\arrow[d]&
 (\mathfrak E/\langle P\rangle)\times\mathbf P^1
             \arrow[d,equal]\\
 \mathfrak X_i=(\mathfrak E\times\mathfrak F_i)/\langle\iota\rangle
   \arrow[r,"{\pi_i}"']&
 (\mathfrak E/\langle P\rangle)\times\mathbf P^1 .
\end{tikzcd}
\end{equation}
All products are over $\cO/\omega^m$. The top map sends
$(Q,U)$ to $(\bar Q,x(U))$, where $\bar Q$ is the image in
the quotient of $\mathfrak E$ and $x$ is the degree-two map
to $\mathbf P^1$ given by the Weierstrass coordinate.
Translation by $P$ has no fixed points. Both free quotients
exist and the quotient maps are finite \'etale torsors by
\cite[Tag 07S7]{Stacks}. In particular the $\mathfrak X_i$
are smooth proper lifts of the same surface $X$, and the
two maps $\pi_i$ have the same reduction $\pi$.

Suppose that the two marked lifts were isomorphic modulo
$\omega^2$. Work over $\cO/\omega^2$ for the moment.
The isomorphism lifts to a map of the two product covers
reducing to the identity, by formal \'etaleness of the
target cover. More explicitly the dashed arrow in
\[
\begin{tikzcd}[row sep=large,column sep=huge]
 E\times F\arrow[r,hook]\arrow[d,hook]&
 \mathfrak E\times\mathfrak F_1\arrow[d]\\
 \mathfrak E\times\mathfrak F_0\arrow[r]\arrow[ur,dashed]&
 \mathfrak X_1
\end{tikzcd}
\]
lifts the given special fiber map, where $E=\mathfrak E_k$
and the bottom arrow is the quotient followed by the
hypothetical isomorphism. Restrict to the origin of
$\mathfrak E$ in the source and project to $\mathfrak F_1$.
This gives a map $\mathfrak F_0\to\mathfrak F_1$ reducing
to the identity on $F$. It is an isomorphism. Indeed the
underlying spaces agree and on the two successive quotients
of the structure sheaves by powers of $\omega$ the map is
the identity by flatness. This contradicts the calculation
of the $j$-invariants.

It remains to check the hypothesis of Lemma~\ref{lem:hodge-test}
for $\pi$. Write $H^*(E,\Omega^*_{E/k})$ with its two gradings.
Translation by $P$ acts trivially on these groups. It fixes
constants and invariant differentials, and Serre duality
gives the assertion in cohomological degree one.
Since $2$ is invertible, taking invariants is exact. Finite
\'etale descent and the K\"unneth formula consequently give
\begin{align*}
 H^*(X,\Omega^*_{X/k})
    &\simeq \big(H^*(E,\Omega^*_{E/k})
                  \otimes_k H^*(F,\Omega^*_{F/k})\big)^{\iota}\\
    &= H^*(E,\Omega^*_{E/k})\otimes_k
                         H^*(F,\Omega^*_{F/k})^{\iota_F} .
\end{align*}
Here $\iota_F$ denotes inversion on $F$. The first factor is
pulled back isomorphically from
$E/\langle P\rangle$. The second is pulled back isomorphically
from $\mathbf P^1$ by $x$. To see this also at a branch point,
use local parameters $t$ upstairs and $t^2$ downstairs
after passage to geometric completed local rings. Invariant
functions are series in $t^2$, and invariant differentials
are multiples of $t\,dt=\tfrac12 d(t^2)$ by such series.
Thus $(x_*\Omega^b_{F/k})^{\iota_F}=\Omega^b_{\mathbf P^1/k}$
for $b=0,1$. Finiteness of $x$ and exactness of invariants
give the assertion on cohomology. These identifications are
the pullback by $\pi$ in each bidegree.

Applying Lemma~\ref{lem:hodge-test} to the two bottom maps
of \eqref{eq:proper-quotient} now gives equivalences from a
common multiplicative diagram to the diagrams of the two
lifts on global sections. Both maps on the special fiber
are $\pi^*$. Their composite, inverting one of the two,
therefore induces the identity under the marking.
\end{proof}

In particular the automorphisms \eqref{eq:universal-operator}
and \eqref{eq:total-periodic} on global cohomology agree for
these lifts. By Theorem~\ref{thm:first-recovery} their first
operators on the complexes of sheaves differ. Convergence on
global sections detects the images of the restriction maps
in \eqref{eq:global-edge} and \eqref{eq:prismatic-edge}.
Reconstruction of the marked scheme in
\eqref{eq:adams-thickening} uses the products and restrictions
to opens throughout the tower.

\appendix
\section{Comparison with the unfiltered cooperations}\label{app:comparison}

We explain the relation between Theorem~\ref{thm:whole-hopf}
and the calculation before introducing the even filtration.
In this appendix we forget the circle action. We keep the
point of the circle used for the coefficient maps.

\begin{proposition}\label{prop:unfiltered}
For $m\geq2$ the spectral sequence from the even filtered tensor
product \eqref{eq:main-object} to
\[
 \pi_*\left(\THH(k)\otimes_{\THH(\cO/\omega^m)}\THH(k)\right)
\]
degenerates at $E_1$. There is a splitting on homotopy groups
compatible with the Hopf algebroid structure. In particular
\eqref{eq:whole-ring} and \eqref{eq:whole-coprod} give the
unfiltered graded Hopf algebroid by placing a class of filtration
degree $j$ and homological degree $h$ in topological degree $2j+h$.
\end{proposition}

\subsection{A filtered pushout}
Write $\Fil^\bullet_{\rm HKR}\HH(-/\Z)$ for the
Hochschild--Kostant--Rosenberg filtration of
\cite[\S2.2]{BMS2}. We use integral $\HH$ here, also for
animated rings. Its $j$-th graded piece for an animated ring $S$
is $\mathbb L\!\bigwedge_S^j L_{S/\Z}[j]$. We shall use that
this filtered functor preserves pushouts. Indeed it preserves
geometric realizations by its construction from polynomial
rings. It takes coproducts to filtered tensor products. On
associated graded this follows from the direct sum description
of the cotangent complex of a tensor product and the exterior
power formula. The filtrations and their tensors are complete,
since their $j$-th terms are $j$-connective for $j\geq0$.
Coproducts and geometric realizations suffice for the assertion
on pushouts.

\begin{lemma}\label{lem:integral-square}
The following square is a pushout of filtered commutative rings
\begin{equation}\label{eq:integral-square}
\begin{tikzcd}[column sep=large]
 \Fil^\bullet_{\rm HKR}\HH(\Z[z]/z^m\,/\,\Z)
    \arrow[r,"z\mapsto0"]\arrow[d,"z\mapsto\omega"']&
 \Z\arrow[d]\\
 \Fil^\bullet_{\ev}\THH(\cO/\omega^m)\arrow[r]&
 \Fil^\bullet_{\ev}\THH(k).
\end{tikzcd}
\end{equation}
The filtration on $\Z$ has its only graded piece in weight zero.
\end{lemma}
\begin{proof}
Use the polynomial cover with $q+1$ variables in every corner.
For the top row we claim that if $S=\Z[z]/z^m$ or $\Z$, the
natural filtered map
\[
 \Fil^\bullet_{\rm HKR}\HH(S/\Z)\longrightarrow
   \Tot_q\tau_{\geq2\bullet}\HH(S/\Z[z_1,\ldots,z_{q+1}])
\]
is an equivalence. The relative equations form a regular
sequence, so the relative Hochschild--Kostant--Rosenberg
filtration is the indicated Postnikov filtration. For the
assertion on graded pieces use the transitivity triangle
\[
 L_{S/\Z}\longrightarrow L_{S/\Z[z_1,\ldots,z_{q+1}]}
   \longrightarrow\left(\bigoplus_{i=1}^{q+1} S\,dz_i\right)[1].
\]
The last term is split augmented by zero with extra codegeneracy
deleting the first entry. The exterior power filtration gives
the same contraction for every term of positive degree in the
last variable, leaving the exterior power of $L_{S/\Z}$.
This proves the claim by completeness.

The left vertical map of relative charts is obtained from
$\Sp[z]/z^m\to\cO/\omega^m$ and the map from $\Z$ through
the coefficients of the target. Indeed base change of relative
$\THH$ of the pointed monoid algebra from $\Sp$ to $\Z$ gives
precisely the relative $\HH$ of $\Z[z]/z^m$. The right vertical
map is defined in the same way with $z=0$. These are actual
maps of the even charts, compatible with all changes of
variables. Apply $\tau_{\geq2\bullet}$ and totalize to obtain
\eqref{eq:integral-square}.

Now take associated graded and remove $[2j]$ as in
Section~\ref{sec:coop}. The square in degree $q$ is
\[
\begin{tikzcd}[column sep=large,row sep=large]
 (\Z[z]/z^m)\pd{t_{z_1^m},t_{z_2-z_1},\ldots,t_{z_{q+1}-z_q}}
       \arrow[r]\arrow[d]&
        \Z\pd{t_{z_1},\ldots,t_{z_{q+1}}}\arrow[d]\\
 (\cO/\omega^m)[u_1]\pd{t_{z_1^m},t_{z_2-z_1},\ldots,t_{z_{q+1}-z_q}}
       \arrow[r]&k[u]\pd{t_{z_1},\ldots,t_{z_{q+1}}}.
\end{tikzcd}
\]
The vertical maps preserve the divided power generators.
The top arrow kills the positive divided powers of $t_{z_1^m}$
and takes $t_{z_{i+1}-z_i}$ to $t_{z_{i+1}}-t_{z_i}$.
To compute the pushout, first note that
\[
 (\cO/\omega^m)\Ltensor_{\Z[z]/z^m}\Z\simeq k .
\]
In fact the resolution of $\Z$ has successive maps $z,z^{m-1}$,
alternately, starting with $z$ onto the augmentation ideal.
After tensoring, exactness in positive degrees is the pair of
identities $\operatorname{ann}(\omega)=(\omega^{m-1})$ and
$\operatorname{ann}(\omega^{m-1})=(\omega)$. Consequently the
pushout is $k[u_1]\pd{t_{z_1},\ldots,t_{z_{q+1}}}$, and \eqref{eq:kchart} identifies
it with the bottom right ring by an invertible change of $u_1$.
The normalized bound of Lemma~\ref{lem:interchange} applies also
to the two integral diagrams, by exactly the same monomial
decomposition. This proves the pushout assertion on graded
pieces after totalization. The source of the filtered comparison
is complete by the connectivity argument in the proof of
Proposition~\ref{prop:basechange}, proving the lemma.
\end{proof}

\subsection{Splitting the Hochschild factor}
By pasting \eqref{eq:integral-square}, the filtered algebra for
$r+1$ copies of the special fiber has the following description
using the first copy for coefficients
\begin{equation}\label{eq:split-A}
 \Fil^\bullet_{\ev}\THH(k)_0\otimes_{\Z}
 \Fil^\bullet_{\rm HKR}\HH\left(
        \Z^{\otimes^{\mathbb L}_{\Z[z]/z^m}(r+1)}\,/\,\Z\right).
\end{equation}
Here we have used preservation of pushouts by the filtered
Hochschild functor. The first factor splits as a filtered complex
of $k$-modules, with $k[2j]$ in filtration degree $j$, by the Postnikov
filtration over a field. Its multiplication respects weights
as a map of underlying complexes, since it factors through the
tensor product over $k$.

We recall the splitting of the second factor, specifying the
category in which it is used. Denote by $\mathbb L\Sym_\Z$
the free \emph{animated} commutative ring functor on connective
complexes of abelian groups. The derived tensor products of
animated rings used here have the ordinary derived tensors as
underlying complexes, as one sees by a simplicial polynomial
resolution. In augmented animated rings we have
\begin{equation}\label{eq:free-animation}
 \Z\Ltensor_{\Z[z]/z^m}\Z\simeq
        \mathbb L\Sym_\Z(\Z[1]\oplus\Z[2]).
\end{equation}
Indeed present $\Z[z]/z^m$ by the pushout of
$\Z[z]\leftarrow\Z[y]\to\Z$, with $y\mapsto z^m$ and
$y\mapsto0$. The pushout is discrete by freeness of $\Z[z]$
over $\Z[y]$. Suspension in augmented rings preserves
pushouts, and the suspension of a polynomial algebra on one
generator is $\mathbb L\Sym_\Z(\Z[1])$. The suspended map of
$y\mapsto z^m$ is zero on the degree-one generator, since it
induces zero on the conormal modules at zero. This determines
the map up to homotopy by freeness, and the suspension of the
polynomial ring has no higher homotopy groups by the ordinary
Koszul resolution. Taking the pushout gives
\eqref{eq:free-animation}. For $r$ arrows one tensors $r$ such
factors over $\Z$.

Thus the second factor of \eqref{eq:split-A} has a splitting
with terms
\begin{equation}\label{eq:split-HKR}
 \mathbb L\Sym_\Z\big((\Z[1]\oplus\Z[2])^{\oplus r}\big)
 \otimes_\Z\mathbb L\Sym^j_\Z\big((\Z[2]\oplus\Z[3])^{\oplus r}\big)
 \quad\text{in filtration degree }j .
\end{equation}
Indeed the Hochschild algebra is the free animated algebra on
the direct sum of the two displayed complexes of generators.
This follows by tensoring with
the pointed circle, since the free functor preserves colimits
and the chains of the circle split using the point. For a free
abelian group in place of $(\Z[1]\oplus\Z[2])^{\oplus r}$,
the Koszul resolution identifies the component of symmetric
degree $j$ in the shifted variable with the $j$-th exterior
power placed in degree $j$ before the shift by $[-2j]$. Hence the splitting
is the Hochschild--Kostant--Rosenberg filtration on polynomial
rings, naturally in linear maps. Resolve $(\Z[1]\oplus\Z[2])^{\oplus r}$
by simplicial free abelian groups and realize to get \eqref{eq:split-HKR}.
Multiplication adds the indicated weights.

The term of filtration degree $j$ in \eqref{eq:split-HKR} is at least
$2j$-connective. Indeed $(\Z[2]\oplus\Z[3])^{\oplus r}$ is a double
suspension of a connective complex. On a free abelian group $V$ the formula
$\mathbb L\Sym^j(V[2])=\Gamma^j(V)[2j]$ follows by a second
suspension. In a basis one resolves the augmentation of the
exterior algebra on $V[1]$ by adjoining a divided power variable
of degree two for each basis element, with differential the
corresponding exterior generator. Exactness is the same
two-term calculation as in Lemma~\ref{lem:Tate}. Realization
of a free resolution gives the connectivity bound in general.

\begin{proof}[Proof of Proposition~\ref{prop:unfiltered}]
It remains to check structure maps. The splitting
\eqref{eq:split-HKR} is respected on underlying complexes by
the maps of Hochschild algebras coming from any of the maps
between the animated rings in \eqref{eq:split-A}. To verify
this, consider the two sets of free generators in \eqref{eq:split-HKR}.
The map on $(\Z[1]\oplus\Z[2])^{\oplus r}$ is in weight zero by
the circle base point. The image of $(\Z[2]\oplus\Z[3])^{\oplus r}$
has zero projection to weight zero by the augmentation of the
circle. Its projection to weights at least two is null, since
the source is free in degrees two and three and these weights
are $4$-connective. Thus on the
generators the map is homotopic to a map respecting weights.
By freeness it is homotopic to the induced graded map after
forgetting weights. This argument uses maps of animated
algebras before forgetting to complexes.

For a map preserving the first vertex we are done. If it changes
the first vertex, the additional map to check is the inclusion
of a different copy of $\THH(k)$ into \eqref{eq:split-A}. Its
restriction to $k$ as a map of $\Z$-complexes has zero projection
to positive weights. These weights are $2$-connective, and $k$
has projective dimension at most one over $\Z$. Its value on
$u$ is in weight one since the map is filtered and weights at
least two are $4$-connective. On $k[2j]$ the map is obtained by
multiplying the coefficient map with the $j$-th power of that
value. Thus it respects weights. This argument allows the
coefficient map in weight zero to have a nontrivial extension
component. In particular it does not equate the two inclusions
of $k$ as maps of $\Z$-complexes.

The maps on the tensor products are obtained by multiplying
the maps on these two factors. Hence their maps on homotopy
groups preserve the splitting, including insertion of the middle
vertex and reversal. The filtered objects split as modules by
\eqref{eq:split-A}--\eqref{eq:split-HKR}, with finitely many
weights in every homotopy degree. Their spectral sequences
therefore degenerate and the maps just computed agree with the
associated graded maps. Theorem~\ref{thm:whole-hopf} now gives
the assertion. We have proved a splitting of the Hopf algebroid
on homotopy groups. No multiplicative splitting of $\THH(k)$
as a filtered commutative ring spectrum is used.
\end{proof}

\begingroup
\raggedright
\bibliographystyle{alpha}
\bibliography{ref}
\endgroup
\end{document}